\documentclass[10pt,letterpaper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in,headheight=15pt]{geometry}
\usepackage{fancyhdr,url}

\newtheorem*{mainthm}{Intermediate bound}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}[lemma]{Proposition}

\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}

\usepackage{booktabs}
\usepackage[hidelinks,hypertexnames=false,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={An explicit order bound for graceful trees},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem*{goal}{Main theorem}
\newcommand{\proofpart}[2]{%
\clearpage
\setcounter{section}{0}\setcounter{lemma}{0}\setcounter{equation}{0}
\renewcommand{\thesection}{\arabic{section}}
\fancyhead[R]{\small Part #1\quad #2}
\phantomsection\label{part:#1}\addcontentsline{toc}{part}{#1\texorpdfstring{\quad}{ }#2}
{\noindent\Large\bfseries Part #1\quad #2\par}\medskip
}

\title{An explicit order bound for graceful trees}
\author{Christopher D. Long}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
A graceful labeling of an $n$-vertex tree is a bijection to $\{0,\ldots,n-1\}$ whose edge differences in absolute value are distinct. We give the sufficient order $n\ge 10^{550000}$ using the constructions of Younso and Folz and a leaf extension theorem of Liu. The main matching is controlled by pairs of placements and moments of component orders through degree four. We bound these moments by distributing cuts among the actual components, including the cost of closing the prescribed sites. Short cyclic transfers and a variable number of arms in the trees reserved for missing differences reduce the required order further. The result leaves the conjecture for smaller orders open.
\end{abstract}

\section*{Introduction}
A graceful labeling, or $\beta$-valuation in the terminology of Rosa \cite{Rosa}, uses every difference from 1 to $n-1$ exactly once. The aim here is to bound the order of a possible counterexample to the graceful tree conjecture.

\begin{goal}
Every tree of order $n\ge 10^{550\,000}$ admits a graceful labeling.
\end{goal}

Set $E_0=1$ and $E_{i+1}=2^{E_i}$. Since $10^{19728}<E_5=2^{65536}<10^{19729}$, our threshold lies between $E_5$ and $E_6$. The preceding version \cite{V} gave $1+2^{10^{10^{60}}}$, between $E_6$ and $E_7$. Even the new exceptional range is far beyond practical enumeration.

\paragraph{Prior work.}
Letzter, Pokrovskiy and Williams \cite[Theorem 1.3]{LPW} obtain at least $(1-\varepsilon)n$ different lengths for every sufficiently large tree at fixed $\varepsilon>0$. Younso \cite{Y} and Folz \cite[Theorem 1.1]{F} give the asymptotic graceful conclusion. Folz also controls the number of edges missing a common cut and provides a Lean development. We use their explicit procedures. In particular we must quantify the sizes needed for those procedures before invoking them. The quantitative problem for arbitrary trees was treated in earlier versions of this paper \cite{T,V}.

Two restricted bounds are useful for comparison. For $N$ edges and $k$ nonleaves, Liu \cite[Theorem 1.1]{Liu} gives gracefulness when $N\ge10^{1500}k$. This is one of our cases. Zhang \cite[Corollary, p.~1]{Zhang} gives an $\alpha$-labeling when a polynomial in the number of leaves is at most $N$. Our sparse test in Part V5, Section 1, uses $N\ge10^{1900}$ and $N\ge10^{1320}m$, where $m$ counts edges after suppressing vertices of degree two.

\paragraph{What must be rounded.}
A component has many possible placements. A placement asks for the component itself, its labels and the lengths it realizes. We seek disjoint requests while controlling the errors on every initial interval of long lengths. The joint choice matters. Younso \cite[Section 5]{Obstruction} gives an obstruction to retaining a prescribed assignment of lengths under rounding, and \cite{Completion} groups a label with a length at a high-degree neighbor in a related completion problem. For simultaneous objectives in uniform hypergraph matchings see Ehard, Glock and Joos \cite{EGJ}. Here the rows can have different sizes, and random availability can be correlated.

\clearpage
\section*{Guide to the proof}
The proof is organized in parts with local section, equation and theorem numbers. Part A proves the main theorem. The supporting parts give the constructions in the order in which the estimates are strengthened. They include intermediate choices of parameters to make individual arguments checkable. Each such choice applies within its own part. For the final result apply replacements in the order
\[
  \mathrm{V6},\quad\mathrm{V5},\quad\mathrm{L},\quad\mathrm{O},\quad\mathrm{S},\quad\mathrm{P},\quad\mathrm{A}.
\]
In particular $\mathrm{V5}$ is an internal part identifier. The external references V and T mean the published versions \cite{V} and \cite{T}. F denotes Folz \cite{F} and Y denotes Younso \cite{Y}. All internal parts are included here.

\begin{center}\small
\begin{tabular}{@{}lp{.76\linewidth}r@{}}
\toprule
Part & Role in the argument & Page\\\midrule
A & Adaptive decomposition, rotations, refined pair costs and final parameters & \pageref{part:A}\\
V6 & Base construction, corrected pruning, ordinary placements and completion & \pageref{part:V6}\\
V5 & Sparse reduction, exchanges, selectors and boundary estimates & \pageref{part:V5}\\
L & Local matching process, individual scales, opening and protection & \pageref{part:L}\\
O & Linear independence of requests, short initial segment and emergency lists & \pageref{part:O}\\
S & Conditional leaf placements, whole rows and the joint menu of Section 7 & \pageref{part:S}\\
P & Pair estimate, narrower boundary and two successive lists for paths & \pageref{part:P}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Which estimates to use.}
First apply V5 Section 1, including V Section 2 and Appendix A as indicated there. This leaves the case with positive proportions of both leaves and nonleaves. Use V6 Sections 3--6 and 8 for the placement rules with the modifications below. The initial degree tests and final short-length procedure use T Sections 7 and 15. The interval construction and the tree operations use F Sections 3--8 and 13--16.

Choose the opening by P Section 3, with the forest seed specified in P Section 4.1. Apply A Sections 1--3 and 6.1 to the sites, protected pieces and noise. The ordinary law uses V5 Section 2 and S Section 2. Use S Sections 4 and 7 for the private rows, replacing the rotations by A Section 4. Use P Section 2 for the boundary, with the changes of A Sections 2 and 3. Use L Section 1.4 with P Section 2.4 on individual scales. On the main scale apply P Theorem 2 with A Section 5, then A Sections 6.2--6.4. The estimates at the earlier general cutoffs are not additional lower bounds on $n$.

\paragraph{Correction to version 3.}
In Section 3 of \cite{V} the bound $b+2$ for the number of vertices of degree at most one after pruning is false. Subdivide each arm of a five-leaf star ten times. After ten rounds the remaining star has $b=1$ branch and five leaves. The degree sum gives $2+\sum_{\deg v\ge3}(\deg v-2)\le3b+2$ in a nontrivial remainder of maximum degree five. A singleton also satisfies the inequality. With $C$ eligible centers in $m_0$ original components the resulting bound is $8^{34}(4C+2m_0)$ marks, including components that disappear. Part V6, Section 3, supplies the full count. It preserves the required supply.

\paragraph{Conventions.}
The parameter $H$ counts positions in the working interval after the opening. Write $M=H-1$. A deficit $h$ refers to length $M-h$ there. Prefixes at $h$ count deficits strictly below $h$. Rates and auxiliary symbols in matching lemmas are local to those lemmas. We use standard independent-sum and bounded-difference estimates \cite{Hoeffding,M} and give the martingale estimates where needed.
\clearpage
\begingroup
\setcounter{tocdepth}{1}
\small\tableofcontents
\endgroup

\proofpart{A}{Adaptive cuts and the final bound}
A graceful labeling of an $n$-vertex tree is a bijection to
$\{0,\ldots,n-1\}$ giving different absolute differences on all edges.
\begin{theorem}\label{A:main}
Under the inputs specified below the construction gives a graceful
labeling of every tree of order $n\ge10^{550\,000}$.
\end{theorem}

Use the supporting parts listed in the guide and F for Folz \cite{F}. We amend P,
retaining its cited inputs, including the sparse reduction in V5
Section 1, the corrected pruning in V6, the work of Younso and the leaf
theorem of Liu cited there, and F Sections 3--8 and 13--16. In the
remaining case at least $10^{-1501}n$ vertices are leaves and at least
$10^{-1501}n$ are nonleaves.
For the window menus we always use S Section 7. Equation references carry the letter of their part when needed. Parameters
in the rotation and matching sections are local to their procedures.

\paragraph{Quantitative comparison.}
At a fixed loss parameter $\delta$, the main forest inventory now
allows a factor $10^{-30}F$ more pieces than P, where
$F=2\cdot10^{5350}$. The small scales still have a separate cost.
The minimum noise fraction over all exits rises from $10^{-28800}$
to more than $10^{-18250}$. In the joint application a normalized
fourth moment is bounded using a cut budget of order $n/10^{18500}$
and the actual residual forest. The path lower bound below explains
why a uniform improvement at a fixed cut budget cannot come from
rebalancing alone.

\section{Adaptive cuts and order moments}

Prescribe the seed, suppliers and necessary high vertices, with the
original exemptions and order. Close the sites $S$ under addition of a
vertex with two site neighbors. Work in the remaining forest. An intact
limb attached only to a prescribed site is already a separate component.
Keep it uncut and count its actual moments, or charge it separately as
an opening or parity omission. Exempt regions are outside the active
tree. Write $g_j(t)=3^j(t+1)^j$ for positive integer $t$, $g_j(0)=0$,
$j=2,3,4$. These functions are increasing and discretely convex even at
zero since $3^j\ge2\cdot2^j$. Thus splitting and shrinking components
can only reduce $Q_j=\sum_D g_j(|D|)$, the ordinary part of $M_j$.

\paragraph{Grid sites.}
For each free component $C$ put $n_C=|C|$ and let $a_C$ count its
attachments to $S$. Choose integers $0\le d_C<n_C$ independently.
There is a closed extension of $S$ with at most
\[
 \sum_{C:d_C>0}(2d_C+a_C-1)
\]
additional sites, for which the contributions $Q_j(C)$ from the
pieces of $C$ satisfy simultaneously, with
$q_C=\lfloor n_C/(d_C+1)\rfloor$ and $u_C=n_C-d_C$,
\[
\begin{split}
 Q_j(C)&\le \lfloor u_C/q_C\rfloor g_j(q_C)+g_j(u_C\bmod q_C)\\
       &\le 3^j(1+1/q_C)^j n_C^j/(d_C+1)^{j-1}.
\end{split}\tag{A1}
\]
Sum these bounds and the uncut contributions before adding the
boundary indices. No common order threshold is used.

Indeed repeatedly remove from the search a deepest current descendant
subtree of order greater than $q_C$, taking its root as a site.
Each child subtree then has order at most $q_C$. The detached
subtrees are disjoint so their number is at most $d_C$. Complete the
list arbitrarily to $d_C$ vertices. Insert these requests successively with closure, skipping
vertices already forced. The $a_C$
external neighbors are distinct and mutually nonadjacent by acyclicity.
Every forced insertion has at least two earlier neighbors. The induced forest
on these external neighbors and the new sites has at most its order
minus one edges, so at most $d_C+a_C-1$ further sites are forced
when $d_C>0$. No other component is affected. Concentrating the
remaining order in parts of size $q_C$ proves the first inequality.
The second uses $g_j(t)/t\le g_j(q_C)/q_C$ for $1\le t\le q_C$.

In a connected active tree with $S\ne\varnothing$, the sum of $a_C-1$
over all components off $S$ (including uncut ones) equals the number of components of $S$ minus
one, by contraction. Thus after reserving this overhead one can spend
a fixed total number of deliberate cuts to minimize any nonnegative
linear combination of
$\sum_C6^j n_C^j/(d_C+1)^{j-1}$ by successively taking the largest
remaining decrease. These are simultaneous upper bounds by (A1),
and the decreases in each component are nonincreasing. This is the separable case of marginal allocation \cite{FG}. For sharper
bounds tabulate the actual closure cost and moments for each choice
in each component, then add the tables, discarding coordinatewise
dominated vectors. The different components have no coupling in
closure. Any final closed set can be realized by the required
deliberate order with forced insertions interleaved, skipping requests
already present. Monotonicity keeps all forced vertices in the set.

\paragraph{Example.}
With one prescribed center and three paths of orders $4,17,40$
off it, spend five deliberate cuts, minimizing
$\sum_{j=2}^4\sum_C n_C^j/(10(d_C+1))^{j-1}$.
The successive decreases give $(0,1,4)$ cuts. Rooting at the attachments,
the deepest-subtree construction leaves two pieces of order four
and six of order eight with no additional closure.
For $(Q_2,Q_3,Q_4)$ it gives $(4824,124848,3289896)$,
attaining all three integer upper bounds in (A1) for this construction.
An implementation can use an exact priority queue followed
by a reverse breadth-first pass and closure.

\paragraph{Consequences for the physical choices.}
Before any further omissions a nonsite in a component of order $t$
has degree at most $t$, counting its possible site neighbor. For
$L_j=\sum_D |D|^j\le Q_j/3^j$ every component has order at most
$L_j^{1/j}$, and the total order in components larger than $u$ is
at most $L_j/u^{j-1}$. Use the first bound for a protected parity
component and the overshoot in thinning an exchange group (twice
this bound for a degree sum). In the random three-way partition,
a supply with contributions at most $2|D|$ per component has variance
at most $4L_2$ in each class, so the probability of retaining less
than a sixth of a supply $B$ in its assigned class is at most
$144 L_2/B^2$. These comparisons use only the moments at the relevant
stage. Include the protected component among virtual stops as before.
Use the actual site count in the grid and stop estimates, prescribing
the heavy vertices before cutting if necessary. The remaining
omission, supply, parity and grid inequalities still have to hold.

\paragraph{Delaying cuts until greedy completion.}
There is also a way to spend omitted order instead of grid sites.
In a free component of order $n$, use the same deepest-subtree search
at any positive integer threshold $q$, obtaining $d\le n/(q+1)$ disjoint
detached subtrees of orders $t_i$. If there is only one attachment
to the sites, root at that attachment. Set $b=2$ for at most one
attachment and $b=1$ otherwise. Within each detached subtree leave
the root blank. At a blank vertex retain the $b$ largest child
subtrees there, or all if fewer, and recursively leave the other
child roots blank. Earlier detached child subtrees begin at blank
vertices. Thus after all other vertices are treated the blanks can
be filled in increasing original depth with at most three earlier
neighbors, counting a parent, retained children and any site contact.
For $b=2$ a site contact can only replace the missing parent.
The surviving components have order at most $q$. The blanks cost at
most four times their number in vertices and incident edges, charging
each incident edge once at the later endpoint. Count the blanks as
additional virtual stops and omit their incidences before choosing
windows and exchange groups. Keep protected limbs and the parity
component separate. Use this option only where these extra costs fit.

If the current child counts are at most $b$, this costs just one
blank per cut. For child counts at most $b+1$ a detached subtree
costs at most $1+\lfloor\log_{b+1}t_i\rfloor$ blanks by descent
into its smallest child. More generally let $D\ge b+2$ bound child
counts and $\gamma=\log_D(D-b)$. The number of blanks is at most
\[
              \sum_i(2t_i^\gamma-1)
               \le 2n^\gamma d^{1-\gamma}
               \le 2n/(q+1)^{1-\gamma}.                         \tag{A2}
\]
To prove the first bound induct on subtree order $t$. For $a\ge b+2$
children the sum of the $\gamma$ powers of the smallest $a-b$ orders
is at most $(a-b)((t-1)/a)^\gamma\le t^\gamma$ by concavity,
since $(a-b)/a^\gamma$ increases up to one at $D$. The $a-b$
subtracted units in the induction cover the root and one unit of
slack. For $a=b+1$ use $2t^\gamma(1-a^{-\gamma})\ge1$ since
$\gamma\ge1/2$, $a\ge2$ and $t\ge3$. Concavity gives the rest.
For a prescribed blank root with its parent already assigned,
a complete $D$-ary tree of height $h$ forces at least
$\sum_{i=0}^h(D-2)^i$ blanks, since at least $D-2$ children must
come later at each step. Thus the exponent for $b=2$ is sharp for
this prescribed-root problem.

\paragraph{A path lower bound.}
If a path of order $n$ loses $d$ vertices to sites and omissions,
put $n-d=(d+1)v+w$ with $0\le w<d+1$. Then
\[
              Q_j\ge(d+1-w)g_j(v)+w g_j(v+1).                 \tag{A3}
\]
Indeed at most $d+1$ intervals survive and different intervals cannot
reconnect off the path. Equalizing their orders proves the bound.
On a path with free choices and $n\ge3d+2$ equality holds for all
three moments with any prescribed split between sites and blanks.
Separate balanced intervals by single removed vertices. The intervals
have at least two vertices, so closure holds. For $d=o(n)$ this
also matches the leading expression on the right of (A1) at the
same deliberate count. A spine with a leaf appended at each of a
positive fraction of its vertices gives the obstruction even with
linearly many distinct leaf parents.

The distinction between deliberate and total sites matters. Join two
centers by a path of two edges and give each center $m$ leaves. With
two sites in total and no omissions, at least one center remains
because closure would otherwise force the middle vertex. This center
has at least $m-1$ remaining leaves by closure, so $Q_4\ge 3^4m^4$.
On a path of the same order and with the same two sites available,
the optimum is asymptotic to $3^4(16/27)m^4$. Thus the path optimum
at a fixed total site count is not a universal upper bound.

\section{Adaptive protection of the forest reserve}

Use the two supplier thresholds $F=2\cdot10^{5350}$ and
$F_c=10^{1799}$ of P, with $E=10^{-1510}$,
$\eta=10^{-1501}$, $C=10^{120}F/E$ and $B=10^{-100}E/F$.
Here we treat failure of the supplier tests. Put
\[
             \alpha_f=10^{-160}\delta E/F_c .
\]
The two physical inventory conditions now suffice separately,
\[
 1000\xi T<\alpha_f H,\qquad 1000s_0<\alpha_f H/F .          \tag{F1}
\]
Retain the mean-width bounds of P, in particular
$40s_0<\xi T$ and the residual mass bound $5\xi T$.
Assume $10^{100} F F_c\delta<E$, $F\le k_0$, $F\le\xi T$, and
$10^{10}(S_{\rm seed}+k_0+n/k_0)<10^{-90}En/(FF_c)$.
Make the actual cuts, seed exclusions and parity protection first.
For the moment version replace the parity allowance $k_0$ in the
stop comparison by the bound from (A1), as in Section 6.
These exclusions provide a set of at most $10^{-98}En/(FF_c)$ genuine stops,
including every vertex of the protected component or spare leaf.
The nonleaf incidence bound for any set $D$ is
\[
            \sum_{v\in D} d_+(v)\le(F_c+2)|D|+n/C+Bn .       \tag{F2}
\]
All estimates below are on the original tree except during the
temporary selection of shapes.

\subsection{A choice between small pieces and stars}

In path mode first count leaves at parents with at least 16 leaf
children, rooting at a nonleaf. If their count is at least $\eta n/2$,
discard parents with at least $F$ leaf children, costing fewer than
$Bn$ leaves by the failed leaf test. Among the fewer than $10^5$
dyadic classes $Q\le l<2Q$ of remaining leaf counts $l\ge16$, one
gives disjoint stars on $Q$ edges with
\[
               M_c\ge10^{-70}En/Q,\qquad 16\le Q\le F.       \tag{F3}
\]
Indeed take $Q$ leaves per parent in a class accounting for at least
$\eta n/(3\cdot10^5)$ leaves. Call this the leaf-star case.

Otherwise there are at least $En$ distinct leaf parents. In leaf
mode this is the definition, and in the remaining path mode at least
$\eta n/2$ leaves have parents with at most 15 leaves each. Retain
one leaf per parent temporarily, deleting only the other original
leaves. By (F2) the degree sum on $D$ in this smaller tree is at most
$(F_c+3)|D|+n/C+Bn$. Delete vertices of degree above $4F_c+4$.
The degree sum deleted is at most $6Bn$ by applying the bound to
that very set. There are at least $.9En$ intact marked leaf edges
and at most $1+6Bn$ components.

If the degree sum at vertices of degree at least 128 in this forest
is at least $10^{-60}En$, take a dyadic class $R\le d<2R$ of these
degrees attaining at least $10^{-65}En$. There are fewer than
$10^5$ classes. From this class take vertices of one depth parity
in the original rooting, retaining at least half by number.
Each chosen vertex has at least $R-2$ nonleaf children in the
original tree, since at most one retained neighbor was an original
leaf and at most one is its parent. Select $Q=R/2$ such children.
The stars are disjoint by depth parity and unique parents.
The number is at least $10^{-65}En/(4R)$, so (F3) holds here too.
Call this the nonleaf-star case.

In the remaining case delete the vertices of degree at least 128.
There are fewer than $10^{-59}En$ components and at least $.8En$
intact marks. The deepest-top hitting argument of P gives $M_c\ge10^{-50}En$ disjoint copies of one
of the three small shapes. Indeed if fewer than $3\cdot10^{-50}En$
tops are deleted, their degree cost is below $10^{-47}En$.
The remaining forest has maximum degree 15 and neither of the two
three-arm shapes. Its components have at most $10^{28}$ original
leaves each by the same 20 rounds of pruning, contradicting the
mark count. Call this the small-shape case and set $Q=1$ for
counting candidates only. Restore all removed vertices and leaves.

\subsection{Separate supplies of isolated edges}

In either star case reserve $N_I=\lceil100\xi T\rceil+2$ isolated
edges, including the pieces for repairs and the extra assignment of
local zero. In path mode with leaf-stars use the degree-two intervals
of S. Before genuine exclusions their total order is at least
$(\eta-2E)n$ in at most $10En+1$ intervals by V5 Section 2.
Each exclusion removes at most one position and adds at most one
interval. Cutting the surviving intervals into disjoint blocks of
six, dropping the remainders, gives at least
$(\eta-3E)n/6-11En-1>\eta n/100$ blocks. Omit the central four
vertices in each chosen block and take the middle edge. Only the two
outside vertices of each path of four can have an earlier neighbor
outside. Vertices and incident edges cost $9N_I<10^{-80}\delta n$
by (F1).

In the nonleaf-star case choose these edges separately as follows.
Give each of the $M_c$ star centers weight one. Use the deepest
subtree stops of L with threshold 100 on this weight, adding at
most $M_c/100$ stops to the genuine stops. Let $D$ be all stops
together with the branch vertices of their spanning tree, so
$|D|$ is at most twice the number of stops. Discard centers in
$D$. This leaves more than $M_c/2$ centers and hence at least
$M_c/200$ occupied components off stops. Keep one center in each.
Choose the $N_I$ smallest such components. The selection fits
because $Q\le2F_c+2$ in this case and
\[
       \frac{200 N_I}{M_c}
         \le \frac{200\cdot 102\xi T Q}{10^{-70}En}
         <10^{-84}\delta .
\]
By averaging, the selected components have total order at most
$10^{-84}\delta n$.

At a retained center $w$ at most two directions contain a stop,
since $w$ is outside $D$. Choose one of its nonleaf children $v$
in another direction and a further child $u$ of $v$. Reserve $vu$.
Omit $w$ and all its directions without stops. This stays in the
chosen component and exposes at most two edges at $w$. In particular
the many neighbors of $w$ have not been charged separately as
forbidden centers. An assigned edge or the single assignment $v$
at zero is internal to the omitted region. In either construction
all neighbors of the zero vertex are blank. Its parity contribution
is known as in V6 Section 6. Grow first from $v$,
starting there if blank, and place $w$ with at most three earlier
neighbors. All omitted directions can be finished outward.
This accounts for fewer than $10^{-80}\delta n$ vertices and
incident edges in total. For both star cases the isolated indices
fit since the individual levels use at most $20s_0$ and the main
matching and repairs each use $\lceil10\xi T\rceil$.

\subsection{Protection of the branching pieces}

Forget the temporary stops from the isolated-edge selection and
include all vertices of its omitted regions as new genuine stops.
In the small-shape case this extra set is empty. Apply the virtual
stop rule again, now at threshold $100F_c$ on one representative
of each original candidate. The set $D$ of stops and spanning
branch vertices satisfies
\[
 |D|\le 2\left(\frac{M_c}{100F_c}
        +10^{-98}\frac{En}{FF_c}+10^{-80}\delta n\right).
\]
Discard candidates meeting or adjacent to $D$. The loss is at most
$(F_c+3)|D|+n/C+Bn<M_c/2$ by (F2), (F3) and
$10^{100} F F_c\delta<E$. As in S, an original leaf of a candidate
has its only neighbor in the same candidate. This count works
regardless of the candidate's order. Thus more than
$10^{-73}En/(QF_c)$ components off stops contain a surviving
candidate. Keep one per such component.

In the small-shape case take the smallest $\lceil100\xi T\rceil+2$
occupied components, using the ordinary inventory for all three
purposes including local zero. In a star case use the smallest
\[
        N_B=\lceil20s_0\rceil+\lceil10\xi T/Q\rceil
\]
occupied components. Use the first term for individual-scale
16-stars and the second for main $Q$-stars. In either case the
number chosen is at most $200\xi T$ for small shapes, or
$22s_0+11\xi T/Q$ for stars. Dividing by the occupied count
gives less than $10^{-85}\delta$ by (F1) and $Q\le F$.
Thus the total order of chosen components is below
$10^{-85}\delta n$. Omit each piece, its immediate buffers and
their directions without stops, using the full $Q$-star even
when only 16 of its arms are to be used. This is the omission
rule of S. It cannot enter any earlier omitted region, and exposes
at most two further edges per buffer. Thus omitted order plus incidence is at most four
times the selected order. The original parity budget holds. After using any connected part, finish the
piece and then its buffers and omitted branches. In particular a
large star center need never be placed after all its leaves.
The exchange arrays and windows are chosen after these omissions,
so only the already budgeted incidence losses enter their counts.

\subsection{Varying the number of arms at the main scale}

For a star on $l\ge16$ edges give the center slope one and all leaves
slope ten. The normalizer and profiles of P become
\[
 A_l=l/11,\qquad V(x)=g(x/11),\qquad
 J_l(x)=\frac{11}{2l}g(x/2)+\frac{11}{20}g(x/20)\le J_{16}(x).
\]
Use $l=16$ on the individual scales $t+U<s_0$, and $l=Q$ thereafter.
In the branching measure of V5 use $A_l$ at each $t$. Before deleting
collisions the deficit mass is exactly the same as for 16 arms,
while label loads only decrease. Indeed given the base and orientation
each edge has the very same law, and $l/A_l=11$. The total contribution
of leaves at any depth is unchanged, and that of the center decreases.
This argument includes floors, the one-sided correction at the individual
scales and any independent per-vertex grid restriction on the main
scales using the same law at each leaf. Thus the capacity estimates
with those restrictions need only be checked for the 16-star.

Each main star pays $Q$ deficits with multiplicities before deletions.
Its family has mass at most $5\xi T/Q$ by the residual bound. Spread
uniformly among $\lceil10\xi T/Q\rceil$ indices for load at most $1/2$
each. Use $r_i=2Q+2$, sufficient for the index, $Q+1$ labels and $Q$
lengths. The contribution to each moment is at most
\[
       (11\xi T/Q)(3Q)^j\le 10^3H k_0^{j-1},\qquad 2\le j\le4 .
\]
For the independent projection bound condition on the base and
orientation. Given $u$ independent numerical projections there are
at most $r_i^u$ role choices. Solve for $u$ pivots after exposing the
other depths. Each atom is at most $3/(\sigma s_0)$, even when the
grid restriction removes a third of an individual depth law.
The index load is at most one, so $A\ge 10H/(\sigma s_0)$ suffices
in the pair estimate. The lower bound of $s_0$ on the number of
main indices is needed only for the isolated-edge calculation.
The rank and marking rules are the ordinary unmarked tree rules.

Two leaf labels coincide exactly when the two corresponding deficits
coincide, and center and leaf labels are on opposite sides. Condition
on one leaf to test a coincidence. The total score loss on deleting
these rows is at most
\[
      \frac{5\xi T}{Q}\binom Q2\frac{3}{\sigma s_0} Q
            \le \frac{100 F^2\xi T}{\sigma s_0}.
\]
It suffices that $10^8F^2\xi T/(\sigma s_0)<zH$.
At main scales true seed exceptions and initial large lengths are out
of reach if $10 Z^2<s_0/3$, and small fixed lengths do not occur.
Conditioning the left depths to miss the grid removes the remaining
fixed hits. Subsequent whole-row screening is charged by the same
moments as for ordinary rows, including the added star indices.

\section{Larger noise and fewer fixed hits}

In the notation of Part P, the shift and the fixed
positions were required to fit a very small absolute allowance. We
give two separate replacements. They apply also when the main star
has more arms than the individual stars.

\paragraph{The noise cost in the forest.}
Write $R=\lceil\omega_f H\rceil$. In place of
$\omega_f H<\xi m/100$ use
\[
 R\le10^{-30}m,\qquad 10^9(\delta T+R)\le\xi T .
\]
For the profile $V$ of P the function $xV(x)$ is nondecreasing
and $V(m)=1$. Thus $xV(x)\ge m/10$ for $x\ge m/10$.
The integrated strip error in V5 (B) is still
$10^7(\delta r+\omega_f H)+10^4\epsilon_X rV(r)$ by the telescoping
bound of S. In the isolated label estimate of V5 Section 4 this gives
\[
 4(4\varepsilon+3\cdot10^4\epsilon_X)V(x)
 +4(2\xi+3\cdot10^7\delta+10^7 R/x)
 <10^{-5}V(x)+10^{10}\xi,\qquad x\ge m/10 .
\]
Indeed the term with $R/x$ costs at most $4\cdot10^{-22}V(x)$.
For smaller depths $r_h=1$ for every contributing deficit as before.
All simultaneous comparisons beyond $T$ and the mean inventory
use the second inequality above. No estimate requires $R\le\xi m$.

\paragraph{Conditioning on grid avoidance.}
We allow the number of ordinary forest sites to exceed $zH$.
Assume their labels lie on the left at depths at most $R$,
with spacing at least $10^{35}-1$ apart from initial exceptions.
Charge the seed and other exceptional fixed hits separately below.
Fixed edges between ordinary grid sites have short length.

On individual scales keep the right-side correction of P. On main
scales use its left-side counterpart when $t+U\le4R$.
In each block of $10^{20}$ consecutive integers designate its fixed
grid position if present, otherwise any one position. Condition each
left depth independently given base and orientation to miss the
designations. Right noises stay unchanged. At $t+U>4R$ the depth is
already above $R$. For isolated main edges use the conditioned uniform
split on the left at $h\le4R$ and leave larger splits alone.
Here and below we recompute isolated masses after the branching
correction, before choosing splits.

By L Section 2 the atom inflation on the changed side is below
$1+10^{-18}$. Indeed at noise length $l=\sigma(t+U)$ the designated
mass differs from $10^{-20}$ by at most $2/l$. The cumulative
change is below $5/l$, and the untouched end has variation at most
$2/l$. The convolution error on one edge is at most $10/l^2$.
Integrating as in P with $t+U\ge h/10^{13}$ gives error below
$10^{-12}$ per deficit, including the individual correction.
For a star of $Q$ arms the edge factor is $Q/A=11$ at every
base, with $A$ the sum of reciprocal edge slopes.
All changes have support below $10^{15}(s_0+R)<m/10$ in the
application, including contributing isolated splits at affected
depths. Each vertex law is conditioned on at most one side per
orientation and base. Thus the flat inflation bound $1.004017$ of P
still suffices. Both orientations together use the same bound.
The uniform split retains its coefficient bounds $6/h$ and $4/x$.
This proves the capacity and deficit estimates including the original
initial omissions, without paying for a whole main row at every grid hit.

\section{Short cyclic rotations with two carry entries}

Use the whole-row menus of S Sections 4 and 7, with groups of path
packets by absolute displacement and individual triangle packet coins.
The changes to F Section 4.5 are extra padding and a new implementation
of F Lemma 3.1. We use short cycles even for an arbitrarily long list.

\paragraph{Parameters.}
Write $K=\lfloor10^{-20}(H-1)\rfloor$ for the packet radius,
$q=10^{-1650}$, and put
\[
 (a,\nu)=
 \begin{cases}
 (q/2,5.007)&\text{on paths},\\
 (2^{-84}q,3.004)&\text{on leaves}.
 \end{cases}
\]
The path tests ask for all packets at one absolute displacement.
They use independent group coins and have probability at least $a$.
Leaf tests ask for individual packets by column and signed displacement.
Conditional on all selectors they are independent with probability at
least $a$. Indeed no two packet positions can require opposite sides of
a gate by the band separation of S, and gates on the same side are
distinct. Packet proposals have priority. Forest colors do not affect
the central bands. Thin independently to probability $a$ for lower
bounds only.

Suppose $H\ge10^{1000}$ and $Ka^\nu\ge10^{130}\log H$.
Outside probability $.001$, the following rotation works simultaneously
for all lists of $s\ge1000$ requests in each column satisfying F
Lemma 3.1, with $D$ other damaged packets, whenever
\[
                      s+D\le10^{-130}K a^\nu .                 \tag{R}
\]
Padding up to 1000 is allowed before this comparison. Requested ports
must be distinct within each column, active and intact, in $[-K,K]$.
Damage may be chosen after the menus are known. Only the actual damaged
packets are lost. A common group coin does not require common use.

\subsection{A supply of choices}

Here is a version of the box argument of S Section 3. At one choice
take $k\le2\cdot10^6$ integer variables in $[-K/10,K/10]$.
There are at most $10^8$ tests, each on a port with displacement a
nonconstant affine integer form, of gradient of $\ell^1$ norm at most
four and intercept of magnitude at most $10H$. All tested values must
stay in range. Count repeated test identities only once, identifying
opposite forms on paths. Suppose every sublist of coefficient rank $r$
contains at most $\nu r$ tests. Ranks are over the rationals.

Use an integer box of side $m=\lceil10^{21}a^{-\nu}\rceil$. Discard
points where different tests have the same identity. At most $10^{16}$
proper affine hyperplanes suffice, so at least half the points remain.
For $b$ tests the count $X$ of successful remaining points has mean at
least $m^k a^b/2$. For a fixed first point classify second points
sharing a test by the actual rank $r$ of all tests at the second point
which hit the first point's identities. Choose a basis of these hits
and prescribe its signed targets in at most $(2b^2)^r$ ways. The basis
fixes $r$ pivots given the other coordinates. Joint success costs at
most $a^{2b-\nu r}$, as there are at most $\nu r$ shared tests.
Disjoint lists are independent. Hence
\[
 \frac{\operatorname{Var} X}{(\mathbb E X)^2}
 \le 4\sum_{r\ge1}\left(\frac{2b^2}{ma^\nu}\right)^r<.001 .
\]

Choose a positive integer direction $v$ with entries at most $10^{48}$
so every nonzero integer vector of $\ell^1$ norm at most eight has
nonzero dot product with it. Indeed choose the entries in order.
A relation with last nonzero coefficient at the current index fixes
one forbidden value. The relations number at most
$16(2k+1)^7<10^{48}$ by encoding earlier coefficients with seven
signed indices or blanks. Translate $[0,m-1]^k$ by $100mjv$
for $0\le j\le\lfloor K/(10^{53}m)\rfloor$. The boxes fit.
A proper affine equality with integral gradient of norm at most eight
meets at most one box, since the variation within a box is at most
$8m$. For each pair of tests and each sign the range in one box
can meet the other range in at most one translated box. Greedy selection
thus gives at least $K/(10^{70}m)$ boxes with disjoint tested identities.
Except with probability at most $\exp(-K/(10^{71}m))$ at least
$K/(4\cdot10^{70}m)$ of them succeed by the binomial lower tail.
There are fewer than $(1000H)^{10^9}$ test lists, since a test uses
at most four signed indices, one column and one intercept. The union
failure is below $.001$. At any such choice we can therefore avoid
$10^{14}(s+D)$ affine equalities as above under (R). This includes
equalities where both entries still involve later choices, if their
difference is now determined.

\subsection{Closing each short cycle}

Use the order, partial sums, potentials $F_i$, perturbations $Z_i$,
initial released rows $y_i$ and discrepancies $T_i$ of F Lemma 3.1.
Here $x_i$ denotes the request in the column under discussion,
$T_{i+1}-T_i=y_i-x_i$, and
$|T_i|\le2.2K+2$, $|y_i|\le1.4K+2$. First make only the choices
for the initial rows, avoiding requests and damage. Choose all free
potential coordinates of one $Z_i$ together. The tests completing
at this choice are from at most two copies of the complete graph of
potential differences. Within one copy any rank-$r$ set has at most
$2r$ members on four vertices, $3r/2$ on three vertices, by summing
over connected parts. Thus the two copies cost at most $4r$ and
$3r$, respectively, and the box argument applies. The gradients
of initial entries in one physical column are distinct consecutive
differences. Complete padding rows of fresh ports can be obtained
beforehand by the same argument with one copy, using potentials in
$[-K/10,K/10]$.

For each column partition the cyclic list into $\lfloor s/1000\rfloor$
consecutive intervals with sizes differing by at most one.
With one interval retain the original cycle. Otherwise each size is
between 1000 and 1500. At every cut $j$ choose two fresh ports of
that column with displacements
\[
 c_j=\lfloor T_j/2\rfloor+u_j,\qquad
 e_j=T_j-c_j,\qquad |u_j|\le K/10 .
\]
These are two scalar tests. Equality between them excludes at most one
value. Avoid all other entries in that column. For an interval from
cut $j$ to cut $j'$ append the two pairs
\[
    (x,y)=(c_{j'},c_j),\qquad (x,y)=(e_{j'},e_j).
\]
The augmented list has equal sums in the two columns of this display.
Indeed the original sum of $y-x$ on the interval is $T_{j'}-T_j$.
Starting with discrepancy $T_j$, the discrepancy after the first
appended pair is $T_{j'}+c_j-c_{j'}$, within $.2K+1$ of
$(T_j+T_{j'})/2$, and the second restores $T_j$. Hence on every
short cycle the new discrepancy vector $T$ satisfies
$|T_i|\le2.4K+3$, and $|x_i|,|y_i|\le1.4K+3$.
Each carry port appears as output once and input once. It is released
only at its output occurrence and consumed at the input occurrence.
The transfers can be recorded together, with all releases before
putting any rows back. Thus the added entries cancel exactly and
require no initial release of the carries.

\subsection{Many transfers on a short cycle}

Fix one of these cycles of length $n_1$ with $1000\le n_1\le2000$.
Let $L=1000$ and introduce integer choices
$P_{hi}\in[-K/10,K/10]$ for $1\le h\le L$, indices $i$ cyclic.
Put $P_{0i}=0$, $P_{L+1,i}=T_i$, and define
\[
 v_{hi}=x_i+P_{h,i+1}-P_{hi},\qquad
 A_{hi}=P_{h+1,i}-P_{hi}.
\]
Then $v_0=x$, $v_{L+1}=y$ and
$A_{h,i+1}-A_{hi}=v_{h+1,i}-v_{hi}$. Apply the transfer identity
of S Section 3 for $h=L,L-1,\ldots,0$, with output $v_h$, input
$v_{h+1}$ and discrepancies $A_h$. In the notation $p-q'$ for the
chosen column, the other five differences up to orientation are
\[
 A_{hi},\quad -A_{h,i+1},\quad
 P_{h+1,i}-P_{h,i+1}-x_i,\quad
 P_{hi}-P_{h+1,i+1}-x_i,\quad A_{hi}+A_{h,i+1}.
\]
For triangles keep only the first and third of these. All entries
have absolute value below $6K$, since $|A_{hi}|\le2.5K+3$,
$|v_{hi}|\le1.6K+3$. Each intermediate $v_{hi}$ is released once
and consumed once. In every auxiliary column the two occurrences of
the same port prescribed by the transfer rule are treated as one
physical entry.

Choose the $Ln_1$ variables together. For paths the first two
auxiliary columns require the same list of absolute displacements.
Thus there are five test families, the intermediate $v$, vertical
differences $A$, the two diagonals, and the sums of neighboring $A$'s.
For triangles there are three families, the intermediate $v$, vertical
differences and the first diagonal. Write $c=1+1/L$ and
$b=n_1/(n_1-1)$. In every sublist of rank $r$ the numbers in the five
families are at most
\[
                         br,\quad cr,\quad cr,\quad cr,\quad bcr .
\]
Indeed the first gradients are cyclic differences, on which deleting
one of the $n_1$ positions leaves independent gradients. For vertical
differences and each diagonal, there are disjoint paths with $L$
variable entries and two fixed ends. Any $L$ of the $L+1$ differences
on a path are independent. The last family is the tensor product of
the vertical differences and the adjacent sums on the cycle. Deleting
any one of the adjacent sums leaves an independent family by solving
along the resulting path. Retain a uniformly chosen set of $L$ vertical
indices and $n_1-1$ cyclic indices independently. The retained tensor
products are independent, and each given member survives with
probability $1/(bc)$. Taking expectations proves the last bound.
The same deletion argument gives the preceding four bounds.
Now $b+3c+bc<5.007$ and $b+2c<3.004$.
The ranks are unaffected by column orientation signs.

In any one physical column all entries required to be distinct
have proper equality exclusions. Within one transfer sequence these
are consecutive cyclic differences, vertical or diagonal differences
on paths, or vertical differences of consecutive sums. Their coefficient
vectors within each family are distinct and nonzero, including at the
two fixed ends since $L\ge2$ and $n_1\ge3$. Different families of
one sequence use different physical columns. Different sequences use
disjoint new variables. Earlier initial and carry entries are fixed at
this step. Including all columns, fewer than $10^5s$ entries are
involved since each interval adds at most two positions and there
are at most six rotations, each with $1000$ intermediate lists and
$1001$ sets of at most five auxiliary lists. At most $10^8$ entries
move at any single choice. Hence $10^{14}(s+D)$ equality exclusions
suffice, including the earlier choices. The box argument proves (R).

\subsection{Edit tolerance for the joint construction}

Use
\[
            \rho=10^{-9250},\qquad\delta=10^{-9450}.
\]
Suppose $H\ge10^{10000}$, and use the simultaneous counting event of
the joint argument with absolute errors $zH^j$ for $z\le10^{-8710}$.
In the head case impose S Section 7's restriction that final supplied
labels avoid the assigned head shifts. Assume its grid and band
separations and the same availability of at least $10^{-100}H^j$
deterministic candidates per ordinary or central list in $j=1,2$
variables, after exclusions. In particular the $10^3$ times the number
of heads lost on a free leaf line is covered by the original box
of side at least $K/100$ when the number of heads is below $10^{-100}H$.
The role ranges and the signed array of S are unchanged.

There is a useful distinction between ordinary requests and padding.
At no point are six ordinary designations required.
\begin{itemize}
\item A preparation through a prescribed terminal and a noncentral
opening through a prescribed displacement have one column fixed.
On paths the other five columns need designated entries of intact
ordinary rows. A fixed anchor specifies both ends as one entry,
including a newly edited pair. At such a new pair the two internal
labels near $.40M,.60M$ and three successive differences are the
five tests. In a leaf opening there are just two other entries.
These are precisely F Section 4.3's compatible roles after its
coincidence exclusions and the gate exclusions of S.
\item The parity correction on paths asks for one designated positive
length in the remaining column of prescribed parity. The two reversed
signs for a nonzero piece ask for two different magnitudes. No other
entry of the opened rows needs a designation.
\item A central terminal also fixes one column. Its companions are
at most five port tests. Only padding asks for a full fresh row of
ports, and this is the one-copy potential test proved above.
\end{itemize}
The ordinary probabilities in S Section 7 are at least $10^{-1718}$
per compatible request multiplicatively. They include the gate and
the extra forest color tests where applicable. For central tests,
conditional on selectors, each distinct packet identity costs at
most one factor of $a>10^{-1701}$ in the lower bound. Therefore the
expected number of successful choices in each counted list is at least
\[
             10^{-100-5\cdot1718}H^j=10^{-8690}H^j .
\]
There are at least $10^{-8700}H^j$ successes after the simultaneous
deviations. These are counts of occurrences on surviving proposals
or active packets, before any edit. The separate uniform box event
handles the full padding rows and all subsequent rotations.

For edits of size at most $\rho M$ per set, the number of initial
terminals after deleting affected rows and packets is at most
$10^4\rho H$ as in S. Preparation yields at most 25 new entries
per terminal. The sign changes and parity correction cost fewer
than $10^8$ ordinary rows per original terminal. The potential in S
after these operations is at most $10^{16}\rho H(M/K)^{13}$ with
$(M/K)^{13}<10^{264}$. The same argument holds for leaves since
$2(.944)^{13}<.95$. Each noncentral repair decreases the potential
by more than $.09$, so there are fewer than $10^{282}\rho H$ such
repairs, each producing at most 25 more entries. The number of physical
positions touched, packets damaged and requests including up to 1000
padding rows is below $10^{320}\rho H=10^{-8930}H$ before the rotations.
Each excluded position costs at most $10^6 H^{j-1}$ choices by S,
charging a touched row by all positions and a touched packet by
the packet itself. Thus the lists continue to work.

In either mode $10^{-130}K a^\nu>10^{-8420}H$ and
$Ka^\nu>10^{130}\log H$. This pays also for the box choices of the
padding, counting all earlier exclusions. The simultaneous rotation
then applies under (R). The final count and parity identities are
unchanged since all carries cancel. Thus the exact private completion
holds with the new tolerance and $10^{17}\delta H<\rho M$.

\section{Two different charges for meetings of placements}
Use the notation and process of P Theorem 2, distinguishing shared
trials from actual intersections. Replace the probability floor there
by two lower bounds.

\paragraph{One exceptional request.}
All but at most one numerical token per row have probability at least
$p_0$. The possible exception has probability at least $p_* \le p_0$
and is a single pin at a vertex with no second pin. Use the tree
forms of P. For $L=1,K$ put
\[
 R_L=L/p_0,\qquad C_L=\max\{1,L/(p_*R_L^2)\},\qquad
 \lambda=\Delta R_K^3 A/H .
\]
Here $K$ denotes the matching horizon factor. For an exposed numerical
set of rank $u>0$ in the second row $f$, its inverse probabilities
times at most $L$ per entry cost at most
\[
                         C_L R_L^{3u-1}.                       \tag{5}
\]
A pinned connected part on $v$ variables has rank $v$, at most $2v$
pins and $v-1$ edges. When the exception occurs in it, replace two
ordinary pin allowances by the one exceptional factor. A part with
no pin has only its independent edges. Multiplication gives (5).
This applies also to isolated and branching rows without an exception.

To avoid ambiguity, $I_0$ bounds the initial variance, $J_0$ is used in P (3) and $J_*$ bounds the expected dynamic loss after multiplication by $1/s$. In particular the new total cost is
\[
 W=\nu M_3+\sqrt{2M_3J_0(20/a^2+40/d^2)}+J_*/s.
\]
Use the same damping as in P with this $\lambda$, setting
$\nu=\lambda+t_*(Kd+s)$, $t_*=\log K$. In its failure estimate
replace $I$, the $J$ inside the square root, and the $J$ divided
by $s$ by the following three bounds, respectively.
\[
\begin{split}
 I_0&=C_1\Delta R_1^2(A/H) M_2^2,\\
 J_0&=C_1\Delta\big[R_1^5(A/H)^2 M_2^2+2R_1^2(A/H) M_2\big],\\
 J_*&=(C_K/K)\big[R_K^5(A/H)^2 (M_3 M_{5/2}/K+M_4^{11/8})
                              +2R_K^2(A/H) M_{7/2}\big].
\end{split}                                                      \tag{6}
\]
Use $M_{j+1/2}\le\sqrt{M_j M_{j+1}}$. Retain the original marked
neighborhood condition $\mu\le d/4$, barriers and score variance.
The old comparison $KP\le P_m^2$ served only to count the exposed
factors and is superseded by (5).

\paragraph{Proof.}
Fix an ordered pair with first row $e$ from component $i$ and second
row $f$ from $j$. After designating independent entries, an additional
$v$ basis projections cost at most
$(\Delta r_i R_L^3 A r_j/H)^v/v!$ by P Section 1.1.
The exponential sum is absorbed by damping. In the availability
calculation take $L=1$. The unpinned covariance includes both score
factors $r_i r_j$ and needs one numerical exposure. Its first
$\Delta r_i$ choices give $I_0$. For (3) of P there are no score
factors. The $r_i^2\Delta$ choices for the two designated numerical
entries cost $C_1R_1^5(A r_j/H)^2$ each. For a common index take
$i=j$ and $2r_i\Delta$ choices with $C_1R_1^2 A r_i/H$ each.
Summing with the index loads gives $J_0$. The score charge in
the initial trimming is applied afterwards by Cauchy as in P.

For deletion during matching use the actual cost multiplier
$r_i\sqrt{r_j}/s$ at (4) of P. Both rows must contain the very same
unmarked pair, so $\Delta$ is absent from the first choices.
Furthermore the product drift in P has the term $-2$. Keep it.
There are at least two common tokens, so the drift bound
$|e\cap f|-2+(Kd+s)r_i r_j$ is nonnegative and the same stopping proof
uses $K^{|e\cap f|-2}$. A common index costs $K$ only when $i=j$. This leaves a factor
$1/K$ in that case and $1/K^2$ otherwise, outside (5) at $L=K$.
For two common numerical entries there are at most $r_i^2$ choices
and the two pivots cost $(A r_j/H)^2$. With the multiplier, these
orders contribute $r_i^3 r_j^{5/2}$. For distinct indices sum this as
$M_3 M_{5/2}$, and for equal indices use
$\sum_i r_i^{11/2}\le(\sum_i r_i^4)^{11/8}$.
With one index among the designated pair they contribute
$2r_i^{7/2}$ since $i=j$. This gives the last line of (6).
The other martingales and the dyadic prefix argument are unchanged.

\paragraph{A sharper noise estimate.}
For ordinary placements the independent projection bound of P holds
with $A=10^{30}/\omega$ when $\omega\le\tau$. Here is a direct
way to count the free coordinates. Fix the roles, including local
types and signs, of $u$ independent requests. Condition on common
noise, latent complementary ranks, the trade choices and latent traded
ranks, and width. Keep independent vertex noises unexposed. For the
$v\le2u$ participating coordinates there are product upper bounds on
the mass of each specified tuple. Each factor has sum at most 100
and maximum at most $100/(\omega H)$, as follows.

\begin{itemize}
\item A raw ordinary value uses its actual conditional probability
from the independent vertex noise. A complete path window uses at
most twice the raw product law, also after summing out any unspecified
positions. Do not condition on its independent window ranks. A pending
path uses one anchor coordinate with atom at most $10/(\tau H)$
and total mass at most one. The other endpoint is its fixed translate.
\item Keep the leaf parent noise. The complete child in S (C1) costs
at most twice the independent raw child law conditional on common
noise, uniformly in the exterior. Bound the pending flag by one.
Integrate out any untested coordinates. This works because (C1) is
normalized for each exterior and its denominator is unchanged.
\item For a specified subset of fresh or restored values, expose raw data
first and impose the required raw tests on the complement. Test the
new values in their actual order, ignoring the other constraints. Each
costs at most $10/H$ by the forward estimates in S. The choice to
redraw can depend on earlier draws. No condition is placed on later
successes. Sum over the subsets by adding the constant function $10/H$
to each applicable raw envelope.
\end{itemize}
Thus after fixing the free coordinates each of the $u$ pivots costs
at most $100/(\omega H)$. Sum the free coordinates against their
envelopes. The result is at most $100^{2u}/(\omega H)^u$ per role
choice. The $10^3 c_i$ choices per request in P, even allowing
another factor $10^4$ per involved coordinate for local variants,
fit the asserted bound. The conditional bounds are uniform in the
latent data, which are now integrated. This saves a power of the
inverse noise and removes the inverse window fraction from $A$.

\section{Joint application}
Let $H$ be the working order, $M=H-1$ and $D=\log_{10}H$.
We use $n/2\le H\le n$, so $D\ge549999$. Keep the fractions
$\eta,E,\tau,q,p_1,p,\xi$ of P, in that order
\[
 10^{-1501},\quad 10^{-1510},\quad 10^{-1540},\quad 10^{-1650},
 \quad 10^{-1750},\quad 10^{-3500},\quad 10^{-3600}.
\]
The other choices are
\[
\begin{array}{cccccc}\toprule
 \rho&\delta&\zeta&z&k_0&\omega_f\\ \midrule
 10^{-9250}&10^{-9450}&10^{-9550}&10^{-19400}&10^{18500}&10^{-13881}\\
\bottomrule
\end{array}
\]
Here $k_0$ parametrizes the deliberate cut budget. In the forest take
\[
 m=\lfloor10^{-13850}H\rfloor,\qquad T=10^{4216}m,\qquad
 s_0=10^{-5300}m,\qquad U=10^{600}.
\]
Round $s_0$ down to the dyadic grid from $U$. This gives $s_0/H>
10^{-19151}$, $T/H\le10^{-9634}$, and $zH/s_0<10^{-249}$.
Use $\sigma,\kappa,\varepsilon$ of P.

\subsection{Physical sites and moments}
Keep the exits in P Section 3 and the corresponding grid steps, including
$10^{35}$ in the forest. Use
\[
 \alpha_s=10^{-40}\delta/C\quad\text{in copies},\qquad
 \alpha_s=10^{-50}\delta\quad\text{in the seven-vertex start},\qquad
 \omega_s=10^{-25}\alpha_s p_1/L_i .
\]
In the second case there are no opening limbs to charge by $C$.
The cost $1000\alpha_s n$ for fragments and the fixed entries fits
$10^{-40}\delta n$ there. In copies $100(C+10)\alpha_s n$
is below $10^{-37}\delta n$. Both allocations are smaller than
$10^{-100}Bn$ in units of vertices. Use $H=n-\lfloor\alpha_s n\rfloor$
as in P. The noise fractions are $5\cdot10^{-18250}$ in copies and
$5\cdot10^{-14806}$ in the seven-vertex start.
The copy and leaf supply thresholds and segment ordering are unchanged.

Take heads above degree $H^{.868}$, other medium sites above $H^{.695}$,
block size $b=\lfloor H^{.171}\rfloor$, and the heavy supplier filter
$H^{.52}$. Keep the promotions of P. With at most $5H^{.132}$ heads
and $4H^{.305}$ medium sites the shift bounds are $H^{.133}$ and
$H^{.478}$, respectively. In fact for $G=10^{35}$, $Z=10^{22000}$
and $S_{\rm seed}<10^{10361}$ as in P,
\[
\begin{split}
 2Z+1000G(H^{.132}+S_{\rm seed}+2)&<H^{.133},\\
 2Z+1000G(H^{.305}(b+1)+S_{\rm seed}+2)&<H^{.478}.
\end{split}
\]
In the forest take exactly the seed parameters of P Section 4.
Its order comparisons still hold, including $10Z^2<s_0/3$.
The seed strip bound and the supplier choices give the stated range of
$H$. The supplier filter loses at most $4H^{.825}$ entries. Indeed
$10^{10}FH^{.825}<Bn$, $\alpha_s n>10^6 F$,
$H^{.042}>10^{12}L_\ell$ and $10^{10}H^{.478}<\omega H$.
Thus the heavy shift at a switch is paid by a previous allocation of
at least $H^{.52}/3$. The residue and offer proofs of P apply without
changing $Q$ or $r_*$ in terms of $S=\lfloor\alpha_s n\rfloor$.

Prescribe the seed and its required neighbors, selected suppliers
and heavy requests, in the interleaving of S. The additional high
degree list may now end after the heavy vertices. Insert closure as
required. A selected limb of order at most $C$ has no such interior
request and remains intact. In the active forest of Section 1
exclude the protected opening limbs from further cuts. When a parity
choice is needed use S's sacrifice before allocation, protecting the
resulting site or component after cuts. As in S no used limb can be
inside that protected component. Apply the following rule before any
optional omissions. No delayed cuts are needed for the universal bound.

Spend at most $\lfloor n/k_0\rfloor$ deliberate cuts on the free
components. For $j=2,3,4$ set
\[
 B_j(d)=\sum_C \frac{n_C^j}{(1+d_C)^{j-1}} .
\]
Minimize $\sum_{j=2}^4 B_j(d)/k_0^{j-1}$ by the successive decreases
of Section 1. One may also minimize the actual moment cost in the
closure tables against the corresponding bounds. The comparison
allocation $d_C=\lfloor n_C/k_0\rfloor$ shows that the minimum of the
displayed normalized sum is at most $3n$. More precisely the comparison
is bounded by
\[
     \sum_C n_C\sum_{j=2}^4\min\{1,(n_C/k_0)^{j-1}\}.
\]
Indeed $\lfloor n_C/k_0\rfloor+1>n_C/k_0$.
Use (A1) for the chosen allocation, bounding $3^j(1+1/q_C)^j$
by $6^j$ and each individual normalized term by the full sum. Intact small limbs add at most
$6^j n C^{j-1}$ to the order moments. Including the main boundary
indices, even for the variable stars, gives
\[
 M_j\le10^{15}H k_0^{j-1}\le H^{1+.034(j-1)},\qquad 2\le j\le4 . \tag{7}
\]
The proof uses the actual orders and cut counts. The comparison
allocation is a bound on the objective and need not be implemented.

Globally closure at most doubles the deliberate site count by
acyclicity, including the initial forces counted in $S_{\rm seed}$.
Outside supplier and seed requests there are at most $4H^{.305}+
5H^{.132}+n/k_0$ deliberate sites. Thus the old $3n/k_0$ allowance
in S suffices. Since $10^{10}G/k_0<\omega$ and
$10^4G_i\alpha_s/F_i<10^{-5}\omega_s$, all ordinary grid shifts
are below $\omega H/100$ by S. This is the grid comparison needed
in the noise estimate. It does not require $n/k_0<zH$.

Use (7) also before omissions for the ordinary moments.
Any one component has order below $H^{.276}$, so the protected
component and exchange overshoot have this allowance in place of
$k_0$ (twice as much for a degree sum). In the forest
\[
 10^{10}(S_{\rm seed}+H^{.276}+n/k_0)<10^{-90}En/(FF_c).
\]
This verifies the genuine stop bound of Section 2 including parity.
Every supply used in the three-way component partition in S before
thinning has size at least $10^{-1520}H$. The variance estimate of
Section 1 therefore gives simultaneous retention of a sixth with
positive probability, using $M_2\le H^{1.034}$.
The same trade rates, degree filter at $10^{1520}$ for window
parents, parity rules, omitted incidence bounds and head grouping
as in S apply. In the grouping calculation use $n/H-1<10^{-9400}$
and $10^6(\omega+\alpha_s+T/H)<10^{-30}\delta$, with $\alpha_f$
in the forest and $T=0$ in supplier exits.

In (F1) we have $\alpha_f=10^{-12919}$,
$\xi T/H\le10^{-13234}$ and $Fs_0/H\le2\cdot10^{-13800}$.
In particular (F1) holds, $10^{100}FF_c\delta<E$,
$40s_0<\xi T$, $F<\min(k_0,\xi T)$ and
$10^8 F^2\xi T/(\sigma s_0)<zH$. The mean-width estimate of P Section 3 requires only the integrated bound once the pointwise estimate of Section 3 above has been made. Indeed, summing V5 (B) and using $V(h/2)\le 2V(h)$ gives
\[
 \sum_{U\le h<T}r_h
 \le4\xi T+10^7(\delta T+R)+10^4\epsilon_X TV(T)<5\xi T .
\]
Here $\xi T=10^{616}m$ and $R=\lceil10^{-13881}H\rceil\le10^{-30}m$. Moreover $T/H>\tfrac12\,10^{-9634}$, so $\zeta T+100zH<\xi T$. This verifies the repair inventory without the earlier pointwise restriction $\omega_f H\le\xi m$. Use the large stars only on the main
scales in their two cases. The initial fixed hits other than grid
labels and short lengths can be charged separately. The initial
edge count and the exceptional seed positions in P cost at most
$100(S_{\rm seed}+Z^2+1)$ such hits. Even multiplied by $1000F$
this is below $zH/10^6$. The individual scale estimate is the
spacing and separator calculation in P, with the same grid step.

\subsection{Restricting exceptional requests}
Use the scores and projections of P Section 4 with
\[
 p_0=10^{-1800},\qquad p_*=H^{-.218},\qquad
 A=H^{.036},\qquad \Delta=10^{200}(b+1)<H^{.172}.
\]
The pivot estimate covers ordinary rows since $10^{30}/\omega<A$.
For the boundary, $10^6 H/(\sigma s_0)<A$ and
$\lceil10\xi T\rceil>s_0$ suffice, including the isolated rows.

To separate the individual scales reserve a little probability for
the main matching. Multiply every individual scale's fractional
weights and its associated numerical color allocations by $1-10^{-30}$.
This loses less than $10^{-26}s$ on a scale of size $s$,
well inside the slack in P's $\kappa s$ estimate. Use the reduced
probabilities in that estimate including the rare color test.
The emergency allocations stay unchanged. The short-scale colors
occur only at depths and deficits below $m/10$. At labels there the
flat margin of P exceeds $10^{-5}$ after the emergency allocation,
and below $m$ regular rows have no length requests. Thus even at
a fully allocated long length the main availability is at least
$10^{-30}$ when a main row needs it. Indeed, after excluding fixed
hits, if $q_s$ are the original individual probabilities on such a
length, its remaining interval has size
$1-(1-10^{-30})\sum_s q_s\ge10^{-30}$. The joint realization with the
whole-row menus is the uniform-interval construction of S Section 7.

Elsewhere the unused interval for ordinary head grouping gives
at least $10^{-1520}$ on ordinary single entries whenever needed,
by S Section 2. An unbundled pending anchor has at least the
ordinary mark rate $10^{-1718}$, since in the pending head case the
chosen window class is entirely at heads. Thus only a grouped head
token, ordinary or pending, can be exceptional.

Contract the regular components, retaining just the edges from them
to heads. In this forest a component with $a_i$ such contacts has
distinct neighboring heads. Summing $(a_i-1)_+$ costs at most the
number of heads, by keeping just the positive incidences and counting
forest edges. Discard from the matching all components with at least
two head contacts. By (7) this costs in score at most
\[
             M_4^{1/4}(5H^{.132})^{3/4}<H^{.4}.
\]
This deletion, and all further screening, is after the fractional
demand calculation. The construction still charges failures to the
unscreened targets. The remaining components have at most one head
request per row, with no second pin there.

For a crossing of the head block, the one endpoint must lie within
$H^{.133}$ of a block end. At its unique vertex use the unconditional
point mass after averaging the latent ranks and combining complete
and pending uses. It is at most $20/H$, including restored choices,
by the same marginal estimates used for tail contacts. The conditional
noise atom by itself would be insufficient. Thus crossing losses cost
at most $100(H/b+1)(1+H^{.133}) M_1/H$, where $M_1<10^6H$
by the orders and inventory. Tokens below $p_*$ have incident mass
at most $10^8 H^{1+.132}p_*$ in total by the head count.
Since there is only one possible such request per row, the lost score
is at most
\[
            M_4^{1/4}(10^8H^{1+.132}p_*)^{3/4}<H^{.962}.
\]
Here H\"older is over the discarded rows, using the index loads.

As in P, the single-block marked-partner estimate is
$20(H^{-.132}+bH^{-.305})\le40H^{-.132}$, with probability at
least $10^{-1718}$ on both ends. This gives
\[
       \mu\le10^{190+3436}H^{-.132}<H^{-.125}.
\]
The number of related projected partners of an arbitrary token is
at most $\Delta$. The mass of related marked and unmarked pairs
inside rows is bounded, respectively, by
\[
 10^{190}H^{1-.132},\qquad
 10^8H^{1+.132}\Delta A^2 M_2/H^2 .
\]
Convert each mass $D_0$ to score by $M_4^{1/3}D_0^{2/3}$ as
in P. The ordinary internal repetition cost
$10^{25}M_3/(H(\omega\tau)^4)$ and the boundary costs of Section 2
and P also fit. All screening losses together are below $zH/100$.

\subsection{Simultaneous errors}
Use (6) with P Theorem 2 and
\[
 K=10^{9700},\qquad a=1/K,\qquad d=H^{-.124},\qquad
 s=H^{-.465},\qquad b_0=zH/100,\qquad q_0=200 .
\]
Since $10^{1800}<H^{.0033}$ and $K<H^{.018}$,
$R_K<H^{.0213}$ and $\lambda<H^{-.728}$.
In both cases $L=1,K$ the larger term in $C_L$ is
$L/(p_*R_L^2)$. Thus
\[
 \begin{array}{ccc}
 I_0 < H^{1.495} & J_0 < H^{.541} & J_* < H^{.456} \\
 V < H^{-.252} & \nu M_3 < H^{.963} & J_*/s < H^{.921}.
 \end{array}
\]

For clarity, in the distinct-index term of $J_*$ the probability
factor is $K^2/(p_*p_0^3)$. The resulting exponent is at most
\[
 .218+2(.018)+3(.0033)+2(.036)+.119=.4549 .
\]
The equal-index numerical term has exponent at most
$.218+3(.0213)+.072+1.102(11/8)-2<0$.
The term involving an index among the pins costs less than
$2H^{.218+.036+.085}$. Distinguishing equal indices is important
at this precision. The square root in P's total cost with $J_0$
is below $H^{.930}$, so $W<H^{.9635}$ and $b_0>H^{.964}$.

As in P take fewer than $10^4$ families on at most $1000H$ bins,
$N_0\le10^8H^{1+.132}$ and $N\le1000H$. The marked moment term
in P (1) is below $H^{-2}$ by $.125/2-.018>.04$.
Both negative exponents in the stopping terms have magnitude
above $H^{.003}$ since $.252-2(.124)=.004$ and
$.124-3(.018)>.06$. The prefix term has
$\sum l^2<H^{.001}$. Hence the revised failure sum is below $.01$.
With the screening costs included we have simultaneous error at most
$\zeta C+zH$ on every prefix of target $C$.

The simultaneous list and count tests of P still use deviation
$zH^j$. With at most $10^6H$ trials and influence
$10^{100}(b+1)^2H^{j-1}$ their bounded-difference exponent exceeds
$H^{.24}$ since $4(.171)+39020/D<.76$. There are fewer than
$(1000H)^{102}$ tests besides the separate uniform box event.
The compatible choices of S Section 7 still apply. The number
of moving coincidences removed per free leaf line for head shifts
is at most $10^3H^{.132}$, and packet separation exceeds $H^{.133}$.
These tests, the rotation, the individual scales, emergency tests
and main matching therefore succeed on a common realization.

\subsection{Repair checks}
Follow P Section 4 with the ordinary length score on $[U,T)$,
the same two successive path lists and the same single-label
supplier offers. Here $p_1$ is for one supplied label, $p=p_1^2$ for a pair, and the four-designation greedy threshold stays $10^{-6900}$. No four-designation test is charged at rate $p$. At the new parameters
\[
 zH<10^{-10}p r_* \quad\text{at either supplier exit},\qquad
 zH<10^{-10}pm \quad\text{in the forest}.
\]
Indeed $pr_*\ge p_1\alpha_s H/(2\cdot10^4 L_i)$, and
$\omega_s H/(pr_*)\le2\cdot10^{-21}$. In the forest the missing
prefix bound below $T$ in P is unchanged. Where the main errors
are present $zH/h<10^{-248}$, and at $h\ge m/10$ this improves
to $10^{-5548}$. The individual term uses $s_0/m\le10^{-5300}$.
Hence the early doubled loss is below $10^{-10}h$ for $U\le h<m/10$
and the later loss below $ph/10$ for $m/10\le h\le T$.
The extra grid exclusions in emergency lists cost at most $10+10h/G$
by spacing, and at the ordinary lists both depths exceed $R$.
At most $6\xi T$ isolated repairs are needed. For $h\ge T$,
$\omega_f H/T<10^{-4245}$, so the long obstruction estimate
$10^{15}((\delta+\xi+u)h+\omega H)<ph/10$ of P holds, with
$u=1/L_\ell$ only at the seven-vertex exit and the supplier
handoff as before.

The global cost $10^9\delta H$ of omissions and unmatched orders
in P is unchanged by these comparisons. In particular the global
count uses the number of fixed $x_i$ and the absolute pending and
order scores. The obstruction bound $10^{15}\delta H$ fits the
second path list ($10^{-5170}H$ choices) and global greedy lists
($10^{-6900}H$ choices). Complete the reserved regions in Section 2
in the stated order. For an unused isolated region start at its
designated vertex. Use the parity protection of S. As in P, subtraction
of assigned edges gives the exact counts and parity for the remaining
windows. The mark differences are at most
$10^{17}\delta H<\rho M$. The new rotation and list argument applies.
This proves Theorem~\ref{A:main} and hence the main theorem with the stated inputs.

\paragraph{Limitation.}
For $E_0=1$, $E_{i+1}=2^{E_i}$ the order is still between $E_5$
and $E_6$. The flat width and the cut budget now individually have
room to be nonzero at $H=E_5$, unlike the preceding choices.
The shifts of the seed with $Z=10^{22000}$, the pivot and pair
comparisons and the simultaneous errors do not fit there.
The path obstruction is for a decomposition at a fixed expenditure.
It places no restriction on graceful labelings themselves.

\proofpart{V6}{The basic construction}
\noindent\small\textbf{2020 Mathematics Subject Classification.} Primary 05C78. Secondary 05C05, 05C70, 05D40.\\
\textbf{Keywords.} Graceful labeling, trees, absorption, fractional matching, effective bounds.\normalsize

\section*{Introduction}
Let $N=n-1$. A labeling is a bijection from the vertices of a tree to $\{0,\ldots,N\}$. The length of an edge is the absolute difference of its endpoint labels. The labeling is graceful if these lengths are distinct.
\begin{mainthm}
Every tree on $n$ vertices is graceful if
\[
                    n\ge 10^{10^{75}}.
\]
\end{mainthm}
With $E_0(x)=x$ and $E_{j+1}(x)=2^{E_j(x)}$, version 2 \cite[Theorem 23]{T} gave $E_{20}(1)$. Version 3 \cite{V}, with the pruning correction on page 2, gave $1+2^{10^{10^{60}}}$. The present threshold lies strictly between $E_5(1)$ and $E_6(1)$. We separate the mean length of a chain from the number of different parents that can provide leaves. The former determines a lower bound on the proportion of leaves when the chain argument fails. The latter determines which of three constructions to use, each with its own choice of accuracy.

Write F for Folz \cite{F}, T for version 2 \cite{T} and Y for Younso \cite{Y}. The numbers attached to these letters refer to the respective sources. We use their explicit combinatorial procedures, including the rotation of F, Lemma 3.1, the path construction of F, Sections 5--8, and the initial trees of T, Sections 7 and 15. We bound their requirements and give the modifications needed here. We do not use an unspecified order threshold from the asymptotic theorems. We use Liu \cite[Theorem 1.1]{Liu} for trees with very few nonleaves. Appendix A includes the two quantitative matching lemmas from T.

Suppress the vertices of degree two, replacing each maximal chain by one edge. Let $m$ be the number of resulting edges. Sections 1 and 2 handle $N/m\ge 10^{10^9}$. In the other cases Section 3 selects the vertices and short trees to use. Section 4 constructs the reserve that will finish the labeling. Sections 5 and 6 assign fractional weights to placements in the interior and near the ends of the label interval. Sections 7 and 8 round the weights and repair the omissions on one realization of the reserve. Section 9 combines the bounds. Unless indicated otherwise $\log$ denotes the natural logarithm.

\section{A finite interval input}
\begin{prop}\label{V6:interval}
For $M\ge10^{10^8}$, three equal-size subsets of the integer interval $[-M,M]$, each with at most $10^{-20000}M$ omissions and with combined sum zero, admit a partition into zero-sum triples, one entry from each set.
\end{prop}
\begin{proof}
We give the constants for F, Sections 3 and 4. Work on separate copies of the full lists. Take $K=\fl{10^{-20}M}$, centers $(h,h,-2h)$ with $h=\fl{M/100}$, and cyclic differences of $(0,1,100)$ for $W$. The magnitudes of $rW_i$ for $1\le r\le3$ are distinct. Use the six permutations of $(0,1,3)$ as in F, Section 4.2. Thus each port $(i,t)$, $|t|\le6K$, owns six triples, with entries in column $j$ displaced by
\[
              r(100KW_i+t)-100KW_j,\qquad r\in\{\pm1,\pm2,\pm3\}.
\]
The disjointness follows from $2\cdot18<100$ and injectivity in $t$. The displacements are below $5\cdot10^4K$. A zero-sum triple of ports can be released by permuting its three shifted values at each multiplier $1,2,3$ as in F. Activate each packet independently with probability $10^{-60}$.

Give a full zero-sum triple weight $\max(|x|,|y|,|z|)/(M(M+1))$. The load at magnitude $a$ is one by
$a(a+1)+2\sum_{j=a+1}^M j=M(M+1)$.
For each column $i$ let $U_i$ fix that entry and translate the others oppositely by a uniform integer in $[-K,K]$. Deduct the image of the expected packet measure under $1-\prod_i(1-U_i)$. This has the same one-column marginals, by commutation. Each of the seven terms costs at most $10^{-60}/(2K+1)$ per triple and all are supported at maximum magnitude above $.009M$, inside the interval. The rest is nonnegative and has the availability load outside active packets.

Given one displacement $t$, take the other displacements within $K/100$ of $-t/2$, excluding actual magnitudes below $K/1000$ in both. This leaves at least $K/100$ choices. On each such row with prescribed actual magnitude at least $K/1000$ split off $10^{-40}/M$ to designate that entry. At most three splits fit since the remaining weight before splitting is at least $K/(4000M^2)$ there. A possible designation has load at least $10^{-65}$. Conditional on availability choose independently at each entry its designated or undesignated role with probabilities proportional to these two loads.

Here are details of the rounding. Use separate tokens for the two roles, grouped by packet, or by single position outside packets. Drop residual roles of probability below $10^{-100000}$ and rows using a block twice. The total dropped weight is below $20M10^{-100000}+10^5$, since two specified entries force the third and have combined row weight at most $2/M$. The scores consist just of row count. In T, Section 11, Lemmas 8 and 9 (Lemmas~\ref{V6:lem:poisson} and~\ref{V6:lem:block} here), take
\[
 n'=M,\quad K'=100,\quad r=3,\quad B'=1,\quad D_0=40,\quad
 p_*=10^{-100000},\quad a=10^{-50000}.
\]
For example $A^4=10^{1200000}$, $R<10^{50012}$ and $trR<10^6$ in that calculation. Both pair thresholds exceed $10^{-10^7}$, and each failure estimate is below $.01$. Indeed $d>10^{-150030}$ in T, Lemma 8, and $p>10^{-300100}$. Thus $p\exp(-trR)/A>10^{-1100000}$ and $a^2/(A^4D_0r^3(2K')^2)>10^{-1400000}$. Count also available ordinary entries within $10^{-50000}M$ of expectation. Thus fewer than $10^{-49000}M$ entries miss selection outside the packets.

Simultaneously count successful choices for each designation step, direct port step, padding row and possible scalar step of F, Lemma 3.1. A scalar step asks for at most 24 ports with slopes $\pm1$ in $[-K/10,K/10]$. Only count lists whose forms stay in the port range throughout. Repetitions do not lower probability. For padding take both free potentials of magnitude at most $K/3$. For a terminal at displacement at most $K$ the prescribed rule gives the other ports within $K$. In dimension $j=1,2$ there are at least $10^{-50}M^j$ candidates and probability at least $10^{-1500}$ for each. Two designations may share an inactive packet, which only improves this lower bound. One block changes a count by at most $10^6M^{j-1}$ by solving one nonconstant affine equation. There are at most $10M$ blocks and $(100M)^{100}$ tests including available-entry count. Bounded differences shows that every supply exceeds $10^{-2000}M^j$ with joint failure below $.01$.

Now delete every row or whole packet meeting an omission. At most $100\cdot10^{-20000}M$ terminals result, including earlier misses. At displacement larger than $K$, borrow the other entries from intact rows at their designations. Each of the at most four new terminals has displacement at most $\max(K,.96|t|)$ by two applications of the rule. There are fewer than 2000 generations. The final borrowing is from ports. Total work, including padding and rotation, uses fewer than $10^{-16000}M$ entries, allowing $10^6$ elementary operations per node. Each spent or missed entry costs at most $10^6M^{j-1}$ candidates. In the scalar choices of F, Lemma 3.1, the at most 24 forms affected by one scalar have at most $10^4(s+1)$ forbidden equalities for lists of size $s$, by the distinct coefficient vectors in that lemma. The supplies suffice. Counts and sums are preserved by subtracting complete rows, so the borrowed lists have equal sizes and combined sum zero. Pad by three rows if needed, apply that rotation, and put back the padding. This proves the proposition.
\end{proof}

\section{The chain calculation}
The two openings of F, Sections 5--8, are partial forests paying the largest and smallest lengths respectively. The first reads labels from the outside of two lists, the second from the inside. At either end the local payment for an edge across the lists is the sum of its two indices, after subtracting one at the inner end. A connection is a chain of at least $Kh$ edges. Removing the edges and interiors of connections leaves pieces. Allocate a leaf piece of minimum principal order to the inner opening and all other pieces to the outer one, as in F, Section 7. Here principal vertices are the vertices of the suppressed tree. We use the notation of F for the openings. Put $M_0=10^{10^8}$ and use
\[
 \begin{gathered}
 A_0=10^{10^9},\quad \gamma=10^{-7},\quad c_*=10^{-10},
 \quad H=10^{15},\quad \theta=10^{-200000},\\
 \xi=\theta^4,\quad \nu=\theta^{20},\quad g=\theta^{-10},
 \quad J=\theta^{-3},\quad L=10^{14},\quad Q=3L^2,\\
 K=\theta^{-20},\qquad E=\theta^{-60},\qquad B_0=\theta^{-150}.
 \end{gathered}
\]
These letters are local to this section. All references to numbered equations in the chain construction use the numbering in F. For $N/m\ge A_0$ take $h$ maximal with $h(h+B_0m)\le\gamma N$, $u=h+B_0m$. Testing $M_0^2$ and then $h+1$ gives
$h\ge M_0^2$ and $\gamma N/2\le hu\le\gamma N$. There is a connection since $Kh<N/m$. We do not use the wider counting choice in F.

For clarity $M_0=10^{100000000}$, $B_0=10^{30000000}$ and the tested $h$ is $10^{200000000}$. For $m\ge1$ the test costs at most $m(M_0^4+B_0M_0^2)<\gamma A_0 m$. At the maximal $h$, $(h+1)(u+1)\le(1+1/h)^2hu$. In particular $h^2\le\gamma N$, $B_0>\gamma K$, and $10^{100}B_0^2/h<\theta^{100}$. Every use of $h^{-1}$, $B_0^{-1}$ or $B_0^2/h$ below is uniform in $m$. For expressions of the form $(1+\log h)/h$ it is enough to test the left endpoint by monotonicity.

\paragraph{Width.}
For the nonpath outer construction take $\Lambda=B_0^2$. In F (9) use $c_0=10^{-8}$ when $\tau\ge10^5\Lambda$. Of the first $2r-1$ children there remain at least $r/3$ at span at least $\Lambda r/2$, with $r=\fl{\tau/(256\Lambda)}$. If there are fewer than $r$ nonleaves, all nonroot vertices are available, since $r\le m/8$ and the outer side has at least half the principal vertices. For $32m<10^5$ use the special span at least $7\Lambda m$. Thus the total span is between $10^{-8}\Lambda m^2$ and $12\Lambda m^2$. After subtracting $\binom{\Delta}{2}$ the first admissible $k$ has $c_*u\le k\le20u$. The excess over the required integer in F (7) is at most $6k+10$. After moving the last leaf by at most $\Lambda m$ the translation needed is at most $200h$.

Each initial window subdivision has length at least $q/(2LQ)-2$ at child coordinate $q$. At most $10^3g(Q+L+1)q/\Lambda$ places are excluded, since previous interiors use at most $2Q$ positions and sums per child and principal grid entries or sums through $(L+5)q$ have spacing at least $\Lambda$. At anchors use $10^3 g(Q+1)m$ exclusions against $Em$. In the lower width estimate before the anchors sum $4q/L$ per child with $q\le\tau\le Lq$, and $2\tau$ for $q<\tau/L$. This costs at most $10\tau^2/(L\Lambda)$ by spacing. Above $\tau=10^{12}\Lambda$ the linear term and this error use less than half of (9). Below this cutoff the negative terms are less than $10^{15}\Lambda<h^2/10$. Counting the at most $10^3(Q+1)(1+\tau/\Lambda)$ initial entries or sums through $2\tau$ gives, throughout F (10),
\[
  10^{-10}(h+\tau_+/B_0)\le w(t)\le10^{30}(h+\tau_+/B_0),
       \qquad w(t)\ge h/2,\quad \tau=t-P_0 .
\]
For the inner construction $d_0\le k/h$, and when positive $d_0\le40B_0m/h$. The terms $L_1,\binom{\Delta}{2}$, the allowance for the exceptions and the rounding remainder in F (7) together cost at most
$10^{30}(E/B_0^2+1/h)k^2$. Thus $|q_0/k-1|\le\xi$ and the integer offset choices cost at most $10^3g(d_0+m+1)<.001k$ each. For paths use the two singleton starts of F, Section 7.3.

\paragraph{Discrete starts and exact totals.}
There are two distinct small corrections. With interlacing multiplicity $a=2d_0+1$, width of a single square $\ell$, $b_0=a\ell^2$ and $q_0=a\ell$, the free lists at $b_0$ have lost the sums $0,\ldots,d_0-1$. Direct summation, before using any large-order estimate, gives
\[
 W(b_0)=b_0+\sum_{j=0}^{d_0-1}(2b_0-j)
       =q_0^2-\binom{d_0}{2}.
\]
The other correction comes from F (7). In the inner grid the positive remainder after the largest admissible square is at most $a(2q_0+a+1)$. With $d_0=0$ the translation is that remainder, at most $2\ell+2$. With $d_0>0$ choose the translation $1$ or $2$ of its parity. Then $d_0\ge32$ and the required offset mean lies in $[2k,4.1k]$, since $a=2d_0+1$, $|q_0/k-1|\le\xi$ and $a/k\le 2/h$. At radius $.05k$ the mean rule of F, p.~16, permits the holes and opposite-slope exclusions above. The largest square also has $\ell\ge c_*h/2$ and $\ell\le129h$, using $a=1$ for $k\le128h$ and otherwise $k/(2h)\le a<k/(2h)+4$. The small correction to $W(b_0)$ therefore costs less than $\theta^4$ in relative width. For an actual path take $h\le k\le h+2$ with $3\mid2k-1$, $\ell=k-2$. Both imbalances are zero or one. The single index $\ell^2+\ell+2k-2=k(k-1)$ satisfies F (7) exactly.

\paragraph{Common part.}
The band exclusions are at most $10^4g(K+Q+1)m$ per choice. In fact there are at most $10m$ vertices in each band, previous edges involving a start or initial window cost at most $10(Q+1)m$, and only $4K+7$ other bands can matter. At marks the bound is $10^4gm$. We have $KEm\le u$ and $Ju>100(k+KEm+|\Delta|)$. In F (11) an error bound is $10^7Jum$ since at most $100m$ straddling edges are needed, by the two monotone segments per chain, with cost at most $10^3Ju$ per edge (only the portion after the anchor counts on the long incoming step). Mark terms and the principal truncation cost at most $10^4(k+Em)m$ and the exceptional correction error at most $20km$. Hence $|w/k-1|\le\theta^{10}$ there. Also $|k-k'|\le 2m+1$. In (12) the ratio is at most $10^{100}(1/B_0+1/h)$ by counting the at most $100m$ crossing intervals, principal vertices and exceptions, or using the preceding initial-entry bound before the anchor band. Thus (4) follows since $2+40w/g<\xi w/10$. Throughout $t\ge100w$. The unit variation of $W$ is at most $10+2\nu w$ so the relative change in $4w$ steps is at most $100\nu$. Even $2\cl{100/\theta}$ such changes preserve the rounding margins of (5).

Use $F-T\le c_*hu$ by the displayed estimate on p.~23 of F. This gives the two orders at most $6000\gamma N$. The direct starts after $T$ or in the inner construction have both their count and their ratio $t/w$ bounded by $300h/c_*$. Before $2h^2$ in the outer construction use $4h$. Between $2h^2$ and $T$ take reservations up to $u/h$. Since $t/w\le10^{12}B_0$ and, if this region occurs, $T\le100B_0u$, the remaining direct count there is at most $10^{60}B_0(1+\log h)<h$. For the last permissible start $P(t)$,
\[
 P(F)/k'\le10^{12}/h,\qquad
 P(t)t/(hw^2)\le10^{100}B_0^2/h .
\]
The range up to $T$ uses $P(t)\le t$ and the second $P(t)\le u/h$. The bound $1+6k'/g$ handles holes at $F$.

\paragraph{Stepping and reservations.}
Use $J_0=\cl{100/\theta}$ in F's last-step rule. Then $J>300J_0$, $200J_0\nu<\theta/100$, and $1/w<\theta^{100}$ everywhere. Stop the rounded $(2+35\theta)w$ steps at the first crossing of the remaining threshold $J_0(2+36\theta)w$. The gap of $2\theta J_0w$ to the lower threshold costs at most $3w$ for the step and $300J_0\nu w$ for the change in threshold. Splitting the rest into $J_0$ counts, differing by at most one, therefore gives (5) of F throughout.

At a permissible start every resting end $u'$ has index at most $2P(t)$, so $u'<.001k'$. The final $Y$ interval $F+[-.8,-.7]k'$ and the final $X$ interval $F+[-.6,-.5]k'$ lie above the preceding position prefixes by F (5) and the local density bound. The second interval contains only final marks among free $X$ positions. When choosing $Y$, at most $k'/100+5\xi k'+5r+10$ candidates are lost to holes and prior reservations, including its sum with $u'$. For $X$ the count is at most $5\xi k'+5r+10$ because the new sum is near $2F$. Both bounds are less than $.02k'$. The first sum lies above $F-k'$ and the second below $2F-1.1k'$. The current sum prefix ends before $2t+w\le3P(t)$ at the time of reservation, whereas the original final sum prefix reaches beyond $2F-k'$. Thus both reservations use sums that can be deleted from the future list. The final change of the two sides of F (2) is exactly $u'+2y+x=(u'+y)+(y+x)$. This also explains why the $r$ reserved positions on each side must be excluded from the last matchings.

\paragraph{Layer tolerances.}
In F, Section 6, $D_0=1000H$ and $r\le6P(t)/(D_0h)$ give $rt\le\theta^{10}w^2$, $r\le\theta^{10}\min(w,k')$. In the computation of $A$, changing the deleted sums and resting marks costs at most $20rt$, and rank-to-index errors and the two cutoffs cost at most $100(\xi w^2+w)$. Hence $1.99\theta^2w^2<A<2.01\theta^2w^2$ at intermediate boundaries. The move has mean between $7.9a$ and $8.1a$ in F's notation, with $4a>3(a+\xi w+2)+2$. The initial square gives $|q_0/w-1|\le\theta^4$ by $w^2=q_0^2-\binom{d_0}{2}$. Thus $|\delta|\le 5\theta^2 w$ for the change in path count. Mergers exclude fewer than $100(\xi w+r+|\delta|+1)$ choices per step apart from the stated $.006w$ long ends.

For the two matchings the rank errors in the unmoved parts are bounded by $10^3\theta^2w$ (sum the two changes of width, holes, mergers and reserved entries). In the first list at most $100\theta w$ exceptional ranks deviate by at most $200\theta w$, by the mark move and the width of the doubled interval. The total error in the exchange calculation including the rounding of $n$ is below $10^8\theta^2w^2$. Thus the required excess differs from $R^2=w(Q_{\rm step}-2w)$ by less than $.001R^2$. The new mean lies between $3R$ and $6R$ above the division and the exclusion count is below $.11R$. After centering and taking out the private marks the three lists in either application fit radius $\cl{w+100R}$ with at most $10^3R$ omissions, since the exchanged sums move by at most $15R$ and the doubled positions number at most $100\theta w$. The private-mark intersection has size at least $w-10^3R$. Now $R/w\le\sqrt{40\theta}$ suffices for Proposition~\ref{V6:interval}.

\paragraph{An independent check of the layer calculation.}
In units based at $t$, with $2t$ subtracted from sums, the extra $\ell$ consecutive $X$ entries have doubled sum $\ell(\ell-1)$ and the last $2\ell$ marks have sum $-\ell$. These contributions account for the $-\ell^2$ in the excess. Disturbing each local rank by $\xi w+1$ changes these two contributions together by at most $10w(\xi w+1)$. The two cutoffs on $Y$ and the sums each charge at most $10(1+\xi w)^2$ before reservations. For reservations compare the first $2b$ sums before and after deletion and replace $r$ trial marks. Each replaced sum lies between zero and $3t$ and each mark between zero and $2t$, giving the claimed $20rt$ allowance.

In the matchings write $d=Q_{\rm step}-2w$ and $n'=Q_{\rm step}-f-(-\delta)_+$ as in F, where $f$ equals $r$ only on the last step. The undisturbed first total less the sum of the first $n'$ available sums is $n'((n'-1)/2-w)$. Its difference from $wd$ is bounded by $d^2/2+20\theta^2w^2+3w$ by expanding $n'$ about $Q_{\rm step}$. Outside the moved ends, the $X$ rank offsets are bounded by the contributions from replacing $\ell$ and $\ell'$ by $w$, the mergers and the holes. Each removes or inserts at most $20\theta^2w$ ranks. The new degree-two block has size $Q_{\rm step}-2\ell-\delta+r-f\le50\theta w$ and its start and end are within $100\theta w$ of $w$. This gives the exceptional-rank bounds above. For the exchange, dividing the excess by $\fl{R/10}$ gives a mean increment between $9.98R$ and $10.02R$. The removed mean is between $5R$ and $6R$ below the split. This leaves the required margin for the integer mean rule. In the second matching the intersection of $[w,3w]$ and $[2w,4w]-Y$ has length at least $w$ for $0\le Y\le 2w$ and loses at most $100R$ for the perturbed positions. The holes of the two lists, exchanges and earlier prescriptions together cost less than $900R$ by the preceding rank bounds. Deleting each privately assigned triple preserves the total. Each doubled position leads through its first matching partner to a private mark, preventing a cycle. Thus no per-layer rounding errors are accumulated in the total sums.

\paragraph{Joining.}
Use $D=10^{21}$ and $c=1/2$ in F, Lemma 5.2. This covers $2D_0h+14+8Hh$, the prescribed paths and $N/(kh)$. For total orders $n_1,n_2$ use $n_1+n_2\equiv1+N\pmod2$ by the two imbalances of F, p.~24, which count the degree defects on opposite sides. The sum of the defects on the whole inner principal set is one and the sum of the degrees on one side of a proper coloring is $N$. Varying $v$ over $0,\ldots,p-1$ in one opening changes its order by twice that amount, so the unassigned order can be made divisible by $2p$ without changing any bounds. In F, Lemma 8.1 use $\delta=10^{-20002}$, so $2\delta p$ deletions are admissible in radius $k-1$. The targeting excludes at most $6\delta p$ choices against intervals of size $(k-1)/10-2$. Take $100/\delta$ passes for permutation, $H'=20(D+1)$ and $M'=10^6D$ for transfers. Then $K>(M'+3)H'+2M'D/\delta$ and
$4\cl{H'h/(2M')}+100/\delta<ch/10$. The path ordering and transfers of F, Section 8.2, use no further smallness conditions.

For the targeting step write $p=2k-1=3v'$. There are at least $v'/3-2>\delta p$ common positions in the middle third. The translation of the two target blocks to coordinates centered at $k-1$ gives absolute coordinates at most $.9(k-1)$. For each involution split at most $p/2$ transpositions into batches of size $\fl{\delta p}$, costing at most $4(1/\delta+1)$ passes per involution. The fixed excess of passes can be spent by a cyclic shift and its inverse within a pass. At most $Dk/K$ connections require credits. The available passes per opening are at least $ch/10$ because $p<2k$ and $h\ge M_0^2$. The grouping into two or four paths has integral even packet values by the parity argument of F, Section 8.2. Hence the transfers in increments of two reach each cumulative target exactly, including the case of a single connection when no transfer is needed.

These substitutions give the cutoff $A_0$ in the long-chain construction of F, including bounded $m$. In the complement $m\le 2f-3$ for $f$ leaves, so $f> N/(2A_0)$. By Liu's Theorem 1.1 it remains to consider at least $\eta n$ leaves and $\eta n$ nonleaves, where $\eta=10^{-2\cdot10^9}$.

\section{Parameters and physical supplies}
Assume henceforth that both the leaves and the nonleaves number at least $\eta n$. In the path case the unassigned windows will have three edges. In the copy and forest cases they are single leaf edges. A site is a vertex fixed before the random placement. A contact is an edge from a mobile vertex to a site. A supplier is a site providing leaves or singly attached components for the initial placement. The word copy below refers to a component at such a supplier and imposes no isomorphism requirement. To avoid a dependence of a cutoff on its own matching error, the local parameter $P$ is chosen separately on each exit. Put
\[
 P_{\rm path}=10^{10^{10}},\qquad E=P_{\rm path}^{-10^7} .
\]
If there are fewer than $En$ distinct leaf parents take the path exit with $P=P_{\rm path}$. Otherwise mark a single leaf per parent and run the two tests of T, Section 7, with $c=10^{-100}E$, $Y_{-1}=10$ and
\[
 C_i=\cl{10^4(Y_{i-1}+1)^4/c},\quad f_i=c/(100C_i),\quad
 P_i=\cl{(10^{10^{10}} C_i/f_i)^{32}},\quad Y_i=P_i^{10^7}\quad(i=0,1).
\]
When $cn$ marks fall outside the large components in a test, the incidence count in T gives at least $cn/(2C_i)$ singly attached marked components of order $2$ through $C_i$, on at most $2n/Y_i$ suppliers. Group them by whether a deepest leaf has its parent at the root. In what follows we only need the first bit for the windows. For the exchange choose a common root degree separately by pigeonholing. Thus there are more than $f_i n$ copies for consideration before selecting that degree. Use $P=P_i$. A copy here can be any such singly attached component with its own original edges.

If neither test stops, take the forest $R^\circ$ of T, Section 7. It has at most $cn$ components and at least $(E-5c)n$ intact marked pairs, with degrees at most $Y_1$ throughout their ambient one-neighborhoods and those of all other retained vertices. Use
\[
 P=\cl{(10^{10^{10}}Y_1/E)^{32}}.
\]
The count of marked pairs and summation of degree minus two give at least $En/(2Y_1)$ branches. Select exchange leaves, branches of one common original degree and pairs for windows from separate supplies as in F, Section 13.

\paragraph{Checking the two local tests.}
For a cutoff $Y_i$ the number of deleted vertices is at most $2n/Y_i$. Contracting components after their deletion shows that at most this many have two or more attachments. With one mark per parent, marks whose parent was deleted and marks in small multiply attached components cost at most $2(C_i+1)n/Y_i$. This proves the stopping count. Otherwise intersect the two forests of large components. An earlier component is retained or discarded in full, because the cutoffs increase. In the intersection at most
\[
 n/C_0+2n/Y_0+(Y_0+1)(n/C_1+2n/Y_1)<cn/100
\]
vertices lie within distance two of the last high-degree set. Indeed first count vertices adjacent to the first high-degree set via incidence edges. For the remaining vertices, a shortest two-step path to the last high-degree set uses a boundary edge of a large component with its nearer endpoint of degree at most $Y_0$. Delete from the intersection only vertices at distance at most one from the last high-degree set. Every lost internal edge lies in the induced forest on the counted vertices. Thus fewer than $cn/100$ edges are lost and there are at most $cn$ remaining components. Each surviving vertex has its entire original one-neighborhood of degree at most $Y_1$. In particular $Y_1/E\le P^{1/32}$, and at the copy exits $C_i/f_i\le P^{1/32}$. These smaller powers suffice even after charging $(Y_1+1)^3$ for a greedy array or $C_i$ for pigeonholing a root degree.

\paragraph{Short branching trees.}
There are also many disjoint copies of either a six-edge star or the tree with arms of lengths $10,10,1$. To see this, if vertices of degree at least six in $R^\circ$ have degree sum at least $10^{-60}En$, take stars greedily, losing at most $(1+Y_1)^2$ possible centers per choice. Otherwise delete those vertices. At most $10^{-60}En$ additional components and as many marked pairs are lost. In the resulting forest of maximum degree five remove leaves and isolated vertices simultaneously for ten rounds. Components that disappear have size at most $8^{34}$ each by diameter. Every removed vertex in a surviving component lies within ten steps of the remainder. In each nonempty connected remainder with $b$ vertices of degree at least three, at most $3b+2$ have degree at most one. This follows from the degree sum and maximum degree five, including the singleton case. Any of its degree-two vertices with a removed neighbor, and each of its branches, is the center of the required arms because a surviving neighbor in each of two directions certifies continuation for ten steps, by reversing the pruning. Charge each surviving original mark to its nearest vertex of the remainder, counting at most $8^{34}$ per vertex. The mark itself is a leaf and was removed, so every charge goes to one of these centers or to a vertex of degree at most one. In fact if $C$ is the number of centers and $m_0$ the component count before pruning, at most $8^{34}(4C+2m_0)$ marks are accounted for, including vanished components. Since $m_0\le(c+10^{-60}E)n$, there must be at least $10^{-40}En$ centers. Greedy packing within distance 20 still leaves more than $10^{-110}En$ choices. In either case there are at least $P^{-1/4}n$ candidates in a disjoint array. This argument takes degrees in the supply forest for the shape and original degrees for the costs.

\paragraph{Common schedule.}
With $P\ge 10^{10^{10}}$, take $u$ according to the case.
\[
 u=10^6\quad\text{in paths and copies},\qquad
 u=10^{20}\quad\text{in the forest}.
\]
The common choices are
\[
\begin{array}{lll}
 \tau=P^{-10}, & q=P^{-24}, &\rho=P^{-100000},\\
 \delta=P^{-200000}, & L=2P^{300000}, & \alpha=P^{-600000},\\
 G=2P^{10^6}, & U=10^{10000}, & \omega=P^{-2u},\\
 z=P^{-3u}, & v=P^{-6u}, & k_0=P^{7u},\\
 D=P^{2\cdot10^{21}}, & Z=10^{10^{60}}, & n\ge 10^{10^{75}} .
\end{array}                                                     \tag{1}
\]
Only the forest uses $U$ and the multiple widths. One may use $D$ as displayed even on the two earlier exits because $D$ is used only in the upper bounds for row sizes and scores. With the new choices,
\[
 \begin{gathered}
 10^{10}v(L^3+G)<\omega^2,\qquad
 10^{10}L\omega<\delta\alpha,\qquad
 3k_0/z^2<D,\\
 L^{20}/P^{10^7}<P^{-10^6},\qquad
 10^{30}(L^{-1}+P^4\alpha)<\delta /10^{10}.
 \end{gathered}
\]
The second inequality is needed in the two supplier exits. In the first inequality only the grid in use matters. These inequalities follow by comparing integer exponents. In particular the small fractions multiplying $n$ in the proof have a uniform meaning for $n$ at or above the threshold. Round counts of subsets down, numbers of reserved indices up, and real score bounds in the indicated direction. The displayed slack absorbs the change of one unit.

Write $H$ for the order of the working interval after opening. In particular $H\ge n/2\ge10^{10^{74}}$ for the working orders below. We use $\log_{10}P\le 8\cdot10^{36}$, verified independently of the order hypothesis in Section 9. Hence $G,L^3,U<Z^{1/100}$, $D<Z$ and $Z<H^{10^{-13}}$. In the forest $Z^{100}<\delta T_0$ with $T_0$ as in (2).

\paragraph{A seed with many paths.}
In the forest we need the first $U$ local deficits paid before rounding. We combine the fresh tests of T, Section 7, with a short use of the scan in F, Section 13.3. This separates the number of branches needed on one path from the number of extra deficits. Put
\[
 G_*=10^{30},\qquad U=10^{10000},\qquad
 h=10(G_*+2)(U+2),\qquad J=10^{40},\qquad
 c_*=\frac{E}{100(h+1)^{J+10}} .
\]
The cutoffs $C_i,Y_i$ in this seed argument are local. Restart at $Y_{-1}=P$. For $0\le i\le3$ use
\[
 C_i=\cl{10^4(Y_{i-1}+1)^4/c_*},\qquad
 Y_i=\cl{\max\{Y_{i-1}+1,10^6(C_i+h+2)^3/c_*\}} .
\]
Set $B=\cl{1/c_*}$, $d=Y_3+P+10$ and $Q_0=10^{41}(B+1)$. We have
\[
             (dQ_0hU/c_*)^{100}<Z^{1/100},\qquad Z=10^{10^{60}} .
\]
Indeed $h+10<10^{10032}$ and $\log_{10}(1/c_*)<10^{45}$. Starting with $b=10^{45}$ as an upper bound on $\log_{10}(Y_{-1}+1)$, each step gives bounds $6b$ and $21b$ on $\log_{10}(C_i+1)$ and $\log_{10}(Y_i+1)$ respectively. Thus all four steps stay below $10^{51}$. These estimates use $\log_{10}P\le8\cdot10^{36}$ and $\log_{10}(1/E)\le10^{17}$. In particular $n>Z^{100}$ more than suffices for all the counts below.

Use the original marks, one leaf per distinct parent. As in the two local tests, stop if at least $c_*n$ marks lie outside the components of order greater than $C_i$ after deleting vertices of degree greater than $Y_i$. The same incidence count gives at least $c_*n/(2C_i)$ singly attached components of orders $2$ through $C_i$ on at most $2n/Y_i$ suppliers. Some supplier has at least $c_*Y_i/(4C_i)>h+1$ of them. Choose $h$ of these limbs, avoiding the limb of a prescribed even-degree vertex other than the center if one exists. Reserve these limbs in full, exempt from subsequent cuts. Each has only one edge out, so closure under two neighbors cannot first enter it. Their roots are the arms of a separator star, each with a further neighbor. If the center is the only even-degree vertex its label zero already has the required parity.

Suppose no test stops. Intersect the four large-component forests. Each component of the first is retained or discarded whole, so the intersection has at most $n/C_0$ components and at least $(E-4c_*)n$ intact marked pairs. Fewer than $c_*n/100$ of its vertices are within distance four in the original tree of a vertex of degree greater than $Y_3$. Indeed along a shortest such path $v_0,v_1,\ldots$ take the first $j\ge1$ with $\deg v_j>Y_{j-1}$. The edge into $v_j$ leaves a large component at test $j-1$. For $1\le j\le4$ there are at most
\[
          (Y_{j-2}+1)^{j-1}(n/C_{j-1}+2n/Y_{j-1})
\]
possible starts, counting backwards through vertices of degree at most $Y_{j-2}$. Summing gives the claim. Delete only vertices within distance three of the last high-degree set. All lost internal edges lie in the forest on the counted vertices. Now also delete one prescribed even-degree vertex if present, of degree at most $Y_3$. The remaining forest has at most $2c_*n$ components and at least $(E-5c_*)n-1$ intact marked pairs. Every original degree within distance three of it is at most $Y_3$.

If a vertex has $h$ nonleaf neighbors in this forest take an ordinary star there, again with a further neighbor on each arm. Otherwise charge a marked leaf to the first branch on its chain, where a branch has degree at least three in this forest. Path components cost at most two marks each. Each branch receives at most one direct mark and at most one per nonleaf arm, hence at most $h$ in total. There are at least $En/(2h)$ branches. Join successive branches along the chains between them, retaining isolated branches. This forest has maximum degree at most $h$. Remove edges representing more than $B$ original edges. The chains are edge-disjoint, so at most $n/B$ edges are removed, leaving at most $3c_*n$ components.

A maximal packing of disjoint paths on $J+2$ branches has at least $c_*n/(h(J+2))$ paths. Otherwise deleting the packed vertices leaves at least $En/(2h)-c_*n/h$ branches in at most $4c_*n$ components, each of diameter at most $J$. Their combined order is at most $4c_*n(h+1)^{J+1}$, a contradiction. Lift the paths to the original tree. They remain vertex-disjoint and each has order $q'$ between $J+2$ and $Q_0$. Divide the vertices into 100 consecutive intervals as equally as possible. Choose an interval containing at least $J/100$ internal branches and orient the path so at least $.49q'$ vertices follow it. Start at the first or second vertex of the interval to retain the more frequent parity of branch positions at even indices, numbering from zero. Trim at most one final vertex for even order $2L'$. Since the interval has size at most $.011q'$ and $2L'\ge.48q'$, at least $10^{35}$ branches have positive even indices less than $L'/20$.

Keep the most frequent order $2L'$, losing a factor at most $Q_0$. Choosing one path excludes at most $Q_0(d+1)^6$ paths at distance at most six in the original tree. Indeed the two radius-three neighborhoods then intersect, and counting three steps from either side uses only degrees at most $d$. More explicitly, for each vertex reached from the chosen path in at most three steps count paths back to the other path through vertices of degree at most $d$. Each resulting endpoint belongs to at most one of the disjoint paths. The size bound above gives
\[
 \frac{c_*n}{h(J+2)Q_0^2(d+1)^6}>100U .
\]
Choose $t=100U$ paths at mutual distance at least seven. Each selected internal branch has a private neighbor off its path. These neighbors are distinct and induce no further edges to the chosen vertices, by separation and acyclicity.

\paragraph{Paying the initial deficits.}
Left and right depths $x,y$ mean original labels $x,N-y$, paying deficit $x+y$ on the edge between them. On either star use the construction of T, Section 15. Give the center zero and the arms right depths $0,\ldots,h-1$. At right depth $U-j$ give a further neighbor left depth $h-U+2j$, for $0\le j\le U$. This pays the deficits $h,\ldots,h+U$ in addition to $0,\ldots,h-1$. Set $X=1$, $Y=h$. The extra labels have local depths at least $G_*U$.

For the paths give the even positions on successive paths left depths $0,\ldots,L't-1$ in order. Start at $x=y=0$ with $x+y$ the next deficit. If right depth $y$ is occupied, pay this deficit separately as described below and increase only $y$. Call this a skip. Otherwise put the successor of the vertex at $x$ at right depth $y$, paying $x+y$. Stop here for the last $x$. For every other $x$ pay $x+y+1$ by the edge to left depth $x+1$ if on the same path, and separately if a new path starts there. Increase both $x$ and $y$. These rules use all path edges.

To pay deficit $j$ separately, choose an unused selected branch at left depth $u\le j/4$ and place its private neighbor at right depth $j-u$. Require these separate targets to be mutually $G_*$-spaced. Write $A(j)$ for the number of separate payments before deficit $j$ during the scan. We verify inductively that $A(j)\le10j/L'$. The first separate payment is at $2L'-1$. At either kind of payment $y-x$ counts skips, so
\[
 y\le(j+A(j))/2\le .51j,\qquad j-A(j)\le(2L'-1)t,\qquad j\le3L't .
\]
Thus the target is ahead of the scan. All selected branches on the first $\cl{j/(8L')}$ paths have depth at most $j/8+L'/40<j/4$. There are at least $10^{35}j/(8L')$ choices against at most $(2G_*+2)A(j)$ exclusions, including used branches. Each skip through deficit $j$ is caused by a distinct earlier separate payment at deficit at most $.51j/(3/4)=.68j$. Each change of path follows another $2L'-1$ ordinary edges. Counting the prospective payment as well gives, for $j\ge2L'-1$,
\[
 A(j+1)\le (j+1)/(2L'-1)+A(\fl{.8(j+1)})\le 10(j+1)/L'.
\]
This proves the induction, and the bound on $j$ also ensures termination.

At the stop put $X=L't$, $Y=y$ and $S_0=X+Y$. The last deficit is $S_0-1$. All right depths below $Y$ are occupied, and $S_0\le3L't$ by $S_0-A(S_0)=(2L'-1)t$. Continue paying $S_0,\ldots,S_0+U-1$ separately. The first $\fl{t/5}$ paths give at least $10^{35}t/6$ choices at depth at most $j/4$ against $(2G_*+2)(30t+U)$ exclusions. Each target exceeds $Y$ since $Y\le .51S_0$. Outside the filled strips the only extra labels are the last right endpoint and at most $31t$ mutually $G_*$-spaced targets.

\paragraph{Exterior neighbors.}
In every case use $[X,N-Y]$ with $X$ subtracted, so $M=N-X-Y$, $H=M+1$. All lengths above $M-U$ are paid. The extra seed labels in the two end strips of local depth at most $r$ number at most $\min(31t+1,2+2r/G_*)$, using $t=100U$ also for the star estimate. All seed depths, the order and incidence cost of the reserved limbs, and the number and degree sum of the exterior neighbors of an ordinary seed are below $Z^{1/100}$. Indeed the paths use at most $tQ_0+31t$ vertices, and the star at most $2h+1$, with the ordinary neighborhoods bounded by the radius-three estimate. For a separator star exempt the chosen limbs as above and use local shift $-1$ at the center for all other contacts.

For an ordinary seed place all immediate exterior neighbors on the low grid of step $2G$ in $[Z,2Z]$ in original coordinates, allowing offsets of one for prescribed parity. Each has just one seed neighbor and no two are adjacent. In fact each path with its extras and immediate neighbors is connected and lies within distance two of the path. These sets are at mutual distance at least three, so the initial set is already closed under two earlier neighbors by acyclicity. The same holds for one ordinary star. Choose greedily, retiring both parity choices at a used grid point. Earlier labels and lengths forbid at most $6Z^{1/100}+10$ grid points at a step, fewer than are available since $G<Z^{1/100}$. An edge from grid label $p$ to a left seed vertex has length at most $2Z$. For a right seed vertex at depth $y$ the local deficit is $p+y-X-Y$, between $Z/2$ and $3Z$. In particular these lengths do not conflict with the initial payments. The protected even vertex may be a grid neighbor. Determine the site set and the parity choices below before assigning the grid labels.

\paragraph{Parity and cuts.}
In the two leaf exits protect one even-degree vertex if one exists. For copies it may be in a single copy which we then sacrifice. For the ordinary forest seed avoid that vertex as above. For a separator star avoid a specified even vertex other than its center, if any exists, by allowing one spare limb. A sole even vertex at the zero center needs no adjustment. After closure, if any even vertex is off the sites and outside the seed and reserved limbs, save one such component for the last greedy stage, protecting it from the opening and later selections. In copies deliberately save a nonopening copy containing an even vertex if such copies exist. Otherwise the protected even vertex, if needed, is a site. Give it the parity cancelling the fixed even-degree sum, and give all other even-degree sites and unplaced even vertices in exempt limbs even labels. This choice can be made at the grid assignment, as the seed is already known. In the supplier cases with no even vertex off sites, no opening copy contains an even vertex and all sites can use even labels. Every unassigned even vertex of that component can then receive a prescribed parity in rooted order with at most two earlier neighbors. This avoids a list test at the full degree of the protected vertex.

In copies deliberately insert the suppliers, alternating the opening list below with the list of high degrees in decreasing order, beginning with a supplier. In the forest start from the seed and its fixed neighbors or the star center. Add vertices of degree above $k_0$ and make deepest subtree cuts of threshold $k_0$ in the remaining components. Apply closure under two earlier contacts at every stage as in F, Section 13.2. The edge count doubles the deliberate count at most, hence the fixed set has size below $vn$ and ordinary components have order at most $k_0$ with at most one site contact per vertex. For cuts with a forced cascade the discarded child subtrees only get smaller. A singly attached copy cannot be entered by closure, nor by a deepest cut when rooted at its attachment. In paths use the leaf parents and the branches after deleting leaves, with closure, as sites. Interleave the supplier list and the decreasing original degrees among these deliberate sites. Their number is at most $4En$ and off them the nonleaves form at most $10En+1$ intervals of vertices of degree two. Omit the nonleaf neighbors of sites and cut at isolated vertices to enforce the same order bound. Keep one unused leaf for parity.

\paragraph{Spacing the larger sites.}
Classify by original degree. Put
\[
 \gamma_0=10^{-7},\qquad b=\fl{H^{2\gamma_0}} .
\]
A head has degree above $H^{1-\gamma_0}$. A medium site has degree above $H^{1-10\gamma_0}$ and is not a head. All other sites are light. Call heads and medium sites heavy, and medium and light sites the tail. Promote the separator center and the first supplier, when present, to heads. There are at most $5H^{\gamma_0}$ heads and $4H^{10\gamma_0}$ medium sites by the degree sum. The initial ordinary seed and its exterior sites have degree at most $d$ and are light. The order $H$ is already determined since in the supplier cases we use $S=\fl{\alpha n}$ and $H=n-S$.

In paths and copies filter the opening supply first. Use the initial supply in the chosen window class of copies before reserving the parity copy or pigeonholing a root degree for exchanges. Fix the order with ties broken once here. Require $L^{20}$ leaves or copies and for heavy suppliers also $H^{1/10}$. These filters are only for the opening. Losing one parity component as well costs in total at most
\[
 L^{20}F_0 +4H^{1/10+10\gamma_0}+k_0+1,
\]
where $F_0=En$ or $2n/Y_i$ in the respective cases. This is below $\eta n/100$ in paths and $f_i n/1000$ in copies by (1) and the definitions of the tests. If an eligible heavy supplier exists, use the largest such supply first, followed by the remaining eligible supplies in decreasing order. Otherwise use decreasing supply. Here heaviness for filtering and choosing the first supplier is tested before its promotion. Allocate half of each available supply rounded down. All allocations exceed $L^{20}/3$. Use one rank from this list and one rank from the decreasing original degree list in each turn, beginning with a supplier. Repeated or already inserted requests count for this purpose. Append the other suppliers after the eligible ones. In the forest use the degree list after the seed. All high degrees requiring control occur in these lists unless already placed or exempt. In paths each vertex of degree at least three is either a leaf parent or a branch after removing leaves.

Use F, Section 13.2, with grid spacing $L^3$ for paths and copies, and $2G$ above $2Z$ for subsequent forest sites. The first supplier gets local zero. Allow the parity offsets and retire the whole grid position if either parity is used. At each insertion, forced or deliberate, take the first feasible grid point. There are at most two earlier neighbors, since closure holds before each deliberate insertion and two propagating branches in one cascade cannot meet again in a tree. With $i$ earlier sites at most $5i+1$ points are forbidden by used points, earlier lengths and a possible midpoint. In the forest allow a further $10Z^{1/100}$ exclusions for the initial edges. For a new medium site only, exclude shifts within $100b$ of any earlier medium shift. This costs at most $202b+5$ points per earlier medium.

Closure at most doubles the cumulative deliberate count by acyclicity. Thus all heads have absolute shift at most $H^{1.4\gamma_0}$, since they are present after $O(H^{\gamma_0}+Z^2)$ insertions and they need no medium exclusions. More explicitly one can use $1000(L^3+G)(H^{\gamma_0}+Z^2+1)$ here. Holes left by the medium exclusions are available to other sites. All medium sites are present after at most $100(H^{10\gamma_0}+Z^2)$ insertions and have shift at most $H^{13\gamma_0}$ including their extra exclusions. Every shift is below $\omega^2H$ in absolute value by (1) and the total site bound. Only the separator center has negative shift $-1$. Interpret its signed length as label plus one. The later grid still costs at most $10+10r/G$ in the two forest end strips of width $r$.

In increasing label order the $i$th eligible supplier has shift at most
\[
 1000L^3(i+1)+H^{13\gamma_0}\one_{\text{an eligible heavy supplier exists}} .
\]
Indeed the first $i$ requests all meet this bound, using at most $4i$ insertions, and in the absence of eligible heavy suppliers they need no extra exclusions. At a switch to supplier $i\ge2$ the depth $y$ is at least $(i-1)L^{20}/3$. When the extra term is present the first allocation alone has size at least $H^{1/10}/3$, including the allowance for one parity loss. Thus the displayed bound is at most $y/L^{10}$ in either case.

\paragraph{Opening for the two supplier exits.}
Use F, Section 13.3, with $S=\fl{\alpha n}$, $X=0$ or $2$ and $Y=S-X$. In paths begin with F's seven vertices. Use the allocation order sorted by actual label. The $i$th smallest eligible supplier label has the same upper bound just proved. At a switch at depth $y$ the cumulative gaps cost at most $y/L^{10}$ by the switch estimate. The number of switches is at most the number of suppliers. In paths use the special depths $v_i\in[Li,Li+L/10]$ and the target $x_i$ in F. A trial for $x_i$ conflicts with at most three earlier trials from the same ceiling class, and at most ten other positions from sites and gap lists by their spacing and the allocation length. A gap at $h$ has at least $h/(30L)$ candidate indices before excluding $1+h/L^3$ sites and $(2L+3)h/L^{10}$ earlier uses. Thus at least $Q=S/(100L)$ offers remain, and only the sites, the last two depths, gaps, the seven-vertex start and overshoots can block their proposed labels. The total of these exceptional hits is below $\omega^2 H$. The $x_i$ contribute at most $20(1+r/L)$ in intervals of length $r$. All extra placements lie on disjoint buffered fragments or copies, which cost at most $100(C_i+10)\alpha n$ vertices in copies and $1000\alpha n$ in paths. Here $H=n-S$.

\paragraph{Leaving buffers for the short trees.}
In the forest reserve local zero on an extra short tree as described in Section 6. To obtain the supply, additionally mark virtual stops by removing deepest subtrees of size at least $h_*=\cl{P^2}$, recording just their roots. Include the actual sites among the stops. Discard short-tree candidates whose closed neighborhoods touch a stop or a branch vertex of the minimal subtree spanning the stops. The number of these special vertices is at most twice the number of stops. If a special vertex hits several candidates it has degree at most $Y_1$ by the original one-neighborhood bound. Thus fewer than $10(Y_1+1)(v+1/h_*)n$ candidates are lost, allowing also the bounded seed cost. Keep one per occupied component off the stops. There are still more than $P^{-4}n$ candidates. Each immediate buffer has at most two directions containing stops. At a buffer omit all outgoing subtrees in the other directions, in addition to omitting the piece and the buffer from the ordinary placement. All these vertices belong to the same component of order at most $h_*$. No such subtree reaches another selected piece. Hence we can reserve $1000\alpha n$ pieces, losing fewer than $10^5(h_*+1)\alpha n$ vertices and edges, since at most two exterior edges per buffer remain. Use the same procedure for pieces from which only one edge will be placed. The protected parity component can be excluded first.

For the regular placement use $\fl{\tau H}$ separated windows and at least $P^{-3}H$ vertices of each exchange type. In copies reserve separate copies for the two exchange roles and choose the head or tail subclass for windows after the contact test below. In paths use four consecutive vertices per window and the exchanges of F. In the forest exclude the removed regions and their neighbors in choosing arrays. A deleted edge spoils at most two members of any disjoint array by incidence. At sites count only neighbors in the local array, using the $Y_1$ bound. Separation through distance two of earlier choices costs at most $10(Y_1+1)^2$ candidates each. All supplies exceed these charges even after pigeonholing a branch degree. In each exit at least $P^{-3}H$ regular vertices have no site contact.

\paragraph{Order of selection.}
Determine the opening, parity exclusions and sites first. Exclude seed vertices, exempt limbs and the protected component from the short pieces and subsequent arrays. The total seed cost away from a separator center is below $Z^{1/100}$, including its initial exterior sites in the ordinary case. After selecting short pieces choose the exchange and window arrays. Edges crossing from regular components to omitted buffers are charged to the buffers. On paths the isolated cuts are not new sites and the degree-two order needs no orientation choice.

In making these choices it suffices to have $P^{-1/4}n$ candidates in each disjoint array before the final exclusions. In the forest the fewer than $10(Y_1+1)(v+P^{-2})n$ stop losses, the bounded seed losses, and the one parity component of order $k_0$ leave at least $P^{-1/4}n/2$ short pieces. Keeping one per component off the stops still leaves $P^{-4}n$ pieces. The total vertex and incidence cost of the selected regions is below $10^5(1+\cl{P^2})\alpha n$. For exchange and window arrays the same losses plus $10(Y_1+1)^2$ exclusions per selected vertex cost less than $P^{-1/4}n/2$ even using $10P^{-3}n$ exchange vertices. A surviving window parent in this case is chosen away from sites. In copies take the exchange roles in different copies away from the selected windows. For paths, $\eta\ge P^{-1/4}$ and one may take disjoint intervals with a fixed buffer of four vertices, losing at most 20 possible starting positions per choice. The positive fraction without contacts can be witnessed by unused nonroots, interior degree-two vertices, or the off-site window and exchange supplies in the forest.

\section{Windows and contact reservations}
Use local labels $I=[0,M]\cap\mathbb Z$, $H=M+1$, and short lengths $J=[1,\fl{.8M}]\cap\mathbb Z$. The private matching for leaves has rows $(a,x)$ with positive labels in $I$ and $|a-x|\in J$. For paths the rows are $(a,x,y,b')$ with both ends in $[.45M,.55M]$ and three lengths in $J$. A matching uses distinct labels and distinct lengths. Its anchor is $a$ or the ordered pair $(a,b')$, respectively. Initially $b'-a=\fl{.499M}-\fl{.500M}$. A pending window has its anchor assigned and its other labels and internal lengths unpaid. The marks prescribe anchors, labels still to supply, and lengths still to pay. We need a numerical version of F, Lemma 4.2, with a modification when several large suppliers carry the window parents. Denote its marks by $A,P_s,D_s$ to distinguish them from the parameters. Use $K=\fl{10^{-20}M}$ and take $W$ from the potentials $0,1,100,10000$, omitting the last for triangles. The six magnitudes $1,99,100,9900,9999,10000$ give distinct products with $1,2,3,4,6,7$ by direct comparison. Displacements after packet translation are below $10^7K$. They stay in disjoint bands for different columns, including the two ends of an anchor pair.

\paragraph{Rates in F.}
Give each designated ordinary proposal $q/M^j$ with $j=1,2$ for leaf and path windows respectively. Use the full prescriptions and ranges of F, Section 4.3. One admissible prescription has at least $(K/1000)^j$ completions since the permitted boxes have side at least $K/100$, and each of fewer than 100 equalities removes at most $(2K+1)^{j-1}$ points. The exception for a prescribed path difference equal to the signed gap is as in F. Each designation therefore has load at least $P^{-26}$. For an entry the total ordinary load is below $10^6q$, and a pair has load below $10^6q/M$ by fixing independent forms, allowing both signs. Here $P$ is large enough that even $10^{1000}<P$. At positions choose the ordinary and packet options as in F with packet offer rate $q$ per position. Each complete packet needs at most 84 positions. Each permitted mark has probability between $P^{-27}$ and $P^{-23}$, including packet contributions. The signed subtraction in F, Section 4.4, costs at most
\[
  10^9\,2^8 q/K^{k-1}< P^{-22}/M^{k-1}
\]
on a tuple of $k=2,4$ labels, by splitting according to the one possible boundary coordinate and averaging in the kernels of the $2k-1$ forms. The load at a signed difference is bounded by the absolute load. Denote this array by $w$ and the expected number of anchors by $\mu$. In particular $\mu\ge P^{-30}H$.

\paragraph{Head blocks.}
Partition the common numerical coordinates into intervals of $b$ consecutive integers, shortening the last. At screening, after the rank corrections and the pre-screening demand calculations in Section 5, drop full rows whose head contact uses label and length in different blocks. Every such label is within $H^{1.4\gamma_0}$ of a boundary and has total demand at most two before reduction. Even charging $D$ score units per lost row, the cost is at most
\[
  10D(H/b+1)(1+H^{1.4\gamma_0})<z^2H.
\]
This includes the promoted sites. No intervening band of degrees needs to be discarded.

\paragraph{The multiple-supplier modification.}
Either the head suppliers or the tail suppliers still own at least a third of the original eligible window copies, excluding opening and parity losses. Use windows from one such class unless the single-supplier rule below applies, in which case that rule takes precedence. The relevant supply is the window class chosen at the cutoff, before the additional opening filters. If the window parent has no contact, or all its contacts are in the tail, use the ordinary marks with independent label and length menus. In the remaining case write $\lambda_i$ for the fraction of the selected windows at head site $i$ with shift $c_i$. Use the following split of leaf marks.

Choose a site $i$ with law $\lambda$ independently in each block. Within that block pair a potential anchor position $x$ with length $d=x-c_i$ whenever the latter is positive and in the block. At each pair flip an independent fair coin, enabling either the anchor or the length. Double the offer probabilities on the enabled side. For an unpaired position use an independent coin in the same way or leave its rate unchanged. The option for a supplied label is always available as an alternative at its label position, at the original rate, exclusive with the anchor. Packet offers at a label obey the same gate as their own role. The choices fit since all rates are below $P^{-22}$. Conditional on the site choice, an individual offer has its original marginal. A leaf packet has all its numerical positions in different blocks for large $H$, since its magnitudes are separated by at least $K$ within each displaced band and the bands are disjoint. Thus its mark probabilities are also unchanged. An ordinary private row with two tests in interacting blocks can simply be dropped in rounding.

On an anchor mark at $x$, authorize only the selected supplier and charge the contact length $d$ at the same time. Do this only within a block and with a legal $d$. An unusable anchor mark remains reserved at its label. A bundled pending token $(i,x)$ has probability $\lambda_i\Pr(x\in A)$. These authorized contacts are disjoint as lengths and avoid $D_s$. At a fixed $d$ their total probability equals the sum of these probabilities over valid mates, precisely the mass that will be removed from ordinary contacts before edits. The splitting is unnecessary on unbundled pending roots, which request their contact separately.

\paragraph{Verification of the debit.}
Write $\pi_A(x),\pi_P(x),\pi_D(d)$ for the marginal mark probabilities. The independent variables in a leaf block can be drawn in the following order. First draw the selector, next the coins, then one categorical offer at each position using fresh independent random numbers. At $x$ the options for designation as a supplied label and for a packet at a supplied-label position have constant probabilities. Anchor options use either twice their ordinary rate or zero. At $d$ the length options are doubled on the other coin outcome. The remaining probability at each position goes on no offer. A choice which only conditions on the selector thus leaves every single offer probability unchanged. The probability of a particular packet, conditional on all selectors, is the product of its offer rates, since its numerical positions lie in distinct blocks. Its central anchor, supplied-label and length bands are disjoint even after enlarging them by $2b$. Thus these assertions apply also to a packet containing a marked anchor or a marked length.

Put $\mathcal H_d=\{i:x=d+c_i\text{ is an allowed anchor in the block of }d\}$ and
\[
 C_d=\sum_{i\in\mathcal H_d}\lambda_i\pi_A(d+c_i).
\]
An ordinary length is available before ordinary grouping with probability $1-\pi_D(d)-C_d$. Indeed the summands concern mutually exclusive selector outcomes. Each forces an anchor offer that rules out the length offer at $d$, including a packet offer there. At a label the exclusion probability is still exactly $\pi_A(x)+\pi_P(x)$. At the fractional stage each of $m_i$ windows at $i$ contributes mass $\pi_A(x)/m_0$ for its pending contact when $m_0=\sum m_i$ and $\lambda_i=m_i/m_0$. The conditioning event in Section 5 cancels its denominator $\phi$. Hence the charge at $d$ before editing is $C_d$. If $u_d$ is the pre-edit demand with all pending contacts included, the remaining ordinary demand after editing is at most
\[
       u_d-C_d+e_d
\]
where $e_d$ is the bound for all new demand caused by fresh ranks. In using this inequality remove the entire original credit before adding fresh ordinary uses, including those of a restored window. At the individual correction stage a pending token can only be lost. Marked labels without a usable mate remain excluded from ordinary demand. Dropping crossing rows only decreases the left side. Thus no second debit or assumption of independence of $A$ and $D_s$ is used. At a tail-only window the contact and anchor are two requests and $C_d=0$.

There is a subtlety concerning joint tests. A list asking for both an anchor and its gated length can be impossible. For leaf repairs the required anchor is at most $.13M$ and the supplied label at least $.87M$. Neither test requires a length mark. For a parity or greedy list the label requested is a supplied label, compatible with every gate. For F's private rotation and designation counts a step can request both an anchor and lengths. To ensure availability one can use the following additional rule.

\paragraph{One supplier or dilution.}
Before ordering sites, if any supplier owns at least $f_i n/100$ copies in the selected class (here $i$ is the cutoff index), give it local label zero and use all windows from it. Use the largest such supplier. It is necessarily a head even before promotion since $f_i n/100>H^{1-\gamma_0}$ and the opening order gives it zero. At zero no separate activation coin between different sites is needed. A simultaneous request for an anchor and a length in F, Section 4.3, uses different numerical values, so the gate is harmless. Request this supplier first, then the others in the order specified in Section 3.

Otherwise choose the windows evenly from the large surviving class. With at least $f_i n/3$ copies and fewer than $f_i n/100$ at each supplier, no supplier need own more than $1/10$ of the chosen windows (take proportional floors and round the remaining counts upwards). For any specified $x,d$ at most one site shift makes them mates. Thus at least $9/10$ of the choices in a block leave both ordinary designations jointly possible. This suffices since a leaf step asks for at most one such pair. Sign adjustment uses length designations alone. Active packet tests use only central bands, separated even across all packets between label and length roles. Consequently no list requires rare choices of the block selector. More explicitly, a leaf step fixes one column of $(a,x,x-a)$ and requests the other two. Only the case of prescribed $x$ asks simultaneously for an anchor and a length. In the single-supplier case the exclusion $a=|x-a|$ costs at most one choice for positive $x$. In the dispersed case condition on a selector avoiding that mate. The two offers now use different coins and independent categorical draws. If they lie in different blocks they already use independent trials. For prescribed $a$, the supplied-label probability is constant on both outcomes of any involved coin, and for prescribed length the two labels are distinct. These cases exhaust the ordinary step. The gain is that $f_i$ need never be reduced to the reciprocal of a rank cutoff.

This case distinction is made on the initial supply, before any head choices. In the large single-supplier case the loss at that supplier to the opening and the protected component is at most $\alpha n+k_0+1<f_i n/1000$. In the dispersed case these losses together are less than $f_i n/1000$. For the ordinary private tests an exceptional coincidence of an anchor and its gated length is possible in only the one block containing both. Averaging over its selector gives the stated lower bound without requiring that this pair of tests be independent. The private rows selected in the later rounding need at most one trial of any block, because we remove overlapping rows there. Simultaneous designation tests used to find repairs may still refer to different rows using the same block. Their joint count is taken before selection. Each missing marked object costs only the candidates using its own moving numerical position.

\paragraph{Quantitative private reserve.}
For path marks use the independent options at the two anchor ends of F, with square-root rates, and ordinary length menus. Packets have disjoint positions, and contain 12 rows of seven numerical positions counting the two ends. In either case split ordinary roles as in F. Tests involve at most $10^4$ independent position or block trials each. For a rotation ask for at most 24 active packets. Each list has probability at least $P^{-50000}$, using $24\cdot84$ offers at rate $q$ even for paths. The same lower bound holds for padding, steps, preparation and sign choices because the ordinary role requirements use at most six designations with probability at least $P^{-27}$ apiece, with the gate proviso above. Use F's compatible roles, in particular the middle column for an initial positive path length. The lists for sign adjustments with fixed nonzero sum must use distinct magnitudes. Exclude repeated magnitudes as in F.

All candidate boxes have at least $10^{-100}H^j$ choices after deterministic exclusions, for $1\le j\le3$, with at most $10^6 H^{j-1}$ choices per specified position. One trial changes at most $10^{10}(b+1)H^{j-1}$ terms. Bounded differences over at most $10^6 H$ trials gives $P^{-55000}H^j$ successful choices simultaneously with failure below $.01$ over $(100H)^{100}$ possible lists. The ordinary private matching is made separately on the same trials, since private objects do not compete with tree objects. The matched row count differs by at most $10zH$ from its unscreened target by Section 7, so the missed marks number less than $z^{1/2}H$. For $k=2$ the ordinary object count uses three entries per row, for $k=4$ it uses six, counting a paired anchor as one. In either case its expectation equals this number times the total ordinary row weight before screening. Include the actual count in the concentration event with error $zH$. Each active packet is taken whole.

For edits at most $\rho M$ per set, the number of initial terminals, including damage to whole packets, is below $10^4\rho H$. The preparation and sign adjustments in F, Section 4.5, cost below $10^6$ operations per terminal on average, since the total absolute discrepancy is at most $20M$ per terminal and a piece of magnitude $.01M$ needs two requests. Contraction takes fewer than 2000 generations, with at most 36 children each. Multiplying by $10^{4000}$ still costs less than $P^{-60000}H$. Thus the same deletion and scalar-exclusion argument as for Proposition~\ref{V6:interval} applies. This gives the tolerance $\rho$, for all edits on that realization satisfying the counts and parity in F, Lemma 4.2.

\section{Ordinary ranks and a strip estimate}
Assign an independent uniform rank to each window vertex. In each connected piece left by removing windows alternate an independent uniform rank with its complement. A mobile edge with independent ends has density $2(1-x)$ for its length on $[0,1]$, whereas a complementary edge or a contact to zero has density one. Write $s_0$ for the number of independent-end edges. We must add $s_0F_1$ to the aggregate length density, with $F_1(x)=2x-1$. Put $G_1=4\max(F_1,0)-1$.

Here are the trades of F, Claim 14.1, in the coordinates $(F_1,G_1/9)$. For $t$ of density $2(1-t)$ interchange the ranks of $U=(t,t/2)$ or $V=(3t/4,t/4)$. A bar reflects both ranks and $\mathrm{rev}$ reverses their order. The star on $V$ means to take two mobile leaves.
\[
\begin{array}{c|cc|cc|c}
 &\text{first}&\text{second}&(a,-b')&(c,e)&\kappa\\ \hline
\text{branch, leaf}&V&U&(d+1,-d-9)&(-1,d+1)&d^2+d-8\\
\text{internal, site leaf}&U&\overline U_{\rm rev}&(3,-7)&(-3,11)&12\\
\text{root, leaf}&V^*&\overline U&(2,-10)&(-2,d+10)&2d
\end{array}
\]
Indeed the old mobile densities less one at the two vertices and the new one are $(0,F_1,G_1/9)$ for $U$ and $(G_1/9,G_1,F_1)$ for $V$, by the inverse branches of $|1-2u|$ and $|1-u-v|$. A first contact adds $G_1-3F_1$ for $U$ and $G_1-F_1$ for $\overline U$. A second contact gives the negative. Multiply by the mobile degrees and add the contact changes. This works for varying copies since the chosen root has one contact and $d\ge1$ mobile neighbors. The forest branch has $d\ge3$. Each determinant $\kappa=ae+b'c$ is positive. Use total weights $s_0 e/\kappa$ and $s_0 b'/\kappa$. These are transitions of the individual marginal laws, obtained by splitting the old mass at each vertex, with independent choices at separated vertices. No edge has both ends traded. Separate the exchange vertices from windows and their neighbors, using different copies for the two roles if necessary. Here $s_0/H\le P^{1/4}\tau$, all degrees used at windows and exchanges are below $P^{1/4}$, and the old rank densities in the exchanges are at most eight. Uniform spreading on the indicated supplies uses less than $P^{-5}$ of any old rank. The aggregate labels stay uniform and the aggregate lengths become uniform in the continuous calculation.

Round by $\fl{Hz}$ for rank $z$, then add $e_v-e_0$ with independent uniform integer noises on $[0,R]$, $R=\cl{\omega H}$, one $e_0$ per component. Use signed contacts. By F, Claim 14.2, the total mass at a positive length is at most $\beta+10^5(\omega+1/R)$, with equality to this accuracy for $.79H<j\le M-4R$, where $\beta H$ counts regular edges. Indeed each interval endpoint costs at most 100 atoms of size $1/H$ per edge before averaging, from the densities in the exchange table and rounding by at most two. Symmetrize mobile lengths and contacts before folding. A site shift of size at most $\omega^2H+1$ moves the averaging interval by that amount, and unfolding a contact only decreases the upper bound. The negative unit shift at a star is included in the error. Here $|1-\beta|\le P^4\alpha$ by the omitted incidence counts.

In the middle half of the $e_0$ choices, of probability $\phi\ge1/3$, subtract $w/(\phi\fl{\tau H})$ from each window tuple law, inserting its pending anchors with the corresponding marking probabilities divided by $\phi\fl{\tau H}$. A full tuple has conditional probability at least $(5H)^{-k}$ inside the interval, so the multiplier differs from one by less than $P^{-11}$. The retained marginals are unchanged conditional on $e_0$, so edges from a retained vertex to an outside mobile neighbor therefore keep their laws. As in F, Section 14.4, ordinary label and length loads fall by their excluded mark probabilities. Count each pending root contact for the moment as an actual length. Head transfers in the preceding section then remove its full specified mass at each legal within-block pair. Pending marks never have to be restored after a deletion.

For the forest only, independently for each component choose a width $T_i$ with distribution
\[
 \begin{split}
 T_0&=\fl{P^{-10^{20}}H},\qquad T_i=2^i T_0,\qquad
 l=\cl{10^{19}\log P},\qquad T=T_l,\\
 a&=10^{-13},\qquad w_i=a(1-a)^i\quad(0\le i<l),\qquad w_l=(1-a)^l,\\
 W(x)&=\sum_{i:T_i>x}w_i .
 \end{split}                                                     \tag{2}
\]
Thus $w_l\le P^{-10^6}$, $1000T<\alpha H$, and every jump except the last removes fraction $a$. A rank at either depth less than $T_i+2$ is rejected and redrawn in the middle third. This includes pending parents, whose leaves are then restored. Other exits use no extra width.

Use the fresh choices of F, Section 14.5, also for ordinary illegal or fixed hits. Conditional on preceding choices a fresh rank has atoms below $10/H$. A pending path end is central and never needs this change. A vertex in the other cases checks at most one mobile predecessor and one contact, a path vertex at most two earlier neighbors. The initial fixed local lengths cost at most $\omega H$, with the additional forest seed hits absorbed into this bound since even $Z^2<\omega^2 H$. A fresh predecessor causes a new fixed-length hit with probability at most $20\omega$ by exposing the raw child beforehand. In particular the probability of change at any vertex at level $i$ is at most
\[
 10^5\big(\omega+L^{-1}+\alpha+T_i/H\big)
\]
with $T_i=0$ in the other cases. Increases at a point are bounded by 20 times this divided by $H$, by charging the last fresh endpoint. For a pending contact, an unusable crossing of a block boundary may be dropped in full orders afterwards. A recovered leaf is charged to the parent's change.

Reduce regular weights by the factor $1-\delta$. This covers the preceding errors, including $P^4\alpha$, since ordinary single-entry availability before grouping exceeds $.99$. With no other debits the resulting demands are at most the corresponding probabilities, including pending credits. At a depth $x$ in the forest the ordinary label demand in fact leaves at least
\[
                 (1-P^{-22})W(x)                              \tag{3}
\]
unused in the ordinary label availability. To see this, at every level counted by $W$ the label demand is zero after rejection. At other levels it fits the same availability. This estimate applies to each side separately. Head authorizations will debit demand and availability equally.

Write $L_h$ for regular mass after reduction at length $M-h$ before discarding full rows for collisions or block crossings. In the forest take $U\le h\le 10T$, and $r_h=1-L_h$. At these lengths $D_s$ is empty and there are no pending contacts. The extra two positions rejected include the possible negative shift. Thus $r_h\ge W(h)$. For $U\le h\le T_0$, $r_h=1$ by the $T_i+2$ rejections and the lower bound $-1$ on shifts. A useful integrated estimate, allowing fixed long hits as holes, is
\[
 0\le \sum_{h\in I}(r_h-W(h))
 \le 10^7\delta s+10^7\omega H+
         10^5 \sum_{T_i\le 3s} w_i T_i                       \tag{4}
\]
for integer intervals $I\subseteq[s,3s]\cap[U,10T]$. Indeed a level with $T_i>3s$ contributes no excess. At each other level use the unscreened smoothed lower bound except for the top $4R$ lengths. Out-of-range hits, zeros and fixed lengths cost at most $10^5\omega H$ per level. Fixed label hits at an endpoint of a raw edge paying these lengths lie within end strips of width $3s+2$ or in overflow, so cost at most $10^5(\omega H+s/L)$ by the one-point bounds summed over edge incidences. Here charge all the additional seed targets to $\omega H$, without requiring spacing $L$ between them. Rejection by the level cutoff costs at most $10^5T_i$ in the same count. Fresh middle choices do not create any lengths under consideration. A changed predecessor does not force further changes except for a fresh conflict or a restored window leaf. The latter edge is charged to its two raw endpoints. The same argument works on $[0,r)$ for $r\ge T$, with the sum over all levels, and in the other two exits without the $T_i$ terms. For pending parents on $[0,r)$ use the label test in place of the edge test. In the forest the extra sum satisfies
\[
 \sum_i w_i T_i\le 2w_l T .
\]
Consequently the ordinary prefix bounds of F hold from $T$ upwards with error $10^8\delta r+10^8\omega H$. Near zero one must first recover the missing lengths.

\paragraph{Checking the order of the operations in (4).}
One must compute $L_h$ before discarding entire rows. Here is a direct check. Count separately one loss for each regular edge with an endpoint affected, including both endpoints of edges within windows. A pending window contributes no internal difference above $.8M$, and the signed subtraction has zero marginal at such a length. All exterior edges retain their conditional laws before the individual corrections. At a fixed level the density calculation therefore supplies at least $\beta-10^5(\omega+1/R)$ at the tested positive lengths, apart from at most $4R+2$ of them. Multiplication by $1-\delta$ costs at most $2\delta$ per length. If $T_i>3s$ both endpoints of an ordinary edge now lie in $[T_i+2,M-T_i-2]$, or the edge is a contact at shift at least $-1$ with its mobile endpoint in that interval. In either case the new mass on $I$ is zero. Use the preceding lower bound only for $T_i\le3s$.

For such a level an endpoint lost to strip rejection has raw probability at most $100(T_i+3)/H$ by the uniform atom bound. To charge the other reasons for a lost raw edge, first fix the raw ranks. At an unchanged predecessor a fixed or zero difference is charged at that edge's raw point bound. At a changed predecessor the choice, given raw data, has at most two preimages per forbidden positive difference, so the cost is at most $20$ times the fraction of forbidden differences. There is no multiplication by the number of vertices in the component. The raw probability of a fixed-label hit on an edge contributing to $I$ is bounded using only the two strips through depth $3s+2$ and overflow. A nonpositive contact forces the mobile label into the shift strip or overflow. A restored leaf has exactly one edge, already charged to the loss at its parent. A fresh rank is in the middle third and cannot create a tested length. A mobile endpoint of very high degree is counted by its incidences, whose sum is at most twice the number of regular edges. These bounds give the right side of (4). Finally $1/R<\omega$, and $T_0\ge P^{-u}H/2$ in the forest. For the short prefix $T_0/10^6$ the previously ignored term $\omega H$ need not be charged at all since every ordinary level has identically zero mass there. The formula $r_h=1$ in this range is exact.

\section{Filling the boundary with short trees}
The next calculation is independent of how the bulk law was produced. It uses the two shapes above and modifies the slopes in Y and T, Section 12. In particular a nearly balanced tree with long alternating paths need not be attached to the short branching trees.
\begin{prop}[Shortest arms for this test]\label{V6:arms}
For a star, six edges are necessary and sufficient for some choice of positive slopes to give $A_*>B_*$. For a three-arm tree with one arm of length one, the other two arms must together have at least twenty edges. Lengths ten and ten suffice.
\end{prop}
\begin{proof}
Normalize the center to reciprocal slope one. In reciprocal slopes $u_v$ the edge contribution is $u_v u_w/(u_v+u_w)$ and the vertex cost is $u_v/2$. Let $m_j$ be the maximum additional surplus furnished by a path of $j$ edges starting at a vertex of reciprocal slope one, omitting the cost of this starting vertex. Homogeneity gives
\[
 m_0=0,\qquad
 m_{j+1}=\max_{y>0}\{y/(1+y)-y(1/2-m_j)\}
       =(1-\sqrt{1/2-m_j})^2 .
\]
The maximum is at $y=(1/2-m_j)^{-1/2}-1$. The update is increasing, fixes $1/4$ and has derivative below one on $[0,1/4)$. Hence the increments are positive and decreasing. The center costs $1/2$, so five leaves fail since $5m_1<1/2$. For a pair of arms of fixed total length the maximum is at the most even split. The recurrence gives
\[
 m_1<.085787,\quad m_9<.2049769,\quad m_{10}<.208703 .
\]
These inequalities follow by rounding each square root down to a multiple of $10^{-12}$, which gives upper bounds at the next step. The sum is less than $1/2$, ruling out all totals through 19. The rational constructions in the proof below give sufficiency.
\end{proof}
This obstruction applies only to the stated test on slopes. It places no lower bound on the size of a graceful tree or on a threshold for the conjecture.

\begin{lemma}\label{V6:profile}
Suppose (2)--(4) hold, $r_h=1$ for $h<T_0/2$ in the working range, and $W(h)\le r_h\le1$. One can realize the residual demands for $U\le h<T$ by fractional placements of the short trees and isolated edges, except possibly for the first $3\cdot10^{-12}U+4$ lengths. The label demand at depth $x$ on either side is at most $.9995 W(x)+10^{10}\delta$ if the short-tree margin is at least $.0007$ in relative terms. The latter margin holds for both shapes. The additive term can be omitted when $x<T_0/10$.
\end{lemma}
\begin{proof}
Give the center slope 1, the short leaves slope $5/2$ and the two long arms slopes $a_i=(1-i/12)^{-2}$, $1\le i\le10$. Write
\[
 A_*= \sum_{uv}\frac1{a_u+a_v},\qquad B_*=\sum_v\frac1{2a_v}.
\]
For the star these are $12/7,17/10$. For the other tree the exact values are
\[
 A_*=\frac27+2\sum_{i=1}^{10}\frac1{a_{i-1}+a_i}
 =\frac{76808617717131409}{18244255696990050},\qquad
 B_*=\frac{3029}{720},\qquad a_0=1 .
\]
In both cases $B_*<.9993 A_*$. The largest individual slope is 36 and the largest adjacent sum is 52.

Let $\sigma=10^{-12}$, $\varepsilon=10^{-7}$. Give the bipartition a fair orientation. At real $t\ge0$ place a vertex at depth
\[
 d_v=\fl{U/2+a_vt+(t+U)V_v},\qquad V_v\text{ independent uniform on }[0,\sigma].
\]
Use base measure
\[
 (1-\varepsilon)W(70(t+U))\,dt/A',\qquad
 A'=\sum_{uv}\E (a_u+a_v+V_u+V_v)^{-1}.
\]
There is no upper endpoint loss except the change of $W$. Every realized deficit and depth is below $70(t+U)$ and the deficits are at least $U$. The substitution for a single depth has derivative at least $a_v$. Its load per side is at most $(1-\varepsilon)(1+\sigma)(B_*/A_*)W(x)$.

For a single edge first take the floor after summation. Changing variables for the unit length cell gives the reciprocal derivative in $A'$. The full cell occurs as soon as $h>U+2\sigma U+1$. For this cell $h\le70(t+U)\le210h$. To replace the floor of the sum by the sum of floors use the estimate of T, Section 12. With fixed $t$ and first noise, the second interval moves by less than one, which matters only near a boundary of its support. Averaging first noise bounds the change by $10/(\sigma(t+U))^2$. Integration over $h/70\le t+U\le3h$ and the at most 21 edges costs at most $10^6 W(h)/(\sigma^2 h)$. Thus the resulting length mass $p_h$ is at most $(1-\varepsilon/2)W(h)$ and, after the initial exception, at least $(1-2\varepsilon)W(h)-2w_l$ since a factor 210 crosses at most nine dyadic jumps. These are bounds before rejecting internal coincidences.

Give an isolated edge the remaining mass $r_h-p_h$, uniformly over opposite depths $x,h-x$ with $.4h\le x\le .6h$. Skip the stated initial exceptions. At a given $x$ the mass on one side is bounded by
\[
 \sum_{5x/3\le h\le5x/2} \frac6h
       \big(2\varepsilon W(h)+2w_l+r_h-W(h)\big).
\]
For $x<T_0/10$ the excess $r_h-W(h)$ vanishes and the last jump is absent even in comparing $W(210h)$ to $W(h)$ unless $210h\ge T$. For larger $x$ use (4) with $s=x$, noting
\[
  \sum_{T_i\le3x} w_i T_i
       \le 10a x W(x)+10x w_l .
\]
This follows by summing the reversed geometric progression with ratio $1/(2(1-a))$. The displayed edge load is below $10^{-5}W(x)+10^{10}\delta$ since $\omega H/x\le 20P^{-10^{20}}$ and $w_l\le P^{-10^6}$. The claimed bound follows. 
\end{proof}

\paragraph{A check at a discontinuity.}
For an edge $uv$ write $Y_u,Y_v$ for the two real depths. Conditional on $t,Y_u$, the intervals for $Y_v$ in the events $\fl{Y_u+Y_v}=h$ and $\fl{Y_u}+\fl{Y_v}=h$ have identical length and their endpoints differ by less than one. Their intersection lengths with the noise support can differ only within distance two of one of the support endpoints. The first noise has density $1/(\sigma(t+U))$, so that the probability discrepancy is at most $10/(\sigma^2(t+U)^2)$. The common weight $W(70(t+U))$ is fixed at this stage. There is no differentiation of that weight at a dyadic jump. In the length integral one has
\[
 \int_{t+U\ge h/70}\frac{dt}{(t+U)^2}\le \frac{70}h .
\]
For the isolated edges through depth $x$, at most $x$ possible deficits are relevant, each with coefficient at most $4/x$. For $x\ge T_0/10$ the coefficient of $W(x)$ after (4) is bounded by $4(2\varepsilon+10^6a)<10^{-5}$. The term without $W(x)$ is at most $4(10^7\delta+10^7\omega H/x+(10^6+2)w_l)<10^{10}\delta$. For smaller $x$ the comparisons use $W=1$ on the contributing deficits and can lose at most $9a$ under scaling by 210. This check also works at the last jump where the isolated-edge law alone may have to supply a whole residual.

\paragraph{Trimming and colors.}
The additive error in Lemma~\ref{V6:profile} is harmless in prefixes. At any overloaded label remove just enough isolated-edge weight incident there to bring the boundary demand down to $(1-P^{-22})W(x)$. The short-tree part alone fits, so this is possible, and at a label it costs at most $10^{10}\delta$. For a prefix $h<r$ only depths $x<r$ matter. Thus the total loss is at most $2\cdot10^{10}\delta r$ and none occurs below $T_0/10$. Reserve an extra probability $10^{-4}$ for emergency labels at each positive depth $x<T_0/10$ on either side. This fits by (3) and Lemma~\ref{V6:profile}.

Split the bases according to $s\le t+U<2s$ and the isolated edges according to $s\le h<2s$, with $s=2^jU$. Treat scales $s<T_0/10^5$ individually. For each scale take $10s$ distinct pieces for branching placements and $10s$ for single-edge placements. Use separate indices for the two families and spread uniformly within the family. Larger scales are combined, with $10T$ pieces for each of the two types. The masses fit since $A'>1$ and the edge demands are at most one. Keep $10T$ further pieces for repairs. All these requests fit the reserved supply. Only a connected subgraph of any chosen piece will be placed at this stage. On one additional spare piece put its center at local zero before the matching. Designate this center after choosing the sites and never use its piece for the boundary matchings. Its neighbors are all blank. No ordinary level, boundary depth, repair label or leaf mark uses zero. If the center has even degree, the protected component compensates its known contribution $X$. If there is no saved component then every remaining off-site piece center has odd degree.

Every individual scale has depths and deficits in $[s/3,110s]$. For example the sum on the last long-arm edge has unperturbed value $U+52t$, possibly nearly $104s$ if $U/s$ is small. The factor $70$ used for the pointwise weight in the preceding lemma multiplies $t+U$, which can approach $2s$. The corrected support uses $U+(52+2\sigma)t+2\sigma U<105s$ and the lower bound follows from the minimum slope one and the even value of $U$. For the isolated edge use its interval of splits. At each numerical position give each individually treated scale its own color of probability its fractional load at that position. At labels choose these and emergency colors exclusively outside the marks, and leave the rest for main uses. At lengths choose exclusively from the corresponding loads, leaving the rest for main uses. The allocation fits even if a small scale meets the first main scale. The relevant labels are near the ends, away from all packet entries. Here forest leaf marks use independent label and length menus and there are no contact transfers to these labels or large differences, since every ordinary level rejects both strips. The colors can therefore be made on independent singleton trials, also independent across the two kinds of positions. Fixed hits may simply be discarded after sizing the colors. This keeps the regular matching and each individual matching disjoint.

\paragraph{When two scales meet.}
For a position $u'$ denote the individual nominal loads by $q_j(u')$, the emergency allocation by $e(u')$, and the availability after the ordinary mark exclusions by $p(u')$. These probabilities are fixed before the menus. The previous inequalities give
\[
 \sum_j q_j(u')+e(u')+\text{main demand}(u')\le p(u').
\]
At a length this follows from $L_h+r_h=1$ and downward trimming. At a label it follows from (3) and the cap on isolated edges. Choose the color only when available, with conditional probabilities $q_j(u')/p(u')$, $e(u')/p(u')$ and the remainder for the main matching. Omit a position with zero denominator. Small-scale length positions are above $.8M$ and label positions have depth below $110T_0/10^5$. Thus these particular trials are independent across numerical positions before any coupling into blocks for the main proof. Grouping those trials for the main proof does not change their joint law. Individual scales have disjoint physical indices, and a label or length can be available to only one of them or to the main matching. Scales need not be independent of one another. The later separate matching choices require no common random choice beyond this fixed allocation. This verifies the quantifier needed for the union bound.

\paragraph{The individual matchings.}

Write $S_*=Z^{1/10}$, $\kappa_*=10^{-13}$ and $\kappa=P^{-400}$. Consider $s=2^jU$, $j\ge0$. In particular $10^6/(\sigma^2 U)<10^{-8}$ for $\sigma=10^{-12}$, $U$ is even, and the support is contained in $[s/3,110s]$. The scale uses two disjoint sets of $10s$ physical indices. Boundary labels, large lengths and these indices give fewer than $10^4s$ tokens. Each row has at most 22 labels, 21 lengths and one index. Each prefix score is at most 21, and there are at most $110s+2$ prefixes. Each pair of different tokens has load at most $10^{40}/s$. For two numerical roles of a branching row use a nonsingular two-column minor of the depth and edge-sum forms. Conditional on the base $t$, each independent depth atom costs at most $1/(\sigma s)$. Sum over at most $44^2$ pairs of positions and integrate at most $s$ mass. For an isolated edge two numerical roles determine the split and deficit, of weight at most $6/s$. An index paired with any request costs at most $1/(10s)$ by the uniform index choice. A repeated label or length is bounded by exposing one unshared coordinate, costing at most $44^2\cdot21/\sigma<10^{20}$ total score per scale.

For $s<S_*$ use rank 44, $K=10^4$, score bound 21, singleton blocks, $p_*=10^{-26}$ and error $a=10^{-15}$ in Appendix A. Delete colors of probability below $p_*$, losing at most $10^5p_*s$ length score by the support and rank. At the doubled size constant in Lemma 4,

\[
 t^{-1}=8(2K)44/a<10^{22},\quad R<10^{24},\quad
 d>10^{-65},\quad p>10^{-153},\quad trR<2200.
\]

For example $\log(16K/a)<48$ and $trR\le44(48+t)$. Hence $\exp(-trR)>10^{-1000}$. In Lemma 5, $A=p_*^{-44}=10^{1144}$. Both pair thresholds exceed $10^{-4700}$ while $10^{40}/s\le10^{-9960}$. Both negative exponential rates (before multiplying by $s$) exceed $10^{-4700}$. Even after allowing both prefactors $7(110s+2)R$ and $4(110s+2)$ the total failure estimate is below $\exp(-\sqrt{s})$. Indeed $s\ge10^{10000}$ and the prefactors have logarithm below $\sqrt{s}$. With $t=100U$ from the seed, the fixed-hit loss is at most

\[
10^6\left(1+s/G+\min(31t+1,2+220s/G_*)
        +Z^{1/100}\mathbf{1}_{110s\ge Z/2}\right).
\]

For $s<S_*$ the last term vanishes and the seed term inside parentheses is at most $2+220s/G_*$. The loss is below $\kappa_*s/10$. Together with the rare colors, internal collisions and $4as$ from Lemma 5 this gives less than $\kappa_*s$ error in every prefix.

For $S_*\le s<T_0/10^5$ use the following variable-accuracy calculation, since $s\ge S_*\ge\kappa^{-250000}$. The fixed-hit bound above is below $\kappa s/10$ here as well. Indeed $(31t+1)/S_*<P^{-1000}$ and at $110s\ge Z/2$ the last term divided by $s$ is at most $220Z^{-99/100}<P^{-1000}$. The dyadic sum of all failure estimates is below $.01$. Disjointness between scales follows from the same single-choice color trials above. This summation does not assume independence of the scales.

\paragraph{Quantitative rounding on small scales.}
After the deletion of rare colors we can use $p_*=\kappa^2$. Write $R'$ for the round count in Lemma 4, with doubled size constant. From $\kappa=P^{-400}$ and tolerance $\kappa/100$ we have $t^{-1}<\kappa^{-2}$, $R'<\kappa^{-3}$, $d>\kappa^8$, $p_{\rm pair}>\kappa^{20}$, $trR'<10^4\log(1/\kappa)$. Both right sides of the small-pair tests in Lemma 5 exceed $\kappa^{11000}$. The actual pair bound $10^{40}/s$ is below this as $s\ge S_*\ge\kappa^{-250000}$. The exponents in the two failure probabilities exceed $\kappa^{1200}s>s^{3/4}$, enough to include the $110s+2$ scores. Here we use the conservative bounds $r=140$, $K=10^4$, score bound 70, singleton blocks, step tolerance $\kappa/100$ and discard colors of probability below $\kappa^2$ at score cost at most $10^5\kappa^2s$. Only scales with $s\le3r$ can incur a loss for $h<r$. Their sizes sum to at most $6r$. Thus on these larger individual scales $\kappa s$ accuracy at each scale holds for all prefixes with total error below $10\kappa r$, even at a prefix cutting through several overlapping supports.

\section{Main placement and simultaneous tests}
We round the component placements and the main boundary placements together. Using only pair loads and a worst-case product of inverse probabilities would impose an exponential condition on the rank. Instead we control the loads of larger subsets of each placement, both when exposing the available tokens and throughout the matching rounds.

\paragraph{Finiteness.}
Real variables in a placement law specify masses on a finite set of discrete outcomes by integration. Uniform block selectors are used only for comparisons against finitely many thresholds. We can thus work with finite independent menus. Every application of bounded differences below uses the two-sided bound $2\exp(-2x^2/\sum c_j^2)$ at deviation $x$ when varying trial $j$ changes the statistic by at most $c_j$ (McDiarmid \cite{M}).

\paragraph{Grouped requests.}
Use the individual ordinary probabilities after all exclusions above. For a head contact at site $i$, let $b_i(y)$ be its remaining ordinary pair demand for label $y$ and length $y-c_i$, within one block. Let $a_i(y)$ be the probability that both corresponding single entries are available before this grouping, excluding also authorized pending contacts. At a pair of positive demand the pre-grouping availability of each entry and their joint availability are at least $1-10P^{-22}$, by the union bound, since the individual small-scale and emergency colors never occur at these pairs. Write $\ell_i H$ for the original number of regular contacts at $i$. Individual rank atoms after the exchanges, reserve subtraction and fresh corrections give
\[
 b_i(y)\le(1+P^{-4})\ell_i,\qquad
                \sum\ell_i\le1-P^{-3}/2 .
\]
For the first bound use that a single-vertex marginal before correction is at most $(1+P^{-5})/H$. Conditional changes at a window restore the retained marginal, and the unpaid child of a pending parent is never a site contact. The retained parent can itself be a contact and has its original marginal when its complete and pending uses are added. For the second use the vertices without contacts and $n/H-1\le 2\alpha$.

As in F, Section 15.1, assign disjoint intervals in $[0,1]$ of lengths $(1+2P^{-4})\ell_i$. Give each block one new independent uniform. Authorize the pair at $i$ if both entries pass and the uniform lies in the initial segment of its interval of length $b_i(y)/a_i(y)$. Thus one supplier is active per block for ordinary groupings. Pair authorizations are mutually disjoint at a numerical position, have exactly the demanded probabilities and cannot interfere with a pending authorization. Subtract them from the ordinary single-entry options. Single-entry availability at a tail contact is still at least $P^{-4}$ by the unused part of the block interval and the previous single-entry bound. For pending tail contacts the anchor probability itself is at least $P^{-27}$. Every such indicator is determined by at most $10^9(b+1)$ independent trials, allowing the entire block and the packet positions touched by any of its options.

\paragraph{Numerical bounds for overlapping trials.}
Each actual label, length or anchor position participates in at most $10^4(b+1)$ tokens, allowing supplier identities in a head block. Each trial can therefore affect at most $10^{15}(b+1)^2$ tokens by incidence with bounded packets. For the single entries on either side of a tail contact there is a sharper deterministic estimate. Use an independent trial per whole block, including its position variables and selectors. Starting at a position, all its possible mates stay in its block. For any position belonging to a packet, every other position of that packet is one of a fixed list of affine functions of this position. Indeed eliminate $t$ between $r(100KW_i+t)-100KW_j$ and the corresponding expression with $r',j'$, translating the centers and allowing fixed signs and the anchor gap. There are fewer than $10^6$ maps with absolute slope between $1/7$ and 7, counting inverses. The image of an entire block under one map hits at most ten blocks. The same holds for the two positions of a path anchor by translation. Determining whether a position carries a mark requires only its own possible packet and the offers at its positions. The gates for these offers use their own blocks. Determining whether a single entry is debited to a pending contact or ordinary pair requires marks in its own block, including those of its possible mates. The ordinary pairing tests the earlier mark choices directly, so this search ends after one step. Therefore each starting block has fewer than $10^9$ possible influencing blocks, and the reverse bound is the same. Each tail single token has at most $10^{21}b$ potential tail partners sharing any trial, on either side, including different tokens for an anchor and an ordinary label. This linear dependence on $b$ is crucial.

\paragraph{Why pairwise intersections cost only one block width.}
One can bound the support using the set of whole blocks without conditioning on the selectors. A candidate ordinary mate or pending mate ranges inside the given block. Deciding if the mate is ruled out requires only marks of positions in that block, including the other coordinate of a path anchor when applicable. Each mark uses its own ordinary offers plus the offers in a single potential packet through that position. Testing one of the latter offers never requires the activation test for yet another packet. All translated forms can include the possible path-end offset on either side. For the packet maps one may choose one of six port columns, two of six image columns, and two of twelve signed multipliers, together with at most four choices of which anchor ends occur. This gives at most $6^3\cdot12^2\cdot4$ forward maps. Inverses and the translation-only cases fit the stated million. For a fixed source token the union over the entire block of possible mates therefore meets at most $10^9$ trial blocks. A trial block is in the support of tests starting in at most $10^9$ blocks by the inverse maps. Per starting block there are at most $10b$ single tokens relevant to tail pairs. Consequently the number of possible partners for a covariance is bounded by $10^{19}b$. For general tokens a bound of $10^{15}(b+1)^2$ affected by one block suffices throughout. In particular taking a crude product of the numbers of potential suppliers on both sides is unnecessary.

\paragraph{Counting joint occurrences.}
Include one always available index token per component or reserved boundary piece. For a regular component a row specifies its entire placement outside the unpaid parts of pending windows. Request ordinary labels and lengths separately except where grouped above. A bundled pending anchor consumes one token including its contact. An unbundled anchor requests its contact length separately if present. Keep the component index even for a component consisting entirely of one pending window. Discard internal repetitions of labels or lengths before matching. A boundary row uses its own piece index and its labels and lengths. Each index has load at most one, so a matching uses each physical piece at most once.

\subsection{A rounding criterion}

Take $W\ge10^{10}$ and $H\ge W^{100000}$, with $H$ an integer. Here $W$ is an accuracy parameter, unrelated to the tail function in (2). Allow at most $H^2$ tokens, nonempty finite rows $e$ of distinct tokens, nonnegative weights $w_e$, and a common family of at most $H^{101}$ nonnegative deterministic scores on the rows. The rank and each score are at most $W$, and every score has total fractional target at most $1000H$. Write $w(S)$ for the sum of the weights of rows containing $S$.

Let $I_x$ be the availability indicator of token $x$, of probability $p_x\ge H^{-1/1000}$, depending on a specified set of independent trials. Write $x\sim y$ for intersecting trial sets, also including $x=y$. Each token has at most $H^{1/1000}$ neighbors including itself. Two distinct tokens in the same row never satisfy $x\sim y$. At most $1000H$ tokens are simultaneously available and $w(\{x\})\le p_x$.

For distinct $x,y$ split the pair load as $w(\{x,y\})=u_{xy}+a_{xy}$ with both terms nonnegative. The first term will be for unrelated occurrences and the second for two requests at a single ungrouped contact. Assume

\[
 u_{xy}\le H^{-1/5},\qquad
 \frac{a_{xy}}{p_xp_y}\le W^{-200},\qquad
 \sum_{\substack{y,z\ne x\\y\sim z}}
 \frac{a_{xy}a_{xz}}{p_x^2p_yp_z}\le W^{-100}.
\]

For every $S$ of size $k\ge3$ assume

\[
 w(S)\le H^{-(k-2)/5}.
\]

\textbf{Conclusion.} With failure probability less than $.01$ over the trials, there exists a matching on available tokens whose error on each score is at most $3H/W$. All targets here are for the rows after screening. The mass lost in screening before the theorem is applied must be accounted for separately.

\subsection{Conditioning on independent trials}

Keep the rows whose tokens are available, multiplying weights by the reciprocal product of their probabilities. Put

\[
 X_e(S)=\prod_{v\in e\setminus S} I_v/p_v,\qquad
 Y_S=\sum_{e\supseteq S} w_e X_e(S).
\]

In a row the trial sets are disjoint, so $\mathbb E X_e(S)=1$. The raw load at $S$ is $Y_S\prod_{v\in S}I_v/p_v$. In particular $Y_S$ is independent of all the indicators in $S$ for each $S$ of positive load.

\paragraph{Overlap estimates.}

Consider a list of at most 400 rows through $S$. When a further row is appended, call an unpinned token of that row exposed if it is related by $\sim$ to any unpinned token of the previous rows. There are at most

\[
 M=400W H^{1/1000}\le H^{2/1000}
\]

possible exposed tokens. For a fixed list, the expectation of the product of the $X$ factors is bounded by the product of $H^{j/1000}$ over its rows, where $j$ is the number of exposed tokens when appending that row. Indeed, integrate in reverse order. Bound the exposed factors by their maxima. Every unexposed factor in that row is independent of the preceding rows and the other factors in the same row. The bound still holds when any of the $X$ factors are replaced by 1.

Consequently the cost of appending a row with exactly $j\ge1$ exposed tokens is bounded, after summation over that row, by

\[
 M^j H^{j/1000}\max_{\substack{|T|=j\\T\cap S=\varnothing}}w(S\cup T).
\]

To see the summation bound for many rows, first apply the product estimate to each fixed list, then sum from the last row backwards using the uniform estimate above. Additional restrictions on the row can be dropped in this sum. If adding a score multiplier, multiply the cost bound by $W$. For $j=0$ use the total weight or total score through $S$.

For $k=|S|\ge2$, summing all $j\ge1$ costs at most $H^{-(k-2)/5-.19}$ by the geometric series with ratio $H^{-.197}$. In particular, if $k\ge3$,

\[
 \mathbb E Y_S^{100}\le (2H^{-(k-2)/5})^{100}.
\]

By Markov's inequality and the factor $H^{k/1000}$ for pinned denominators, the probability that any raw load for any $k\ge3$ exceeds $H^{-(k-2)/10}$ is at most

\[
 \sum_{k\ge3} 2^{100} H^{2k-10(k-2)+k/10}<.001 .
\]

\paragraph{Centered bounds for pairs and scores.}

For each pair use the centered moment of order 100 of $Y_S$ and expand in products of $X_e(S)-1$. For a tuple of rows put an edge between two row occurrences if their unpinned trials overlap or their unpinned sets have a common token. A tuple with an isolated occurrence contributes zero. All other tuples have an ordering with at least half the occurrences meeting a previous one, by ordering a spanning tree of each connected component from its root. Allow all permutations and choices of the meeting steps. For a moment of even order $q$ the total combinatorial factor is at most $q!\,4^q$, allowing also the expansion into uncentered terms. The bounds in the preceding paragraph apply for each ordering. A pair has total weight at most one and a meeting step costs at most $H^{-.19}$. Thus

\[
 \mathbb E|Y_S-w(S)|^{100}\le 100!\,4^{100} H^{-9.5}.
\]

After a union over at most $H^4$ pairs, the probability of any deviation exceeding $H^{-.02}$ is less than $.001$. Outside this event every raw pair load is at most

\[
 W^{-200}+H^{.002}(H^{-.2}+H^{-.02})\le W^{-150}.
\]

For a score take $S=\varnothing$ and $q=400$. A step without a meeting costs at most $1000H$. For a meeting, use load at most one for $j=1,2$ and the higher load bounds for $j\ge3$. Its cost including the score is at most

\[
 W\left(H^{.003}+H^{.006}+\sum_{j\ge3} H^{.003j-(j-2)/5}\right)\le H^{.01}.
\]

The centered moment is at most $400!\,4^{400}(1000H)^{200}H^2$. Hence the probability of any raw score deviation larger than $H/W$ is less than $.001$ even after multiplying by $H^{101}$.

\paragraph{Trimming.}

For a pin $x$ put $L_x=Y_{\{x\}}/p_x$. Its expectation is at most one. For two rows through $x$ only intersections outside the pin can contribute to the covariance. Contributions with at least two exposed tokens on the second row cost at most

\[
 H^{.002}\sum_{j\ge2} H^{.003j-(j-1)/5}<H^{-.18},
\]

using the first-row weight at most one and dropping the subtracted product of expectations. For exactly one exposed token, bound the factors of the two intersecting tokens $y,z$ by $1/(p_y p_z)$ and integrate the other unshared factors. This costs at most

\[
 \sum_{\substack{y,z\ne x\\y\sim z}}\frac{w(\{x,y\})w(\{x,z\})}{p_x^2p_yp_z}.
\]

This also works if the one exposed token on the second row meets several on the first. Indeed one can bound just that second token by its reciprocal probability and then integrate the first row using independence within it. The terms involving an unrelated occurrence cost at most $2W H^{.001+.004-.2}$ by summing its potential neighbors and using $\sum_{y\ne x} w(\{x,y\})\le W$. The remaining terms cost at most $W^{-100}$ by hypothesis. This proves $\operatorname{Var} L_x\le 2W^{-100}$.

Trim the raw weights by the product of $\min(1,1/L_x)$ over the row, with zero load requiring no trim. The total weight lost is at most $\sum_x I_x (L_x-1)_+$. Since $L_x$ is independent of $I_x$, the expected loss is at most $2000H W^{-50}$. The probability that any score loses over $H/W$ is below $.001$, by multiplying the total loss by $W$ and using Markov once. All trimmed loads are now at most one. Higher loads only decrease.

\subsection{Poisson rounds with controlled higher loads}

Fix any successful trial realization. Apply the proof of Lemma 4 (Appendix A.1) to the trimmed row system with $n=H$, $K=r=B=W$, and $\epsilon=1/W$. We replace its initial pair hypothesis by tracking larger subsets throughout the proof. The other hypotheses hold since there are at most $1000H$ available tokens and the raw score bound gives targets at most $(1000+1/W)H$. In its notation

\[
 \begin{gathered} t=1/(8W^3),\quad R=\lceil t^{-1}\log(8W^2)\rceil\le W^4,\\
 tR\le3\log W,\quad d=\epsilon/(32R^2)>W^{-10},\quad
 p=(d/(100W^4))^2>W^{-30}.\end{gathered}
\]

At the start of round $i+1$, require these upper bounds for all $k$-sets of tokens, counting real rows only:

\[
 B_{2,i}=W^{-150}e^{4ti},\qquad
 B_{k,i}=H^{-(k-2)/10}e^{2kti},\quad k\ge3.
\]

They hold initially by the preceding moment estimates. For $i\le R$ we have $B_{2,i}\le W^{-138}<p$ and $B_{k+1,i}/B_{k,i}\le W^{156} H^{-1/10}\le H^{-.09}$ for every $k\ge2$.

Condition on any successful history. Pad all current single-token loads to one using singleton rows. Give each row $f$ an independent Poisson count with mean $tw_f$ for its current weight $w_f$. As in Appendix A delete tokens touched by any ring, keep the isolated single rings as the matching increment, and multiply surviving real weights by $e^{t(|e|-1)}$ before trimming. For a fixed $k$-set $S$ condition on survival of all its tokens. The counts at rows disjoint from $S$ remain independent. The weight of padded rows meeting $e\supseteq S$ is at least $|e|-r^2p$ by inclusion-exclusion, and those meeting $S$ have weight at most $k$. Thus the expected new load at $S$ before trimming is at most

\[
 e^{t(k-1+r^2p)} B_{k,i}.
\]

This lies at least $tB_{k,i}$ below $B_{k,i+1}$. Changing one count at $f$ disjoint from $S$ has range at most $3\sum_{v\in f}w(S\cup\{v\})$, of maximum $3rB_{k+1,i}$ and sum weighted by $tw_f$ at most $3trB_{k,i}$. The conditional variance of the corresponding martingale difference is at most $tw_f$ times the squared range by comparison with zero. This gives a total variance bound $9tr^2 B_{k,i}B_{k+1,i}$.

The elementary exponential estimate in Appendix A.1, at deviation $tB_{k,i}$ now costs at most

\[
 \exp\!\left(-\frac{t B_{k,i}}{36r^2 B_{k+1,i}}\right)
 \le \exp(-H^{.08}).
\]

Indeed the product of the deviation and the maximum range is at most twice the stated variance bound. At maximum rank the remaining load given survival is deterministic, and the same conclusion holds. If $S$ does not survive its load is zero. The product trim cannot increase this load. All these constraints together cost at most $RW H^{2W}\exp(-H^{.08})<.001$ over all rounds. At each round take a union over the score failures and load failures conditional only on the preceding successful history. No estimate on a history after its first failure is needed.

The only use in Lemma 4 of the exponentially small initial pair hypothesis was to keep the pair loads at most $p$. The rest of that proof applies round by round given the preceding successes, with its seven tails per round per score costing at most

\[
 7H^{101}R\exp(-d^2H/(2000W^6))<.001 .
\]

There is therefore a deterministic matching with error at most $H/W$ on the trimmed scores. Adding raw deviation and trim gives the conclusion. In particular none of the error estimates involves a product of inverse probabilities over a whole component without a compensating higher-load estimate.

\subsection{Why forest placements satisfy the higher load bounds}

Use $n\ge10^{10^{75}}$, $H\ge n/2\ge10^{10^{74}}$ and $W=H^{10^{-11}}$. Then $\log_{10}W\ge10^{63}$. By Section 9 and (1), $\log_{10} P\le 7.87\cdot10^{36}$ and $u\le10^{20}$, so $\log_{10}D<2\cdot10^{58}$. In particular $Z=10^{10^{60}}$ for the seed is less than $W^{1/100}$. Thus each of $D,k_0,\omega^{-1},\tau^{-1},P,H/T_0$ (where used), and $z^{-1}$ is less than $W^{1/100}$. The raw label noise range parameter of Section 5 will be denoted by $R_{\rm noise}$ to distinguish it from the round count above. In particular $R_{\rm noise}\ge\omega H$. We prove the higher load bounds and the $u_{xy}$ bounds even before discarding off-block, rare and overlapping requests. For counting purposes crossing contacts can retain a provisional paired identity until their rows are discarded. Count occurrences with fixed assignments of distinct row positions to the specified tokens. Splitting a position into alternative token identities has no cost for a fixed token, which specifies its own identity.

\paragraph{Regular rows.}

A pending path anchor is one variable, since its two labels differ by a fixed signed gap. Contract each such path, and remove the unpaid children of pending leaf windows. The remaining mobile edges form a forest. A request on a mobile edge fixes a difference up to sign, with a possible fixed offset from contraction. A label or site contact fixes one vertex variable. A grouped or bundled token fixes only one such variable. There are at most two pins at a vertex, since each uncontracted vertex has at most one site contact, and the contracted path has no contact. In particular, for distinct numerical requests the only rank-one pairs are an ungrouped contact and the request for the label or anchor at that same vertex. These are precisely the occurrences to treat separately in $a_{xy}$.

For $s\ge1$ numerical requests consider only the vertices and edges they involve. The constraint matrix has rank $d\ge(s+1)/3$. Indeed a connected part on $v$ vertices containing a pin has rank $v$ and at most $3v-1$ requests. A connected part containing no pin has $v-1\ge1$ independent edge differences, and again the number of requests is at most three times its rank minus one. The facts follow by solving along the tree. Contracting a path does not produce a cycle or parallel edges. Add the ranks across parts.

Here it matters to avoid summing the possible fresh-rank choices over the whole component. For $\ell\le2s$ specified variables and fixed values, the total mass in a component with these values and specified local roles is at most

\[
 \left(\frac{100}{\omega\tau H}\right)^\ell.
\]

To prove this, condition on the common noise $e_0$, the strip width if present, and the original ranks and rank trades outside windows. Ordinary nonwindow noises are still independent with atoms at most $1/(\omega H)$. Given $e_0$, a complete window has its original product law multiplied by at most two, and a pending anchor has mass at most $10/(\tau H)$ at one value, as in Section 5. Distinct windows are independent at this step. If a specified variable is fresh, condition on all raw choices and charge at most $10/H$ at its actual draw in the traversal order. Conditioning is forward in time. For example, if a vertex is required to change and take a particular value, its conditional probability given the history is zero if no change is called for and otherwise at most $10/H$. No conditioning on a later change event is used. A restored child is fresh. For specified variables that are not fresh keep just the necessary raw value tests. Sum over the at most $2^\ell$ choices of the subset drawn fresh. A paired anchor counts once. There is no restriction on the number of other variables changed.

More explicitly, when the role itself can arise in two forms, such as a complete leaf window or a restored pending window, sum over the raw types of just the windows incident to the specified variables. There are at most $2^{2s}$ possibilities. This fixes which raw variables can be present and the offset conventions. For a fixed role assignment either the equations are inconsistent or at most $2^s H^{\ell-d}$ tuples satisfy them. Each allowed free coordinate has at most $H$ choices. Each sign fixes all the other coordinates in its tree once a free root is chosen for each unpinned part. A request has at most $10^3(k_0+1)^2$ choices of physical role and orientation. The count includes all variants of a one-vertex request and both positions of a pending path anchor. Therefore the load for $s$ numerical tokens, summed over components, is at most

\[
 W^{10s} H^{1-d}.
\]

Here the factor $H$ allows at most $n\le2H$ components, with the factor two absorbed into the coefficient. When a component index is specified the bound is $W^{10s}H^{-d}$, since the index fixes the component. Only one index can occur. For $k=s\ge3$ we have $d-1\ge(k-2)/3$. For $k=s+1\ge3$ with an index we have $d\ge k/3$. For unrelated pairs the numerical rank is two or the index fixes the component and the remaining request has rank one.

The same local estimates bound internal equality losses. At two different underlying positions of the same kind, an equality imposes a nonzero equation in at most four variables. A repeated label inside a pending path is impossible by its gap. Distinct length positions cannot be parallel forms after the contractions, as there is at most one contact per vertex and mobile edges form a forest. Applying the preceding atom bound with one equation and summing over choices gives total lost score at most $W^{30}$ across all regular components, including the rank factor $W$. This bound also applies to collisions involving the numerical coordinates of grouped requests.

\paragraph{Main boundary rows.}

Fix an orientation, the physical roles and whether the shape is a branching tree or an isolated edge. For branching placements at $t+U\ge T_0/10^5$, each depth atom conditional on $t$ is at most $10^5/(\sigma T_0)$, with $\sigma=10^{-12}$, independently across vertices. The conditional law is integrated against at most $H$ mass. The requests specify depths and adjacent sums of depths. Negating the coordinates on one side of the bipartition changes sums into signed differences, so the same rank calculation applies. The atom argument gives $W^{10s}H^{1-d}$ including the bounded role choices. An isolated-edge pair of depths determines $h$ exactly. At $h\ge T_0/10^5$ the pair has total weight at most $6/h$ by the uniform split, so the measure on two depths has atoms at most $6\cdot10^5/T_0$. This gives the same bound for these rows, including the single-request case by summation. A specified physical index multiplies either bound by $1/(10T)\le W/H$ by uniform distribution. Equality losses for branching rows follow from the same single-equation argument. On an isolated edge the two labels are on opposite sides. Thus the boundary and regular rows together meet the stated bounds with ample margin, since $W^{20k}\le H^{20k/100000}$ and $k/1000<(k-2)(1/3-1/5)$ for $k\ge3$.

\paragraph{Private rows.}

The private problem uses only ordinary rows of rank at most six. Its complete packets are reserved separately. Any two numerical roles are independent linear forms on the free potentials in Section 4. Consequently any pair of tokens has weight at most $10^6q/M$ in the notation of that section. This alone gives all higher bounds, because $(6-2)/5<1$ and the local interval has $M=H-1$. There are no related occurrences.

\subsection{Screening the requests and controlling contacts}
Use whole blocks as the independent trials, with all the independent auxiliary draws of a block included in that trial. Deterministic indices have empty support. The support count above allows at most $10^9$ blocks in either direction, with at most $10^7(b+1)^2$ possible token identities originating in a block. Thus there are at most $10^{25}(b+1)^2<H^{.001}$ potentially related tokens per token, including itself. We may use $10^8(b+1)H<H^2$ possible tokens in all since a mate of a numeral lies in the same block and fixes its site. At most $100H$ are simultaneously usable in either problem. The private tokens certify a completion on the marks. They are separate from the requests in the tree matching.

We check the exceptional occurrence bound even before deleting rows with trial intersections. An exceptional occurrence consists of a single ordinary length and the single label or unbundled anchor at a tail contact. A path anchor has no contact and a grouped or bundled request has already absorbed its contact. Given the two numerical positions, the shift is unique because contacts are signed and the retained contacts have positive signed length. For a fixed first token $x$ and a fixed site, the necessary value at the vertex has mass at most $10/H$ per incident position by Section 5, including fresh choices. Thus the mass per specified pair through site $i$ is at most $10\deg(i)/H$. In one block of possible partner positions at most one medium shift can contribute, by the $100b$ spacing, and at most $b$ light shifts can contribute. There are at most two relevant partner identities per position. Consequently
\[
 \sum_{y\ {\rm in\ one\ block}}a_{xy}
 \le 20(H^{-\gamma_0}+ b H^{-10\gamma_0})\le 40H^{-\gamma_0}.
\]
For a fixed $y$, all $z\sim y$ originate in at most $10^{18}$ blocks. At either end of an exceptional occurrence $p_x,p_y\ge P^{-30}$ by the unused grouping interval and the pending mark bounds. Indeed in the forest the ordinary label depths are at least $T_0+2$ and a contact deficit is at least $T_0+1$, excluding the emergency and individual colors. Each occurrence through $x$ has at most one such partner, so $\sum_y a_{xy}\le1$. Both the normalized pair and the double sum in the rounding hypotheses are at most
\[
                  10^{24}P^{120}H^{-\gamma_0}< W^{-200}.
\]
The decay here depends on $H$ even when the tree order grows arbitrarily above the threshold.

First drop rows with internal repetitions, and crossing head contacts as in Section 4. Then remove all rows using a token with probability below $H^{-.001}$, and rows containing distinct tokens sharing a trial. For the last two deletions a bound on loss per score is
\[
 W\left[10^8(b+1)H\big(H^{-.001}+H^{.001-.2}\big)
              +10^{23}H^{1-\gamma_0}\right]<z^2H.
\]
For rare tokens sum loads bounded by probabilities. For unrelated occurrences sum the pair bound over intersecting pairs. For exceptional occurrences sum the one-block estimate over $10^{18}$ blocks and at most $10H$ possible first single entries. These estimates also apply to the private matching, with no exceptional occurrences. The other screening losses, including the $W^{30}$ collision bound, are each below $z^2H$, apart from fixed boundary hits charged in Section 8. Each surviving row now has independent tests. The grouping and color allocations give the one-token hypotheses and the joint estimates persist after deletion. The order, prefix and pending scores of Section 8 and the private row count have targets at most $200H$ with fewer than $(100H)^{100}<H^{101}$ scores. The rank and each score are below $D<W$.

Apply the rounding result to the main and private rows on the same experiment. With probability at least $.98$ both matchings exist. Since $3H/W<z^2H$, the resulting errors including screening are below $10zH$. For the other bounded-difference estimates in Sections 4 and 8, $b\le H^{2\gamma_0}$ keeps the exponents above $H^{.9}$. For example at most $10^6H$ trials of influence $10^{15}(b+1)^2H^{j-1}$ and deviations $P^{-60000}H^j$ suffice for the private lists. The other main tests can use deviations $zH$ with $j=1$. Their expected counts exceed the requested counts by more than these deviations. The bounds cover the polynomial numbers of lists there. Emergency trials in the shortest strips are treated separately.

\section{Repairs on the same realization}
Score order of regular components, pending count, all length prefixes down to $.8M$, and, for leaf windows, all pending-parent prefixes. The length scores include grouped contacts and paid edges of boundary pieces. The small matchings have already paid for their omissions separately. A main boundary row meeting a fixed entry is discarded, charging at most 70 score units per unit incident mass. There are at most $10vn+10Z^2$ such entries in the forest, so this costs below $zH$. For the private matching include its total row count. The sizes of the mark sets and all anchor prefixes have errors at most $zH$ by the same block bounded-difference calculation.

The resulting simultaneous estimates are as follows. Deficit always means $h=M-d$ in local coordinates.
\begin{enumerate}
\item The number of unassigned vertices and unpaid edges outside the pending windows and the intentionally blank boundary pieces is at most $10^9\delta H$. Count the latter pieces and their buffers in this allowance too, using their total incidence bound. The number of pending windows differs from $\mu$ by at most $10^9\delta H$. A discarded component costs at most twice its order in edges. The losses of pending windows at the rank correction are bounded by summing change probabilities over parents.
\item In the two supplier exits, for each $r$ down to the end of the long range, missing long differences and missing marked parents in $[0,r)$ are each at most
\[
                10^{12}(\delta r+\omega H).                       \tag{5}
\]
Only the length assertion is needed on paths. This follows from Section 5, charging screening and crossing losses and rounding scores in total orders. In the forest (5) applies from $T$ up, after repairing the earlier missing differences. For the pending-parent bound in this case the correction by the strips costs at most $10^5\sum w_i T_i$.
\item In the forest below $T$ the loss from the small matchings is at most $10\kappa r+\min(6\kappa_*r,2\kappa_*S_*)$ in each prefix, apart from $3\sigma U+4$ at the start. Main boundary rows have no support below $T_0/10^6$, by the lower bound $s/3$ on the first combined scale. Neither do ordinary rows there. Thus up to that cutoff the loss bound is entirely local. Above it the further cost is at most $2\cdot10^{10}\delta r+100zH$ from the trimming, fixed hits and scores. This uses $r_h=1-L_h$ at each length, so no assumption on independence between bulk and boundary realizations is needed.
\end{enumerate}

\paragraph{Simultaneous lists.}
Use $p=P^{-160}$. In the supplier exits require at least $pQ$ available labels in $P_s$ among the offers after excluding fixed proposed labels (at least $Q-\omega^2H$ candidates) at each $0\le h<r_*=\fl{Q/100}$. In either leaf exit, for each $h$ from the end of the opening repair range ($T$ in the forest, $r_*$ in copies) until $M-h\le.8M$, require at least $ph$ successes
\[
 .4h\le x\le.6h,\qquad y=x+M-h,\qquad x\in A,\quad y\in P_s .
\]
For paths use both labels in $P_s$, and for each permitted offered pair $(a,b')$ require $|a-x|,|b'-y|$ distinct in $D_s$. As in F, Section 15.3, $a>b'$ ensures no identical forms. For greedy placement use either parity in $[.4M,.6M]$ at $x\in P_s$ with distinct nonzero distances in $D_s$ to up to three specified earlier labels in $I=[0,M]$ or at distance at most $.1H$ from $I$, demanding $pH$ choices. The shortest tests for these lists still use at least $\omega^{1/2}H$ candidates up to an absolute factor. Conditional on the selectors, ordinary supplied-label options are compatible with length options at the same integer. In a gate coupling, a supplied label can always be drawn on either outcome. Anchor and supplied-label requests use different positions. On paths require only compatible anchor pairs from the original offers. Thus each eligible test has probability at least $P^{-120}$. Each block changes at most $10^{15}(b+1)^2$ terms per list since each moving request has slope one in absolute value. There are fewer than $(100H)^{10}$ lists. The joint failure probability is below $.01$ by (1) and bounded differences.

For $U\le h<T_0/10$ in the forest demand $10^{-9}h$ opposite label pairs with depths $x,h-x$, $.4h\le x\le.6h$, both in the emergency color. At most $10+10h/G$ grid positions, $2+2h/G_*$ seed entries, and previously fixed labels in the corresponding strips must be excluded before testing. The remaining pairs have disjoint positions and mean count at least $1.8\cdot10^{-9}h$. The lower-tail bound $\exp(-10^{-11}h)$ sums to less than $.01$ starting at $U$. For $T_0/10\le h<T$ use $ph$ opposite pairs in $P_s$ with the same depth constraint. These tests have the main-scale concentration just used. For them fixed exclusions cost below $ph/10$. All the lists can be required on the same trials as the matchings by the union bound.

\paragraph{Repair order.}
First pay the forest deficits below $T$ by a fresh isolated edge in a spare short piece per unpaid deficit. The small list loses at most twice the prefix loss from prior uses, less than $10^{-10}h$ by (1) and item 3. In the second range the earlier emergency labels cannot interfere with $P_s$. Even charging all losses, $10\kappa h+2\kappa_* S_*+3\sigma U+4+2\cdot10^{10}\delta h+100zH<ph/10$ there. In the supplier exits instead use the offers while $h<r_*$. There are more than $pQ$ successful tests before earlier use and each prior payment blocks at most two. Equation (5) suffices since $\omega H<\delta r_*$. The buffers protect every placed edge in these operations.

When the prefix ends at $h$ it counts earlier losses, so the current missing length consumes no candidate in advance. In the first forest range,
\[
 2(10\kappa h+6\kappa_*h+3\sigma U+4+2\cdot10^{10}\delta h+
                  100zH\one_{h\ge T_0/10^6})<10^{-10}h.
\]
This uses $h\ge U$ and $zH/h\le2\cdot10^6 P^{-2u}$ where the last term is present. The small-scale sum uses $\sum_{s<S_*,s\le3h}s\le\min(2S_*,6h)$. For $h\ge T_0/10$, $4\kappa_* S_*<\delta h$ since $Z^{100}<\delta T_0$. In the next range $U/h\le 10 U/T_0$ makes even the initial exception negligible compared with $p$. Emergency and ordinary supplied marks are disjoint at each position. A prior edge from a different color cannot spend one of the listed emergency labels. No mark at depth zero is used.

Proceed in decreasing order of all remaining long lengths. A leaf repair uses a still pending anchor at $x$ and its supplied label at $y$. In paths complete an intact pending window using its two supplied labels and the two tested extra lengths. There are still at least $\mu/2$ pending windows since $10^{12}\delta H<\mu/100$. Initial fixed hits, spent entries and absent pending parents cost at most $10^{15}(\delta h+\omega H)$ per list by (5) and the fixed strip count. In the forest this estimate for spent entries also uses $10\kappa T_0/100+2\kappa_* S_*+3\sigma U+4$ for the early expenses. This is below $\delta T$ since $T/T_0=2^l$. A spent label or length blocks at most four choices per list. Thus all long lengths are paid.

When counting the obstructions for greedy lists, include earlier fixed or repaired entries that use reserve marks. The regular matching itself spends none of the supplied-label or reserved-length marks. Next grow missed regular components in rooted order, so each vertex has at most one earlier site and a predecessor. For copies continue opening roots and their placed children, and for paths use the degree bound two. In the forest grow each partially used short tree from its connected used part, then its buffers, then the removed side branches. Each buffer has at most two other earlier neighbors in the directions of stops, and the side branches have no other earlier neighbors. For a separator star the exempt limbs grow away from the initial placements. Preserve prescribed parity where needed and process the saved component or spare leaf last. One spent label excludes at most one choice, and one spent length excludes at most six because there are at most three prescribed neighbors. There are fewer than $10^{15}\delta H$ such obstructions in all, allowing the incident edges of all buffers and the earlier repairs. The middle choices give distances in the allowed short range.

In original coordinates the sum of all labels equals that of all lengths. The condition modulo two for the remaining windows is precisely that the labels at even-degree vertices sum to zero modulo two, since in an edge sum both ends occur once. In the leaf exits impose this condition by the reserved even vertex when needed. In paths impose the equivalent odd-degree condition by the spare leaf. Subtract the assigned edges. In a pending path the two missing labels each occur twice. In a leaf window all remaining labels enter once, so their sum is known. The translation by $X$ changes neither congruence. Thus the requirements of F, Lemma 4.2, hold, including the exact counts by the number of pending windows. In each reserve the symmetric difference is at most $10^{17}\delta H<\rho M$ since only fixed hits, changes and later payments use marks, and the final sizes are determined by the pending count. Local zero is occupied in the supplier exits. In the forest local zero is occupied by the extra center. Thus positive leaf labels suffice. To make the final count explicit, let $a$ pending windows remain. Their retained entries form exactly $a$ anchors. The labels still unassigned and lengths still unpaid number $(k/2)a$ and $(k-1)a$ respectively. Outside the original marks, each remaining short length or available label is an omission of the main or individual matchings, an unused authorization, or an entry set aside for repair. Equivalently, to bound the symmetric difference one need only count marks already consumed, then use the two cardinalities and the concentration bounds for the original sets. For example if $P'$ is the unused label set then
\[
 |P'\mathbin{\triangle}P_s|=2|P_s\setminus P'|+(k/2)a-|P_s|.
\]
Use the same identity for lengths. The remaining anchors are a subset of the marked anchors. All hypotheses of the edited private matching are now simultaneous. Its rows assign precisely the missing labels and lengths.

\section{Proof of the intermediate bound in Part V6}
\begin{proof}For $N=n-1$ either $N/m\ge 10^{10^9}$ and Section 2 applies or the leaves exceed $\eta n$. If there are fewer than $\eta n$ nonleaves then $10^{1500}\eta n<N$ and Liu's theorem applies. Otherwise one of the path, copy or forest cases of Section 3 applies. The last uses no hypothesis on the number of small components beyond the two tests. Sections 4--8 construct the ordinary placement and complete the remaining labels and lengths on a single realization. For the total failure probability allow $.02$ per main or private matching, $.01$ for the private tests, $.01$ for the main lists and counts, $.01$ for the emergency lists and $.01$ in total for the dyadic matchings. The order condition for these estimates is checked next.

\paragraph{Order arithmetic.}
Use integer upper bounds for decimal logarithms. With $b_0=10^{10}$, $e=b_0\,10^7$, $c'=e+100$ and $y=1$, perform twice
\[
 C'=10+4y+c',\qquad f'=c'+2+C',\qquad
 p'=32(b_0+C'+f')+1,\qquad y=10^7p'.
\]
Here $c',f'$ bound logs of reciprocals, and $p',y$ bound the logs of $P_i,Y_i$. The constants allow $Y+1\le2Y$ and $\cl{x}\le10x$ for $x\ge1$. For the forest take $p'=32(b_0+y+e)+1$. In order of application, the resulting bounds on $\log_{10} P$ are
\[
        10^{10},\qquad 9.61\cdot10^{18},\qquad
        2.46\cdot10^{28},\qquad 7.87\cdot10^{36}.
\]
For $n\ge10^{10^{75}}$ we have $\log_{10}H\ge10^{74}$, so with $W=H^{10^{-11}}$,
\[
 \log_{10}D<2\cdot10^{58}<\log_{10} Z=10^{60}
       <10^{61}\le\log_{10}(W^{1/100}).
\]
These are uniform lower bounds on the available order in every exit. All failure allowances sum to at most $.08$. The common realization and its completion therefore exist. Finally
\[
 65536<10^{75}\log_2 10<4\cdot10^{75}<2^{65536}
\]
puts the stated order strictly between $E_5(1)$ and $E_6(1)$.
\end{proof}

\appendix
\section{Finite matching lemmas}\label{V6:sec:matching}
For convenience we give the two arguments from \cite[Section 11, Lemmas 8 and 9]{T}, following \cite[Appendix G]{Y}. All hypergraphs here are finite, may have parallel rows and have nonempty edges. A token is a vertex of the hypergraph. A load is the sum of the nonnegative row weights through a token, and a pair load is defined using two distinct tokens. A score $c$ is summed once per row, with fractional target $\sum_e w_e c_e$. Absolute error means a two-sided bound on that sum. Different scores need not be independent. The variables $K,r,B,n$ in the next two lemmas are local.

\subsection{One matching for all deterministic scores}
\begin{lemma}\label{V6:lem:poisson}
Use a finite family of nonempty rows with nonnegative weights. Suppose there are at most $Kn$ tokens, rank at most $r$, loads at most one and $J$ scores in $[0,B]$ with targets at most $Kn$ each. Let $K,r,B\ge1$, $0<\epsilon\le1$. Define
\[
 t=\frac{\epsilon}{8Kr},\quad R=\ceil{t^{-1}\log(8K/\epsilon)},\quad
 d=\frac{\epsilon}{32R^2},\quad p=\left(\frac{d}{100Kr^3}\right)^2 .
\]
If initial pair loads are at most $p\exp(-trR)$ and
\[
 7JR\exp\left(-\frac{d^2n}{2000r^4KB}\right)<1 ,
\]
one matching has error at most $\epsilon n$ on every score.
\end{lemma}
\begin{proof}
Condition on the past at the start of a round. Pad each load to one with a private zero-score singleton, discarded after this round. Give every edge an independent Poisson count of mean $tw_e$. Keep a real edge if it rings exactly once and nothing else meeting it rings. Delete all vertices touched by any ring, including at collisions. Multiply surviving real weights by $\exp(t(|e|-1))<3$. With $L_v$ the resulting loads, zero on deleted vertices, trim each weight by multiplying by
$\prod_{v\in e}1/\max(1,L_v)$. This restores load at most one without enlarging any pair. Even without trimming, pair weights grow at most $\exp(tr)$ per round, hence never exceed $p$.

Fix a score and let $T$ be its current target. Write $h_v=\sum_{e\ni v}w_ec_e$, so $h_v\le B$ and $\sum h_v\le rT$. If $U_e$ is the weight of all padded edges meeting $e$ including itself, inclusion-exclusion gives $|e|-r^2p\le U_e\le |e|$ and $U_e\ge1$. The expected gain lies between $te^{-rt}T$ and $te^{-t}T$, by the factor $tw_e e^{-tU_e}$ for selection. Expected untrimmed survival differs from $e^{-t}T$ by at most $2tr^2pT$ since its multiplier is $\exp(t(|e|-1-U_e))$. Given survival of $v$ the forbidden rate for an incident edge decreases from $tU_e$ to $t(U_e-1)$. Consequently $\mathbb E[L_v\mid v\text{ survives}]\le e^{tr^2p}$.

Write $w_{vx}$ for the pair load. Conditional on survival of $v$ the remaining counts are still independent. Changing a count at $f\not\ni v$ changes $L_v$ by at most $3\sum_{x\in f}w_{vx}$. This has maximum $3rp$ and sum weighted by $tw_f$ at most $3tr$. Comparing each martingale difference with the zero-count outcome bounds the variance by their product. Thus $\mathbb E(L_v-1)_+\le 2tr^2p+3r\sqrt p\le5r^2\sqrt p$. The trim loss is at most
\[
 Z=3\sum_v h_v(L_v-1)_+,\qquad
 \mathbb EZ\le30Kr^3\sqrt p\,n<dn/2
\]
while $T\le2Kn$. This uses $1-\prod a_i\le\sum(1-a_i)$ for factors in $[0,1]$.

Here are the tail details, including the dependence of the gain on already exposed edges. If the range when revealing count $f$ is $D_f$, its conditional variance is at most $tw_f D_f^2$ by comparison with zero. Counts can be truncated at two. Use the common increment and variance bounds
\[
 b_0=10r^2B,\qquad V=500r^4KnB .
\]
We use the conditional variance method for martingales (compare Freedman \cite{Freedman}). For deviation $x=dn$, $b_0x\le2V$. Applying $\exp(u)\le1+u+u^2$ on $[-1,1]$ to the centered increments at parameter $x/(2V)$ and multiplying the conditional bounds yields $\exp(-x^2/(4V))$ per tail, also for a stopped martingale.
\begin{itemize}
\item The surviving score has range $3\sum_{x\in f}h_x$. For $Z$ use
$9\sum_{x\in f}(h_x+\sum_{v\ne x} w_{vx}h_v)$. The first summand allows deletion of $x$ itself. The latter range is at most $9r^2B$ and its $tw_f$-weighted sum at most $9tr^2T$ by symmetry of the pair matrix and its row sums at most $r-1$. Both variance bounds follow.
\item For the conditional expectation of gain use range
$c_f+b_f+t\sum_{x\in f}h_x$, where here $b_f$ sums scores of previously revealed single rings meeting $f$ which are still isolated in the revealed history. They form a matching. A future affected selection must ring and meet $f$, giving the last term even after conditioning on the past. The range is at most $3rB$. Stop the gain martingale after the first exposure making the total score of revealed positive counts exceed $6Kn$. Through this exposure,
$\sum_f w_f b_f\le 6rKn$ by charging each earlier positive edge to its later neighbors, of total weight at most $r$. More explicitly, if $\tau$ is the first crossing step (one past the last step if none), then for the exposed order $f_i$,
\[
 \sum_{i\le\tau} w_{f_i} b_{f_i}
 \le \sum_{j<\tau} c_{f_j}1_{\{f_j\text{ rings}\}}
          \sum_{i>j:\, f_i\cap f_j\ne\varnothing}w_{f_i}
 \le 6rKn.
\]
The indicator of running the next step is predictable. The crossing edge itself makes no contribution to this charge. The variance is bounded by $3rBt(T+6rKn+trT)\le V$. The stopping statistic has mean at most $tT$ and variance at most $tBT$ by independence. Its crossing probability costs one further tail at $x=dn$.
\end{itemize}
Thus seven tails suffice per round per score without any union over token overloads. On success the next target differs from $e^{-t}T$ by at most $4dn$, including trimming and $2tr^2pT$. Induction gives error $4idn$ after $i$ rounds, in particular $T\le2Kn$. For the total gain the geometric factors are bounded below by $1-rt-e^{-Rt}$ and above by $t/(e^t-1)\le1$. The accumulated error divided by $n$ is at most
\[
 K(rt+e^{-Rt})+(R+4tR^2)d <\epsilon .
\]
The size test gives positive probability of the joint event, using conditional bounds only on histories with earlier success. All selections in distinct rounds are disjoint.
\end{proof}

\subsection{Independent blocks with possibly dependent colors}
\begin{lemma}\label{V6:lem:block}
Retain the score, rank and size hypotheses above. Partition tokens into independent blocks with at most $D_0$ tokens each. Within a block the indicators may be arbitrarily dependent. Each edge uses at most one token per block, each token has probability $p_v\ge p_*>0$ of availability, and its initial load is at most $p_v$. Write $A=p_*^{-r}$ and let $\lambda$ bound the initial pair loads. For a per-step error $a\in(0,1]$ require
\[
 \lambda\le\min\left\{\frac{a^2}{A^4D_0 r^3 K^2},
 \ \frac{p\exp(-trR)}{A}\right\}
\]
where $p,t,R$ and the size test in Lemma~\ref{V6:lem:poisson} use $(2K,r,B,a)$. Then except with probability at most
$4J\exp(-a^2n/(A^4D_0r^3KB))$, one available matching has error at most $4an$ on all scores.
\end{lemma}
\begin{proof}
For available rows divide by the product of their request probabilities. The resulting score is unbiased. Given availability of $v$ the rescaled load has mean at most one. Its own block does not otherwise enter. Another block $S$ has influence at most $A\sum_{x\in S} w_{vx}$, of maximum $AD_0\lambda$ and sum at most $Ar$. Thus the expected positive excess, zero for unavailable $v$, is at most $A\sqrt{D_0r\lambda}$. Using the preceding product trim bounds the loss by $Z=A\sum_v h_v(L_v-1)_+$, with mean at most $A^2rKn\sqrt{D_0r\lambda}\le an$. A block changes $Z$ by at most
\[
 A^2\sum_{x\in S}\left(h_x+\sum_{v\ne x} w_{vx}h_v\right).
\]
The bound dominates the raw score influence as well. Maximum and sum are bounded by $A^2D_0rB$ and $A^2r^2Kn$. Bounded differences proves the stated probability. The raw deviation is at most $an$, the trim costs at most $2an$, and the last rounding costs $an$. For that last application the trimmed score is at most the raw score, hence at most $2Kn$, and its pair load is at most $A\lambda$.
\end{proof}

\proofpart{V5}{Chains, exchanges and the boundary}
\section*{Statement and dependencies}
A graceful labeling of a tree of order $n$ uses each label $0,\ldots,n-1$ once and each positive edge difference $1,\ldots,n-1$ once.
\begin{mainthm}The construction below gives gracefulness for every tree of order $n\ge 10^{10^{18}}$.\end{mainthm}
Put $E_0=1$ and $E_{j+1}=2^{E_j}$. Then
\[
 65536<10^{18}\log_2 10< 4\cdot10^{18}<2^{65536},
\]
so $E_5<10^{10^{18}}<E_6$. No conclusion for the full range starting at $E_5$ is asserted.

This part gives replacement arguments for V6, the basic construction above. V denotes \emph{An explicit order bound for graceful trees}, \cite{V}. We use F for Folz \cite{F}, T for \cite{T}, and Liu's theorem \cite{Liu}. We retain the notation, exchanges, packet identities, noise estimates, matching arguments and completion procedures of V6 except where changed here. The construction draws on Younso \cite{Y}. This is a proof with these inputs.

\paragraph{Reading guide.} Section 1 replaces the sparse reduction. Sections 2 and 3 change the physical supplies and private reserve of V6 Sections 3--5. Sections 4 and 5 give the new boundary profile and the initial seed. Sections 6 and 7 replace the numerical hypotheses in V6 Section 7 and check the application, including the edits in V6 Section 8. Numbered formulas (1)--(5) in the dense argument refer to V6. The base strip scale $m$ in Section 4 is $T_0$ in V6. Use $u_F=30500000$ and $U=10^{10000}$ throughout the forest construction. The small initial seed has its own local cutoffs. The working interval has order $H\ge n/2$ by the opening sizes below, hence $\log_{10}H\ge .99\cdot10^{18}$. The physical selections precede all random menus, regardless of the order of exposition.
\section{A finite sparse reduction for graceful trees}

We replace V Sections 1--2 using F Sections 3--8 and V Appendix A. All parameters through the density reduction are local. The interval input will also be proved at the smaller scale.

\textbf{Sparse assertion.} Let a tree have $N$ edges and $m$ edges after suppressing all vertices of degree two. If

\[
N\ge10^{1900},\qquad N/m\ge10^{1320},
\]

then it admits a graceful labeling. The first restriction may be dropped if the second is strengthened to $N/m\ge 10^{1900}$.

The point of separating the two requirements is that an absolute lower bound on $N$ can pay for a quadratic term in the initial width test. The density reduction pays only for the term linear in $m$.

\subsection{An interval estimate}

\textbf{Lemma.} For an integer $M\ge10^{700}$, give each of three copies of $[-M,M]\cap\mathbb Z$ at most $10^{-44}M$ omissions. If the surviving sets have the same cardinality and combined sum zero, they partition into zero-sum triples with one entry of each type.

\textbf{Proof.} First operate on the three full lists. Use the triangle packet in F Section 4.2, with these local parameters

\[
k=\lfloor10^{-4}M\rfloor,\quad c=\lfloor .3M\rfloor,\quad
C=(c,c,-2c),\quad W=(1,4,-5).
\]

The port in column $i$ at displacement $|t|\le6k$ has six triples. In column $j$ their entries run through

\[
C_j+r(40kW_i+t)-40kW_j,\qquad r=\pm1,\pm2,\pm3 .
\]

Use the six permutations of potentials $0,1,3$ to form each multiplier row by cyclic differences. The eighteen products $rW_i$ are distinct, and $2\cdot18<40$ separates their ranges. Dependence on $t$ is injective. Each packet contains its own port, and different packets are disjoint. If three ports make a row, their shifted values $40kW_i+t_i$ sum to zero. Apply the six permutations to potentials realizing these three cyclic differences at each positive multiplier $1,2,3$, and undo the column shifts. Omitting the identity at multiplier one releases exactly the three requested ports. The bound on every displacement is $818k$.

Activate packets independently with probability $.006$. Start from the full zero-sum weighting of F Section 4.4 with mass $\max(|x|,|y|,|z|)/(M(M+1))$ on a triple. At magnitude $a$ the sum of numerators is $a(a+1)+2\sum_{j=a+1}^M j=M(M+1)$. Let $U_i$ average translations fixing column $i$ and changing the other entries oppositely by a uniform integer of magnitude at most $\lfloor .08M\rfloor$. Deduct the image of the expected packet measure under $1-\prod_i(1-U_i)$. Commutation preserves the required marginals, so at each entry the remaining load equals the probability of being outside active packets. Each of the seven averaging terms costs at most $.006/(.16M-1)$ on a triple. In any one term each coordinate moves at most $.16M$. Hence the support stays inside the lists and the third magnitude stays above $.35M$. The total possible cost is less than $.27/M$, leaving a nonnegative weighting.

Given a prescribed displacement $t$ choose the other two displacements summing to $-t$, each within $k/5$ of $-t/2$, excluding actual magnitudes below $k/20$ for both companions. Such choices lie in the interval. Indeed the raw companion centered at $C_j$ has value within $k/5$ of $C_j+C_i/2-x_i/2$, of magnitude at most $.95M+k/5$. There are at least $2k/5-2k/10-4>k/6$ choices. For each such choice whose prescribed entry also has magnitude at least $k/20$, split off mass $10^{-6}/M$ designating that entry. Up to three splits fit since the unsplit weight is above $3\cdot10^{-6}/M$, by the support estimate or the original formula. Each eligible designation has load above $10^{-11}$, and the remaining role has load above $.99$ since at most $2M+1$ splits designate the same entry. Ignore zero roles. Given inactivity of the containing packet, if any, choose roles independently at its entries, in proportion to their loads.

Group the two roles per entry by packet, with separate positions elsewhere. Drop rows using one block twice at cost below $10^5$ in total mass. Indeed there are fewer than $13M$ tokens, at most 36 per block, and two specified entries in different columns force the third and have joint weight at most $2/M$. Apply V Lemma 5 to row count with size parameter $M$, $K'=100,r=3,B=1,D_0=40,p_*=10^{-11},a=10^{-56}$. In its deterministic step the size constant is 200. Then $A=10^{33}$, $R<10^{62}$, $trR<421$, $d>10^{-182}$ and $p>10^{-376}$. Thus $p\exp(-trR)/A>10^{-600}$ and the other pair threshold exceeds $10^{-255}$. Both concentration exponents exceed $10^{300}$ and the stated failure estimates are below $.01$. Count available ordinary entries to error $aM$ as well by bounded differences. Their expectation is three times the original ordinary mass, so fewer than $10^{-50}M$ ordinary entries are unmatched.

Count the local choices for a designation step, direct port step, padding row and scalar step simultaneously. In F Lemma 3.1 a scalar of a triangle affects at most eight auxiliary entries. Indeed it enters two column forms. Each form uses two consecutive differences for the auxiliary $y$ entries and, in the triangle rotation, the two other entries $T_i,T_i-x_i$ up to sign. In particular the latter entries involve a single index $i$. For the scalar take every list of at most eight in-range forms $\pm u+b$ on the integers $|u|\le k/10$. A list has success probability at least $.006^8$. Repetitions increase this bound. At the direct port step, when $|t|\le k$, both needed displacements are within $k$ and the two packets have activation probability $.006^2$ jointly. Two designated companions have joint probability at least $10^{-22}$, including when they share an inactive packet, since conditioning on the common inactivity divides the product by the probability of inactivity. For a padding row use two integer potentials of magnitude at most $k/3$ and a zero potential, requiring three active packets.

Each count therefore has expectation at least $10^{-27} M^j$ in dimension $j=1,2$. At most $10M$ independent blocks occur. Each form has its values in a specified column. One block changes a count by at most $10^6 M^{j-1}$, since a specified position fixes one nonconstant affine form. There are at most $(100M)^{100}$ counts, including the ordinary-entry count. Bounded differences gives all supplies above $10^{-28}M^j$ and the stated ordinary-entry accuracy with joint failure below $.01$. For example the exponent even for deviation $10^{-28}M^j$ in a supply count is at least $2\cdot10^{-69}M$. For the ordinary count at deviation $10^{-56}M$ use $2\cdot10^{-125}M$. Both dominate $100\log(100M)+10$ throughout the range.

Use this realization. Write $\epsilon=10^{-44}$. Delete every selected row or whole active packet hit by an omission. The surviving unmatched entries, called terminals, number at most $60\epsilon M$, charging at most eighteen entries per omission. For $|t|>k$ borrow both companions from their designated positions on intact selected rows. These rows are distinct since each has just one designation. Remove both rows and install the new triple. Each of the four resulting terminals has displacement at most

\[
|t|/4+3k/10
\]

by applying the companion estimate twice. Starting even at $1.6M$, eight iterations take this below $k$. At $|t|\le k$ borrow the companions directly from ports. All nodes together number at most $60\epsilon M\sum_{i=0}^8 4^i<6\cdot10^6\epsilon M$.

The lists of borrowed ports have equal sizes and combined displacement sum zero by subtracting complete rows and using $\sum C_i=0$. If necessary pad with three rows, and restore the padding afterwards. The padded list length per column is at most $s=12\cdot10^6\epsilon M+3$. F Lemma 3.1 uses at most $12s$ ports in all, counting required ports, the three lists of auxiliary differences and two more entries per column per rotation index. Thus even counting all eighteen entries of every packet touched, earlier uses, omissions, damage and misses involve fewer than $10^{11}\epsilon M$ entries. Each such entry rules out at most $100M^{j-1}$ candidates by the same moving forms. The additional coincidences excluded at each scalar cost at most $10^4(s+1)$ by the distinct coefficient vectors in F Lemma 3.1. These losses total less than $10^{-29}M^j$, leaving a legal choice at every step. More precisely, exclude each equality when assigning the last scalar on which the two coefficient vectors differ. This avoids accidental identities after substitution. All previously used complete rows and surviving packets are disjoint until an explicitly requested opening. At each ordinary repair the two designated positions must lie on still intact selected rows, so exclude all previously touched and unmatched entries. At the port step a borrow records a debt on the corresponding intact packet. After paying all debts by the simultaneous rotation and restoring any padding, every surviving entry occurs once. $\square$

\subsection{Chain parameters and margins}

Retain the combinatorial procedure of V Section 2 and F Sections 5--8. In particular, auxiliary paths, joins and the order in which layers are built are unchanged. Use the following local values, independent of those in the interval lemma.

\begin{center}\begin{tabular}{cccc}
 Parameter  &  Value  &  Parameter  &  Value \\\hline
 $\gamma$  &  $10^{-7}$  &  $c_*$  &  $10^{-2}$ \\
 $H$  &  $10^6$  &  $\theta$  &  $10^{-98}$ \\
 $\xi$  &  $10^{-205}$  &  $\nu$  &  $10^{-211}$ \\
 $g$  &  $10^{209}$  &  $J$  &  $10^{106}$ \\
 $L$  &  $10^{14}$  &  $Q$  &  $3L^2$ \\
 $K$  &  $10^{73}$  &  $E$  &  $10^{287}$ \\
 $B_0$  &  $10^{363}$  &  $\delta_{\rm join}$  &  $10^{-46}$ \\\end{tabular}\end{center}

These parameters are chosen separately. In particular $\xi$ replaces the local error parameter called $\theta^4$ in F. The checks below justify the change without assuming that a qualitative choice of sufficiently small constants is uniform.

Take $h$ maximal with $h(h+B_0m)\le\gamma N$, and $u=h+B_0m$. Testing $h_0=10^{945}$ costs as a fraction of $N$ at most $10^{-10}+10^{-12}<\gamma$ under the two hypotheses. The stronger mean alone gives the same estimate since $m\ge1$. Testing $h+1$ then gives $\gamma N/2\le hu\le\gamma N$. Also $Kh<N/m$ since $B_0>\gamma K$. This supplies at least one connection. Paths themselves admit the alternating-extremes labeling.

\paragraph{Start and width.}

Use the outer construction of F Section 7.2 with $\Lambda=B_0^2$. The lower bound on quadratic span is independent of the new parameters. For $\tau\ge10^5\Lambda$ and $\tau\le32\Lambda m$, put $r=\lfloor\tau/(130\Lambda)\rfloor$. In parent order take the first $2r-1$ children. The first $r$ nonleaves supply these if present. Otherwise use the fact that the outer opening contains at least half the principal vertices and $r<m/4$. Exclude the special leaf, nonleaves numbered below $5r/4$ and leaves with number below $r/4$. At least $r/3$ remain with span at least $\Lambda r/2$ and coordinate at most $\tau$. Indeed the parent number is below $r$, the ranks of the ordinary children in their separate lists are at most $2r$, and the coordinates in F are bounded by $(6r+1)\Lambda$. The exclusions cost at most $3r/2+1$ entries. Thus the sum of spans through $\tau$ is at least
\[
 \Lambda r^2/6\ge \tau^2/(6\cdot131^2\Lambda)>10^{-6}\tau^2/\Lambda ,
\]
using $r\ge\tau/(131\Lambda)$. At $\tau=32\Lambda m$ this gives at least $.001\Lambda m^2$. If $32m<10^5$ the special leaf alone costs at least $7\Lambda m>.001\Lambda m^2$. The upper bound $12\Lambda m^2$ follows from the grid and maximal displacement of that leaf.

As in V, $|\Delta|\le m+1$ and the first admissible width $k$ has $c_*u\le k\le20u$. Indeed the lower target for $k(k-1)$ is at least $h^2+.001\Lambda m^2-(m+1)(m+2)/2\ge .00045 u^2$, and the upper target is at most $13u^2$. The excess is below $6k+10$ since successive admissible widths differ by three. Translate the remaining excess after moving the special leaf by up to $\Lambda m$. The translation costs at most $200h$ since $\Lambda m\ge120B_0m+10$.

The grid exclusions in V fit by

\[
10^3g(Q+L+1)+2<\Lambda/(2LQ),\qquad
10^4g(K+Q+1)<E .
\]

Before the anchors, V's total straddling loss beyond the root charge is at most $10\tau^2/(L\Lambda)$. Indeed for children through $\tau/L$ each of at most two crossings costs at most $\tau$, and for the remaining children through $\tau$ each costs at most $2\tau/L$. Grid spacing gives the bound. For $\tau\ge10^{12}\Lambda$ even adding the root term $\tau$ uses less than half the quadratic lower bound. Below that point the negative terms are below $10^{15}\Lambda<h^2/10$. For the upper bound count at most $10^3(Q+1)(1+\tau/\Lambda)$ initial entries and sums through relative coordinate $2\tau$ for $\tau\ge0$, each with contribution at most $4\tau$. Consequently on $h^2\le t\le T$, writing $\tau=t-P_0$,
\[
 w\ge h/2,\qquad
 10^{-4}(h+\tau_+/B_0)\le w\le 10^{30}(h+\tau_+/B_0).
\]
For $\tau\ge10^{12}\Lambda$ the lower bound follows from $W(t)\ge h^2+5\cdot10^{-7}\tau^2/\Lambda$. For smaller nonnegative $\tau$ we have $10^{12}B_0<h/100$, and before $P_0$ we have $W(t)=t$. For the upper bound, the count costs at most $4\cdot10^3(Q+1)(\tau+\tau^2/\Lambda)$ above the full-list term $t$, and $\tau\le(h+\tau/B_0)^2$ because $h>B_0$.

For the inner start, $d_0\le k/h$ and, if positive, $d_0\le40B_0m/h<m$. Thus the relative squared error in the largest admissible square is at most $10^{30}(E/B_0^2+1/h)<\xi$, as in V. Each offset loses at most $10^3g(d_0+m+1)<.001k$ choices. Retain the corrected exact formula $W(b_0)=q_0^2-\binom{d_0}{2}$. In particular $|q_0/w(b_0)-1|<\xi$ since $q_0/k$ is within $\xi$ of 1 and $d_0/k\le1/h$. The offset mean lies between $2k$ and $4.1k$ when $d_0\ge32$, since the positive remainder is at most $(2d_0+1)(2q_0+2d_0+2)$ and the translation is one or two with its parity. With $d_0=0$ simply translate by the remainder.

\paragraph{Common bands and direct steps.}

The common band argument uses $KE/B_0=10^{-3}$ and $Ju>100(k+KEm+|\Delta|)$. Each band has at most $10m$ entries. For collisions with sums between bands only $4K+7$ neighboring bands matter, plus the initial $10(Q+1)m$ upper bound on edges at starts. This is covered by the grid exclusions above. At marks $10^4gm<c_*B_0m/4$. In F (11) the error bound $10^7Jum$ from V costs at most $10^{27}J/B_0$ relative to $k^2$. This uses at most $100m$ straddling edges, each at cost below $10^3Ju$, and the mark, principal and exception charges in V. Consequently $|w/k-1|<\xi/10$ there. At the last boundary $|k-k'|\le 2m+1$ contributes less than $\xi/10$ in relative width as well. Throughout the construction $w\ge c_*h/2>10^{940}$.

For F (12) the relative error is at most $10^{100}(1/B_0+1/h)<\nu$ by counting straddling edges and principal vertices, or using the preceding pre-anchor count and the lower width in (10). The density cost satisfies $2+40w/g<\xi w/10$. The variation bound $10+2\nu w$ for one unit of $W$ gives relative change below $100\nu$ in $4w$ steps. With $J_0=\lceil100/\theta\rceil$, $J>300J_0$ and $200J_0\nu<\theta/100$, so even the last subdivision in F Section 7.4 satisfies F (5). Indeed the overshoot at the first crossing of $J_0(2+36\theta)w$ is at most $3w+300J_0\nu w<2\theta J_0w$ and rounding a subdivision costs one.

The terminal gap satisfies

\[
(F-T)/(hu)\le(1+2/h)KE/B_0+E/(B_0 h)+(J+40)/h<c_* .
\]

The bounds of $6000\gamma N$ on each opening order and $300h/c_*$ on both the direct count and $t/w$ after $T$ or in the inner opening follow as in F Section 7.4. Before $2h^2$ in the outer opening use $4h$. On $[2h^2,T]$ allow reservations at starts $t\le u/h$. Other starts number at most $10^{60}B_0(1+\log h)<h$, since $t/w\le3\cdot10^4 B_0$ from $t-P_0\ge.49t$ and $T\le100B_0u$ whenever this range exists. The last inequality follows at the minimum $h$ and then by monotonicity.

A useful tightening of V's estimate for the last permissible start $P(t)$ is

\[
P(F)/k'\le10^{12}/h,\qquad
P(t)t/(hw^2)\le10^{10}B_0^2/h < \xi .
\]

Up to $T$, use $P(t)\le t$ and square the preceding ratio. After $T$, use $P(t)\le u/h$, $F\le2hu$ and $w\ge c_*u/2$. If no reservation is permitted $P(t)=0$. The bound at $F$ uses $k'\ge c_*u/2$.

\paragraph{Layers and joins.}

Take $D_0=1000H$. With $r$ resting ends the occupancy estimate $r\le6P(t)/(D_0 h)$ gives $rt\le\xi w^2$ and $r\le\xi\min(w,k')$. These replace the stronger margins in V. For the first reserved sum the holes near $F$ number at most $1+6k'/g<k'/100$. Both target intervals in V have at most $k'/100+5\xi k'+5r+10<.02k'$ exclusions, and $2P(F)<.001k'$. The first sum is above $F-k'$ while the current sum prefix ends before $3P(t)$ at reservation. Both sums are in the original final prefix. At the last boundary the reserved path through $u',y,x$ debits $u'+2y+x$ on both sides of F (2).

At an intermediate layer V's error in the excess $A$ is bounded by $20rt+100(\xi w^2+w)$ in addition to the rounding of $\ell=\lfloor(1-\theta^2)w\rfloor$. The combined error relative to $2\theta^2w^2$ fits since $200\xi+200/w+\theta^4<.01\theta^2$. Thus the mean shift is in $[7.9a,8.1a]$ for $a=\lfloor\theta w/2\rfloor$, with $4a>3(a+\xi w+2)+2$. The path-count change is at most $5\theta^2w$. This follows from the initial and final width errors and the $100\nu$ variation bound. The allowed merger range of length $.2w$ exceeds the $.006w$ long ends and $100(\xi w+r+5\theta^2 w+1)$ further losses.

The two matchings in V use only the path-count change, the bound on resting ends, local holes, the mark move and the variation of width. In particular the ordinary rank errors are at most $10^3\theta^2 w$ because each deletion, duplication from mergers, hole and change in width costs at most $20\theta^2 w$ ranks per list. The moved old marks, new doubled positions and first extra marks account for at most $100\theta w$ ranks of error at most $200\theta w$ in the first list. The total discrepancy from $R^2=w(Q_{\rm step}-2w)$ is bounded by $10^8\theta^2w^2<.001R^2$. The same exchange of $\lfloor R/10\rfloor$ sums and the private marks of V apply. In either matching the centered radius is $\lceil w+100R\rceil>10^{700}$, with at most $10^3R$ omissions. Since

\[
10^3R/w\le10^3\sqrt{40\theta}<10^{-44},
\]

the interval lemma applies even after removing the prescribed triples. The private marks force each doubled entry to lead to a mark, excluding cycles.

Use $D=10^{10}$ and $c=1/2$ in F Lemma 5.2. These cover the length bound $2D_0h+14+8Hh$, the prescribed extensions and $N/(kh)\le 2/(c_*\gamma)$. The divisibility adjustment is unchanged. The two opening orders sum to $N+1$ modulo two by F Section 7.4, and the final offset in one opening changes the total by every even residue modulo $2p$, where $p=2k-1$.

For the transpositions of F Lemma 8.1, $2\delta_{\rm join}p<10^{-44}(k-1)$ and $k-1>10^{700}$. Targeting avoids at most $6\delta_{\rm join}p$ positions in intervals of size at least $(k-1)/10-2$. Both partial matchings extend by the interval lemma. The table of F uses four passes per batch. Splitting two involutions into batches of at most $\lfloor\delta_{\rm join}p\rfloor$ and padding therefore uses at most $100/\delta_{\rm join}$ passes. Put $H'=20(D+1)$ and $M'=10^6D$. Then

\[
K>(M'+3)H'+2M'D/\delta_{\rm join},
\qquad
4\lceil H'h/(2M')\rceil+100/\delta_{\rm join}<ch/10 .
\]

There are at most $Dk/K$ connections and at least $ch/10$ passes per opening. F Section 8.2 assigns the paths in even packets, giving intermediate cumulative deficiencies below $H'h$ and correcting each by transfers of two. This gives the exact lengths and completes the sparse assertion.

\subsection{Additional audit details}

The following checks address dependencies in F and V that could otherwise invalidate a substitution of constants. They are included to specify the proof of the sparse assertion. In particular the small-error requirements in V involving $\theta^{100}$ are not hypotheses here. They were slack estimates, and our replacement bounds would fail those stronger tests.

\paragraph{Exact starts, holes and the final prefix.}

In the inner opening F (7) calls for a positive remainder after the square. With $a=2d_0+1$ and $q_0=a\ell$ write it as
\[
 m_* = k(k-1)+\binom{\Delta}2-L_1-q_0^2-q_0-(4k+1)d_0.
\]
Here $L_1\le3Em^2$, $|\Delta|\le m+1$ and $d_0\le k/h$. The choice $\ell=1$ leaves positive remainder, since $a\le 1+2k/h$, $k\ge .01h$ and $3Em^2/k^2\le 3\cdot10^4 E/B_0^2$. At the largest permissible $\ell$ we have $q_0\le2k$ and $0<m_*\le a(2q_0+a+1)$. Substituting these bounds back gives the stated relative squared error. Now $\ell\ge c_*h/2$, since if $a>1$ then $k>128h$ and $k/(2h)\le a<k/(2h)+4$. Also $\ell\le129h$ in both cases. If $d_0>0$ we have $u\le2B_0m$. The translation $r$ is chosen as 1 or 2 with the parity of $m_*$, so the offset mean is $2k+(m_*-r)/(2d_0)$, in the stated range. The choices within $.05k$ then avoid earlier endpoints by the integer mean rule of F Section 6. At the last pair each mutual distance is affine in the last chosen scalar up to absolute value, with slope magnitude two. Thus the exclusions for mutual separation fit the same $10^3g(d_0+m+1)$ budget. For zero exceptions the translation is at most $2q_0+2$. In all cases the opening grid fits inside $b_0+(q_0,4k)$ since $3Em<k/4$.

The correction to F Section 7.1 is important. Only sums $0,\ldots,d_0-1$ have been removed below $2b_0$. The complete-list contribution is $b_0$. The deleted sums add
\[
 2b_0d_0-\binom{d_0}{2},\qquad
 (1+2d_0)b_0=q_0^2.
\]
The estimate on $q_0/w(b_0)$ follows from $d_0/k\le1/h$, independently of an asymptotic estimate for $\ell$.

In the common bands an earlier competing edge ending at band $j$ has sum restriction from both endpoints. If both ends of each edge are in bands, their distances in band number are at most $K$, and competing endpoints lie within $2K+3$ bands of $j$. For an edge in from a lower start, count lower starts separately and use all bands through $K+2$ against it. The gap between sums from distinct bands can be bounded using just their indices and the budget $g\ll Em$. A band has fewer than $10m$ entries of degree at most two. The count of at most $4K+7$ nearby bands and $10(Q+1)m$ initial edges therefore fits the $10^4g(K+Q+1)m$ exclusion above, allowing two earlier neighbors at an insertion. They cannot be the two ends of an exception. Thus the two new sums themselves are well separated. The final gap isolates the remaining marks and sums. The earlier steps with window subdivision have at most $2Q$ interior indices and sums per earlier child, with at most $q/\Lambda$ such children and $O(Lq/\Lambda)$ principal grid obstructions. For the latter one may take $10(L+5)q/\Lambda$ by spacing for the principal indices and unit sums through $(L+5)q$. Even with two predecessors and a $2g+1$ cost per obstruction these counts fit the first grid inequality.

In the range of F (11), cut each chain at each principal endpoint, turn of band number and exception. A monotone run straddles a given index at most once, allowing also the edge at a turn. The prior-to-anchor segment ends no higher than the anchor, with at most one incoming crossing per segment. There are at most $2m$ such segments, at most $m$ common-band chain interiors, and at most $2m+2d_0+1$ extensions. Counting initial and terminal steps separately gives fewer than $100m$ crossings. The same decomposition bounds the imbalance of alternating indices below $t$ by $10^3m$. The forest induced there has at most the initial component count plus the number of crossing edges as its component count. All its edges give sums below $2t$, and only crossing edges and exceptions can contribute further sums. This proves the bound used for (12) by division by $k/2$. Before the anchors the count through $2\tau_+$ above suffices even after division by $10^{-4}(h+\tau_+/B_0)$.

The distinction between $\xi$ and $\nu$ is necessary because $1/g$ exceeds $\nu$. List holes through width $20w$ are bounded in terms of $\xi$. To get $|y_b-t|\le3\nu w$ from (12) use the hole bound only on intervals of length $3\nu w$. Indeed $2+6\nu w/g<\nu w$. Also $|\#\{j:z_j<2t\}-2b|\le2\nu w$ by (12). The ratio $t/w\ge100$ follows before the outer anchors by the upper width bound and $t=P_0+\tau\ge h^2+\tau$ for $\tau\ge0$, and for $t<P_0$ by $W=t$. After them $t\ge h^2+32B_0^2m$ and $w\le2k\le40u$. For the inner opening $t\ge q_0\ell$. This keeps the early exceptional sums out of the local windows. At a step of up to $3w$ free entries there are at most $4w$ raw indices, so the unit bound on $W$ gives the relative variation used for (5). Over the last $J_0$ steps the relative change is bounded by $(1+100\nu)^{J_0}-1<200J_0\nu$. This allows the rounding error of one in each subdivision.

\paragraph{Reservations and the two matching totals.}

The direct count uses $T\le100B_0u$ when $T\ge2h^2$, since then $P_0\le1.01h^2$ and $32B_0^2m\ge .99h^2$. The starts after $u/h$ in that range grow by a factor at least $1+1/(3\cdot10^4 B_0)$, hence the coarse $10^{60}B_0(1+\log h)$ bound. Elsewhere the $300h/c_*$ estimate follows from $w\ge k/2$ and $F\le132hk/c_*$ in the appropriate opening. Together with $4h$ early steps these counts fit $Hh$.

At a reservation the two endpoint prefixes have used at most $3P(t)$ vertices, giving the occupancy bound. Old resting ends remain marked. Each newly resting end $u'$ has $u'\le2P(t)$. The possible final $Y$ and $X$ slots are respectively in $F+[-.8,-.7]k'$ and $F+[-.6,-.5]k'$. The last incoming jump in free rank is at least $(2+30\theta)w$, with $|w/k'-1|<10\theta^2$ there, so these positions lie above the preceding two prefixes. Free $X$ slots here are final marks. The sums with $u'$ are near $F$, and the sums on the last edge are near $2F$. They fall in disjoint ranges, and below $2F-k'$, which the original final sum prefix reaches by (4). At intermediate boundaries use the first $2b$ sums after deleting reservations. At the final boundary use $2b_*-2r$ sums instead. This adjustment is exact by the equal debits in F (2). Reaching the final sum count cannot require backtracking, since $2r$ is less than a single step's supply of sums.

For the intermediate excess take coordinates based at $t$ on both sides and $2t$ for sums. The first extra $\ell$ positions have doubled sum $\ell(\ell-1)$ in the absence of holes, and the last $2\ell$ marks have sum $-\ell$. Their contribution to the excess is $-\ell^2$. Replacing ranks by actual coordinates costs at most $10w(\xi w+1)$ and each cutoff correction at most $10(1+\xi w)^2$. Even after deleting $2r$ reserved sums the first $2b$ working sums lie below $3t$ by (4), and each replaced trial mark lies below $2t$. This proves the $20rt$ reserve allowance. The earliest $a$ trial marks can now move by the stated mean with radius $4a$. All replacements lie above $t-(1+8\theta)w$, above the earlier prefix ending below $t-(1+20\theta)w$. Thus there is no interference with already used positions.

Write $d=Q_{\rm step}-2w$, $\delta=\ell'-\ell$ and $f=r$ on the final step and zero otherwise. After $(-\delta)_+$ mergers the two lists have size
\[
 n'=Q_{\rm step}-f-(-\delta)_+.
\]
The number of new doubled positions is $Q_{\rm step}-2\ell-\delta+r-f\le50\theta w$. Merger ends in $[.3,.5]w$ can be chosen on distinct short paths since fewer than $.006w$ ends belong to long paths on direct steps and resting paths are absent from this choice. A chosen path excludes at most two ends from further choices. The corresponding $Y$ in $[1,1.2]w$ loses only the already specified positions, holes and collisions with earlier sums, which fit the merger bound.

In the first matching the remaining old ends start near $-w$, with $O(\theta w)$ deviations only at the moved marks. Explicitly their start before the move differs from $-w$ by at most $20\theta^2w$ from the width error, $r$ and holes. Deleting merger ends costs at most $10\theta^2w$ ranks. The doubled positions and first $\delta_+$ extra marks have coordinates within $100\theta w$ of $w$ by the mark rule. On the second list there is no such movement since every new position, apart from $f$ and the first extra marks, is included. On $Y$ and sums, the cutoff errors and holes cost at most $10\xi w+10$ ranks before deleting at most $2r+2|\delta|$ positions. These estimates imply the ordinary and exceptional rank budgets above.

The ideal first matching exceeds the smallest $n'$ sums by $n'((n'-1)/2-w)$. Since $|n'-Q_{\rm step}|\le6\theta^2w$ this differs from $wd$ by at most $d^2/2+20\theta^2w^2+3w$. Adding even $3n'\cdot10^3\theta^2w+100\theta w\cdot200\theta w$ for rank errors fits the $10^8\theta^2w^2$ bound. The exchange of $\lfloor R/10\rfloor$ values therefore requires a mean increment between $9.98R$ and $10.02R$. Removing values between $5R$ and $6R$ below the split allows new values between $3R$ and $6R$ above the split on average. Radius $R$ in the integer mean rule works against fewer than $.11R$ exclusions at any step. Centering the two $X$ lists at zero and $2\lfloor w\rfloor$, and $Y$ at $\lfloor w\rfloor$, puts all lists and corresponding negated sums within the stated common radius. In the second matching the intersection of $[w,3w]$ and $[2w,4w]-Y$ has length at least $w$ for $0\le Y\le2w$. For the actual $Y$ and after all exchanges, missing positions, nonmarks and prior prescriptions, it retains at least $w-10^3R$ integers. Assigning private marks thus works successively. Deleting each prescribed triple preserves the zero total. There are at most $50\theta w$ such prescriptions, so the omission count of $10^3R$ also holds afterwards.

\paragraph{Exact lengths and density reduction.}

There is room for the joins because $n_1+n_2\le12000\gamma N$ and $ckh\le10\gamma N$. The centered targeting intervals for the switch from F Section 8 have at least $(k-1)/10-2$ choices, and the middle third of the $p/3$ possible common indices has more than $\delta_{\rm join}p$ indices. The switch table admits all required sums, with the first two ends interchanged at a cost of two edges in either direction when desired. In each opening the credit for extensions and joins per end is at most $(N+1)/p+1\le Dh+2$. Thus $H'h$ covers each packet of two or four paths and also the two incidences with an extra even path. At most $Dk/K$ connections need an extra path, against at least $k-Dk/K-1-k/2$ even paths in each opening. The initial credits on a connection have the parity of its length by the original proper coloring. Pair the odd inner paths in twos, one exception on each side, as in F. All remaining packets have even value. Taking longest cumulative prefixes leaves even deficiencies smaller than $H'h$. Each connection gets at least $M'$ packets since its credited value is at least $(K-2H')h$ and its initial credit at most $H'h$. Hence there are at least $2M'$ outer ends for the two neighboring transfers. The simultaneous exchanges use at most $M'Dk/K<\delta_{\rm join}p$ pairs. After correcting the deficiencies the final permutation costs at most $100/\delta_{\rm join}$ passes. This verifies the pass budget uniformly, including when there is only one connection.

For $N\ge10^{1900}$ the complementary case has $2f-3\ge m>N/10^{1320}$, where $f$ counts leaves. Consequently $f>10^{-1321}(N+1)$. Liu's theorem \cite[Theorem 1.1]{Liu} applies whenever $n-f\le10^{-1500}N$. Otherwise $n-f>10^{-1501}n$. In particular it suffices to handle trees having both leaf and nonleaf density at least $10^{-1501}$. A slightly stronger common bound, $9\cdot10^{-1501}$, also follows because $N/(N+1)>.9$.

The absolute condition $N\ge10^{1900}$ holds at $n\ge2^{65536}$. This reduction establishes a sparse input for a proposed height-five theorem. It leaves the entire dense construction to be proved at the proposed order. In particular, density alone does not validate a new set of dense parameters.

\section{Independent choices of openings and windows}

Use the density $\eta=10^{-1501}$ from the sparse reduction. In this section set
\[
 \begin{gathered}P=10^{8000},\quad E=10^{-1510},\quad c=10^{-100}E,\quad
 \tau=P^{-10},\quad q=P^{-24},\quad \rho=P^{-700},\\
 \delta=P^{-1500},\quad L=2P^{2000},\quad G=2P^{8000}.\end{gathered}
\]
Write $H$ for the working order after opening and put $\omega=P^{-2u}$, $z=P^{-3u}$, $v=P^{-6u}$ and $k_0=P^{7u}$. The first two rows in the following schedule are for supplier openings. Use $\alpha=P^{-A}$ throughout.

\[
\begin{array}{c|rr}
\text{opening}&A&u\\\hline
\text{leaves or first copies}&5000&6000\\
\text{second copies}&60000&100000\\
\text{forest}&30000000&u_F
\end{array}
\]

Here $u_F=30500000$ is fixed in the boundary argument. In all cases
$10^{10}v(L^3+G)<\omega^2$, $10^{10}L\omega<\delta\alpha$ and $10^{30}(L^{-1}+P^4\alpha)<\delta/10^{10}$. The charge for removing entire copies in the second row is specified below.

\subsection{Physical supplies}

Call the windows leaf windows if there are at least $En$ distinct leaf parents. Mark one leaf per parent of degree at most $P^{1/4}$. Fewer than $2P^{-1/4}n$ parents fail the degree test, so at least $.99En$ marks remain. Otherwise use four-vertex path windows. The nonleaves induce a tree with at most $En$ ends. The sum of degrees at its branches is at most $3En$. Deleting all leaf parents and these branches leaves at most $10En+1$ intervals of vertices of original degree two, containing at least $(\eta-2E)n$ vertices. This is an inventory of potential paths. We will not make all the deleted parents into sites.

Use two increasing cutoffs
\[
 C_0=P,\quad Y_0=P^{50000},\qquad C_1=P^{50001},\quad Y_1=P^{2000000}.
\]
In the path case, if parents of degree greater than $Y_0$ carry at least $\eta n/2$ leaves, use those parents as suppliers for the leaf opening of V6 Section 3 (the seven-vertex start). Otherwise mark all leaves whose parent has degree at most $Y_0$. There are at least $\eta n/2$ such marks. In either window type the parent of a mark is below or at both cutoffs. Several marks may have the same parent in the path case.

Unless the leaf opening was chosen, test the marks at $i=0,1$ in order. Delete vertices of degree greater than $Y_i$ and count marks in components of order at most $C_i$. If there are at least $cn$ such marks, at most $2C_i n/Y_i$ lie in multiply attached components by contracting the components. A marked leaf and its parent survive together. Thus there are at least $cn/(2C_i)$ singly attached nontrivial components, called copies, even allowing $C_i$ marks in each. Use this copy opening with either window type. Keep all sizes and root degrees. The only opening requirement is a child at each root.

If neither test stops, intersect the two large-component forests as in V6 Section 3. The discarded distance-two count is bounded by
\[
 n/C_0+2n/Y_0+(Y_0+1)(n/C_1+2n/Y_1)<cn/100 .
\]
Discard only through distance one of the last high-degree set. Count lost marks by lost leaf edges, all in the forest on the counted vertices. This works with repeated parents. We get at most $cn$ components, at least $.9En$ marked leaves and all original degrees at distance at most one bounded by $Y_1$.

Use the two short-tree shapes of V6 Section 3. When the degree sum at vertices of degree at least six is at least $10^{-60}En$, their number is at least $10^{-60}En/Y_1$, enough for $P^{-6100000}n$ disjoint six-edge stars by packing at distance three. Otherwise the pruning proof there works with repeated marks. Each lost mark has its own lost edge, and the bound $8^{34}$ for the number charged to a retained vertex counts vertices, independently of parents. For clarity, the degree sum bounds the number of new components as well as the loss of marks. In a connected remainder of maximum degree five and $b'$ branches there are at most $3b'+2$ leaves or isolated vertices. Thus $C$ eligible centers and $m_0$ components before pruning account for at most $8^{34}(4C+2m_0)$ marks. The same lower bound $P^{-6100000}n$ follows after packing the arms of lengths $10,10,1$.

\subsection{Sites, opening and buffers}

Use V6 Section 3 for protection, cuts, closure, grid assignment and spacing of medium sites with the new numerical choices. For either supplier opening insert only the suppliers from the test, all vertices of degree above $k_0$ and the deepest cuts with closure. For the forest include the seed and its exterior as in the seed argument. After removing the fixed vertices and exempt regions, root each singly attached component at its attachment vertex. No cut or forced insertion enters a selected copy since $C_i<k_0$. Keep the two-neighbor closure throughout. The deliberate cost in a supplier case is at most $2n/Y_i+3n/k_0$ with $i=0$ for leaves, and in the forest at most $3n/k_0$ plus the bounded seed. Twice this is less than $vn$. The degree list contains every heavy vertex requiring consideration. The eligibility filters for the opening cost at most
\[
 2L^{20}n/Y_i+4H^{1/10+10\gamma_0}+2k_0+2 .
\]
This is below $cn/(100C_i)$, also enough for the leaf opening. The first eligible heavy supplier, if present, receives local zero. Break ties before the parity loss. The switch, gap and overshoot estimates use only the grid bounds and the minimum allocation of $L^{20}/3$. Take $S=\lfloor\alpha n\rfloor$ and half allocations, largest eligible heavy first in the request list, then sort by final label for consumption. In every path-window mode keep a spare unallocated leaf for parity, chosen outside the omitted regions and the opening. For leaf windows keep the parity exclusion of V6. In an opening with copies, all used copies together cost at most $100(C_i+10)\alpha n$ vertices and incidences, less than $P^{-4000}n$ for either $i$. Keep the whole opening copies free except for their prescribed uses. All their remaining vertices can be grown outward at the end.

In the seven-vertex opening reserve the fragments for V6 Section 3 with four spare vertices at each end, in the degree-two intervals just counted. Avoid sites through the buffers. Removing a site in or next to one of these intervals spoils at most a constant number of positions per incident interval. The total number of spoiled ends before cuts is at most $20En+2$, and cuts inside intervals cost at most $2vn$ new ends. After closure the remaining intervals have ample room even charging 100 positions per opening fragment. Omit each whole buffered fragment from regular placement. Leftover vertices in such fragments have degree two, so they may be finished in any order. All other components use rooted greedy growth, also in the path case. Using only the opening fragments in the seven-vertex start is important when a degree-two interval has other mobile vertices attached at its ends.

For the forest replace the virtual stop threshold by $h_*=P^{10000000}$. The candidates lost to stops and branch vertices of the minimal subtree on the stops number at most $10(Y_1+1)(v+1/h_*)n$ plus the bounded seed cost and a protected component of size at most $k_0$. This is less than half the disjoint supply. For the stop count use the same deepest cuts as V6, temporarily including the whole seed and exempt limbs as stops. Keeping one candidate per occupied component gives at least $P^{-17000000}n$ pieces. As in V6 every buffer has at most two outgoing directions with stops, and subtrees in its other directions belong to a component of order at most $h_*$. Reserve $1000\alpha n$ pieces, with incident edges and omitted vertices costing at most $10^5(h_*+1)\alpha n<P^{-18000000}n$. Protect the additional center that receives zero. The stop count uses $Y_1$ only at neighbors of the candidate shapes. The chosen buffers and their omitted side branches have the same greedy order as V6 Section 8.

In what follows the omitted incidence fraction in the bulk calculation can be bounded by $P^{-3500}$ instead of $P^4\alpha$. This includes the costs of opened copies, buffers, sites without counting retained contacts as omissions, and the parity component. In particular $10^{30}(L^{-1}+P^{-3500})<\delta/10^{10}$. The fixed local labels and lengths in the supplier opening satisfy the original strip estimates. Keep the $x_i$ and gap targets with their spacing and charge the sites and overshoots by their counts and maximum shift. The fixed long lengths outside the paid end run arise from overshoots. These costs are within $\omega H$ with the same allowance for $O(1+r/L)$ in label strips. The charge for omitting a whole region is used in the global edge count, separately from the fixed numerical entries.

\subsection{A degree-weighted exchange}

Choose the windows and the two exchange roles after the regular mobile components have been determined. All have order at most $k_0$. A mobile vertex has at most one site contact. Count mobile degrees $d$ using ordinary mobile edges only. A mobile leaf below means an original leaf whose parent is also mobile.

In leaf mode at least $En/2$ marks remain mobile with their parents. Indeed at most one such mark is charged to each site by parent, and elsewhere use the omitted incidence count. In path mode use the degree-two intervals above, after all exclusions. At least $\eta n/100$ disjoint interior four-vertex windows remain, with an immediate mobile degree-two neighbor outside each end and no contact, allowing a shared spacer. The losses at interval ends and the new cuts were counted above. Omissions internal to an interval spoil at most a bounded number of candidate windows per omitted incidence. Also there are either $\eta n/4$ leaves attached to sites or $\eta n/4$ mobile leaves, since only the omitted regions and the spare parity choice cost leaves. In the first alternative use the internal and site-leaf trades of V6 with separate, nonadjacent internal vertices away from the selected windows. Use $\lceil P^{-3}H\rceil$ eligible vertices per role. The site leaves for this trade are ordinary single-vertex components. This covers also the seven-vertex opening, which leaves at least $\eta n/4$ such leaves by its total consumption.

In the other cases write $m_L$ for the mobile leaf count, so $m_L\ge En/2$. Use the two totals
\[
 B=\sum_{\text{no contact},\,d\ge3}d,\qquad
 C=\sum_{\text{contact},\,d\ge1}d .
\]
In each nontrivial mobile component the number of leaves is $2+\sum_{d\ge3}(d-2)$. If there is a contact its degree pays for the constant two in the bound $B+2C$ for that component. A component without a contact has an edge into an omitted region, except possibly for the whole tree. Thus $m_L\le B+2C+2P^{-3500}n+2$. One of $B,C$ is at least $En/10$. Use just this type of center, and in each component choose the heavier side of a bipartition for its centers. Their degree sum is at least $En/20$ and they are independent.

We need different components for centers, mobile leaves and window candidates. Assign each component independently to one of the three classes uniformly. Each of the three retained supplies is a sum of independent variables, with coefficients at most $2k_0$ since a component is a tree. Its variance is at most $2k_0$ times its mean. By Chebyshev and $k_0\ll En$ all three can retain at least one sixth simultaneously. This partition concerns eligibility only. All components participate in the regular placement. Take the resulting degree sum $D_c\ge En/120$ and use at least $En/20$ mobile leaves, splitting them into two groups of size at least $En/50$ if needed. Leaves with the same parent need no separation from one another since none are adjacent.

For leaf windows choose the larger of the classes of parents with head contact and without head contact. Greedily avoid adjacency of two selected windows, losing at most $2+P^{1/4}$ candidates at each choice by the original degree of their parents. A shared neighbor outside the windows causes no conflict. In either mode we obtain $\lfloor\tau H\rfloor$ windows. Leaf windows at a head use the modification below. A site-free leaf endpoint or the internal path vertices also witness at least $P^{-3}H$ regular vertices without a contact. Here and throughout, path windows refer to the reserve type independently of the choice of opening.

For the boundary estimate thin the center list once more. Take an initial segment of degree sum at least $P^{-3}H$ stopping at the first crossing. Then $P^{-3}H\le D_c\le 2P^{-3}H$ for the new sum since $k_0<P^{-3}H$. Thin the leaf groups to $\lceil P^{-3}H\rceil$ each. Use this new $D_c$ below.

Let $s_0$ count independent-end edges as in V6 Section 5. Then $s_0/H\le P^{1/4}\tau$ by the degree bound and the two path boundary edges. For center $i$ of mobile degree $d_i$ put $s_i=s_0d_i/D_c$. In the no-contact case assign the branch and leaf trades of V6 with masses
\[
 \frac{s_i(d_i+1)}{d_i^2+d_i-8},\qquad
 \frac{s_i(d_i+9)}{d_i^2+d_i-8}.
\]
In the contact case assign the two-leaf trade and the center with leaf trade with masses
\[
 \frac{s_i(d_i+10)}{2d_i},\qquad \frac{10s_i}{2d_i}.
\]
The first contact-case trade uses no center. Each center receives at most $12s_0/D_c$ in total, by maximizing the displayed rational functions for integral $d_i\ge3$ or $d_i\ge1$, respectively. Total leaf participations are at most $20s_0$. Spread them uniformly within the appropriate groups. Even multiplying by eight for the rank densities, the mass taken out at a point is below $P^{-5}$. The net density corrections are exactly $\sum_i s_i F_1=s_0F_1$ by the two rows of the exchange table. This uses transitions at individual vertices. Neighbors keep complementary ranks, and there is no edge between traded vertices or from one to a window. Sharing untraded neighbors does not change any edge law. The one-point bound uses only the bounded densities of the rank changes. Incidence sums in the strip estimates charge each edge by its endpoints. Neither estimate needs a bound on the original degree of a center beyond its component order and one possible contact.

\subsection{Forest window restriction}

In the forest require that every leaf-window candidate has no site contact at its parent. Impose this before partitioning components for the exchange. The marks surviving the two tests suffice. Their parents lie in the supply forest and are adjacent only to vertices of original degree at most $Y_1$. Thus the extra loss is at most $Y_1vn$ plus the bounded seed charge, small compared with $En/10$. The candidate count before partition remains above $En/2$. This restriction avoids making any pending contact authorization near the boundary. The $P^{-3}H$ lower bound on vertices without contacts uses the inventory before thinning to $\tau H$ windows. There are at least $En/2$ such mobile leaves or at least $\eta n/100$ interior path candidates.

\section{Packet activation with one independent trial per packet}

Use V6 Section 4 and F Section 4.2--4.5 for the private reserve, with the following changes. Head contact windows occur only for a copy opening with leaf windows. Among them the proportions $\lambda_i$ can be arbitrary. Use the selector and fair gate for a proposed anchor $x$ and length $d=x-c_i$ in its block. Include an independent fair gate even at unpaired positions with twice the usual ordinary rate when enabled. The supplied label option always uses its original ordinary rate. When there are no head windows use no gates or selectors. Path marks still require both end offers at square-root rates. Apart from the gates each position has independent categorical randomness.

First make ordinary offers only. Then for each packet use one independent Bernoulli variable of mean $q$, included in the block of its port. Activate the packet exactly if this variable is one, every position of the packet made no ordinary offer, and all its gated roles are enabled. A supplied-label role does not require a gate. A failed path-end offer still counts as an offer at its own position. This rule preserves every ordinary designation probability and makes all marked numerical uses disjoint within their respective kinds.

Conditional on the entire selector list, the probability of any particular packet is constant. Its positions are distinct. The central label bands of all packets are disjoint from all their length bands even after enlargement by $2b$. Thus two of these positions cannot use opposite sides of the same gate. A label competing with a possible anchor uses at most its own coin, and distinct labels have distinct coins. For each position the probability of no competing ordinary offer and any required gate outcome is at least $1/4$ by the ordinary load bound. Conditional on selectors the same disjointness holds across any collection of distinct packets, including ones with several positions in the same block. Consequently a packet has probability in $[4^{-84}q,q]$ and up to 24 requested packets have joint probability at least $P^{-600}$. This works also for the central releases that use fewer ports. In particular the rotation cost is linear in the power of $q$ per packet.

Use the actual packet probabilities in the signed subtraction. Each numerical position belongs to at most one packet, so the mark upper and lower bounds and the kernel estimate in V6 Section 4 hold unchanged. The packet selector-independence just proved gives exactly the debit $C_d$ there. At a gate the two sides remain physically incompatible even if one of the marks comes from a packet. The support maps in V6 Section 7 still suffice, since the extra Bernoulli draw is at a position already in the packet and activation tests no other packet. All candidate lists in the ordinary designation steps can use the ordinary offers unchanged.

\subsection{Allowing arbitrary head proportions}

In the leaf completion require the final supplied-label set to avoid all site labels. This is automatic because these labels have been assigned. Every terminal of supplied-label type belongs to this final set. At initialization delete every ordinary row or whole packet touched by an edit. Later steps only move entries of intact rows into the terminal lists. The central auxiliary ports are far from the sites.

For a prescribed supplied label $x$ the step using both a marked anchor $a$ and a marked length $|x-a|$ is impossible on a block with selected shift $c_i$ only if $a-c_i=|x-a|$. For $a>x$ this would force $x=c_i$, already excluded. For $a<x$ it fixes $a=(x+c_i)/2$. Delete that one candidate for every head before testing the list. This removes at most $5H^{\gamma_0}$ candidates among at least $10^{-100}H$. At every surviving candidate even conditioning on all selectors leaves compatible ordinary designations. The other two prescriptions use a supplied label whose rate is constant on both coin outcomes or two different label positions. Sign requests use distinct magnitudes. This proves the step without a lower bound on the chance of avoiding a dominant supplier. The claim concerns only edits needed for the actual completion.

\subsection{Quantitative budget}

Each ordinary designation has probability at least $P^{-27}$ in its permitted role. The simultaneous ordinary requirements in F use at most six such entries, and testing a central release uses at most 24 packets. All the required lower bounds on the individual lists therefore exceed $P^{-610}$, including any factor for the sign choices. Apply the same box and bounded-difference estimates as in V6 with target $P^{-620}H^j$ for dimension $j$. There are at most $(100H)^{100}$ lists. The count of private misses before edits is below $z^{1/2}H$ by the matching estimate. There are at most $10^4\rho H$ terminals after damage to whole packets. The preparation, sign adjustments and at most 2000 rounds of contraction cost less than $10^{4000}$ operations per initial terminal on average as in V6. Even multiplying by $10^{20}$ for scalar exclusions and damaged positions gives fewer than $P^{-690}H$ forbidden positions or scalar coincidences. With the fixed coefficient bounds of V6 this leaves every list usable. The final symmetric differences cost at most $10^{17}\delta H<\rho M$ as required.

\section{A power-law strip for the forest boundary}

This replaces the forest width distribution in V6 Sections 5--6.

The key is to count separately the ordinary edges whose two raw ranks are complementary. At a large difference with deficit $h$ they both have depth about $h/2$. An ordinary contact instead uses a depth about $h$. The distribution of strip widths and the distribution of branching placements can be chosen so these two losses are reproduced by the same two dilations. This avoids bounding each jump by a small fraction of the next jump.

\subsection{The schedule}

Set $u_F=30500000$ and take $\xi=\delta=P^{-1500}$. In this section $m$ denotes the base strip scale, not the number of chains. Use $d=40$ with the six-edge star or the arms of lengths $10,10,1$ and
\[
 m=\lfloor P^{-u_F}H\rfloor,\qquad T=1024P^{60000}m.
\]
Then $m\ge 10^{14}U$, $T=1024\xi^{-d}m$, $1000T<\alpha H$ and $\omega H\le\delta m$. Also $m>4R$, $4/(R+1)^2<\delta$ for $R=\lceil\omega H\rceil$, and $U>4.234\cdot 10^{38}$. We keep the original shapes. The two additional rows of the following test record an optional improvement of the slope estimate only.

\subsection{An exact finite slope test}

Use center slope 1, short leaves of slope $5/2$, and on each long arm of length $j$ use

\[
 a_i=(1-i/(j+2))^{-2},\qquad 1\le i\le j .
\]

Write $c_e=a_v+a_w$ for $e=vw$, $A=\sum_e1/c_e$, and

\[
 g(t)=\min\{1,(m/t)^{1/d}\},\quad g(0)=1,
 \qquad V(x)=\frac{1}{A}\sum_e\frac{g(x/c_e)}{c_e}.
\]

Then $A\ge1.7$, $1\le a_v\le100$ and $2\le c_e\le145$. For both choices of shapes we have

\[
 \frac1A\sum_v\frac{g(x/(2a_v))}{2a_v}\le (1-0.00035)V(x)
 \qquad (x\ge0). \tag{A}
\]

For verification let $y=x/m$. Between consecutive points in the set of all $c_e$ and all $2a_v$, both sides are affine functions of $y^{-1/d}$. Below the least breakpoint they are constant and above the greatest they scale by a common power. At a breakpoint $y$ and for each $q=c_e/y$ or $2a_v/y$, use 1 for $q\ge1$. For $q<1$ bound $q^{1/d}$ between $k/10^{12}$ and $(k+1)/10^{12}$, where $k$ is the greatest nonnegative integer with $k^d\le 10^{12d}q$. Summing the upper bounds on the left and the lower bounds on the right gives the following strict lower bounds on one minus the ratio of the two unscaled sums.

\begin{center}\begin{tabular}{ccc}
 Star or arms  &  $d$  &  Verified margin \\\hline
 6  &  40  &  0.006115730 \\
 $(10,10,1)$  &  40  &  0.000362535 \\
 7  &  4  &  0.017353984 \\
 $(18,18,1)$  &  4  &  0.002035495 \\\end{tabular}\end{center}

The companion \texttt{check\_width5.py} uses only integer arithmetic and rational comparisons. In particular the minimum need not be estimated by sampling between breakpoints.

\subsection{Random widths and ordinary residual}

Choose a nonnegative real variable $Z_0$ with survival function $V$. In each ordinary component use an independent copy of the integer strip width

\[
 K=\min(T,\lceil Z_0\rceil).
\]

The law on integers is finite. For integer $0\le x<T$ its survival function is $V(x)$. For $x\ge T$ it is zero. Use this truncated survival in the ordinary label estimate (3), with the same rejection rule at depths below $K+2$. Since all $c_e\ge 2$, every width is at least $2m$. For $0<y\le x$,

\[
 V(y)\le (x/y)^{1/d}V(x),\qquad
 V(T)\le (145m/T)^{1/d}\le \xi .
\]

Consequently $\mathbb E K\le 1+\tfrac{d}{d-1}TV(T)\le2\xi T$. This is the only width moment needed above the boundary. More generally $\mathbb E[K\mathbf 1_{K\le r}]\le 1+\tfrac{d}{d-1}r V(r)$ for $1\le r\le T$. For $r\ge U$ the right side is at most $2rV(r)$.

Call an edge standard complementary if it is a regular mobile edge with neither end in a window or in the arrays used for rank exchanges. Put $e_0'=$ the number of these edges divided by $H$ and $R=\lceil\omega H\rceil$. Take

\[
 \lambda=(1-\delta)e_0'\big(1-(R+1)^{-2}\big),\qquad
 F(h)=(1-\lambda)V(h)+\lambda V(h/2).
\]

Here $0\le\lambda\le1$ by the regular edge count in V6 Section 5. Keep all contacts as a second class. The remaining mobile edges will be called exceptional. The only numerical sparsity needed for those edges in the calculation below is that their number is at most $10^{-12}H$. After the thinning above the total mobile degree at vertices used for trades is at most $10 P^{-3}H$. At windows the incident count is at most $4P^{1/4}\tau H$. Together these cost fewer than $P^{-2}H$ edges.

For $U\le h<T$ let $r_h=1-L_h$ be the residual after ordinary corrections and the factor $1-\delta$, before screening. We claim

\[
 r_h\ge F(h),\quad r_h=1\ \text{if }h\le m,\qquad
 \sum_{U\le h\le r}(r_h-F(h))
 \le 10^7(\delta r+\omega H)+10^4\epsilon_X rV(r)
 \quad (U\le r<T), \tag{B}
\]

where $\epsilon_X$ is the exceptional edge count divided by $H$. A prefix up to $T-1$ can be bounded by the same formula evaluated at $T$.

\textbf{Proof of (B).} Before the corrections let $M_h$ be the raw demand at length $M-h$. It includes the pending exterior edges, whose laws are unchanged. The signed subtraction on internal edges has zero marginal there. By the point estimates of V6 Section 5, $(1-\delta)M_h\le1$, and the total deficiency from one in any such prefix is at most $10^6(\delta r+\omega H)$. This uses the lower point estimate down to $4R$ from the top and the old bounds on $1/R$ and $1-\beta$.

For $h\ge m$, a standard complementary edge has probability between

\[
 \frac{1-(R+1)^{-2}}{H}
 \quad\text{and}\quad
 \frac{1+(R+1)^{-2}}{H}
\]

of this raw absolute length. Indeed its signed length is $2J-M+e_v-e_w$, where $J$ is uniform on $0,\ldots,M$. For either sign the equation determines a legal $J$ exactly for one parity of $e_v-e_w$. The parity bias is at most $(R+1)^{-2}$ since the noises are independent integers uniform on $0,\ldots,R$. Each such edge is independent of the common width of its component. Exchange choices elsewhere do not condition the original rank at this edge. Thus, writing $C_h$ for the reduced raw standard complementary mass, $\lambda\le C_h\le\lambda+4/(R+1)^2$ for $h\ge m$.

For any raw mobile edge at this length the two oriented end depths sum to $h$. Thus it cannot remain if $K>h/2$. A contact has mobile depth $h-c$ with site shift $c\ge-1$, so it cannot remain if $K>h$. All fresh choices are in the middle third and produce no length in this range. The same applies to a restored pending leaf. It follows that

\[
 L_h\le (1-\delta)M_h(1-V(h))-C_h\big(V(h/2)-V(h)\big).
\]

For nonintegral $h/2$ the smaller of the two integer depths is at most $\lfloor h/2\rfloor$, so the displayed inequality uses a lower bound on the rejection probability. For $h<m$ the two survival values are one and the length cannot occur. These statements give the lower bound on $r_h$.

For an upper bound first use the regular prefix deficiency above and charge the extra $4/(R+1)^2$ per length for $C_h$. It remains to bound losses beyond these baseline rejections. A standard complementary edge has both raw depths within $2R$ of $h/2$ since the sum of the raw labels differs from $M$ by at most $2R$. A contact has mobile depth at least $h-\omega^2 H-1$. Extend $V$ to be one for negative arguments. The remaining rejection probabilities are bounded by

\[
 V(h/2-2R-4)-V(h/2),\qquad
 V(h-\lceil\omega^2H\rceil-4)-V(h)
\]

respectively, allowing for rounding the width and for the two extra positions. At a contact the other depth is far outside the rejected strips. Multiply by reduced point loads at most one and sum by telescoping. The first bound contributes at most $4R+8$ and the second at most $\lceil\omega^2H\rceil+4$.

An exceptional edge can contribute extra strip loss only with $K\le h\le r$. At either endpoint use the uniform atom bound for the raw ranks as in V6 Section 5. The probability of a legal label in the two rejected strips is at most $100(K+3)/H$. Overflow is charged separately. Summing gives at most $10^4\epsilon_X rV(r)$ by the truncated moment bound. This argument does not require independence of the two endpoint ranks. If a pending leaf is restored its single edge is charged to the affected parent as in V6 Section 5.

All other losses are the non-width losses in the proof of (4). At fixed ranks a fresh predecessor creates a forbidden difference with probability at most $20$ times the forbidden fraction. At an unchanged predecessor use the raw difference bound. Fixed labels hit by a raw long edge are in the two strips of depth $r+2$ or in overflow, costing at most $10^5(\omega H+r/L)$ by the same incidence count, charging the seed exceptions to $\omega H$. A zero or nonpositive contact, overflow and fixed lengths are included as in that proof. The budget $10^7(\delta r+\omega H)$ includes these terms, the original prefix deficiency and both telescoping errors. This proves (B).

For prefixes of size $r\ge T$, the unrepaired ordinary deficit count and the pending parent correction use the original argument with $\mathbb E K\le2\xi T$. Their bounds can be taken as $10^8(\delta r+\omega H+\xi T)$, before the screening and rounding costs.

\subsection{The matching branching profile}

Keep $\sigma=10^{-12}$, $\varepsilon=10^{-7}$ and the independent noises of the original profile. On $0\le t<T/256$ give a branching placement base measure

\[
 \frac{1-\varepsilon}{A}
 \big((1-\lambda)g(t)+\lambda g(t/2)\big)\,dt.
\]

Orient its bipartition fairly and independently and put each vertex at depth

\[
 \left\lfloor U/2+a_v t+(t+U)V_v\right\rfloor,
 \qquad V_v\text{ independent uniform on }[0,\sigma].
\]

All deficits are in $[U,T)$ by $\max c_e\le145$ and $m\ge10^{14}U$. Before deleting internal coincidences the label mass at depth $x$ on either side is at most

\[
 \frac{(1-\varepsilon)(1+10^{-9})}{A}
       \sum_v\frac{g(x/(2a_v))}{2a_v}
 \le .99965 V(x).
\]

To see this, for a fixed noise the inverse depth derivative is at most $1/a_v$. At any contributing $t$, $g(t/2)\le(1+10^{-9})g(x/(2a_v))$. This is immediate below the cutoff and otherwise follows from $x/(2a_v)>m$, $U/m\le10^{-14}$ and $V_v\le10^{-12}$. Also $g(t)\le g(t/2)$. Now apply (A).

Write $p_h$ for the length mass at deficit $h$. Then

\[
 p_h\le(1-\varepsilon/2)F(h),\qquad
 p_h\ge(1-2\varepsilon)F(h)-2\xi \tag{C}
\]

where the lower estimate is needed only for $h>U+2\sigma U+1$. For $h<m$ the $2\xi$ term is unnecessary. First take the floor after summation. With the two noises fixed, the real deficit on edge $e$ is $U+(t+U)\nu+c_e t$ with $0\le\nu\le2\sigma$. In the cell for $h$ the reciprocal derivative is between $(1-\sigma)/c_e$ and $1/c_e$. With $f(t)=(1-\lambda)g(t)+\lambda g(t/2)$, the integrand factor is between $f(h/c_e)$ and $(1+10^{-9})f(h/c_e)$, using $t\le h/c_e$ and the same inverse comparison. The cell is full above the initial exception if one first permits all $t\ge0$. The cut at $T/256$ loses at most $\xi$ per length, since $g(t/2)\le(512m/T)^{1/d}\le\xi$ on the removed range. No lost cell is below $m$. The sum over the normalized edge contributions is $F(h)$.

To switch to the sum of the two floors, the fixed-$t$ discrepancy for one edge is at most $10/(\sigma^2(t+U)^2)$ as in V6 Section 6. A discrepancy requires a possible real deficit in $[h,h+2]$. Thus $t+U\ge h/146$ and $f(t)\le2f(h/c_e)$ there. Integrating the bound and using $c_e\le145$ costs at most

\[
 \frac{20\cdot146\cdot145}{\sigma^2 h}F(h)
 <10^{-9}F(h)
\]

at the stated value of $U$. This proves (C). All laws on the actual finite sets of positions are finite after integrating over $t$.

\subsection{Isolated edges and trimming}

Give an isolated edge the remaining mass $r_h-p_h$, which is nonnegative by (B) and (C), except for the initial omissions as in V6. Use the same uniform split $.4h\le x\le .6h$. At a depth $x$, contributing deficits lie in $[5x/3,5x/2]$, and each coefficient is at most $4/x$. There are at most $x$ such integers whenever the list is nonempty. For $x\ge m/10$ apply (B) at $r=\min(\lfloor3x\rfloor,T)$, using $rV(r)\le3xV(x)$ when $x\le r$. Since $F(h)\le V(h/2)\le2V(x)$ for these deficits, the isolated load on one side is at most

\[
 4\big(4\varepsilon+3\cdot10^4\epsilon_X\big)V(x)
 +4\big(2\xi+3\cdot10^7\delta+10^7\omega H/x\big)
 < 10^{-5}V(x)+10^{10}\xi .
\]

For $x<m/10$, $r_h=F(h)=V(x)=1$ throughout the sum and the additive term can be dropped. The combined label load is below $.9997V(x)+10^{10}\xi$. Trim just isolated-edge mass to the old cap $(1-P^{-22})V(x)$. No trimming is needed for $x<m/10$, where the emergency allocation $10^{-4}$ still fits. For $h<r$ the trimming costs at most $2\cdot10^{10}\xi r$ since both depths of an affected edge are below $r$. The total is at most $2\cdot10^{10}\xi T$.

\section{A seed with only one sparse side}

This replaces the forest seed and its fixed-hit estimate in the basic construction (V6). The opening scan is due to Folz, Section 13.3. The seed uses a separate list of distinct leaf parents, three local degree tests and a correction to the small-scale fractional placement law. Apply the changes to the power-law distribution in Section 4. The required absolute bound in this note is $\log_{10}H\ge .99\cdot10^{18}$. This remains above the target $2^{65536}$.

\subsection{Interface}

Take
\[
 P=10^{8000},\qquad E_*=P^{-50001},\qquad U=10^{10000},
 \qquad Z=10^{95\cdot10^{12}},\qquad S_*=Z^{1/10}.
\]
Thus $Z<H^{10^{-4}}$ and $Z^2<H^{\gamma_0}$ since $2\log_{10}Z=1.9\cdot10^{14}<1.98\cdot10^{14}\le\gamma_0\log_{10}H$ for $\gamma_0=1/5000$. The only supply assumption here is at least $E_*n$ distinct leaf parents in the original tree. The leaf-window test gives this directly. In the path-window case a forest opening leaves at least $\eta n/2$ marked leaves of the required parent degrees before the tests. In particular it suffices that at least $10^{-1510}n$ leaves have parents of degree at most $P^{50000}$. No restriction is required on multiplicities in the reserve of short pieces. Use the V6 bulk grid with its current $G$, assuming $G<Z^{1/100}$, $Z^{100}<\delta T_0$, and all the other bulk and rounding conditions. These comparisons fit the forest schedule $G=2P^{8000}$, $\delta=P^{-1500}$, $T_0=\lfloor P^{-30500000}H\rfloor$. The step $2G$ is unchanged. On stars keep $G_{\rm star}=10^{30}$. On the many-path opening take $g=5000$ as the spacing of the additional right labels.

\subsection{Physical supply}

Set
\[
 h=10(G_{\rm star}+2)(U+2),\quad J=4\cdot10^6,\quad
 c=\frac{E_*}{100(h+1)^{J+10}},\quad B=\lceil1/c\rceil,
 \quad Q=10^7(B+1).
\]
Use a separate local sequence of cutoffs, with $Y_{-1}=1$. For $0\le i\le2$ put
\[
 C_i=\left\lceil 10^4(Y_{i-1}+1)^i/c\right\rceil,\qquad
 Y_i=\left\lceil 10^4 h(C_i+1)/c\right\rceil,\qquad d=Y_2+10 .
\]
In particular, none of these cutoffs replaces a cutoff used to select the window type. With $t=100U$ the following conservative bounds follow by decimal logarithms,
\[
 \log_{10}(1/c)<4.1\cdot10^{10},\quad
 \log_{10}Q<4.2\cdot10^{10},\quad
 \log_{10}d<4.2\cdot10^{11},\quad
 1000(tQ+h)(d+1)^2<Z^{1/100}.
\]
Indeed $h+10<10^{10032}$. A bound $b$ on $\log_{10}(Y_{i-1}+1)$ gives bounds $a=6+ib+4.1\cdot10^{10}$ and $6+10032+a+4.1\cdot10^{10}$ for the next two logarithms $\log_{10}(C_i+1)$ and $\log_{10}(Y_i+1)$. Also
\[
 \frac{cn}{4h(J+2)Q^2(d+1)^5}>100U .
\]
The logarithmic cost in the denominator, including $t/c$, is below $3\cdot10^{12}$. For the displayed supply schedule both $d$ and the seed cost are bounded by small powers of the original second cutoff $P^{2000000}$, respectively its 27th and 60th powers.

Mark one original leaf per distinct marked parent. At test $i$ delete all vertices of original degree above $Y_i$. If at least $cn$ marks lie outside components of order greater than $C_i$, lose at most $2(C_i+1)n/Y_i<cn/2$ marks to deleted parents and small components with two or more attachments, by contraction exactly as in V6. At least $cn/(2C_i)$ singly attached marked components of orders 2 through $C_i$ remain on at most $2n/Y_i$ suppliers. Some supplier has at least $cY_i/(4C_i)>h+1$ such components. Use the V6 separator star with $h$ limbs, avoiding a specified even vertex other than the center if necessary. Keep the limbs intact and exempt from cuts. Their total size is at most $h C_i$. If the center is the only even vertex, label zero there gives the required parity.

Otherwise intersect the three large-component forests. All first components are retained or lost whole. At least $(E_*-3c)n$ marked pairs are intact. Fewer than $cn/100$ vertices of the intersection are within ambient distance three of a vertex of degree above $Y_2$. On a shortest such path take the first step $j$ reaching a vertex of degree greater than $Y_{j-1}$. Its preceding edge leaves a large component of test $j-1$. Counting backwards gives at most
\[
 \sum_{i=0}^2 (Y_{i-1}+1)^i(n/C_i+2n/Y_i)<cn/100
\]
possible starts. Delete just through ambient distance two of the final high-degree set. All edges lost in the intersection lie inside the counted vertex set. Now delete a specified even vertex if present, of degree at most $Y_2$. Thus at most $2cn$ components and at least $(E_*-4c)n-1$ intact marked pairs remain. Original degrees within distance two of every remaining vertex are at most $d$.

If a vertex now has $h$ nonleaf neighbors use the V6 ordinary star, choosing a further vertex on each required arm within this forest. Both stars use the original star labeling with center zero and $G_{\rm star}$, so the extra $U+1$ labels have depth at least $G_{\rm star}U$. The old small-scale fixed-hit bound applies to both.

Otherwise charge each mark to the nearest branch along its leaf chain. A path component costs at most two marks, and a branch gets at most one direct mark and one per nonleaf arm. There are at least $E_*n/(2h)$ branches. Join consecutive branches, retaining isolated ones. The resulting forest has maximum degree at most $h$. Remove the at most $n/B$ edges whose original chains have more than $B$ edges. There are at most $3cn$ components. A maximal disjoint packing of paths on $J+2$ branches has at least $cn/(h(J+2))$ members. Otherwise deleting their vertices leaves at least $E_*n/(2h)-cn/h$ branches in at most $4cn$ components of diameter at most $J$, which together hold at most $4cn(h+1)^{J+1}$ vertices. The lifts are vertex-disjoint and have order at most $Q$.

Orient each lift so at least half of its $J$ internal branches lie in the first half, using a half that includes the middle vertex if needed. Begin at the first or second vertex, whichever puts more of these branches at even positions numbered from zero, and trim at most one final vertex for even order $2L'$. At least $J/4-5>900000$ branches remain at positive even positions strictly below $L'$, since trimming changes the half boundary by at most two vertices. Keep exactly $b'=900000$ such branches and choose a spare neighbor off the path at each of them in the retained forest. Acyclicity ensures that these are distinct. Pigeonhole by the resulting order $2L'$.

Consider the expanded candidates consisting of each path together with all its chosen spare neighbors. A vertex lies in at most $d+1$ of them, because the underlying paths are disjoint. Taking one expanded candidate excludes at most $2Q(d+1)^5$ at ambient distance at most four. Their radius-two neighborhoods intersect, and the paths of length at most two on either side of the intersection use degrees at most $d$. This gives $2Q(d+1)^4$ possible endpoint vertices, followed by the multiplicity factor. Thus we can take $t$ expanded candidates at mutual distance at least five. This argument needs only two bounded layers because the spare vertices are already in the retained forest.

\subsection{The opening scan}

Use exactly the scan of V6. For clarity, put the even path positions at successive left depths $0,\ldots,L't-1$. At current depth $x$ place its successor at the next available right depth $y$. Each occupied depth skipped requires a separate payment of $x+y$, advancing just $y$. At the available depth the path edge pays $x+y$. Stop there if $x$ is last. Otherwise pay $x+y+1$ by the continuation to the next left vertex, or separately at a path boundary, and advance both indices.

For a separate payment $j$, use an unused selected branch of left depth $u\le j/4$, placing its spare neighbor at right depth $j-u$. Keep separate targets mutually $g$-spaced. Write $A(j)$ for the count of earlier separate payments. As in V6, $A(j)\le10j/L'$. Indeed the first such payment is at $2L'-1$ and at every payment
\[
 y\le(j+A(j))/2\le .51j,\qquad j-A(j)\le(2L'-1)t,\qquad j\le3L't .
\]
For $2L'-1\le j<4L'$ all $b'$ selected branches in the first path have depth at most $j/4$, using integrality and position strictly below $L'$. For $j\ge4L'$ use the first $\lfloor j/(4L')\rfloor$ whole paths. In both cases there are at least $b'j/(8L')$ candidates, more than $(2g+2)10j/L'$ exclusions from spacing and previously used branches. Every target lies ahead of the scan. A skip through $j$ comes from a distinct earlier separate payment at deficit at most $.51j/(3/4)=.68j$. Each path boundary requires $2L'-1$ ordinary edges. Thus
\[
 A(j+1)\le (j+1)/(2L'-1)+A(\lfloor.8(j+1)\rfloor)\le10(j+1)/L'.
\]

At the stop $X=L't$, $Y=y$, $S_0=X+Y$, the paid range ends at $S_0-1$ and $S_0-A(S_0)=(2L'-1)t$. In particular $S_0\le3L't$. Pay $S_0$ through $S_0+U-1$ separately using branches on the first $2t/5$ paths. Their depths are below $j/4$ and there are $360000t$ choices against at most $(2g+2)(30t+U)$ exclusions. These targets exceed $Y$. Besides the last right endpoint at local depth zero, all seed labels in the remaining interval are mutually $g$-spaced on the right side. There are at most $31t$ of them. This one-sided property is essential below.

The exterior site assignment of V6 applies unchanged on $[Z,2Z]$. Each actual seed is a connected subset of an expanded candidate. With immediate neighbors included, the initial components are at distance at least three, so they are already closed under two earlier neighbors. The order, initial degree costs through the immediate neighbors, and seed depths all fit the $Z^{1/100}$ allowance. Exterior labels on the $2G$ grid may have parity offsets as in V6. One edge to a left seed vertex gives a short length at most $2Z$, and an edge to a right seed vertex gives a local deficit between $Z/2$ and $3Z$. At a step at most $6Z^{1/100}+10$ positions are excluded. The spare center in the boundary reserve still occupies local zero. When needed, reserve the parity leaf outside the seed, or avoid the prescribed even vertex as above. This costs at most one additional vertex deletion before the star test.

\subsection{A one-sided adjustment of the fractional law}

The bound $g=5000$ is too small for the previous deletion estimate on initial scales. In the path seed case partition the right depth integers into intervals of $g$ consecutive integers, and designate one blocked integer per interval. If it contains a separate seed target, designate that target. Otherwise designate any integer there. The additional endpoint at right depth zero is outside all supports. These artificial exclusions apply only to the construction of the early boundary distributions. They consume no label, menu or emergency allocation.

For each branching placement with $t'+U<S_*$, where $t'$ is the real base parameter, keep the orientation and base measure. Given $t'$, independently condition each \textbf{right} vertex depth to avoid the designated integers. Keep the left laws unchanged. For an isolated edge with $h<S_*$ split uniformly among the original choices whose right depth is not blocked. Always recompute the isolated-edge mass from the corrected branching demand. No true spike can occur in a row to which the restriction does not apply, since the minimum depth there is at least $S_*/3>Z^{1/100}$. In particular no extra fixed-hit cost is due to the separate targets. This works equally if the adjustment is made on whole dyadic scales $s<S_*$, in which case its support remains below $300S_*$.

Here are quantitative checks. With $\sigma=10^{-12}$, write $R=\sigma(t'+U)$. A right depth at fixed base is the floor of a uniform real variable on an interval of length $R$. Its mass on the designated integers differs from $1/g$ by at most $2/R$, by deleting the two end blocks of the real interval, using unit cells. The same argument applies to any initial segment of this real interval, with denominator still $R$. If $r,\widetilde r$ are the depth laws before and after conditioning then
\[
 \widetilde r_i\le1.000201\,r_i,\qquad
 \sup_j\left|\sum_{i\le j}(\widetilde r_i-r_i)\right|\le 5/R.
\]
Indeed a partial block's discrepancy from its length divided by $g$ is at most one. The left depth law is unimodal with sum of absolute first differences at most $2/R$. Each edge of the bipartite tree has exactly one right endpoint. Summation by parts therefore changes its mass at any prescribed deficit by at most $10/R^2$ at a fixed base. The atom bounds on any fixed pair of independent noises increase by less than a factor two.

All base densities in V6 and Section 4 are at most one. A contribution to $h$ requires $t'+U\ge h/146$. Thus the total pointwise change to the branching mass is bounded by
\[
 \frac{37\cdot10\cdot146}{\sigma^2h}<10^{-12}\qquad (h\ge U).
\]
Outside $h<300S_*$ this change vanishes. Throughout the affected range both the width and the deficit profile are exactly one, since $300S_*<T_0/10$. The original upper bound $1-\varepsilon/2$ for $\varepsilon=10^{-7}$ still ensures a nonnegative remainder. Outside the original initial exceptions its size is at most $2\varepsilon+10^{-12}$. The initial exceptions retain exactly the same allowance. Conditioning a uniform isolated-edge split increases its point probabilities by at most $1.000201$ by the same block count. In particular the bound $6/h$ is unchanged. At an affected depth $x<300S_*$, all deficits in $[5x/3,5x/2]$ are still in the flat part of the profile since $750S_*<T_0/10$. There are at most $x$ contributing integers of coefficient at most $4/x$, giving isolated-edge load below $10^{-6}$. By Section 4 the unconditioned short-tree load is at most $.99965$ there. Hence including the emergency allocation the total demand at any affected label is at most
\[
 1.000201\cdot .99965+10^{-6}+10^{-4}<.99996<1-P^{-22}.
\]
At unaffected depths use Section 4. The stricter $\varepsilon/2$ in (C) need not persist after conditioning. Its only use here is to keep the branching load below one. No additional trimming is necessary. The two-coordinate pair bounds remain $10^{40}/s$ since even $2\cdot76^2/\sigma^2<10^{40}$. The internal collision estimate still fits $10^{20}$ using one fresh independent depth of atom at most $1.000201/(\sigma s)$ and at most $76^2$ role pairs with score at most 37.

For the early scale matchings just omit the separate-target term from the fixed-hit estimate for the path seed. All ordinary grid and exterior charges are unchanged. On stars use the old fixed-hit estimate with $G_{\rm star}$, without any adjustment of the laws. In the first emergency range count the genuine seed labels in the strips by $2+2h/g$ in the path case. The remaining disjoint opposite pairs still number at least $.18h$. Only genuine seed labels matter for this count. At later ranges charge their total count to $Z^{1/100}$, as in V6. The tests use the same menus, and their union bounds and repair order do not require a new independence assumption.

\subsection{Scope}

This argument keeps the original emergency probability. It reduces the order cost of the seed to explicit powers of the working cutoffs. It does not by itself meet the target $2^{65536}$, whose decimal logarithm is below 20000. The large size of $U$, the required number of distinct parents and the degree cutoffs still matter at that order.

\section{Rounding when the rank is moderate}

Keep the row, score, availability, independence, trial participation and higher-load hypotheses of V6 Sections 7.1--7.3. Use the same family of at most $H^{101}$ score functions throughout. Replace four bounds as follows.

\[
 W\ge 10^4,\qquad H\ge W^{2400},\qquad
 \frac{a_{xy}}{p_xp_y}\le W^{-90},\qquad
 \sum_{y,z\ne x:\ y\sim z}
 \frac{a_{xy}a_{xz}}{p_x^2p_yp_z}\le W^{-60}.
\]

\textbf{Claim.} Except on an event of probability less than $.01$ in the availability experiment, an available matching achieves every target to within $3H/W$.

In particular at $H\ge 2^{65535}$ these abstract size conditions permit $W=10^8$. This gives no control on the rank or the requested accuracy for actual tree placements at that order.

\subsection{Exposure}

Use the reverse integration and centered moments of V6 Section 7.2. Here $W\le H^{1/2400}$ and $H\ge10^{9600}$. Thus $400WH^{.001}\le H^{.002}$. Including denominators costs at most $H^{.003j}$ for a meeting at $j$ exposed tokens before the joint-load bound is applied. At a pinned set of size $k\ge2$ the extra cost from all meetings remains below $H^{-(k-2)/5-.19}$. With no pins the cost of a meeting weighted by a score remains at most $H^{.01}$. Consequently the same 100th moment and union for $k\ge3$ costs at most $\sum_{k\ge3}2^{100}H^{2.1k-10(k-2)}<.001$. The 400th centered moment for the scores costs at most

\[
 H^{101}400!\,4^{400}(1000H)^{200}H^2(W/H)^{400}<.001
\]

after taking the union. For pairs use the smaller deviation $H^{-.04}$ in the centered 100th moment. The cost after taking the union is at most $100!\,4^{100}H^{4-9.5+4}<.001$. Raw pair loads are now bounded by
\[
 W^{-90}+H^{.002}(H^{-1/5}+H^{-.04})<W^{-75}.
\]

At a single pin the variance terms with multiple meetings cost at most $H^{-.18}$ and the mixed terms at most $2WH^{-.195}$ as before. Including the last hypothesis gives variance at most $2W^{-60}$. The expected total trim is at most $2000HW^{-30}$. The probability of losing more than $H/W$ from any score is at most $2000W^{-28}<.001$. This step takes the maximum score per row before using Markov.

\subsection{Conditional rounds}

Apply V6 Appendix A.1 with $K=r=B=W$, $\epsilon=1/W$. We still have
\[
 t=(8W^3)^{-1},\qquad R\le W^4,\qquad
 tR\le3\log W,\qquad d>W^{-10},\qquad p>W^{-30}.
\]
Indeed $\log W\le\sqrt W$ and $24\sqrt W+1<W$ in this range. Use
\[
 B_{2,i}=W^{-75}e^{4ti},\qquad
 B_{k,i}=H^{-(k-2)/10}e^{2kti}\quad(k\ge3).
\]
Then $B_{2,i}\le W^{-63}<p$ and
\[
 B_{k+1,i}/B_{k,i}\le W^{81}H^{-1/10}\le H^{-.065}.
\]
The worst ratio is the transition to triples. The same martingale as V6 Section 7.3, conditional on the survival of the specified tokens and on the preceding successful history, gives failure at most
\[
 \exp(-tB_{k,i}/(36 W^2 B_{k+1,i}))\le \exp(-H^{.05})
\]
since $288W^5\le H^{.015}$. At maximum rank the conditional load is deterministic. Before proceeding to the next round include also all the score tails from Appendix A. The two union bounds over all rounds are
\[
 RW H^{2W}e^{-H^{.05}}<.001,\qquad
 7H^{101}R\exp(-d^2H/(2000W^6))<.001 .
\]
For example $\log H<H^{.005}$ at $H\ge10^{9600}$ and the second exponent in magnitude exceeds $H^{.98}$. Successful rounds therefore exist. The gain and trim calculation in that appendix gives the last error $H/W$. This proves the claim.

\section{Verification at the common order}

Use $\gamma_0=1/5000$, $b=\lfloor H^{2\gamma_0}\rfloor$, $W=H^{1/500000}$ and $D=P^{8u}$. The $W$ here is the rounding parameter. In all three rows of the opening schedule,
\[
 \log_{10}D\le1.952\cdot10^{12},\qquad W\ge D,\qquad
 D>3k_0,\qquad z^{-2}\le W^{3/4}.
\]
Indeed $\log_{10}W\ge1.98\cdot10^{12}$. In the forest $u_F-60000-A=440000$, which covers the strip cutoff below $\alpha H$. The estimates below replace the common $W^{1/100}$ comparison of V6 Section 7.4. In particular we use $Z^2<H^{\gamma_0}$ for the grid and charge actual fixed entries separately, allowing $Z>W$. The earlier condition $D>3k_0/z^2$ only served a degree search that V6 eliminated.

\subsection{Tree placements}

The grid proof of V6 Section 3 gives head shifts at most $H^{1.4\gamma_0}$ and medium shifts at most $H^{13\gamma_0}$, including $O(b)$ forbidden grid positions per earlier medium. Use the initial cost estimate of the seed proof. The medium shifts are mutually at distance at least $100b$. At a supplier switch the two contributing terms are bounded by $1000L^3(i+1)$ and, only with an eligible heavy supplier, $H^{13\gamma_0}$. The previous allocations absorb the first because $y\ge(i-1)L^{20}/3$ for $i\ge2$. The first allocation absorbs the second since it then has size at least $H^{1/10}/3$. Thus the cumulative gaps cost at most $y/L^{10}$. Here $13\gamma_0=.0026$ and $L^{10}<H^{.001}$.

Use V6 Section 7.4 for joint loads. For $s$ specified numerical requests the rank $r'$ satisfies $3r'\ge s+1$ by the pinned forest argument, including after contracting pending paths. In a regular row one index fixes the component. The bound before summing over components is $W^{10s}H^{-r'}$. Indeed there are at most $10^3(k_0+1)^2$ choices of roles per request, at most $2^{2s}$ local window choices and $2^s$ signs. Each of at most $2s$ variables costs $100/(\omega\tau)$ in the atom estimate after taking out $H^{-1}$. The product including a factor two for the number of components is below $P^{(18u+30)s}<W^{10s}$. For the main boundary $10^5H/(\sigma m)$ and $H/(10T)$ are each below $W$. Thus $W^{20k}=H^{.00004k}$ covers all coefficients for $k$ tokens. Since $r'-1\ge(k-2)/3$ without an index and $r'\ge k/3$ with one, every $k\ge3$ load is at most $H^{-(k-2)/5}$. The unrelated pairs have rank two or specify an index and one numerical constraint. The private bound $10^6q/M$ suffices even for six tokens. The internal collision score $W^{30}$ is below $z^2H$.

For two requests at a single unbundled contact the one-block bound is $40H^{-\gamma_0}$ as in V6 Section 7.5. Both the normalized pair and the exceptional covariance sum are at most
\[
 10^{24}P^{120}H^{-\gamma_0}<W^{-90}.
\]
The packet changes do not enlarge the affine support maps. In particular $10^{25}(b+1)^2<H^{.001}$. Drop the rare tokens below probability $H^{-.001}$ and rows with intersecting trials. The cost relative to $H$ is at most
\[
 W\left[10^8(b+1)(H^{-.001}+H^{.001-.2})+10^{23}H^{-\gamma_0}\right]<z^2.
\]
Here $2\gamma_0=.0004$ and $Wz^{-2}\le W^{7/4}$. Crossing head uses cost at most $10D(H/b+1)(1+H^{1.4\gamma_0})<z^2H$. Evaluate all debits before deleting these rows. The ordinary and private matchings each incur error $3H/W<z^2H$ after screening, so the total score error in each problem stays below $10zH$ apart from separately charged fixed boundary hits. The count and list concentration exponents exceed $H^{.9}$ since even $10^6H$ trials of influence $10^{15}(b+1)^2 H^{j-1}$ suffice at deviations $\min(z,P^{-630})H^j$.

\subsection{Joint completion}

Use the same realization for both matchings and every list. Set pending path ends first. Preserve a degree-two mobile vertex immediately outside either end of each candidate path window. Two windows may share a spacer. A vertex adjacent to a pending end thus has degree two. Root the remaining mobile components after setting those ends. All other vertices have at most a predecessor and one site. Complete paths that are not pending create no extra compulsory positions. An omitted degree-two fragment can be finished in arbitrary order.

In a forest opening with path windows the anchor pairs and packet positions are away from boundary labels. Supplied-label roles near the ends use only single-position offers, and all boundary lengths exceed $.8M$. This preserves the independent singleton trials for the very small scales. With leaf windows the forest restriction on window contacts gives the same independence. The emergency, individual and main colors remain disjoint. The power-law strip controls the charge above $T$ by $\mathbb E K\le2\delta T$. Below $T$ the additive boundary error costs at most $2\cdot10^{10}\delta r$ in a prefix of width $r$, vanishing in the initial range specified in the boundary calculation. Include early scale losses and fixed hits as in the seed argument.

First repair the initial range using the chosen opening type. For either supplier opening the offers give $pQ$ choices with $p=P^{-160}$ and $Q=S/(100L)$, and $\omega H<\delta\lfloor Q/100\rfloor$. A repaired copy edge uses a free child at the corresponding root even when the reserve consists of path windows. In a forest opening use the spare short-tree indices. Beyond these ranges apply the leaf or path lists according to the window type. All later costs of V6 Section 8 are at most $10^{15}(\delta h+\omega H)$ per long-length list and $10^{15}\delta H$ per greedy list, within the available margins. For path windows $P^{-30}H$ expected anchors suffice by $10^{12}\delta<P^{-30}/100$. For leaf windows the parent prefixes apply without loss of contacts in the forest.

Grow missed components and partially used regions as in V6. With leaf windows protect an even-degree vertex or component according to V6 Section 3. With path windows always keep one unassigned leaf, also with a forest opening. A choice outside the seed, buffers and paid openings exists by the incidence bounds. Remove this leaf alone from regular placement and spend it last for the required parity of the odd-degree sum. Each pending path interior has degree two. The counts and parity of V6 Section 8 therefore give precisely the final edits in F Lemma 4.2, and each spent site label is absent from the final supplied set. The necessary forest scale comparisons are $S_*\ge P^{10^8}=\kappa^{-250000}$, $750S_*<m/10$ and $Z^{100}<\delta m$. Thus V6 Section 6 applies with rank 44 on the smallest scales, using the adjusted atom estimates above. In V6 Section 8 use
\[
 10\kappa r+\min(6\kappa_*r,2\kappa_* S_*)+3\sigma U+4
\]
for the individual omissions, where $\kappa=P^{-400}$ and $\kappa_*=10^{-13}$. Below $m/10$ the doubled earlier loss stays below $10^{-10}h$ for $h\ge U$, including $100zH$ only from $m/10^6$ on. Above $m/10$ the term $4\kappa_*S_*+6\sigma U+8$ is below $\delta h$. The entire $10\kappa m/100$ charge is below $\delta T$ since $T/m=1024P^{60000}$. The fixed-entry cost for main boundary rows is below $70(10vn+10Z^2)<zH$. The other comparisons of the three repair ranges in V6 follow from these bounds.

The total failure allowance is at most $.08$ by the same union bound. This completes the argument at the stated order, subject to the cited inputs.

\paragraph{Distance from height five.}
At $n=E_5$ the present choice of $P$ gives $\tau H\le 10^{-80000}2^{65536}<1$, so even the first window count is zero. Independently, the forest needs $m\ge 10^{14}U$ and $Z^{100}<\delta m$. Both fail with this schedule. Even an exact matching oracle for the same rows would leave these problems. The abstract rounding result of Section 6 at $W=10^8$ has error $3H/10^8$, whereas the present application asks for an error below $z^2H$. A smaller rank alone would therefore be insufficient. Even leaving $u$ and $P$ variable, the combination $P^{8u}\le W$ and $W^{2400}\le H$ forces
\[
 u\log_{10}P\le\frac{\log_{10}H}{19200}<1.028
\]
at this target. This last constraint uses only the relaxed rounding criterion and the current choice of rank bound. It is specific to this construction and gives no lower bound on the threshold for gracefulness.

\proofpart{L}{Local matching and the opening}
\section*{Scope}
A graceful labeling of a tree of order $n$ uses the labels $0,\ldots,n-1$ once each and realizes each difference $1,\ldots,n-1$ exactly once. The local matching criterion in Section 1 and the physical seed in Section 2 can be read independently. The final application is a modification of Parts V6 and V5.

\begin{mainthm}With the inputs specified below, the construction gives a graceful labeling for every tree of order $n\ge10^{10^{13}}$.\end{mainthm}

V5 and V6 refer to the preceding parts. We keep V5 Section 1, including its use of Liu \cite{Liu}, Folz \cite{F}, Long \cite{T} and the earlier article \cite{V}. We use the corrected pruning count of V6. We retain the construction of V5 Sections 2--4 and its cited inputs except where changed here. Sections 1 and 2 below replace V5 Sections 5 and 6. Section 3 reduces the supply and switch costs and Section 4 checks the joint application. As in V5 the underlying construction draws on Younso \cite{Y}. The exposition uses $H$ for the working order and $P=10^{6500}$ in the general application. All physical choices precede the random menus.

\section{Rounding by local rates}

A token is a vertex of a finite hypergraph. A row is a nonempty edge, with parallel rows allowed. We use nonnegative weights and nonnegative scores $c$ of target $C_0=\sum_e w_e c_e$.

\subsection{A criterion using only local overlaps}

Test the full load at each token. An additional test $i$ specifies a nonempty set $S_i$ and any fixed subfamily $\mathcal F_i$ of the real rows containing $S_i$. Write $k_i=|S_i|$, $L_i=\sum_{e\in\mathcal F_i}w_e$. Choose $T>0$ and barriers $A_i e^{(k_i-1)t}$ on $[0,T]$, with $A_i=1$ for the full single-token tests. Require $\Delta_i=A_i-L_i(0)>0$. Call weights admissible at $t$ if all loads are at most the barriers. Pad to full load one with a zero-score dummy singleton per token. Tests count real rows only. Sums over $f$ include padding. Take a deterministic majorant valid for all admissible weights.
\[
 \sum_{f:\ f\cap S_i=\varnothing}w_f
 \left(\sum_{\substack{e\in\mathcal F_i\\e\cap f\ne\varnothing}}w_e\right)^2
 \le Q_i(t),\qquad
 V_i=\int_0^T e^{-2(k_i-1)t} Q_i(t)\,dt.
 \tag{L1}
\]
For a score define $D_c(f)=c_f+\sum_{x\in f}\max_{e\ni x}c_e$,
$b_c=\max_f D_c(f)$ and $V_c=T\sum_x\max_{f\ni x}D_c(f)^2$.

\textbf{Local criterion.} If positive $a_c$ satisfy
\[
 \sum_i\exp\!\left(-\frac{\Delta_i^2}{2V_i}\right)
 +3\sum_c\exp\!\left(-\frac{a_c^2}{4(V_c+b_ca_c)}\right)<1,
 \tag{L2}
\]
there is a single matching with every error at most $e^{-T}C_0+2a_c$. Zero denominators give zero summands. No rank parameter appears in (L1)--(L2). Large rows can still be costly through overlaps and score influences.

\begin{proof}
Each live row $f$ rings at instantaneous rate $w_f$. Accept a ringing real row and delete all tokens of the ringing row together with every row meeting it. Between rings let
\[
 U_e=\sum_{f:\ f\cap e\ne\varnothing}w_f,\qquad
 w'_e=(U_e-1)w_e
\]
on real rows, continuously recomputing padding. Stop at $T$ or first barrier contact. The differential equations are locally Lipschitz with bounded rates on this region. Generate the next ring by integrating the total rate to an independent mean-one exponential and drawing the identity proportionally to the rates then. There are at most as many rings as tokens. Deleted tokens may be ignored in (L1) since adding dummy singletons there has no effect.

For clarity, a process of velocity $v$ and jumps $j_f$ at rates $w_f$ has drift $v+\sum_f w_fj_f$. With nonpositive drift and downward jumps exponentiate its displacement at parameter $\lambda>0$, subtracting $(\lambda^2/2)\int\sum_f w_fj_f^2$ in the exponent. The expectation stays at most one. Indeed its conditional first-order rate of change is nonpositive by $e^z\le1+z+z^2/2$ for $z\le0$. Integration gives the assertion since all rates, velocities and jump counts are bounded, using zero rates and velocity after stopping. Thus at integrated square bound $V$ an upper deviation $a$ costs $\exp(-a^2/(2V))$ by $\lambda=a/V$. For jumps of either sign bounded by $b$ in absolute value use $e^z\le1+z+z^2$ on $[-1,1]$, compensator $\lambda^2\int\sum_f w_fj_f^2$ and $\lambda=a/(2(V+ba))$. This gives $\exp(-a^2/(4(V+ba)))$ per direction of zero drift.

Follow $e^{-(k_i-1)t}L_i$ while its tokens live, freezing at its left limit if any is killed. Such a killing ring has jump zero in this auxiliary process. For every $e\in\mathcal F_i$ the hazard removed by freezing is precisely the rate of rows hitting $S_i$, at most $k_i$ by padding. The drift contribution after discounting is nonpositive. All remaining jumps are downward and (L1) bounds their integrated square rates. First contact of barrier $i$ forces displacement $\Delta_i$. This proves the first sum of (L2) without conditioning on survival to any future time.

Write $G$ for accepted score and $C$ for the live target. On a ring at $f$ the target loses $\sum_{e:\,e\cap f\ne\varnothing}w_ec_e\le D_c(f)-c_f$. The drift of $C$ is $-C$ by exact hazard cancellation, and that of $G$ is $C$. Apply both tails to $C+G$ and the upper tail to $e^{t-T}C$. The bounds $b_c,V_c$ suffice since $\sum_f w_f D_c(f)^2\le\sum_x\max_{f\ni x} D_c(f)^2$. On joint success all barriers hold to $T$ and
\[
 |C(T)+G(T)-C_0|\le a_c,\qquad C(T)\le e^{-T}C_0+a_c.
\]
The accepted rows are disjoint.
\end{proof}

\subsection{Exceptional contacts in a row}

Mark certain pairs of tokens separately in each row, with no token in two marks of that row. A pair can be marked in some rows and unmarked in others. In the tree application a mark is an unbundled contact and the corresponding label or anchor. Each mobile vertex has at most one contact and repeated tokens have already been screened out.

Take $H\ge10^{10000}$ and $10^8\le W\le H^{1/50}$. Allow $1000H$ available tokens and $H^{101}$ scores of targets at most $2000H$. The size of every row and every score value are at most $W$. For a deterministic fractional matching of single loads at most one put
\[
 d=\frac{10^{-21}}{W^3\log H},\qquad s=H^{-.11},\qquad
 A_k=H^{-.16-.09(k-3)}\quad(k\ge3).
\]
Here $\log$ is natural. Assume marked pair loads at most $d/2$, unmarked pair loads at most $s/2$, and all $k$-loads for $k\ge3$ at most $A_k/2$.

\textbf{Deterministic conclusion.} One matching has error less than $H/W$ on every score.

\begin{proof}
Multiply weights by $1-10^{-4}/W$. Take $e^T=10^4W$, $a_c=H/(5W)$, and separate pair tests with barriers $de^t,se^t$. Use full tests with barriers $A_ke^{(k-1)t}$ for $3\le k\le W$. For test $i$ put $b_x=\sum_{e\in\mathcal F_i:\,x\in e}w_e$ off $S_i$, zero on it. The left side of (L1) is at most
\[
 \sum_f w_f\left(\sum_{x\in f}b_x\right)^2
 \le 2\sum_x b_x^2+se^t\left(\sum_x b_x\right)^2.
 \tag{L3}
\]
The diagonal costs $\sum b_x^2$. For the marked off-diagonal use $2b_xb_y\le b_x^2+b_y^2$ and disjointness of marks in each row. This costs at most another $\sum b_x^2$, independently of row size. Unmarked occurrences give the last term. Also $\sum_x b_x\le W L_i$.

For a singleton the marked parts of the $b_x$ sum to at most one, and the unmarked parts to at most $W$. Thus $\sum_x b_x^2\le2e^t(d+Ws)$ and
\[
 V_i\le10^4W(4d+5W^2s)<10^{-15}W^{-2}/\log H .
\]
For each pair test with $A_i=d$ or $s$ we have $\max_x b_x\le A_3 e^{2t}$ and $d\ge s$. Hence
\[
 V_i/A_i^2\le10^4W(2W A_3/s+W^2s)<H^{-.009}.
\]
For $k\ge3$ use $\sum_f w_f(\sum_{x\in f}b_x)^2\le W\sum_x b_x^2$ by Cauchy and full loads. As $\max b_x\le A_{k+1}e^{kt}$,
\[
 V_i/A_i^2\le10^4W^3 H^{-.09}<H^{-.029}.
\]
At maximum rank the numerator is zero. Finally $b_c\le2W^2$ and $V_c\le4000HW^4 T$.

In (L2) the first sum is at most
\[
 1000H H^{-10^6}+2H^4 e^{-H^{.009}/8}+WH^{2W} e^{-H^{.029}/8}<.001
\]
and the second is at most $3H^{101}e^{-H^{.87}}<.001$, using $\log H\le H^{.001}$. Initial rescaling and terminal residual each cost at most $.2H/W$, and the two score deviations cost $.4H/W$.
\end{proof}

\subsection{Random availability}

Keep $H,W$ as above. Use the trial assumptions of V6 Section 7.1. There are at most $H^2$ possible tokens, at most $1000H$ available simultaneously. Token $x$ has indicator $I_x$ of expectation $p_x\ge H^{-.001}$ determined by specified independent trials. Write $x\sim y$ for intersecting sets of trials, including $x=y$. Each token has at most $H^{.001}$ neighbors including itself. No row uses two related tokens. There are at most $H^{101}$ scores of targets at most $1000H$, with row sizes and scores bounded by $W$. Write $w(S)$ for initial weight through $S$ and $a_{xy},u_{xy}$ for marked and unmarked pair loads. Require
\[
 w(\{x\})\le p_x,\qquad u_{xy}\le H^{-.2},\qquad
 w(S)\le H^{-.2(k-2)}\quad(k=|S|\ge3).
\]
Put $B_{xy}=a_{xy}/(p_xp_y)$ for $y\ne x$. Assume
\[
 B_{xy}\le d/10,\qquad
 \sum_{y,z\ne x:\,y\sim z}B_{xy}B_{xz}\le 10^{-16}W^{-4}.
 \tag{L4}
\]

\textbf{Conclusion.} With failure probability below $.01$ in the availability trials, one available matching attains every target with error at most $3H/W$.

\begin{proof}
Multiply each row weight by $\prod_{x\in e} I_x/p_x$. For a fixed set $S$ of pins let $Y_S$ denote a rescaled load omitting factors at the pins. We allow subfamilies of rows, including just the marked or unmarked occurrences through a pair. The expectation equals the initial subfamily weight. For scores take no pins and include the score multiplier.

We give the moment details to check the larger rank allowance. For a list of at most $q\le10^6$ rows through $S$ an exposed token outside $S$ is one related to an unpinned token of an earlier row. For fixed rows integrate in reverse order, bounding each exposed factor by $H^{.001}$. The others are independent within their row and of all earlier rows. This product estimate survives replacing any row's factors by one. In the resulting deterministic sum work backwards again. A step with $j\ge1$ exposed tokens costs at most
\[
 H^{.023j}\max_{|D|=j,\ D\cap S=\varnothing}w(S\cup D),
\]
since at most $q WH^{.001}$ tokens can be exposed. Include a further factor $W$ for scores. With no exposure use the initial subfamily weight or score target. For centered even moments only lists without isolated occurrences in the graph of unpinned overlaps contribute. Ordering each connected component from a root forces at least half the steps to have exposure. The combinatorial cost is at most $q!\,4^q$ including all orderings, choices of meeting steps and expansions of centered factors.

For $k=|S|\ge2$ all exposure costs together are at most $H^{-.2(k-2)-.176}$ by geometric summation. With $q=1200$, uncentered moments and the pinned factors $H^{.001k}$ give failure probability at most
\[
 H^4(4H^{-.064})^q+\sum_{k\ge3}H^{2k}(4H^{-.037-.109(k-3)})^q<.001
\]
for the unmarked pair and higher thresholds $s/2,A_k/2$. For marked pairs the centered moment gives deviations of $Y_S$ at most $H^{-.075}$ at total cost at most $H^4(4qH^{-.013})^q<.001$. The rescaled marked load is thus at most $d/10+H^{-.073}<d/2$. For scores a meeting costs at most $H^{.067}$ using $w(D)\le1$ for $j=1,2$. Failure of accuracy $H/W$ costs at most
\[
 H^{101}(4q)^q(1000H^{1.067})^{q/2}(W/H)^q<.001.
\]

For a pin $x$ the variable $L_x=Y_{\{x\}}/p_x$ is independent of $I_x$ with mean at most one. In its variance the two-row terms with at least two exposures on the second row cost at most
$H^{.002}\sum_{j\ge2}H^{.023j-.2(j-1)}<H^{-.151}$.
When there is one exposed token $z$ on the second row, choose a related token $y$ on the first. Bound the two factors by $1/(p_yp_z)$ and integrate the rest. This works even if $z$ meets several tokens. The marked-marked cost is at most the sum in (L4). All terms with an unmarked occurrence cost at most $2WH^{-.195}$, by summing its possible partners using $\sum_y w(\{x,y\})\le W$ over $y\ne x$. Thus $\operatorname{Var}L_x\le2\cdot10^{-16}W^{-4}$.

Trim each surviving row by the product over its tokens of $1/\max(1,L_x)$. Loads now fit. The weight lost is at most $\sum_x I_x(L_x-1)_+$, of expectation at most $2\cdot10^{-5}HW^{-2}$ since $\sum_xp_x\le1000H$. Multiply by $W$ and apply Markov once to bound the loss simultaneously on all scores by $H/W$ at failure cost below $.001$. All higher tests persist under trimming. The deterministic conclusion now gives the remaining $H/W$.
\end{proof}

\paragraph{An alternative local hypothesis.}
One may replace (L4) by
\[
 \max_{x,z}\sum_{y\ne x:\,y\sim z}B_{xy}
 \le10^{-60}W^{-3}H^{-.00002}.
 \tag{L5}
\]
This implies its pair part since $\log H\le10^5H^{.00002}$. For $L_x$ use the centered argument with $q=10^6$ instead of the variance bound. A meeting with one exposure costs at most $qW$ times the right side of (L5) plus $qWH^{-.197}$ for unmarked occurrences. Indeed, choose the earlier token in at most $qW$ ways and sum the normalized load through its possible partners. Multiple exposures cost at most $H^{-.151}$. The total meeting cost is below $2\cdot10^{-54}W^{-2}H^{-.00002}$, so failure of $L_x\le1+10^{-5}/W$ anywhere costs at most
\[
 H^2(4q\,10^5\sqrt{2\cdot10^{-54}})^q H^{-.00001q}<.001.
\]
Divide all rescaled weights by $1+10^{-5}/W$. This costs less than $H/W$ in each score, so the same conclusion follows.

\paragraph{More neighbors with a smaller rank bound.}
The conclusion under (L4) holds also with $10^8\le W\le H^{.0005}$, $p_x\ge H^{-.009}$ and at most $H^{.009}$ neighbors including the token. To verify this, retain the deterministic criterion. In the exposure proof $10^6WH^{.018}\le H^{.023}$, so the cost per new exposed token, including its inverse probability, is unchanged. The unmarked pair exponent gap $.064$ is now $.176-.018-.11=.048$. In the higher tests the gap becomes $.013+.101(k-3)$ since $.2(k-2)-.009k-.16-.09(k-3)=.013+.101(k-3)$. Both union bounds still hold with $q=1200$, even using $4\le H^{.0001}$. The marked deviation after including pinned denominators is at most $H^{-.057}<d/4$, and the centered score bound is unchanged. Multiple meetings in a single-pin variance cost at most
\[
 H^{.018}\sum_{j\ge2}H^{.023j-.2(j-1)}<H^{-.135}.
\]
The unmarked contribution with one meeting is bounded by $2WH^{-.155}$, allowing one neighbor count and four inverse probabilities. Their sum is below $10^{-16}W^{-4}$. The trimming argument is therefore the same.

\subsection{Independent colors on an individual scale}

The local rate argument admits a preliminary stage consisting of independent dummy deaths. This avoids paying the product of all inverse color probabilities without using an asymptotic matching result.

\textbf{Small-scale criterion.} Let $0<\kappa\le10^{-13}$ and
\[
 s\ge\max(10^{600},\kappa^{-40}).
\]
On at most $10^4s$ tokens take independent availability indicators of probabilities $p_x\ge10^{-8}\kappa$, and rows of size at most 44. Assume single loads at most $p_x$. Allow $110s+2$ scores in $[0,21]$ of targets at most $200s$ each. For $2\le k\le44$ suppose each $k$-load is at most
\[
 A_k/2,\qquad A_k=s^{-.20-.11(k-2)}.
\]
Except on an availability event of probability below $s^{-2}$, an available matching attains every target to within $.3\kappa s$.

\begin{proof}
Put $\theta=10^{-5}\kappa$, $\alpha=10^8/\kappa$, $\beta=1/\theta$, $a=\log\alpha$, $T=\log\beta$. First multiply real weights by $1-\theta$. For time $0\le t\le a$ give each token an independent unit-rate death clock up to $a_x=\log(1/p_x)$. Its survival to the end has exactly the prescribed law. On death remove incident rows without accepting them. Multiply surviving weights by
$\exp(m_e(t))$, where $m_S(t)=\sum_{x\in S}\min(t,a_x)$.
In this stage there are no matching rings. Follow with the local matching process for time $T$. For each set $S$ of size $1\le k\le44$ use the continuous barrier
\[
 B_S(t)=
 \begin{cases}
 A_S e^{m_S(t)} &\text{during preliminary time }t,\\
 A_S e^{m_S(a)+(k-1)t} &\text{during matching time }t,
 \end{cases}
 \quad
 A_S=\begin{cases}p_x&S=\{x\},\\ A_k&k\ge2.\end{cases}
\]
In particular the single barriers never exceed one and are identically one in the matching stage. Stop at the first barrier contact. As before freeze the load ratio $L_S/B_S$ just before a killing ring. Its drift in the preliminary stage is zero, since the growth due to the live clocks in $S$ cancels the logarithmic derivative of the barrier and the remaining growth compensates outside deaths. In the matching stage the drift is nonpositive by the local criterion.

Write $b_x=L_{S\cup\{x\}}$ for $x\notin S$ and zero otherwise. In the preliminary stage the squared jump rate of the ratio is at most $\sum_x b_x^2/B_S^2$, since each ring deletes one token. In the matching stage the same bound with factor 44 follows by Cauchy and padding. At both stages $\sum b_x\le44B_S$. For $k\ge2$ the ratio $\max b_x/B_S$ is at most $s^{-.11}e^t$ in preliminary time and $s^{-.11}\alpha e^t$ in matching time. For $k=1$ the corresponding bounds are $A_2\alpha e^t$ and $A_2\alpha^2e^t$, including the cost $p_x^{-1}$. Thus the integrated squared rates satisfy
\[
 V_1/\theta^2\le2000 A_2\alpha^2\beta^3
 \le 2\cdot10^{34}s^{-.075}<s^{-.017},\qquad
 V_k\le2000 s^{-.11}\alpha\beta\le2\cdot10^{16}s^{-.06}<s^{-.017}
 \quad(k\ge2).
\]
The initial gaps of the ratios are at least $\theta$ and $1/2$, respectively. The upper tails cost at most $s^{45}\exp(-s^{.017}/8)$ in all.

The live score has zero drift during preliminary time. Thus both score martingales of the local proof extend backwards over that time using $C$ and $e^{-T}C$ respectively. Jumps are below $10^3$ in absolute value, even in matching time, and integrated squared rates are bounded by $10^{10}s(a+T)\le10^{10}s\log s$. At deviation $\kappa s/10$ all score tails together cost at most $3(110s+2)e^{-s^{.92}}$ by $\log s\le s^{.006}$. Together with the barrier tails this is below $s^{-2}$. The initial rescaling and final residual each cost at most $200\theta s$. A set of availability indicators admitting no desired matching forces failure of the joint process. This proves the stated probability bound using only the marginal law of this scale.
\end{proof}

\paragraph{Verification for boundary placements.}
Use the six-edge star or the arms of lengths $10,10,1$. The scale inventories and atom bounds of V6 Section 6 and the one-sided correction suffice. Scores count paid lengths in a prefix and the full range has fewer than $200s$ lengths of demand at most one each. First delete repeated positions and colors of probability below $10^{-8}\kappa$. These cost at most $10^{20}$ and $21\cdot10^4s\,10^{-8}\kappa$ per score. The independent color law here is within each scale only.

For $k=2,3$ the pair bound $10^{40}/s$ suffices. It also suffices for all isolated-edge rows, which have size at most four. For a branching row with $j$ specified numerical positions the forms are depths and sums across tree edges. Changing signs on one side gives pinned coordinates and edge differences. On a part with a pin, $v$ vertices have rank $v$ and at most $2v-1$ requests. Without a pin the edges are independent. In particular rank $r$ satisfies $3r\ge j+1$. Fix the roles in at most $44^j$ ways. Given the base and orientation, choose $r$ pivot depths and condition on the others. The pivot values are determined if consistent. Their joint probability is at most $(2/(\sigma s))^r$ with $\sigma=10^{-12}$, by the independent noises even under the one-sided restriction. Integrate at most $s$ mass and include a further factor $1/(10s)$ for a specified physical index. There is at most one index. For $k\ge4$ this bounds the load by
\[
 10^{16k}s^{-(k-2)/3}<A_k/2.
\]
Indeed the exponent gap at $k=4$ already exceeds $.13$ at the smallest $s$ and increases with $k$. This verifies the criterion. With fixed entries costing at most $\kappa s/10$ as in the seed estimate, total error stays below $\kappa s$. The sum of the failure bounds over dyadic scales starting at $U\ge10^{600}$ is at most $2U^{-2}$. In the application below only the constant choice $\kappa=10^{-13}$ and $U=10^{600}$ is used.

\section{An initial segment at height five}

Here is a separate partial labeling theorem. We use it at two sets of parameters. In both, $N=n-1$, the original label interval is $[0,N]$, and a vertex at left or right depth $i$ has label $i$ or $N-i$, respectively. An edge with depths $x,y$ on opposite sides pays deficit $x+y$, that is, length $N-x-y$. Put
\[
 U=10^{600},\qquad t=100U,\qquad h_*=10(10^{30}+2)(U+2)<10^{632},
 \qquad g=1800.
\]
Write $E_*$ for the required fraction of distinct leaf parents in this section. The two columns describe separate applications.
\[
\begin{array}{c|cc}
 &\text{standalone}&\text{general application}\\ \hline
 n\text{ at least}&10^{13000}/E_*&10^{10^{13}}\\
 E_* &[10^{-6700},1]&P^{-7201}\\
 B_* &\lceil n/10^{680}\rceil&10^6/c\\
 S &10^{12120}/E_*&10^{47000000}\\
 Z &10^{12900}/E_*&10^{110000000}\\
 G &10^{40}&2P^{800}
\end{array}
\qquad c=10^{-10800}E_* .
\]
The local value of $\log_{10}(1/c)$ is at most $17500$ in the first column and equals $46817300$ in the second. In particular the first column applies at $2^{65536}$ for $E_*=10^{-6700}$.

\paragraph{Seed assertion.}
Suppose the tree has at least $E_*n$ distinct leaf parents. Either it has the separator construction below, or it admits the following partial labeling. There are $X,Y\ge0$ with $X+Y+U<S$ such that the initial labeled vertices occupy both end strips of widths $X,Y$, and their edges pay exactly the deficits
\[
                0,\ldots,X+Y+U-1
\]
once each. Within the remaining interval $[X,N-Y]$ these vertices occupy only the right endpoint and at most $t+U$ further right depths, at most one per consecutive $g$-cell among the latter as specified below. They can avoid a specified even vertex. Their exterior neighbors and the closure under two earlier neighbors together with the seed have order at most $S$. These additional vertices admit grid labels with no repeated labels or lengths, including prescribed parities. This extension may pay additional lengths. In the separator alternative we obtain the same complete segment of deficits, with a different disposition of the extra labels and with branches kept intact.

\subsection{One test for large branches}

If some vertex has $h_*+1$ directions into components of orders between 2 and $B_*$ after its deletion, take $h_*$ such components. Omit a direction containing the prescribed even vertex if necessary. This is the separator construction of V6 Section 3. Keep each chosen component exempt from cuts. Give the center zero and the first vertices of the arms right depths $0,\ldots,h_*-1$. For $0\le j\le U$ assign a further neighbor on arm $U-j$ left depth $h_*-U+2j$. These vertices are distinct since each component has order at least two. The deficits are exactly $0,\ldots,h_*+U$. Now $X=1,Y=h_*$, and the extra occupied left depths in local coordinates start beyond $10^{30}U$. Each component can be grown outward without including the exterior of the arms in the grid. If the center is the sole even vertex, zero there already has the required parity. The exempt components cost at most $h_*B_*$ vertices, below $10^{-37}n$ in the first column and below $S$ in the second. Contacts at the center outside these components remain ordinary. The only negative local shift is the center's $-1$.

Suppose the test fails. Count nonleaf neighbors in the original tree by $d_+(v)$. For every set $D$ of vertices,
\[
 \sum_{v\in D}d_+(v)\le (h_*+2)|D|+n/B_* .                 \tag{S1}
\]
Indeed root the tree. Vertices with descendant subtree of order above $B_*$ form a rooted subtree, if nonempty. Its leaves have disjoint descendant subtrees of order above $B_*$. Thus the sum of positive excesses of its child counts over one is at most $n/B_*$. At each vertex allow one parent direction, one large child direction and at most $h_*$ small nonleaf child directions. This proves (S1). In particular $d_+(v)<10^{681}$ in the standalone case.

Mark one leaf per original leaf parent. Remove all vertices of original degree above $Y_*=10^{700}/c$, together with one designated even vertex if one exists. Discard isolated vertices. Before discarding isolates at most $2n/Y_*+1$ vertices are removed. A nontrivial remaining component must attach through an original nonleaf unless nothing was removed. By (S1) there are at most
\[
 1+(h_*+2)(2n/Y_*+1)+n/B_* < cn/10
\]
such components. At most $2n/Y_*+1$ marked pairs are lost since the deleted vertices were nonleaves. A large collection of isolated leaves at one removed parent costs at most one mark.

If at least $4t$ vertices in the remaining forest have at least $10^5$ nonleaf neighbors there, root the components and take $t$ such vertices in a common depth class modulo four. At each take $k=99999$ nonleaf children with one further child apiece. The expanded stars are disjoint and nonadjacent by the depth classes and the unique parent rule. Apply the next scan. Otherwise delete all these fewer than $4t$ vertices and resulting isolates. Count new nontrivial components again by (S1), paying at most $(h_*+2)4t+n/B_*<cn/10$. At most $4t$ further marks are lost. The bounded case therefore starts with at least $E_*n/2$ intact marked pairs and at most $cn$ components. Both forests are induced on their retained vertices.

\subsection{Scanning many stars}

The centers are at right depths and the arms at left depths. Start with $x=y=0$ and maintain $x+y$ as the next deficit. If right depth $y$ is occupied, pay $x+y$ separately and increment $y$ alone. Otherwise place the next center at $y$ and its $k$ children at successive left depths $x$ through $x+k-1$. This pays $k$ consecutive deficits. Increase $x$ by $k$. Stop immediately if this was the last star. Otherwise pay $x+y$ separately and advance $y$ by one. A separate payment at $j$ uses a previously placed child of left depth $u\le j/4$ whose further child is unused. Place the latter at right depth $j-u$, keeping all such targets mutually $g$-spaced.

Let $A(j)$ count separate payments strictly before $j$ during the scan. We claim $A(j)\le 2j/k$. There are none before $k$. At a separate payment $y=A(j)$, so the target lies ahead. There are at least $j/4$ choices of $u$ before exclusions since $x=j-y$. Used children and spacing forbid at most $(2g+2)A(j)<j/4$. Each skip at or before $j$ accounts for a distinct earlier separate payment at deficit at most $4A(j)/3<.01j$. A star boundary uses $k$ preceding ordinary deficits. Thus, including the proposed payment,
\[
 A(j+1)\le(j+1)/k + A(\lfloor.01j\rfloor+1)\le2(j+1)/k .
\]
Ordinary steps preserve the bound, proving it by induction. In particular $j\le kt+2j/k$ during the scan, so the scan terminates.

At the stop $X=x=kt$, $Y=y=A(X+Y)<3t$. Complete deficits $X+Y$ through $X+Y+U-1$ separately. There are at least $kt/4$ choices before at most $(2g+2)(3t+U)$ exclusions. All new targets exceed $Y$. Below $Y$ every right depth is occupied, and $Y$ itself has the final center. Earlier skips consumed exactly one target each, leaving $t-1$ targets besides this endpoint before the final payments. This proves the assertion for the star scan.

\subsection{The bounded case}

Suppose the retained induced forest has at most $cn$ components, at least $E_* n/2$ intact marked leaf edges with distinct parents, and fewer than $h=10^5$ nonleaf neighbors at every vertex. These conditions concern the forest after the parity deletion, if any. Use
\[
 c=10^{-10800}E_*,\quad J=4286,\quad k=2140,\quad
 t=100U,\quad g=1800 .
\]
We require $cn>20t$, $0<E_*\le1$, $\log_{10}(1/c)\le10^9$ and even $U\ge10^{600}$. The packing itself has no degree cost from vertices outside the forest. The symbols $h$ and $k$ in this packing and scan are local.

Call vertices of forest degree at least three branches. Charge each marked leaf to the first branch along its chain. Path components cost at most two marks each. A branch receives at most one mark directly and at most one along each nonleaf arm, hence at most $h$ marks. Thus there are at least $E_* n/(3h)$ branches. On these vertices form a forest by joining successive branches along the chains between them. Its maximum degree is at most $h$ and it still has at most $cn$ components.

Take a maximal disjoint packing of paths on $J+2$ vertices in this last forest. Its size $p$ exceeds $10^{50}cn$. Indeed deleting these paths leaves at most $cn+h(J+2)p$ components of diameter at most $J$. Each lies within distance $J/2$ of a center, so has order below $2h^{J/2}$. For $p\le10^{50}cn$ the resulting upper bound
\[
 (J+2)p+2h^{J/2}\big(cn+h(J+2)p\big)<E_*n/(3h)
\]
is impossible. Lift each packed path back along its chains. These lifts are disjoint. At most $cn$ of them have more than $1/c$ vertices, by summing their orders.

Number positions from zero and select the parity containing at least half of the $J$ internal branches. Trim at most one vertex at each end to make both endpoints of the selected parity. Orient the resulting odd-order path so at least half the selected branches lie in its first half including the midpoint. Drop its last vertex. The remaining path has order $2L_i$. It has at least $k$ branches at positive even positions, of which at least 1000 have position strictly below $L_i$. Indeed before dropping the last vertex there were at least $2143$ selected branches and at most the two endpoints and the midpoint need be discounted. Keep $k$ of the branches including 1000 early ones and choose one spare neighbor off the path at each kept branch. They are distinct by acyclicity.

Group lengths into $L\le L_i<2L$, where $L=2140\cdot 2^b$, $b\ge0$ integral. There are fewer than $10^{10}$ bins. In the largest bin take paths whose original lifts are at mutual distance at least four. To see availability, root the retained forest and process the disjoint lifts by increasing depth of their top vertices. Any earlier lift within distance three must be reached via the parent of the present top vertex. Otherwise its top would be strictly deeper. All vertices on this route, including both ends on the lifts, are nonleaves. Thus there are at most $1+h+h^2$ possible earlier conflicting lifts. Greedy coloring by $2+h+h^2$ colors and taking a largest class gives more than $10^{28}cn$ paths. The expanded paths, including their spare neighbors, are now disjoint and nonadjacent. Inducedness ensures there is no additional edge in the original tree. On each expanded path only a connected subset will be used. Take any $t$ of them, for instance those minimizing the sum of original degrees on their expanded vertex sets. For this choice the sum is at most $2t/(10^{28}c)$ by disjointness.

\subsection{A scan with live targets}

Order the chosen paths by nondecreasing $L_i$. Write $X_i=\sum_{\ell\le i}L_\ell$, $X_0=0$ and $X=X_t$. Give their even positions successive left depths $0,\ldots,X-1$. A right depth $y$ is the original label $N-y$, so an edge across depths $x,y$ pays deficit $x+y$. We use the opening scan of Folz with a different choice of separate payments. A live target is a right depth already used by such a payment but not yet passed by the scan. Only live targets can interfere with new payments.

Start at $x=y=0$. At each left depth $x$, if $y$ is occupied, pay $j=x+y$ separately, increase $y$ by one and repeat. This is a skip. At the first free $y$ place the successor of the vertex at $x$ at that right depth, paying $x+y$. Stop here at $x=X-1$. Otherwise the next deficit is $x+y+1$. If the path continues, its next edge pays that deficit. If a new path begins, pay separately. Advance both indices by one. To describe the latter payment use the \emph{advanced} indices, so this path change has $x=X_i$, $j=x+y-1$, just before testing for skips. Every separate payment uses a fresh kept branch on a completed path, at left depth $u<.9x$, assigning its spare neighbor right depth $j-u$. Thus the target is strictly ahead of $y$, since $x\ge L\ge2140$. A skip replaces one live target by a new one and a path change adds one. In particular before the first path change there are no skips.

First bound the number of spent branches in any partial run obeying these rules. In the range $2^r L\le x<2^{r+1}L$, $r\ge0$, there are at most $2^{r+1}$ chains of successive live targets, each chain starting at a path change. Between two skips from the same chain in this range, $y$ increases by at least $.1\cdot 2^rL$, by the target rule at the earlier skip. If there are $a$ skips in this range then $y$ advances by at most $2^rL+a$. Consequently
\[
 a\le 2^{r+1}+\frac{20}L(2^r L+a),\qquad
 a\le\frac{22}{1-20/L}\,2^r<23\cdot2^r .
\]
Summing gives at most $46x/L$ skips up through depth $x$. This bound for every finite prefix rules out an infinite sequence of skips at one depth.

For $X_i\le x<X_{i+1}$, $1\le i<t$, there are at most $i$ live targets and at most
\[
 46x/L+i\le 93i+92
\]
used branches. The first $\lfloor .9i\rfloor$ whole paths give $2140\lfloor .9i\rfloor$ candidate branches, since their total half-length is at most $.9 X_i$ by the ordering. For $i=1$ use the 1000 early branches of the first path instead. Until $i=100$ require just that a new target differ from all live ones. This costs at most $i$ additional choices, and the supply above suffices. For $i\ge100$ partition the right depths into fixed consecutive blocks of $g$ integers, starting at zero. Require the block of the new target to be free of live targets. This costs at most $gi$ choices, since $u\mapsto j-u$ is injective. The strict inequality
\[
 2140\lfloor .9i\rfloor\ge1926i-2140>1800i+93i+92
\]
holds throughout. This proves inductively that every step works. The shorter early rule causes no difficulty. For $i<100$ we have $x<200L$ and $y\le x+46x/L$, hence every early target is below $410L$.

Write $Y$ for the last occupied right depth used by the ordinary scan, and $S_0=X+Y$. The last deficit paid is $S_0-1$. All right depths below $Y$ are occupied. Since $Y\ge X-1\ge Lt-1$, no early target is live any longer. Pay $S_0,\ldots,S_0+U-1$ separately from the first $\lfloor .9t\rfloor$ paths. These targets all exceed $Y$. Keeping their blocks clear of live or newly used targets costs at most $1800(t+U)$ choices, in addition to at most $93t+U$ used branches. The sum is less than $1926t-2140$. Thus the extra right positions, apart from the last endpoint at $Y$, number at most $t+U$ and meet each block at most once. The local blocks after subtracting $Y$ may start at any offset. There are no extra left positions. The assigned vertex count, each depth, and $S_0+U$ are all below $10t/c$, by $2X\le t/c$ and the skip bound. In particular the left and right ranges are disjoint.

\subsection{The exterior grid, including shared neighbors}

In the bounded case take the $t$ cheapest expanded paths from the stated class. The sum of original degrees is at most $2t/(10^{28}c)$. For stars the sum is at most $(2k+1)tY_*$. Both sums are below $S/10$, and the assigned counts, depths and $X+Y+U$ are below $S/10$. Insert all immediate exterior neighbors, then close the union under vertices with at least two neighbors already inserted. Acyclicity bounds the number of additions in the closure by the size before closure, by counting two edges per addition. The total order is below $S$.

Now label all the added vertices, in any order, from the original-coordinate grid of step $2G$ in $[Z,2Z]$, retiring an entire grid point when either parity offset zero or one is used. Include only points where both offsets fit. If $d$ neighbors are already labeled, earlier grid points and coincidences with earlier lengths exclude at most $S+2dS$ choices. Two new lengths can agree only at a midpoint, excluding at most $d^2$ more. This argument allows several earlier seed neighbors and edges between added vertices. Every previously labeled original leaf already has its unique neighbor labeled, since a seed component is nontrivial, added leaves are exterior neighbors and closure never adds a leaf. Thus $d\le\min(S,d_+(v))$. In the first column
\[
  S+2dS+d^2\le 4S\,10^{681}<Z/(3G)
\]
by (S1), and in the second $4S^2<Z/(3G)$. There are more available grid positions before exclusions than these bounds. This proves the claimed extension.

A grid edge to the right strip has local deficit $p+y-X-Y$ between $Z/2$ and $3Z$ for grid label $p$ and right depth $y$. Edges to the left strip or between grid sites have length at most $2Z$. The two strips and grid are disjoint since $10Z<n$ in both columns. All seed-to-exterior edges have now been paid. Further cuts and grid placement in the general construction need account for fewer than $S$ initial vertices and $S$ initial edges. The degree of a grid vertex, even a head, is charged only on its edges to other fixed vertices. All its remaining contacts stay in the ordinary edge count. The parity choice on an exterior vertex may be deferred until the site set has been determined, as in V6. The closure proof uses no grid labels to choose the sites.

This concludes the standalone assertion. Its grid need not obey the small-shift hypotheses of the later matching theorem. In what follows we use only the general column. In particular $Z^2<H^{\gamma_0}$ and $S<P^{-10^6}H$ there. The separator uses the same grid for later sites with no initial exterior charge, and retains the special treatment of its arms in V6.

\subsection{One-sided conditioning for both constructions}

Use the following correction to the forest profile of the preceding part. We need only the extra right positions above local depth zero, at most one per block of $g=1800$ consecutive integers for a fixed offset. Partition the integer line using this offset. In each block designate its extra position if present and otherwise an arbitrary integer. This imposes a restriction on proposals only. The endpoint at zero is outside all supports.

Write $s_0=m/P^{1000}$ for the early cutoff and suppose that every extra position has depth below $s_0/3$ and $750s_0<m/10$. On each dyadic scale $s<s_0$ independently condition each proposed right depth of a branching tree to miss all designated integers, given its base and orientation. Keep the left noises unchanged. Recompute the isolated-edge masses from the resulting deficit demands. For each isolated edge on a scale $s<s_0$ condition its uniform split to miss designated integers on the right. Unadjusted scales have no true extra position in their support since their minimum depth is at least $s_0/3$.

Here are the estimates including the smaller block size. At base $t'$ write $R=\sigma(t'+U)$ with $\sigma=10^{-12}$. The floor of a real uniform variable on an interval of length $R$ has mass on the designated integers within $2/R$ of $1/g$, by counting the two incomplete end blocks. The discrepancy bound $2/R$ holds on any initial subinterval too, measured against its length divided by $gR$. Thus for the right depth laws before and after conditioning,
\[
 \widetilde r_i\le 1.000557r_i,\qquad
 \sup_j\left|\sum_{i\le j}(\widetilde r_i-r_i)\right|
 \le\frac{4/R}{1-1/g-2/R}<5/R .
\]
The untouched left depth law has total variation of its mass sequence at most $2/R$ by unimodality. Summation by parts changes each edge atom by at most $10/R^2$, since every edge has exactly one right endpoint. Base densities are at most one and contributing to deficit $h$ requires $t'+U\ge h/146$. Integrating gives an absolute change below $37\cdot10\cdot146/(\sigma^2 h)<10^{-12}$ at each $h\ge U$.

The change vanishes for $h\ge300s_0$. Affected depths $x$ are below $300s_0$, and all deficits in $[5x/3,5x/2]$ are below $750s_0$. Here the profiles are flat and the original branching mass is at most $1-\varepsilon/2$ for $\varepsilon=10^{-7}$. The new isolated-edge remainder is nonnegative and at most $2\varepsilon+10^{-12}$ outside the same initial exceptions, which are omitted as before. The split inflation is below $1.000557$ by the same block count. The coefficient bounds $6/h$ and $4/x$ therefore persist, giving isolated load below $10^{-6}$ per side since there are at most $x$ contributing integers.

For the flat part the unconditioned label load of the branching trees is below $.9993$. Indeed the fixed-noise inverse derivative at vertex slope $a_v$ is at most $1/a_v$, so the upper bound is the ratio $\sum_v(2a_v)^{-1}/\sum_{vw}(a_v+a_w)^{-1}$. For the six-edge star it is $(17/10)/(12/7)$. For the arms of lengths $10,10,1$ it is
\[
 \frac{3029/720}{76808617717131409/18244255696990050}<.9993
\]
using $a_i=(1-i/12)^{-2}$ on each long arm. Including the emergency allocation, demand at an affected depth is at most
\[
 1.000557\cdot .9993+10^{-6}+10^{-4}<.99996 .
\]
Thus the existing capacity holds. The bounds $10^{40}/s$ for a pair and $10^{20}$ for internal collisions persist, using $2\cdot76^2/\sigma^2<10^{40}$ and $2\cdot76^2\cdot37/\sigma<10^{20}$. No fixed-hit losses need be charged for these extra right positions in the small-scale matching. For the emergency list, count only genuine seed entries, at most $3+h/g$ up to depth $h$. The earlier margin of $.18h$ disjoint pairs remains available after the other fixed exclusions as in the grid estimate.

\section{Packing the short trees and reducing the supplier cutoffs}
\label{L:sec:small-supply}

We give a replacement for the physical choices in V5 Section 2 and the switch estimate in V5 Section 7. We retain the sparse reduction, the distinction between window type and opening type, and the degree-weighted exchange. Write $H$ for the working order with $n/2\le H\le n$. We use $H\ge P^{10^7}$ for the supply estimates, and $0<\gamma_0\le .0021$ for classifying sites as in V6 Section 3. The more precise bounds on head and medium shifts used in matching are separate requirements. Use
\[
\begin{gathered}
 P=10^{6500},\quad E=10^{-1510},\quad c=10^{-100}E,\quad
 \tau=P^{-10},\quad q=P^{-24},\quad \rho=P^{-700},\\
 \delta=P^{-710},\quad L=2P^{720},\quad G=2P^{800},\\
 C_0=P,\quad Y_0=P^{7200},\qquad C_1=P^{7201},\quad Y_1=P^{29000}.
\end{gathered}
\]
Use $\alpha=P^{-A}$, $\omega=P^{-2u}$, $z=P^{-3u}$, $v=P^{-6u}$ and $k_0=P^{7u}$ with the following choices.
\[
\begin{array}{c|rr}
\text{opening}&A&u\\\hline
\text{leaves or first copies}&800&1180\\
\text{second copies}&8000&4800\\
\text{forest}&59000&88000
\end{array}
\]
At the forest opening allow $P^{-10^6}H$ exceptional vertices and incidences from the seed, including the initial sites and exempt limbs. In this count retain ordinary contacts from mobile vertices to sites in the regular edge set, so no charge for the degree of a separator center is implicit here. Also $k_0<P^{-10^6}H$, which suffices for the separate parity component. For all three rows
\[
 10^{10}v(L^3+G)<\omega^2,\qquad
 10^{10}L\omega<\alpha\delta,\qquad
 10^{40}(L^{-1}+P^{-760})<\delta .
\]
The smallest exponent gaps in the first two comparisons are $2360-2160=200$ and $2360-800-720-710=130$.

\subsection{Two cutoff tests}

Keep the mark rules of V5 Section 2. For at least $En$ distinct leaf parents retain one leaf at each with degree at most $P^{1/4}$, losing at most $2P^{-1/4}n<.01En$. Otherwise take path windows. Either parents of degree above $Y_0$ supply the seven-vertex opening, or at least $10^{-1501}n/2$ marked leaves have parents of degree at most $Y_0$. In either case requiring the forest seed there are at least $P^{-7201}n$ distinct leaf parents. The seed may select its own marks.

In the absence of the seven-vertex opening, test the components of order at most $C_i$ after removing vertices of degree above $Y_i$, stopping if they have at least $cn$ marks. The parent of every mark survives. Contracting components bounds the number with two or more attachments by $2n/Y_i$. Their marks cost at most $2C_in/Y_i<cn/2$, leaving at least $cn/(2C_i)$ singly attached components with a child at the root. If neither test stops, intersect the two large-component forests. The number of their vertices within distance two of a vertex of degree above $Y_1$ is bounded by
\[
 n/C_0+2n/Y_0+(Y_0+1)(n/C_1+2n/Y_1)<cn/100.
\]
Indeed, count the first boundary edges of large components, first for paths passing immediately to degree above $Y_0$, and then for paths with an intermediate vertex of degree at most $Y_0$. Remove just through distance one of the final high degrees. Each edge lost is internal to the counted set, with fewer edges than vertices by acyclicity. This counts distinct lost leaf edges even for repeated parents. At least $.9En$ marked pairs survive in at most $cn$ components, and original degrees in the closed one-neighborhood of this forest are at most $Y_1$.

\subsection{Short-tree supply with a single degree loss}

There are $M_c\ge P^{-29001}n$ disjoint candidates of one shape. To see the improvement, let $B$ be the sum of degrees at least six in the retained forest, using its internal degrees. If $B\ge10^{-60}En$ and at least half comes from degrees at least seven, root each component and take the larger parity class of those vertices. Each has six children available. Taking six children gives disjoint stars, since the parent of each child is unique and centers lie in the opposite parity class. This gives at least $B/(4Y_1)$ stars. If instead at least half comes from degree six there are at least $B/12$ such vertices. Each selected center excludes at most $1+6Y_1$ centers through distance two, again sufficient. When $B<10^{-60}En$, the ten-round pruning argument of V6 Section 3 for the arms of lengths $10,10,1$ gives more than $10^{-110}En$ disjoint candidates. That count uses $3b'+2$ for a remainder with $b'$ branches. Repeated marks remain distinct leaf vertices even if several are charged to one remaining vertex.

\subsection{Stopping by the number of candidates}

Give weight one to one representative vertex of each disjoint candidate and zero elsewhere. Use virtual stops at threshold $r_c=P^{29003}$. In a rooted tree repeatedly choose a deepest vertex whose current descendant subtree, including itself, has weight greater than $r_c$. Record it as a stop and remove its subtree from the search. There are at most $M_c/r_c$ such stops, and each remaining component off those stops has weight at most $r_c$. Indeed each child tree separated by a stop at the time of its removal has at most that weight.

Include also all actual sites, exempt seed vertices and a protected parity component as stops, altogether at most $2vn$ extra stops. Here the forest site count follows by closure from at most $3n/k_0$ deliberate high-degree and deepest-subtree insertions plus the seed. In the minimal subtree spanning the stops there are at most as many branch vertices as stops. Discard candidates meeting or adjacent to any stop or any such branch vertex. Any vertex hitting a candidate lies in the forest's original closed one-neighborhood, so it hits at most $Y_1+1$ disjoint candidates. The loss is at most
\[
 2(Y_1+1)(M_c/r_c+2vn)< M_c/2.
\]
Consequently more than $M_c/(2r_c)\ge P^{-58005}n$ components off stops contain a surviving candidate. Keep one per such component.

Choose the $\lceil1000\alpha n\rceil+1$ smallest occupied components by order, reserving also the piece for local zero. By averaging, their total order is at most $2000P^{-995}n$. This replaces a bound on the size of every component. An immediate buffer vertex of a chosen piece cannot have three directions leading to stops, since then it is a branch vertex of their spanning subtree. Omit the piece, its immediate buffers and the outgoing subtrees of those buffers in directions without stops. All lie inside the chosen component, and none of the latter subtrees contains a different chosen piece. There are at most two exposed edges per buffer. Thus omitted vertices and incident edges together cost at most $10^5P^{-995}n<P^{-760}n/10$. After using a connected part of a piece, complete that piece first, then its buffers with at most three earlier neighbors each, then their omitted subtrees outward. An entirely unused piece can start at any vertex. This gives the required order of greedy placement also when only an isolated edge of the piece was paid.

\subsection{Smaller allocations in the two supplier openings}

Retain the grid of step $L^3$ with possible parity offsets, the interleaved original-degree and supplier requests, and the $100b$ medium separation of V6 Section 3. In the supplier cases the number of deliberate sites before closure is at most $2n/Y_i+3n/k_0$ using $i=0$ for the seven-vertex start. Doubling still gives less than $vn$. The copy order is below $k_0$. Rooting a singly attached component at its attachment prevents a cut inside it, and two-neighbor closure cannot first enter there. The site shifts in a supplier opening are all below $\omega^2 H/1000$ since $1000L^3(vn+100H^{12\gamma_0}+1)$ suffices even including all medium exclusions.

Filter at $L^7$ available leaves or copies per supplier and also at $H^{1/10}$ for every heavy supplier before promotion. For either test
\[
 2L^7 n/Y_i+4H^{1/10+10\gamma_0}+2k_0+2<cn/(100C_i).
\]
Here $Y_i/C_i$ is at least $P^{7199}$ whereas $L^7=128P^{5040}$. The same bound with $i=0$ suffices for the leaf supply. Include the possible parity loss as in V5. Allocate half of each surviving supply, rounded down, and use the increasing order of actual supplier labels, with a largest eligible heavy supplier first at local zero if one exists. There is room for $S=\lfloor \alpha n\rfloor$ planned positions. Even in the second copy test $A-\log_P C_i=799$. Reserving the whole copies used costs at most $100(C_i+10)\alpha n<P^{-760}n/10$. The seven-vertex opening instead uses the degree-two intervals and buffered fragments of V5, costing at most $1000\alpha n$.

At a switch to supplier $i\ge2$ in label order, the current right depth $y$ is at least $(i-1)L^7/3$. The cumulative gaps are bounded by the supplier's local shift, at most
\[
 1000L^3(i+1)+H^{13\gamma_0}
       \mathbf 1_{\{\text{an eligible heavy supplier exists}\}}.
\]
For the first term use the first $i$ interleaved supplier requests, whose insertions including closure cost at most $4i$ sites. Only new medium insertions need avoid earlier medium shifts. In their presence the first eligible heavy allocation alone pays the second term since then $y\ge H^{1/10}/3$. More precisely, the first term is at most $9000 y/L^4$ and the second at most $3H^{13\gamma_0-1/10}y$. Their sum is below $y/L^3$.

Check the scan of F Section 13.3 directly with this weaker gap bound. Write $p(y)$ for the original label of the planned supplier at depth $y$. Take $m_*=\lfloor S/(10L)\rfloor$ indices. The right depths $v_i=Li$ in copies, or $v_i\in[Li,Li+L/10]$ in the seven-vertex opening, are below $S/5$. In the latter case $v_0=3$ and the additional left depths are
\[
 x_i=v_i+p(v_i)-v_{\lfloor3i/4\rfloor}.
\]
Choose $v_i$ before filling switches in its block. The possible $x_i$ differ from $L\lceil i/4\rceil+p(v_i)$ by at most $L/10+3$. Only the at most three earlier indices with the same ceiling can conflict, by monotonicity of $p$. The trial values are distinct, in at most two intervals of width $L/10$ because allocations exceed $L$. Each interval has only boundedly many exclusions by earlier gap targets spaced by $L$ and sites spaced by at least $L^3-1$. The $x_i$ all lie below $S/20$ and number at most $20(1+r/L)$ in any interval of length $r$.

For any unpaid gap $h<S$ at a switch, $h\ge y\ge L^7/3$. Among the first $\lfloor h/(12L)\rfloor$ indices take those not divisible by three. Their right depths are earlier than the switch and at most $h/5$. There are at least $h/(30L)$ such indices. The proposed left targets $h-v_i$ exceed all $x_j$ chosen so far, which are at most $h/4+2L+h/L^3<h/2$. The sites, already used indices and spacing by $L$ from previous gap targets together exclude at most
\[
 2+2h/L^3+(2L+3)h/L^3<h/(60L)
\]
choices. This proves the scan. At least $Q=S/(100L)$ offers survive since at most $S/L^3$ indices are spent on gaps. Their future left targets $S+j-v_i$ avoid the $x_i$ for $0\le j<\lfloor Q/100\rfloor$. In total, gaps and overshoots each cost at most the maximum supplier shift plus two, by monotonicity and $p(y)=X+\text{shift}$ with $X=0$ or $2$. Including the sites, edges between sites, the initial seven vertices and the final two right depths leaves fewer than $\omega^2H$ exceptional hits apart from the $x_i$.

\subsection{Remaining comparisons}

The resulting global omitted incidence fraction is below $P^{-760}$, excluding retained regular contacts from this count. The original trades and thinned arrays of V5 Section 2 now apply with this bound. In particular the additional forest loss at leaf-window parents is at most $Y_1vn$ plus the bounded seed charge. For $r_*=\lfloor Q/100\rfloor$ the new supplier bounds give $\omega H<\delta r_*$. The earlier $\omega^{1/2}H$ lower bound on test lengths is unnecessary. With $p=P^{-160}$ we have $pr_*>10zH$ since $p\omega/\delta>10z$. Thus the main list concentration bound at deviation $zH$ still suffices. In the forest put
\[
 m=\lfloor P^{-88000}H\rfloor,\qquad
 T=1024P^{28400}m.
\]
These values give $T=1024\delta^{-40}m$, $1000T<\alpha H$ and $\omega H<\delta m$. The margin $88000-28400-59000=600$ pays for the strip truncation. Finally $10^{17}\delta H<\rho(H-1)$, and the packet budgets of V5 Section 3 still hold since $10^{4020}P^{-700}<P^{-690}$. These estimates are independent of how the seed and matching hypotheses are met.

\section{Assembly and limits}

\subsection{The common order and grid}

Take $n\ge10^{10^{13}}$, $H\ge n/2$ and the general column of Section 2. The opening costs give $\log_{10}H\ge .99\cdot10^{13}$, so $H>P^{10^7}$. Put
\[
 \gamma_0=.0021,\qquad b=\lfloor H^{2\gamma_0}\rfloor,\qquad
 W=H^{1/2000},\qquad D=P^{8u}.
\]
Direct comparisons in all three rows give
\[
 \begin{gathered}
 \log_{10}D\le4.576\cdot10^9<4.95\cdot10^9\le\log_{10}W,\qquad
 3k_0<D,\qquad z^{-2}\le W^{3/4},\\
 2\log_{10}Z=2.2\cdot10^8<\gamma_0\log_{10}H,\qquad
 13\gamma_0=.0273,\quad 4\gamma_0=.0084 .
 \end{gathered}
\]
In the forest promote all initial exterior and closure sites to heads, irrespective of degree. There are fewer than $S<H^{\gamma_0}$ of them and their shifts are at most $2Z$. This avoids requiring medium separation within the initial grid. With the original heads and any special center this still gives at most $5H^{\gamma_0}$ heads. Only subsequent sites of medium degree need the $100b$ exclusions. Initial paid edges cost fewer than $S$ extra exclusions per earlier neighbor, with at most two earlier neighbors at an ordinary later insertion. By the degree list and closure argument of V6 Section 3 heads have absolute shift below $H^{1.4\gamma_0}$ and medium shifts are below $H^{13\gamma_0}$. Indeed $1000(L^3+G)(H^{\gamma_0}+Z^2+1)$ fits the former and $1000(L^3+G)(H^{10\gamma_0}(b+1)+Z^2+1)$ the latter. All shifts are below $\omega^2H$ in magnitude. Only genuine mobile contacts are counted at the new heads. The initial seed and its closure have fewer than $S$ fixed edges. They contain every edge incident with a labeled non-site seed vertex, except in the separator case where the exempt limbs have already been charged in full.

\subsection{One cutoff for the boundary}

Use V5 Section 4 with $U=10^{600}$, $\xi=\delta=P^{-710}$ and the new $m,T$. Keep the slopes, the two dilations and the exact finite test with exponent $1/40$. In (B) the regular count error $P^{-760}$ and $L^{-1}$ are both below $10^{-40}\delta$, and the thinned exceptional degree sum still costs less than $P^{-2}H$. The seed charge and the errors in (C) fit since $Z^2<\omega^2 H$, $m>10^{14}U$ and $U>10^{39}$. Trimming isolated edges costs at most $2\cdot10^{10}\delta r$ up to deficit $r$, vanishing below $m/10$. The construction keeps the V6 emergency color of probability $10^{-4}$ there. The width moment bound is $\mathbb E K\le2\delta T$.

Change the separation of scales in V6 Section 6 to
\[
                 s_0=m/P^{1000}.
\]
Thus $750s_0<m/10$ and $10Z^2<s_0/3$. Apply the one-sided correction of Section 2 only for $s<s_0$ in the two scans. Use the unadjusted laws for the separator star. Apply the independent-color criterion of Section 1 with $\kappa=10^{-13}$ on \emph{every} dyadic scale $s<s_0$, beginning at $U$. Reserve distinct sets of $10s$ physical indices for the branching shape and the isolated edges as in V6. The combined matching takes all remaining scales with $10T$ indices per type, leaving $10T$ more for repairs. The total, allowing a spare piece for local zero, is below the supply of Section 3. The assignment of colors uses the fractional loads after correction, before collision and fixed-hit deletions. As in V6, the conditional allocation at a position divides those loads by its availability after mark exclusions. The choices for each individual scale have a product law because these end labels and large lengths are outside the packets and head groupings. In the forest there are no pending window contacts. Path-window endpoints are central. Two scales using the same numerical position receive mutually exclusive colors. The independent death process analyzes the marginal law of a single scale only. We never redraw the joint colors.

For $s<s_0$ the fixed-entry loss per score is bounded by
\[
 10^6\left(1+s/G+2+220s/10^{30}
                 +S\mathbf 1_{\{110s\ge Z/2\}}\right)<\kappa s/10 .
\]
Indeed in the two scans the actual extra right positions are avoided. On a separator star the additional $U+1$ positions start beyond $10^{30}U$, so their number through depth $110s$ is at most $2+220s/10^{30}$. Later grid labels in the strip cost at most $10+10\cdot110s/G$. Edges between low grid vertices have small length. Initial grid edges with large lengths have deficit above $Z/2$, when $S/s\le220S/Z$. The endpoint and paid deficits below $U$ are outside the supports. Charging 21 times the mass lost at each fixed position gives the displayed estimate. Thus the earlier variable-accuracy intermediate rounds and the requirement $S_*\ge P^{10^8}$ in V5 are removed.

\subsection{Joint loads with the enlarged main matching}

Use the placement estimates of V5 Section 7 and V6 Section 7.4 with the following explicit checks. After contraction of pending paths every tree row is supported on a forest, with no more than two numerical pins per variable. For $j$ numerical constraints, a pinned component on $v'$ vertices has rank $v'$ and at most $3v'-1$ requests. Otherwise the edge differences are independent. Thus $3r\ge j+1$ for rank $r$. Conditional on raw choices before fresh placements, use the forward atom estimate of V6 on just the variables specified. In particular no estimate conditions a raw rank on a future correction. For regular rows the factor outside $H^{-r}$ per component is at most $P^{(18u+30)j}<W^{10j}$ by V5. This allows two variables per request, the choices of physical roles and the signs. Sum over at most $2H$ components unless an index pins the component. The new first main scale satisfies
\[
 \frac{2H}{\sigma s_0}\le\frac{4P^{89000}}{\sigma}<W,\qquad H/(10T)<W.
\]
These inequalities replace the former atom and index comparisons for boundary rows. A branching row uses independent noises at this scale and has the same rank bound. A split of an isolated deficit has weight at most $6/s_0$ per pair of depths. For private rows of size at most six retain the $10^6 q/(H-1)$ pair estimate from V6.

Thus $W^{20k}=H^{.01k}$ covers the factors in the joint bound on $k$ tokens, apart from $H^{1-r}$ without an index or $H^{-r}$ with one. For $k\ge3$, $.01k<(k-2)(1/3-1/5)$, so the load is at most $H^{-(k-2)/5}$. For unmarked pairs the two numerical constraints are independent or the index specifies the component, giving the required $H^{-1/5}$. These assertions for private rows follow directly from the pair estimate since $(6-2)/5<1$. The internal collision loss $W^{30}$ is below $z^2H$.

Perform the packet and contact debits of V5 Section 3 and V6 Sections 4 and 7 before dropping rows. Mark only unbundled contact-label or contact-anchor pairs in a row. These pairs are disjoint within the row by the one-contact rule and removal of repeated positions. A block of possible partners of a given single token carries marked mass at most $40H^{-\gamma_0}$ since at most one medium shift and at most $b$ light shifts can contribute. Initial exterior sites are heads and do not enter this estimate. At either end of these occurrences the probability is at least $P^{-30}$ as in V6 Section 7.5. The support maps are unchanged, so intersecting trials for a fixed partner involve at most $10^{18}$ blocks of possible partners. Since the total marked mass through a given token is at most one, the pair and sum in (L4) are each bounded by
\[
 10^{24}P^{120}H^{-\gamma_0}
 <\min\left(10^{-22}/(W^3\log H),\,10^{-16}/W^4\right).
\]
Indeed $(\gamma_0-4/2000)\log_{10}H\ge 9.9\cdot10^8$, whereas $120\log_{10}P=780000$ and $\log H<H^{.00001}$ throughout.

There are at most $10^{25}(b+1)^2<H^{.009}$ neighbors in the trial relation. Use the second regime of Section 1, deleting rare tokens below probability $H^{-.009}$ and rows with intersecting trials. The resulting loss per score divided by $H$ is at most
\[
 W\left[10^8(b+1)(H^{-.009}+H^{.009-.2})+10^{23}H^{-\gamma_0}\right]<z^2.
\]
This uses the token count, the unmarked pair bound and the one-block estimate respectively. Crossing head uses cost at most $10D(H/b+1)(1+H^{1.4\gamma_0})<z^2H$ since $.6\gamma_0>.0005(1+3/4)$. The main fixed-entry charge in the forest is at most $70(10vn+10Z^2)<zH$. Apply Section 1 to the main and private problems on the same menus. Each has failure probability below $.01$, and $3H/W<z^2H$. Including the indicated screens leaves score errors below $10zH$ apart from separately charged fixed entries.

\subsection{Simultaneous completion}

Keep V5's private activation, with actual packet probabilities and site labels excluded from final supplied labels. Use $\rho=P^{-700}$. For all main list and count estimates, bounded differences with $10^6H$ trials and influences at most $10^{15}(b+1)^2H^{j-1}$ at deviation $\min(z,P^{-630})H^j$ has exponent above $H^{.9}$, since $8\gamma_0=.0168$ and $z^{-2}\le W^{3/4}$. This covers the polynomial families of lists. The first supplier repair range in Section 3 and the forest lists starting at $m/10$ are long enough for these deviations. The individual scales have total matching failure below $2U^{-2}$. As in V6 the smaller emergency pairs are tested on independent single positions before grouping, with at least $.18h$ disjoint candidate pairs at each $U\le h<m/10$. This includes the genuine seed losses of Section 2 and at most $10+10h/G$ later fixed grid entries, allowing the initial exterior separately by $S$ when $h\ge Z/2$. For the separator use $2+2h/10^{30}$ in place of the scan losses. The failure bounds $\exp(-10^{-11}h)$ sum to less than $.01$. Thus the same union bound as in V5 gives a common realization, with total failure below $.08$.

For the early repairs in the forest, before deficit $h<T$ the prefix loss is at most
\[
 \min(6\kappa h,2\kappa s_0)+3\sigma U+4+
 2\cdot10^{10}\delta h\mathbf 1_{\{h\ge m/10\}}+
 100zH\mathbf 1_{\{h\ge s_0/3\}} .
\]
Indeed only scales $s\le 3h$ can meet this prefix. No main boundary row reaches below $s_0/3$ and ordinary rows cannot pay deficits below $m$. Here $\kappa=10^{-13}$. For $U\le h<m/10$, twice this loss is below $10^{-10}h$ because $zH/h\le6P^{-175000}$ whenever the last term occurs. For $h\ge m/10$ the total is below $P^{-160}h/10$, since $2\kappa s_0<\delta m/10$ and $U/m<\delta^2$. This suffices for the two-color repair order of V6 Section 8. Up to $T$ the individual cost is below $\delta T$. Above $T$ use the width moment estimate, including the pending parent charge. In either supplier case use $r_*$ from Section 3 and the unchanged offered neighbors. Thus the V6 long-length list losses are at most $10^{15}(\delta h+\omega H)$ and the greedy list losses at most $10^{15}\delta H$.

Complete untouched and partly used pieces and their buffers in the order of Section 3. Retain the degree-two spacers at path windows, the spare parity leaf in path mode and the even-vertex rule of V5 in leaf mode. The seed avoids the protected vertex or allows its grid parity, including the separator exception of Section 2. This preserves the final counts and signed parity conditions of V6 Section 8. Actual edits avoid all assigned sites and cost less than $10^{17}\delta H<\rho(H-1)$. Consequently the completion of V5 Section 3 applies without changing the menus. This proves the stated application subject to its cited inputs.

\subsection{What still separates the argument from height five}

Let $E_0=1$ and $E_{j+1}=2^{E_j}$. Since $E_5=2^{65536}$, we have $E_5<10^{10^{13}}<E_6$. At $H\ge E_5/2$ the first availability regime permits $W=10^{390}$ under its remaining hypotheses. The standalone seed already works at $E_5$ with enough distinct leaf parents. The two results cannot simply be composed there. For example, at $n=E_5$ the forest construction with the present $P$ has $\lfloor\tau H\rfloor=0$ and $m=0$. The standalone grid need not satisfy the shift tests, and the distinct-parent supply in the general forest case can be smaller than the standalone hypothesis. In the present schedule $D\le H^{1/2000}$ alone requires $\log_{10}H\ge9.152\cdot10^{12}$ in the forest. These are limitations of this application. The local criterion permits testing the actual quadratic influences directly if one can avoid the global estimates by $D$.

\proofpart{O}{Overlap estimates and shorter reserves}
\paragraph{Scope.}
A graceful labeling of a tree with $n$ vertices is a bijection to $[0,n-1]\cap\mathbb Z$ whose absolute edge differences are all different. Write $E_0=1$, $E_{i+1}=2^{E_i}$. Thus $E_5=2^{65536}$.
\begin{theorem}\label{O:th:main}
With the inputs below, the construction gives a graceful labeling for every tree of order $n\ge 10^{4\cdot10^{10}}$.
\end{theorem}
This part modifies Part L using Parts V5 and V6 and the inputs stated there, including the constructions of Folz (F), Younso and Long and the leaf extension theorem of Liu. We retain V5 Section 1 unchanged. In particular the dense case has at least $10^{-1501}n$ leaves and as many nonleaves. We use the correction given in V6 to the pruning count in Section 3 of \cite{V}. We use F Sections 4.2--4.5 for the private rotations and Sections 13--16 for the underlying placement and completion. We use the V6 menu, noise, and repair procedures with the V5 changes and L's single-scale cutoff. All exponent changes are specified below. Statements about height five alone are separate from Theorem~\ref{O:th:main}.

\section{Direct estimates for placements}

\subsection{Counting a basis}
Use the regular placements of V6 Sections 5 and 7.4. Each component $C$ carries a subprobability on placements. An index identifies the component. A numerical token fixes a label, a signed contact, or an absolute difference with a choice of sign. A grouped request or a pending anchor fixes one coordinate. Contract pending paths and delete unpaid children. On this forest each variable has at most two pins, and there is at most one difference per edge. We consider distinct occupied roles after screening repeated tokens. A pair of rank one is marked, namely an unbundled contact with its own label or anchor. Marks are disjoint within a row.

\begin{lemma}\label{O:lem:basis}
Let $S$ specify $j>0$ numerical tokens. Restrict to any family of rows where the rank of these requests is at least $r$. For $c_C=|C|$ and $A=10^{12}/(\omega\tau)^2$ the total weight through $S$ is at most
\[
 \binom{j}{r}\sum_{C\in\mathcal C(S)}
              \min\{1,(A c_C/H)^r\}.                       \tag{1}
\]
Here $\mathcal C(S)$ may exclude any component unable to serve the requests, and a specified index restricts the sum to its own component. One may take $r=\lceil(j+1)/3\rceil$, or $r=2$ for an unmarked pair.
\end{lemma}
\begin{proof}
A connected part on $v$ variables containing a pin has rank $v$ and at most $3v-1$ requests. A nonempty part with no pin has $v-1$ requests of rank $v-1$. Add over parts. Select $r$ independent requests in the realized row and forget every other request. Each selected token admits at most $10^3 c_C$ roles including signs and local window types. Indeed there are at most $c_C$ vertex positions, $c_C$ contacts and $c_C-1$ edges. A path contraction keeps its external edges, with offsets determined by the end. For an endpoint allow an ordinary vertex, a pending root, either end of a pending path or a restored vertex, and distinguish complete windows if necessary. Even eight types per endpoint and two signs fit the stated factor. A token specifying a site or mate does not give a new choice of site.

For $\ell\le 2r$ involved variables the number of consistent tuples is at most $H^{\ell-r}$ by solving for pivot coordinates. These are final legal coordinates. For any fixed tuple use the forward estimate of V6 Section 7.4. Given common noise, width and ordinary raw ranks, independent noises cost $1/(\omega H)$ per required ordinary value. A complete window costs at most twice its product law and a pending anchor at most $10/(\tau H)$. For a prescribed fresh subset expose all raw data and test fresh values only at their actual draws, at cost at most $10/H$ each, keeping the raw tests on the complementary subset. This uses no conditioning on a later correction. Summing over subsets and raw variants costs at most $(10^4/(\omega\tau H))^\ell$. Multiplication proves (1). Repeated roles that can never occur need no estimate.
\end{proof}

For example, the unmarked pair cost is at most $A^2\sum_C c_C^2/H^2$. For a specified index and a numerical token the cost is $Ac_C/H$. Within a component a repeated label or length imposes one nonzero affine equation on at most four variables, with at most two signs. The two entries of a pending path have a nonzero gap. Distinct length forms cannot coincide identically by the one-contact rule and acyclicity. Thus the loss on a score bounded by $d_C$ per row is at most
\[
 \frac{10^{22}}{H(\omega\tau)^4}\sum_C d_C c_C^2 .           \tag{2}
\]
The bound counts at most $100c_C^2$ pairs and signs and uses the preceding tuple estimate, including the local types at the two roles (at most $8^4$ possibilities). For (2) the constant $10^{22}$ allows these factors. In particular the loss for an order score uses a third moment.

\subsection{Shared trials}
Write $I_x$ for the availability indicator at a token, $p_x=\E I_x>0$. Call tokens related, written $x\sim y$, if they coincide or share an independent trial. A screened row contains no two related tokens. Write $w(S)$ for weight through $S$. For any fixed subfamily through $S$ put
\[
 Y_S=\sum_{e}w_e\prod_{y\in e\setminus S} I_y/p_y
\]
with sum over that subfamily. For a row $e$ let $N_S(e)$ be the union of the neighborhoods of its unpinned tokens, minus $S$.
\begin{lemma}\label{O:lem:var}
With $w_S(D)$ the weight in this subfamily containing $D$,
\[
 \operatorname{Var}Y_S\le
 \sum_e w_e\sum_{\varnothing\ne D\subseteq N_S(e)}
             w_S(D)\prod_{z\in D}p_z^{-1}.                    \tag{3}
\]
In a moment calculation where a new row meets earlier rows, the corresponding bound on its total exposed contribution is the inner sum with $N_S(e)$ replaced by the union of the earlier neighborhoods.
\end{lemma}
\begin{proof}
For an ordered pair retain the entire first product. In the second bound only factors related to the first by their suprema. Every other factor integrates to one, independently of the first product. The covariance is zero without a meeting. Sum according to the exact nonempty exposed set and relax to containment. For several rows integrate in reverse order and then sum the resulting deterministic bounds in reverse order. This also bounds terms with any whole products replaced by one in centered expansions.
\end{proof}
In (3) each numerical set on the right can use (1), with an index treated separately. For a single pin $x$, put $m_y=w(\{x,y\})/p_x$. The one-exposure term for $Y_x/p_x$ is bounded by
\[
 \sum_{y,z\ne x:\,y\sim z}m_y m_z/p_z .                      \tag{4}
\]
The order of $y,z$ matters. This estimate needs no independence between different contacts sharing a gate. For marked occurrences let $a_{xz}$ count just those, and let $d_i(x)$ count incident positions at site $i$ capable of supplying $x$. The one-point estimate in V6 gives
\[
 \sum_{z\sim y,\ z\ne x}\frac{a_{xz}}{p_xp_z}
 \le \frac{10}{Hp_x}\sum_{z\sim y,\ z\ne x}
               \frac{d_{i(x,z)}(x)}{p_z}.                    \tag{5}
\]
Use zero for impossible pairs. The signed difference determines the shift and hence the site. For repeated possible roles count each compatible position. One can retain the actual blocks in (5).

\subsection{Local bounds throughout rounding}
Here is a way to use heterogeneous bounds even after the initial weights have changed. For a test on pins $S$ and a fixed row family, split it into classes $a$. Maintain upper bounds $M_a$ on their loads and $B_{ax}$ on their loads with the extra pin $x\notin S$. These must hold at the current time. They can themselves be included among the barrier tests of L Section 1.1. Let $r_a$ bound the number of unpinned entries in each row of class $a$. Put $B_x=\sum_a B_{ax}$, $F_a=\min(r_aM_a,\sum_x B_{ax})$. Write $U_{xy}$ for current upper bounds on unmarked pair loads throughout the matching. Then the squared jump rate in (L1) is at most
\[
 2\sum_a \min\left(\sum_x B_{ax} B_x,\ F_a\max_{x:B_{ax}>0}B_x\right)
 +\sum_{a,b}\min\left(\sum_{x\ne y}U_{xy} B_{ax} B_{by},
       F_aF_b\max_{\substack{x\ne y\\B_{ax}B_{by}>0}}U_{xy}\right).       \tag{6}
\]
Empty maxima are zero. Indeed put $b_{ax}$ equal to the actual extra-pin loads, so $\sum_x b_{ax}\le F_a$. Expand the square of the sum of the $b_x=\sum_a b_{ax}$ on each ringing row. The diagonal and marked terms cost at most $2\sum_x b_x^2$ by disjointness and single loads at most one. Apply the two bounds separately to each remaining ordered class pair. This proves (6). At the largest pin set in a class the extra-pin loads vanish. For scores the integrated bound can also use any nonnegative prices $h_x$ satisfying $\sum_{x\in f}h_x\ge D_c(f)^2$ on every ringing row including padding, in place of the pointwise maxima in L. Its cost is $T\sum_x h_x$ by the single loads. In particular a component index can carry a cost once. Initial moment bounds alone are not persistent barriers.

Equations (1)--(6) have no global maximum component order. They do not make a large component harmless if it is the only supplier of a pin. The uniform application below keeps a cap for the high moments and score jumps.

\section{Separating row size from precision}
\begin{lemma}\label{O:lem:round}
Use the random availability setting of L Section 1.3. Let $\log_{10}H\ge 10^9$,
$R=H^{.0034}$ and $W=H^{.0015}$. Allow $H^2$ tokens, at most $1000H$ simultaneously available, at most $H^{101}$ nonnegative scores of targets at most $1000H$, and row sizes and score values at most $R$. Assume $p_x\ge H^{-.030}$ and at most $H^{.030}$ related tokens per token. Require $w(x)\le p_x$,
\[
 u_{xy}\le H^{-.28},\qquad w(S)\le H^{-.28(k-2)}\quad(k=|S|\ge3),
 \qquad
 \max_{x,y}\sum_{z\sim y,\ z\ne x}a_{xz}/(p_xp_z)\le H^{-.00659},
\]
where $u$ counts unmarked occurrences. Marks are disjoint in each row. Except on an availability event of probability less than $.01$, one available matching has all errors below $3H/W$.
\end{lemma}
\begin{proof}
Use the proof of L Section 1.3 with $q_0=200000$ even. Constants up to $10^{100}$ and $\log H$ are individually below $H^{.000001}$. A meeting with $j$ exposed tokens has cost at most $H^{.064j}$ times the largest corresponding extended load, by Lemma~\ref{O:lem:var} and $q_0 R H^{.060}<H^{.064}$. For scores include $R$. For centered moments a nonzero list has no isolated row in the graph of meetings outside the pins, by independence. Reordering each component from a root forces at least half of the steps to meet. The expansion and orders cost at most $(4q_0)^{q_0}$, including choices of steps. This counts repeated rows as different occurrences. Without meetings use the initial target or family load.

For one pin divide by $p_x$. With one exposure the marked cost is at most $q_0 R H^{-.00659}$ by the actual neighborhoods, and the unmarked cost is at most $H^{.030+.064-.28}$. Multiple exposures cost at most
$H^{.030}\sum_{j\ge2}H^{.064j-.28(j-1)}$. Their combined meeting bound including the marked term is below $H^{-.00318}$. Therefore the probability of any normalized singleton exceeding $1+10^{-5}/W$ is at most
\[
 H^2(4q_0\,10^5 H^{.0015-.00318/2})^{q_0}<.001 .
\]
No factor $R$ is paid to trim an overloaded row. Divide all surviving weights by the common $1+10^{-5}/W$.

For $k\ge2$ the sum of meeting costs before normalization is below $H^{-.28(k-2)-.215}$. Use uncentered moments for unmarked pairs and all sets of size at least three. After paying $H^{.030k}$ for pins, the target barriers at time zero are half of $s=H^{-.11}$ for unmarked pairs and half of $A_k=H^{-.16-.09(k-3)}$ for larger sets. The failure bound is
\[
 H^4(4H^{-.045})^{q_0}
 +\sum_{k\ge3}H^{2k}(4H^{-.030-.16(k-3)})^{q_0}<.001 .
\]
For marked pairs use centered moments at deviation $H^{-.09}$ before paying for pins. Failure costs at most $H^4(4q_0H^{-.0175})^{q_0}<.001$. The normalized result is below $H^{-.00659}+H^{-.03}<d/2$ for $d=10^{-21}/(W^3\log H)$. A score meeting costs below $H^{.133}$, using the trivial bound one through two exposures and the higher bounds afterwards. The score failure at $H/W$ costs at most
$H^{101}(4q_0)^{q_0}(1000H^{1.133})^{q_0/2}(W/H)^{q_0}<.001$.
The common division costs less than $.02H/W$ per score.

Apply L Sections 1.1--1.2 to these deterministic weights, scaling by $1-10^{-4}/W$, with $e^T=10^4 W$ and $a_c=H/(5W)$. In (6) use a single class and $U_{xy}=s e^t$. For singletons the marked partner masses sum to at most one. The unmarked masses sum to at most $R$. For pair tests each extra-pin load is at most $A_3 e^{2t}$. This gives
\[
 V_1\le10^4W(4d+5R^2s)<10^{-15}W^{-2}/\log H,\qquad
 V_2/A_2^2\le10^4W(2R A_3/s+R^2s)<H^{-.04},
\]
where $A_2=d$ or $s$. Higher tests by Cauchy give $V_k/A_k^2\le10^4WR^2H^{-.09}<H^{-.08}$. At maximum rank use zero. The jumps for scores are at most $2R^2$ with integrated variance at most $4000HR^4T$. Thus the failure sum in (L2) is bounded by
\[
 1000H H^{-10^6}+2H^4 e^{-H^{.04}/8}
 +RH^{2R}e^{-H^{.08}/8}+3H^{101}e^{-H^{.96}}<.01 .
\]
The deterministic conclusion costs less than $H/W$ including final residual and scaling, as the rescaled targets are at most $2000H$. This proves the assertion.
\end{proof}

\section{Two changes to the reserve}

\subsection{Auxiliary port lists}
The following refinement is useful even with very few marks. The packet and activation rules are those of V5 Section 3 with the disjoint displacement bands in V6 Section 4. In F Lemma 3.1, a scalar in a free potential $Z_i$ affects at most two column forms for a triangle and three for four potentials. Per affected form the two consecutive $y$ entries use that scalar. In a triangle the remaining entries depending on it are $T_i$ and $T_i-x_i$, up to signs. With four potentials these entries are
\[
 T_i,\quad -T_i,\quad T_i-x_i,\quad -T_i-x_{i-1},\quad
 -T_{i-1}-T_i,\quad -T_i-T_{i+1}.
\]
Here $T_i$ and $-T_i$ belong to different columns. The index is cyclic and the same port in the two lists being rotated is counted once. For instance $-T_i$ in a restored row is the same port as in a released row of that column. This follows directly from the three differences displayed in F Lemma 3.1. Hence at most 8 or 24 new port tests are needed per scalar, respectively. The lower bound $s\ge3$ on the list length, padding and avoidance of equalities at the last variable in their difference remain in force.

In the V5 activation rule, condition on all selectors. Different packets then use disjoint independent randomness. In fact the gate coins are at different labels or at different lengths, and no packet label can be paired with a packet length by a gate since those bands are separated. Position draws and packet coins are separate. For a list of $b_0$ affine port tests of slopes $\pm1$ over an integer interval of size $l$, assume every test is in range and each packet has conditional probability at least $a$. A particular packet occurs at at most $b_0$ parameter values. Greedy selection therefore gives at least $l/(1+b_0^2)$ choices with disjoint packet sets. The probability of fewer than
\[
             \frac{l a^{b_0}}{2(1+b_0^2)}
\]
successes is at most $\exp(-l a^{b_0}/(8(1+b_0^2)))$ by the independent lower tail. Duplicate tests require only one packet. Each subsequently damaged packet removes at most $b_0$ choices, even for adversarial damage. This proves a simultaneous list estimate by a union bound before any adaptive choices.

For example at $H\ge E_5/2$, $M=H-1$, $K=\lfloor10^{-20}M\rfloor$, $l\ge K/6$, the triangle lists work at $q=10^{-1800}$ and the four-potential lists at $q=10^{-590}$. Indeed $a=4^{-84}q>10^{-51}q$. Both bounds give more than $10^{-15800}H$ successes simultaneously except with probability below $.001$ over $(100H)^{100}$ lists. The factor $H$ in the exponent dominates $\log H$ increasingly. This is a statement about the rotation lists only. The proposed four-potential rate can exceed the supply of path windows.

\subsection{Boundary pieces}
Use a seven-edge star or the tree with arm lengths $18,18,1$. We first check their supply in a forest of at most $cn$ components, with $.9En$ leaf marks and original degrees at most $Y$ in its closed neighborhood, where $E=10^{-1510}$ and $c=10^{-100}E$. Marked vertices are distinct leaves of the forest. If the internal degree sum $B$ at degrees at least seven is at least $10^{-60}En$, one of two cases holds. At least half is at degrees at least eight, giving at least $B/(4Y)$ disjoint stars by taking seven children at centers of a common depth parity. Otherwise there are at least $B/14$ degree-seven centers, each excluding at most $1+7Y$ such centers within distance two. This gives at least $B/(120Y)$ disjoint stars.

For smaller $B$, delete those vertices of degree at least seven. At most $B$ leaf edges are lost, and there are at most $(c+10^{-60}E)n$ components. Prune leaves and isolates simultaneously for 18 rounds. Every surviving neighbor in a given direction supplies an arm of length 18 by tracing survival backwards. A branch of the remainder or a degree-two vertex there with a removed neighbor gives a center. With $b'$ branches a remainder of maximum degree six has at most $4b'+2$ leaves or isolated vertices, by summing degree minus two. Charge a removed marked leaf to the nearest remaining vertex. In a component with a remainder, that vertex is within 18 steps and, if of degree two, has a removed neighbor. A vanished component has diameter at most 36. Thus if there are $C$ centers and $m_0$ components before pruning, the number of marks is at most $8^{38}(5C+2m_0)$. Consequently $C>10^{-40}En$. Greedy packing at distance greater than 36 gives more than $10^{-80}En$ disjoint pieces. The degree here is the internal degree after deletion.

Use V5 Section 4 with $d=4$, $T=1024\delta^{-4}m$ and $\xi=\delta$. The two optional rows of the slope test there give (A) with margin $.002$ or better, and the flat ratios are below $.9948$. The largest slope is 100 and the largest edge sum $1300/9<145$. The inverse changes of variables and two dilations are unchanged. For clarity, the truncated first moment uses $1+(4/3)r V(r)\le2rV(r)$ for $U\le r\le T$, since $rV(r)$ increases from $U$. The cutoff loses at most $(512m/T)^{1/4}<\delta$ per unit demand. The reciprocal derivative error for $x/(2a_v)>m$ is at most $(1+10^{-12}+U/m)^{1/4}-1<10^{-9}$, and the analogous length comparison uses $2\cdot10^{-12}$ and the unit cell. The floor error is bounded as in V5 (C) using $20\cdot146\cdot145/(\sigma^2 h)$, with $\sigma=10^{-12}$, since the sum over edges is bounded using $c_e\le145$. For safety one can use $10^7/(\sigma^2h)$ instead. Thus (B), (C) and the isolated-edge trimming estimates of V5 hold. The estimated isolated load for $x\ge m/10$ is below $10^{-5}V(x)+10^{10}\delta$ as before. The cutoff $m$ will satisfy $m\gg10^{14}U$.

Now use L's one-sided conditioning with cells of size $g=250$. The right law inflation is at most $(1-1/g-2/(\sigma U))^{-1}<1.004017$, its cumulative change at most $5/(\sigma(t+U))$. Summation by parts against the unchanged left law changes each deficit mass by less than $370\cdot146/(\sigma^2h)<10^{-12}$. For $s<s_0$ all affected depths and deficits are below $300s_0$, and $750s_0<m/10$. Including the isolated remainder and the emergency color gives
\[
             1.004017\cdot .9948+10^{-6}+10^{-4}<.99996 .
\]
Even counting true extra labels throughout the prefix leaves more than $.18h$ choices for the emergency pairs since $1/g=.004$.

\paragraph{Individual scale check.}
The range is $[s/3,300s]$ now, and one row has at most 76 entries including its physical index. Use at most $300s+2$ prefix scores in $[0,37]$ with targets at most $300s$. The two sets of $10s$ indices and all numerical positions still use fewer than $10^4s$ tokens. In L Section 1.4 take $\kappa=10^{-13}$, $s\ge U=10^{600}$. Here are the changes in its proof. The constants 2000 and $10^3$ in the variance and jump bounds become 6000 and 3000 since $76+76^2<6000$ and $77\cdot37<3000$. Use $10^{12}s\log s$ for integrated score variance. With $\theta=10^{-5}\kappa$, $\alpha'=10^8/\kappa$, $\beta'=1/\theta$, the variance tests for normalized loads are bounded by
\[
 6000 s^{-.20}(\alpha')^2(\beta')^3<s^{-.017},\qquad
 6000 s^{-.11}\alpha'\beta'<s^{-.017}.
\]
The total bad probability is below $s^{77}\exp(-s^{.017}/8)+3(300s+2)\exp(-s^{.91})<s^{-2}$. Scaling, terminal residual and two deviations cost below $.3\kappa s$. Deleting rare colors costs at most $37\cdot 10^4\cdot10^{-8}\kappa s$. Two numerical requests have weight at most $10^{40}/s$ by conditioning on independent depth noises and solving two independent forms. Collisions cost below $10^{20}$ by one unshared coordinate. For $k\ge4$ the rank test of L gives $10^{16k}s^{-(k-2)/3}$ since $76\cdot2/\sigma<10^{16}$, with the separate pair bound for isolated rows. This is below $s^{-.20-.11(k-2)}/2$ already at $k=4$, with increasing exponent gap. The two- and three-token tests follow from the pair bound. In the fixed-entry estimate of L Section 4.2 replace $110s$ by $300s$ and $220s$ by $600s$, retaining the outside factor $10^6$ which covers the 37-fold charge. With the grid below this costs less than $\kappa s/10$. Hence each scale still costs at most $\kappa s$.

\section{The initial segment at height five}

\begin{theorem}\label{O:th:seed}
For $n\ge E_5$ and at least $10^{-15000}n$ distinct leaf parents, the standalone initial segment assertion of L Section 2 holds with $g=250$ and the first column below. In particular the construction realizes at least $10^{600}$ consecutive largest differences in an injective partial labeling. If there are fewer such parents and the tree is in the dense case, a separate initial labeling realizes $10^{12500}$ consecutive largest differences and provides free neighbors for later repairs.
\end{theorem}

\begin{proof}
Write $E_*$ for the lower fraction of distinct parents, $U=10^{600}$, $t=100U$, $h_*=10(10^{30}+2)(U+2)$ and $c_*=10^{-2100}E_*$. For the second column use $P=10^{600}$. Depths on the left and right mean labels $x$ and $n-1-y$, respectively. The corresponding deficit is $x+y$.
\[
\begin{array}{c|cc}
 &\text{standalone}&\text{joint construction}\\ \hline
 n\text{ at least}&E_5&10^{4\cdot10^{10}}\\
 E_*&10^{-15000}&P^{-3505}\\
 B_*&\lceil n/10^{680}\rceil&10^6/c_*\\
 S&10^{3500}/E_*&10^{3500}/E_*\\
 Z&10^{4350}/E_*&10^{6000000}\\
 G&10^{40}&2P^{360}
\end{array}
\]
Use the separator of L Section 2.1 if $h_*+1$ directions at a vertex have orders between 2 and $B_*$. Its exempt limbs have total size at most $h_*B_*$ and its other contacts remain regular. Otherwise (S1) there gives at most $(h_*+2)|D|+n/B_*$ nonleaf incidences out of any $D$. Delete original degrees above $10^{700}/c_*$ and the designated even vertex, if present. Nontrivial components number below $c_*n/10$ by (S1). Remove isolates. If there are $4t$ vertices with at least $10^4$ nonleaf neighbors in this forest, use the expanded-star scan in L with $k=9999$. Its inequalities hold since $2(2g+2)/k<1/4$, $8/(3k)<.01$ and $(2g+2)(3t+U)<kt/4$. Otherwise delete these fewer than $4t$ vertices and new isolates. Again the extra component count is below $c_*n/10$. The marked leaves have distinct parents, so at least $E_*n/2$ original pairs survive. Both incidence bounds use $c_*n>10^{2600}$ in the first column and $n/B_*\le c_*n/10^6$ in the second.

In the bounded case form the forest of successive branches on chains as in L Section 2.3. Its maximum degree is at most $h=10^4$, and it has at least $E_*n/(3h)$ vertices by charging along arms. Take $J=1006$. A maximal packing of paths on $J+2$ vertices has size $p>10^{50}c_*n$. Otherwise the vertex count would be at most
\[
 (J+2)p+2h^{J/2}(c_*n+h(J+2)p)<E_*n/(3h),
\]
using the center of each remaining tree of diameter at most $J$. Lift to the original chains, discarding the at most $c_*n$ lifts longer than $1/c_*$. Choose parity, trim and orient as in L. Among at least 503 internal branches of the selected parity lose at most two endpoints and a midpoint. There are 500 usable positive even positions, at least 240 strictly before the half length. Choose spare neighbors there. For the half lengths use bins $[L',2L')$ with $L'=500\cdot 2^b$. Fewer than $10^{10}$ bins suffice. Coloring lifts at distance at most three costs at most $2+h+h^2$ colors by ordering from the root, since an earlier conflicting lift is reached via the parent of the current top. A class of more than $10^{28}c_*n$ expanded paths remains. Take the $t$ cheapest in total original degrees and order them by half length.

For the live-target scan of L Section 2.4 use the same rule $u<.9x$ for the paying branch at left depth $u$. A separate payment puts the new target at depth $j-u$ for current deficit $j$. Each skip replaces a live target and each path change adds one. In $[2^r L',2^{r+1}L')$ the number of skips is at most $22\cdot2^r/(1-20/L')<23\cdot2^r$, since two skips on the same chain of replacements require at least $.1\cdot2^rL'$ advance on the right. Thus up to the next path change after $i$ completed paths, at most $93i+92$ branches have been used. For $i=1$ the 240 early choices suffice, including avoidance of the one live target. For $2\le i<100$ use $500\lfloor .9i\rfloor>94i+92$. For $i\ge100$ exclude the whole cell of each live target since
\[
             500\lfloor .9i\rfloor>250i+93i+92 .
\]
For $i<100$ we have $x<200L'$ and $y\le x+9200$, hence $j<420L'$. Since the final right depth is at least $tL'-1$, all early targets have been consumed by then. The final $U$ payments fit since $250(t+U)+93t+U<450t-500$. Thus for strip widths $X,Y$ the scan pays exactly $0,\ldots,X+Y+U-1$ and leaves only the right endpoint and at most $t+U$ extra right labels in the working interval, one extra per cell. The separator has L's separate disposition.

The expanded path sum of degrees is at most $2t/(10^{28}c_*)$ and the expanded star sum is at most $(2k+1)t10^{700}/c_*$, both below $S/10$. Thus the seed with immediate exterior and two-neighbor closure costs less than $S$. In the first column the number of earlier neighbors of an added vertex is below $10^{681}$ by (S1) and the absence of earlier leaf neighbors needing their first edge. Hence $4S10^{681}<Z/(3G)$ grid exclusions suffice. In the second use $4S^2<Z/(3G)$. Both columns have $10Z<n$. This proves the grid assertion, with parity options as in L.

Finally suppose the number of distinct parents is below $10^{-15000}n$ in the dense case. One parent has at least $10^{13499}$ leaves. The nonleaf tree has fewer than $10^{-15000}n$ ends. Removing its branches and the leaf parents leaves at most $10\cdot10^{-15000}n+1$ intervals containing at least $(10^{-1501}-2\cdot10^{-15000})n$ original degree-two vertices. One interval has length above $10^{13490}$. Use F Section 13.3 with this one supplier, $S'=10^{12500}$, $L'=10^{1000}$, $N=n-1$. On seven successive internal positions place
\[
              N-2,\ 3,\ N,\ 0,\ N-1,\ 1,\ N-3 .
\]
Give the supplier label 2 and fill right depths $4\le y<S'$ by its leaves, except for $v_i=L'i+(i\bmod 4)$, $1\le i\le S'/(10L')$. At each exception use a separate degree-two vertex, paying the missing deficit $v_i+2$ from a neighbor of the vertex at $v_{\lfloor3i/4\rfloor}$, where $v_0=3$. Give that neighbor left label $x_i=v_i+2-v_{\lfloor3i/4\rfloor}$. To ensure the $x_i$ are distinct, replace the offset $i\bmod 4$ if necessary by the first of $0,1,2,3$ avoiding the earlier labels in its ceiling class $\lceil i/4\rceil$. There are at most three exclusions and different classes are separated by $L'-6$. Each earlier vertex receives at most two such neighbors, and the last vertex of the seven receives only one. Leave four unused vertices on both sides of each fragment. The interval is long enough, and no other edge between labeled vertices is introduced. The six original deficits and the payments $y+2$ give exactly $0,\ldots,S'+1$. For $3\nmid i$ a spare neighbor is available, and at least $S'/(100L')$ such vertices have depth below $S'/5$. Their possible left labels $S'+j-v_i$, $0\le j<S'/10$, are above all $x_i$. This is a separate initial assignment, with no claim about extending the remaining tree.
\end{proof}

\section{Checking the common order}
We give the substitutions and margins for Theorem~\ref{O:th:main}. Use the second seed column, $n/2\le H\le n$, $\log_{10}H\ge3.99\cdot10^{10}$, and
\[
\begin{gathered}
 P=10^{600},\quad E=10^{-1510},\quad c=10^{-100}E,\quad
 \tau=P^{-11},\quad q=P^{-13},\quad \rho=P^{-330},\quad
 \delta=P^{-340},\\
 L_0=2P^{350},\quad G=2P^{360},\quad
 (C_0,Y_0)=(P^4,P^{3500}),\quad
 (C_1,Y_1)=(P^{3510},P^{14500}).
\end{gathered}
\]
Here $L_0$ is the supplier spacing $L$ in L. Set $\alpha=P^{-A}$, $\omega=P^{-2u}$, $z=P^{-3u}$, $v=P^{-6u}$ and $k_0=P^{7u}$.
\[
\begin{array}{lrr}
\toprule
 \text{Opening}&A&u\\\midrule
 \text{Leaves or first copies}&400&560\\
 \text{Second copies}&3900&2350\\
 \text{Forest}&29500&31000\\\bottomrule
\end{array}
\]
Do not reuse the older absolute lower bounds on $P$ or the earlier conversion $D<W$.

\subsection{Physical selections}
In leaf mode mark one leaf per parent of degree at most $P^{2.6}$, losing at most $2nP^{-2.6}<.01En$. In path mode use the same seven-vertex test at $Y_0$ as L, otherwise at least $10^{-1501}n/2$ leaves have parents of degree at most $Y_0$. Thus the second seed column has enough distinct parents whenever needed. Apply the two copy tests of L Section 3.1. The loss $2 C_i/Y_i<c/2$ and the distance-two bound
\[
 1/C_0+2/Y_0+(Y_0+1)(1/C_1+2/Y_1)<c/100
\]
give exactly the supply alternatives there. In the forest the preceding packing with $Y=Y_1$ gives $M_c\ge P^{-14504}n$ candidates. Stop by candidate count as in L Section 3.3 with threshold $P^{14502}$. Including seed and protection costs at most $2vn$ extra stops, since $S+k_0+3n/k_0$ with closure is below that allowance. A stop or a branch in their spanning subtree touches at most $Y_1+1$ candidates. Thus
\[
 2(Y_1+1)(M_c/P^{14502}+2vn)<M_c/2.
\]
More than $P^{-29007}n$ components contain a surviving candidate. Choose the $\lceil1000\alpha n\rceil+1$ smallest occupied components. Their total order is at most $2000P^{-493}n$. Each buffer has at most two directions leading to stops. The omitted subtrees and buffers cost less than $10^5P^{-493}n$ vertices and incidences by the same charging as in L. In particular this does not bound an individual component by its number of representatives.

In supplier cases the doubled deliberate count is at most $4n/Y_i+6n/k_0<vn$. Here $Y_i>P^{6u+1}$ and $C_i<k_0$. Filtering at $L_0^7$ and $H^{1/10}$ for heavy suppliers costs at most
\[
 2L_0^7 n/Y_i+4H^{1/10+10\gamma}+2k_0+2<cn/(100C_i),
 \qquad\gamma=.0066 .
\]
Used copies cost at most $100(C_i+10)\alpha n$, and the seven-vertex fragments at most $1000\alpha n$. The global omitted incidence fraction is below $P^{-370}$ in all modes, counting the seed and parity exclusions and excluding regular contacts. The first copy case has $A-\log_P C_i=396$, the second 390. In each row
\[
 10^{10}v(L_0^3+G)<\omega^2,\quad 10^{10}L_0\omega<\alpha\delta,\quad
 10^{40}(L_0^{-1}+P^{-370})<\delta .
\]

Use the V6 site ordering with L's promotions and the block width
$b=\lfloor H^{2.2\gamma}\rfloor$. The head and medium degree tests are still at $H^{1-\gamma}$ and $H^{1-10\gamma}$. All initial exterior and closure sites are promoted to heads, and only later medium sites need separation by $100b$. The head and medium shift bounds are respectively $H^{1.4\gamma}$ and $H^{13\gamma}$. Indeed $Z^2<H^\gamma$, and the respective grid costs are bounded by
\[
 1000(L_0^3+G)(H^\gamma+Z^2+1),\qquad
 1000(L_0^3+G)(H^{10\gamma}(b+1)+Z^2+1).
\]
All shifts fit $\omega^2H$, using the site count for light sites. These estimates include initial grid exclusions. At a supplier switch the two contributions relative to depth $y$ are at most $9000/L_0^4$ and $3H^{13\gamma-1/10}$, together below $1/L_0^3$. Thus L Section 3.4 gives $Q=\lfloor\alpha n\rfloor/(100L_0)$ offers with $\omega H<\delta\lfloor Q/100\rfloor$. The $L_0$ spacing, gap exclusions and path windows are unchanged.

\subsection{Trades and private reserve}
Use V5 Section 2 with the adjusted parent degree bound. In its partition proof $k_0\ll En$ and the extra loss $Y_1vn$ in the forest is negligible. There are at least $En/20$ eligible leaf-window parents before the head split if leaf windows are used, or the corresponding path supply of V5. The greedy exclusion at most $2+P^{2.6}$ still gives $\lfloor\tau H\rfloor$ windows. Use the same thinned groups of size or degree sum at least $P^{-3}H$, since $P^{-3}\ll E$. The independent-end count is at most $2P^{2.6}\tau H$, so the density changed at a point by the trades is bounded by $10^4 P^{3+2.6}\tau<P^{-5}$. The exceptional edge fraction is below $P^{-2}$. The head grouping still has margin $P^{-3}/2$ from vertices without contacts and single marginal error below $P^{-4}$.

For V5 Section 3 use $K=\lfloor10^{-20}(H-1)\rfloor$. The V6 Section 4 box bound gives ordinary designation rates at least $P^{-14}$, and rates for complete mark events are below $P^{-12}$ by $10^6q+q<P^{-12}$. Single-end proposals on paths use the original square roots. They are not complete marks. The kernel bound
\[
 10^9\,2^8 q/K^{k-1}<P^{-12}/(H-1)^{k-1},\qquad k=2,4
\]
makes the relative subtraction on a complete tuple at most $10^{10}P^{-12}/\tau<P^{-.9}$. Only the factor-two bound on the complete density is used. Single retained marginals are preserved exactly by the kernel identity. Replace $P^{-22}$ in the regular availability and strip caps by $P^{-12}$ (a sum of the few mark rates fits this also). The conditional activation and the pending-contact debit of V5 do not otherwise change. At both ends of marked pairs availability is at least $P^{-16}$ by the ordinary anchor rate and the unused grouping interval.

Even 24 packets have joint probability at least $(4^{-84}q)^{24}>P^{-315}$, and six compatible ordinary designations have probability at least $P^{-85}$ including a constant loss. The gate exclusions of V5 Section 3.1 discard at most $5H^\gamma$ candidates in one dimension. The V6 boxes of size at least $10^{-100}H^j$ therefore permit simultaneous lower targets $P^{-317}H^j$. Use the bounded-difference estimate below. The $10^4\rho H$ initial terminals including private misses, with the V6 contraction cost, exclude fewer than $10^{4030}\rho H<P^{-322}H$ scalar choices or positions. This affords the V6 multiplicity $10^6H^{j-1}$ and all sign, step and rotation exclusions. In particular the absolute slack $10^{1000}<P$ mentioned in V6 is unnecessary. Here the powers used for point rates pay at most $10^{100}$ individually and the contraction is paid separately.

\subsection{Direct application of the overlap bounds}
Use the forest strip $m=\lfloor P^{-31000}H\rfloor$, $T=1024P^{1360}m$, $s_0=m/P^{400}$. Then $1000T<\alpha H$, $\omega H<\delta m$, $10Z^2<s_0/3$, $750s_0<m/10$ and $2\cdot10^{-13}s_0<\delta m/10$. Use the dyadic split of L at $s_0$. Other openings use no strip. In all modes $3k_0+3<R=H^{.0034}$ and $z^{-1}<H^{.00140}$, with $W=H^{.0015}$ as in Lemma~\ref{O:lem:round}. The accuracy requirement here is $3H/W<zH/100$, rather than $z^2H$.

For (1), $A k_0<H^{.0052}$ since $\log_{10}(A k_0)\le 12+(11u+22)600$. Sum over at most $2H$ components. For $k$ numerical tokens with $k\ge3$, the rank $r$ has $r-1\ge(k-2)/3$. With one index and $k-1$ numerical tokens, $r\ge k/3$ and the component is fixed. Thus in either case the desired $H^{-.28(k-2)}$ holds with slack even after a factor $2^{k+2}$. For example one can use
\[
 2^{k+2}H^{.0052k-(k-2)/3}<H^{-.28(k-2)}/4\qquad(k\ge3).
\]
An unmarked pair without index has rank two, and a pair with index costs at most $H^{-.9948}$. Formula (2) with $d_C\le3c_C+3$, $\sum c_C\le2H$ costs less than $zH/100$.

For main branching rows use independently perturbed depths with atoms at most $2/(\sigma s_0)$, $\sigma=10^{-12}$. Both $2H/(\sigma s_0)$ and $H/(10T)$ are below $H^{.0005}$. Conditional on the base, the selected pivot depths have this atom bound given the others. At most $76^k$ role choices, $H$ mass and the extra index factor $1/(10T)$ when specified fit the same rank comparison. An isolated-edge row uses a uniform split, with weight at most $6/s_0$ at a given pair of depths. It has at most four tokens, and a specified index also gives the factor $1/(10T)$. Collision scores in these boundary rows cost below $10^{10}H/(\sigma s_0)<zH/100$ by a single unshared depth. Private rows of size at most six require a small refinement: the pair bound alone does not give $.28(6-2)\le1$. Their six forms are differences on four potentials. With three free potentials, a rank-two set contains at most three distinct differences up to sign (a triangle), so any four requests have rank three. Each resulting tuple has weight at most $10^6 q/(H-1)^2$ before assigning roles, by the designated prescriptions in F Section 4.4. There are fewer than $12^6$ role and sign choices. For two or three requests use the V6 pair bound. These estimates concern the ordinary private matching only.

By the V6 affine support count each token has at most $10^{25}(b+1)^2<H^{.030}$ neighbors. The marked partner mass per originating block is at most $20(H^{-\gamma}+bH^{-10\gamma})\le40H^{-\gamma}$. This uses one medium shift and at most $b$ light shifts as in (5). There are at most $10^{18}$ related blocks. Hence the last hypothesis of Lemma~\ref{O:lem:round} follows from
\[
                    10^{24}P^{32}H^{-\gamma}<H^{-.00659}.
\]
Delete tokens below probability $H^{-.030}$ and rows with related entries. The charge divided by $H$ is bounded by
\[
 R\left[10^8(b+1)(H^{-.030}+H^{.030-.28})+
          10^{23}H^{-\gamma}\right]<z/100.
\]
Crossing head contacts cost at most $10R(H/b+1)(1+H^{1.4\gamma})<zH/100$, since $.8\gamma>.0034+.00140$. There are at most $1000H$ available tokens, $H^2$ possible tokens and $H^{101}$ scores with targets at most $1000H$, as in V6. Width, regular and pending corrections and the grouped debits precede these deletions. Boundary hits on fixed positions cost at most $100(10vn+10Z^2)<zH/100$ in the main matching. Lemma~\ref{O:lem:round} now applies separately to main and private matchings on the same menus. This proves the $10zH$ error allowance used in L.

\subsection{Repairs}
Take $p=P^{-100}$. The four ordinary designations of a long or greedy list already give probability at least $P^{-60}$ by the compatible-role argument of V6 Section 8. Use the same selector conditioning as V5. Here $p$ is a list threshold and not a lower bound on every grouped-token probability. The shortest supplier and forest tests at $r_*=\lfloor Q/100\rfloor$ and $m/10$ satisfy $pr_*>10zH$ and $pm/10>10zH$, respectively. In the private and main lists use deviations $\min(z,P^{-318})H^j$. With $10^6H$ trials and changes at most $10^{15}(b+1)^2H^{j-1}$ the bounded-difference exponent exceeds $H^{.9}$ since $4(2.2\gamma)+2(.00140)<.1$. Thus all lists hold except with probability below $.01$. Add the two matching failures, the individual scales with total failure at most $2U^{-2}$ and the emergency tests with summed failure below $.01$.

For clarity, the prefix loss up to $h<T$ in the forest is at most
\[
 \min(6\kappa h,2\kappa s_0)+3\sigma U+4+
 2\cdot10^{10}\delta h\one_{h\ge m/10}+100zH\one_{h\ge s_0/3}.
\]
The support starts at $s/3$ and ordinary rows cannot pay below $m$. For $U\le h<m/10$ twice this bound is below $10^{-10}h$, using $zH/h\le6P^{-61600}$ when the last term occurs. Above that range the bound is below $ph/10$. The total early cost is below $\delta T$ apart from the separately budgeted trimming and matching errors. Above $T$ use the truncated first moment, including pending-parent losses. In supplier cases use $r_*$ and the offered neighbors. Thus V6 Section 8 with L Section 4.4 has at most $10^{15}(\delta h+\omega H)$ obstructions in long lists and $10^{15}\delta H$ in greedy lists. The unused pieces and their side branches have the same completion order because only a connected part of each piece was placed, and the shape has at most 38 vertices. Preserve the protected even vertex or the spare parity leaf as in V5, and the site exclusions of V5 Section 3. The resulting edits cost less than $10^{17}\delta H<\rho(H-1)$ per set. The counts and signed parity hypotheses are those of V6 Section 8. The retained private completion therefore applies. This proves Theorem~\ref{O:th:main} with the specified inputs.

\paragraph{What remains.}
The decimal logarithm of $E_5$ is between 19728 and 19729. In this joint schedule even $\delta^{-1}=10^{204000}$ exceeds $E_5$. At that order the nominal window count is positive ($\tau=10^{-6600}$), but the products for private rotations and the forest width are too small. In particular $m=0$. Even the present comparison $3k_0<R$ in the forest requires $\log_{10}H>3.82\cdot10^{10}$. Local estimates do not supply a uniform bound on the required high moments for arbitrary components. The standalone seed and rotation estimates do not assert their simultaneous completion.

\paragraph{A limitation of moment-only bounds.}
An index pin can force a large conditional row size even if the average row size is bounded. Take one row of size $d$ with private index $x$, and $d^2$ disjoint singletons, all with unit weights and disjoint from that row. The mean size tends to one but $\sum_{y\ne x}w(x,y)=d-1$. This simple example explains why (6) takes class bounds conditional on the test and why a uniform improvement needs more information about placements. It is not a counterexample to graceful labeling.

\proofpart{S}{Conditional placements and whole rows}
A graceful labeling of a tree on $n$ vertices uses every integer in $[0,n-1]$ exactly once and realizes every positive difference through $n-1$ exactly once.
\begin{theorem}\label{S:main}
With the inputs specified below, the construction gives a graceful labeling of every tree of order $n\ge 10^{10\,000\,000}$.
\end{theorem}
Write $E_0=1$ and $E_{i+1}=2^{E_i}$. Since $\log_{10}E_5$ lies between 19728 and 19729, this is still a height-six cutoff. Even a sufficient order of $10^{15400}$ would be above $E_4=65536$. We distinguish a bound strictly below $E_5$ from a tower of height at most four in this convention.

\paragraph{Inputs and organization.}
O, L, V5, V6 refer to the preceding parts. F is Folz \cite{F}. We retain V5 Section 1, including the sources there, the corrected pruning argument of V6, and the construction in O with its cited inputs except for the replacements given here. This includes the contributions of Younso, the leaf extension theorem of Liu and the underlying placements and completions in F Sections 3--8 and 13--16. Thus in the dense case there are at least $\eta n$ leaves and at least $\eta n$ nonleaves. We use the packet identities of F Section 4.2. The first proof of the joint bound uses only the scalar version of the rotation with independent packet coins. Section 7 gives a second proof that removes the private matching step. We give separate results with grouped coins to quantify the progress for smaller orders. All physical choices precede the random menus.

\paragraph{Joint schedule.}
Let $H$ be the working order after the initial strips have been removed and $M=H-1$. The opening bounds below give $n/2\le H\le n$, hence $D=\log_{10}H\ge9\,990\,000$. We use
\[
\begin{array}{ccccccc}\toprule
 &\eta&E&\tau&q&\rho&\delta\\\addlinespace[1.5pt]
 \text{fraction}&10^{-1501}&10^{-1510}&10^{-1540}&10^{-1650}&10^{-27500}&10^{-28000}\\
\midrule
 &p&\xi&z&k_0&\omega_f&U\\\addlinespace[1.5pt]
 \text{value}&10^{-6900}&10^{-7000}&10^{-108000}&10^{115000}&10^{-107000}&10^{600}
\\\bottomrule\end{array}
\]
Here $\tau$ is the window fraction, $q$ the private proposal parameter, $\rho$ the edit tolerance, $\delta$ the global loss parameter, $p$ the threshold for repair lists, $\xi$ the prefix tolerance in the forest, $zH$ an absolute error allowance, $k_0$ the component cutoff, $\omega_f$ the forest noise fraction, and $U$ the start of the scale analysis.

\section{One cutoff for suppliers and a linear shift bound}
Use the opening and window distinction of V5 Section 2. Put
\[
 L=2\cdot10^{30}/p,\quad G=10^5 L,\quad
 F=10^{35}GL/p,\quad C=10^{120}F/E,\quad B=10^{-100}E/F .
\]
Use the supplier and forest fractions
\[
 \alpha_s=10^{-40}\delta/C,\qquad
 \omega_s=10^{-25}\alpha_s p/L,\qquad
 \alpha_f=10^{-130}\delta E/F^2 .
\]
Here $\delta<10^{-40}p$, $p<10^{-100}$, $F>10^{1600}$. The precision of prefix tests is set by $p$, while global losses are charged to $\delta$. The following are sufficient margins for this section with $H\in[n/2,n]$, and $\omega$ the noise fraction of the chosen exit.
\[
\begin{gathered}
 10^{10}F H^{.273}<Bn,\quad \alpha_s n>10^6 F,\quad
 10^{10}G/k_0<\omega,\quad C<k_0<10^{-40}\delta n,\\
 10^{10}H^{.124}<\omega H,\quad H^{.076}>10^{12}L,\\
 10^{10}(S_{\rm seed}+k_0+n/k_0)<10^{-90}En/F^2
 \quad\text{in the forest}.
\end{gathered}                                                    \tag{G1}
\]
Here $S_{\rm seed}$ bounds the seed with exterior and closure or the full exempt limbs. For a supplier opening fix $H=n-\lfloor\alpha_s n\rfloor$ before classifying sites. Use original degrees before cuts, with at most $4H^{.073}$ heavy vertices before special promotions. Assume the head and medium shift bounds indicated below.

\subsection{Supplier selection}
If at least $En$ distinct parents have leaves, use leaf windows. Otherwise use path windows. In the latter case test all vertices having at least $F$ leaf children, rooting the tree at a nonleaf. If the combined number of these leaf children is at least $Bn$, take the seven-vertex start with leaves as supply. Otherwise there are at least $(\eta-B)n/F$ distinct parents. In either mode the forest seed can therefore use $E_*=E/F$.

In either window mode also allow supply at a vertex from its child subtrees of orders between 2 and $C$, called limbs. Test all vertices with at least $F$ limbs. If their combined limb count is at least $Bn$, use copies. To handle nesting, delete from the lists every limb containing another tested supplier. Each deletion can be charged to a nearest descendant supplier with no tested supplier strictly between it and the owner of that limb. This charges each descendant at most once. Since the number of suppliers is at most the original list total divided by $F$, discarding also all suppliers now below $F/2$ loses at most $2/F$ of that total. Remaining limbs are disjoint, singly attached, and contain no selected supplier.

In either supplier exit protect a parity choice as in V5, sacrificing at most one limb or one spare leaf before allocation. Discard heavy suppliers with fewer than $H^{1/5}$ entries at cost at most $4H^{.273}$, using heaviness before promotion. A supply of at least $Bn/2$ remains, each surviving list of size at least $F/3$. Allocate half of each list rounded down. Begin with a largest eligible heavy supplier if one exists and continue in decreasing allocation order. Choose only the shortest initial segment covering $S=\lfloor\alpha_s n\rfloor$. Each chosen allocation has at least $F/7$ entries, so there are at most $7S/F+1$ chosen suppliers. Only these are deliberate supplier sites. Additional cuts and high-degree sites are still made by the old rules. A selected limb has order at most $C<k_0$ and no interior site, since closure cannot first enter it and a rooted cut at threshold $k_0$ cannot occur in it. Save the parity component outside the used copies as in V6. If a copy contains an even vertex in leaf mode, set that copy aside first. When all even vertices are sites use prescribed site parities. If the supplier of a sacrificed copy is not chosen, protect the component of its designated even vertex after the cuts, or prescribe its parity if it becomes a site. No used copy can be inside that protected component since every used copy attaches to a chosen site. Process the protected component last, fixing the other even vertices there to even labels so the balancing parity is known in advance. Use the spare leaf in path mode.

\paragraph{Ordering and gaps.}
Use the alternating original-degree and selected-supplier requests with closure, placing the first supplier at local zero. Use a local grid of step $G$ with parity offsets. The first $i$ supplier requests use at most $4i$ sites including closure. Earlier medium exclusions leave their holes available to every light site. Thus in increasing final label order the $i$th supplier has local shift at most
\[
 1000G(i+1)+H^{.124}{\bf1}_{\{\text{an eligible heavy supplier exists}\}} .
\]
Indeed all first $i$ requested suppliers meet this bound, using the separate medium shift bound when needed. This does not require other interleaved sites to be light. The total site count is at most $2(7S/F+1+3n/k_0)$, so shifts at nonmedium sites are at most $1000G(7S/F+2+3n/k_0)$. Consequently every shift is below $\omega_s H/100$ by (G1) and the definition of $F$. Keep the full allocations for consumption in increasing actual label order, truncating only the last one.

At a switch with right depth $y$ we have $y\ge(i-1)F/7$ and, when the heavy term occurs, also $y\ge H^{1/5}/3$. Thus the cumulative gap size is at most $y/(10^5L)$. The gap scan of Part L Section 3.4 works as follows. For $1\le i\le\lfloor S/(10L)\rfloor$ use right depths $v_i=Li$ in copies, and $Li\le v_i\le Li+L/10$ in the seven-vertex start. For the latter take $v_0=3$ and
$x_i=v_i+P(v_i)-v_{\lfloor3i/4\rfloor}$ with $P(y)$ denoting the assigned original supplier label. Only three earlier indices from the same ceiling class can conflict. The possible $x_i$ lie in at most two intervals of width $L/10$ because only one switch is possible in the block. Earlier gap targets are $L$-spaced and sites are $(G-1)$-spaced. Thus a choice is possible before processing the gaps of that block. For a gap $h$ the previously chosen $x_i$ are below $h/2$, since they are at most $h/4+2L+h/(10^5L)+2$ and $h\ge F/7$. Among the first $\lfloor h/(12L)\rfloor$ indices retain those not divisible by three. There are at least $h/(30L)$ proposals $h-v_i$. The $v_i$ are $.9L$-spaced, so each old gap removes at most four indices including its used index and the exclusions for $L$-spacing. The total number lost is at most
\[
                 2+2h/G+4h/(10^5 L)<h/(60L).
\]
Hence all gaps are filled. The $S/(100L)$ surviving offers and the bound $20(1+r/L)$ on the number of $x_i$ in an interval of length $r$ follow as before. Monotonicity bounds overshoots by the last shift plus two. Sites, gaps, overshoots and bounded end exceptions therefore cost less than $\omega_s H$ fixed entries apart from the $x_i$. Used copies cost at most $100(C+10)\alpha_s n$, and buffered path fragments at most $1000\alpha_s n$. Unnecessary allocations consume no copies. Path fragments use the V5 degree-two intervals, of total length at least $(\eta-2E)n$ with at most $10En+1$ intervals before sites. Site and omission losses still fit these bounds.

\subsection{Failure of the tests}
If no supplier exit is taken, then for any vertex set $D$ the sum of numbers of original nonleaf neighbors satisfies
\[
 \sum_{x\in D}d_+(x)\le (F+2)|D|+n/C+Bn .                     \tag{G2}
\]
Indeed there is at most one parent direction per vertex. The rooted subtree of vertices with descendant order above $C$ has at most $n/C$ terminal vertices, so the sum of positive excesses of its child counts over one is bounded by $n/C$. The remaining nonleaf child directions are exactly the tested limbs. The failed limb test proves (G2).

For shape selection only, in leaf mode retain one leaf per parent and delete other leaves. In path mode retain all leaves. Call this tree $T'$. It has at least $En$ designated leaves and the original nonleaves remain vertices of $T'$. In path mode the failed leaf test bounds leaf incidence on $D$ by $F|D|+Bn$ and in leaf mode one per parent suffices. Thus
\[
       \sum_{x\in D}\deg_{T'}(x)\le (2F+2)|D|+3Bn .
\]
Delete vertices of degree above $4F+4$ in $T'$. Their degree sum is at most $6Bn$ by applying this inequality to those very vertices. There are now at most $1+6Bn$ components and at least $.9En$ intact marked edges. The internal-degree packing of Part O, Section 3.2, with degree bound $4F+4$ yields $M_c\ge10^{-80}En/F$ disjoint candidates of a single shape. Missing leaves are restored immediately, before genuine cuts and placements. The ambient neighbor bound in that supplement was used only for subsequent protection, which we replace next.

Apply the virtual stopping construction of Part L Section 3.3 with threshold $100F$ representatives. Include the genuine sites, seed and parity exclusions as additional stops. There are at most $10(S_{\rm seed}+k_0+n/k_0)$ such additional stops. The stops and branch vertices of their spanning tree form a set $D$ of size at most twice the combined stop count. A candidate meeting $D$ costs a vertex of $D$. A candidate adjacent to $D$ through a nonleaf of the original tree costs an incidence in (G2). If the candidate vertex is itself an original leaf, its only neighbor belongs to the same connected candidate, so that case was already counted. The loss is therefore at most
\[
            (F+3)|D|+n/C+Bn<M_c/2 .
\]
This gives more than $10^{-84}En/F^2$ occupied components off stops. Keep one candidate per such component. Choose the $\lceil1000\alpha_f n\rceil+1$ smallest occupied components by order, assuming $\alpha_f n\ge10$. Their total order is below $2000\cdot10^{-46}\delta n$ by averaging. Omit the pieces, their immediate buffers and the directions at buffers containing no stop as before. This stays within those components. There are at most two exposed edges per buffer. Vertices and incidences cost less than $10^{-40}\delta n$ in total. This use of (G2) also protects the leaf-window parents in the forest. Their loss through adjacency to a site is bounded by the right side of (G2) on the site set, because each parent is a distinct original nonleaf. Any original degree filter for exchange costs is separate.

\subsection{Shifts and the two error scales}
The grid calculation supplies shifts of order $\omega H$. Here is the corresponding improvement of Folz Claim 14.2. Put $R=\lceil\omega H\rceil$, and for a contact write $a_i$ for the probability of the unperturbed rounded label $i$, extended by zero off $[0,H-1]$. On this interval it is the cell integral of a density with absolute Lipschitz constant at most $10^3$. Indeed, only uniform marginals and the $U$ trades and their reflections or reversals enter at contacts. The density of $t/2$ equals $4(1-2x)_+$, continuous at the cutoff, and $t$ has density $2(1-x)$. The $V$ trades occur away from contacts. Subtraction of old and addition of exchanged marginals have bounded coefficients by the trade construction. Thus $|a_i-a_j|\le10^3|i-j|/H^2$ for legal indices.

With triangular symmetric noise $e=e_v-e_0$, the folded contact at zero site has mass $\mathbb E[a_{j-e}+a_{e-j}]$ at $j>0$. For a nonnegative shift $c\le R$ the actual signed contact has mass $\mathbb E[a_{j-e+c}]$. When the last index is legal, $|j-e|$ is legal and its distance to $j-e+c$ is at most $c$. The resulting upper error is at most $10^3 R/H^2$ per contact. For $.79H<j\le H-1-4R$ the same comparison works in both directions. For $c=-1$ the only additional bin is $j-e=H$, contributing at most $10/((R+1)H)$ by the peak atom of the noise, besides the Lipschitz error. Hence the aggregate estimate retains the V6 precision. The V5 width comparison for contacts now uses $V(h-R-4)-V(h)$ as an upper error. Its sum telescopes to at most $R+4$ just as for complementary-edge shifts. A nonpositive raw contact costs only the end strips of width $O(R)$.

Finally, in supplier exits the total number of fixed labels of type $x_i$ is below $\alpha_s n$, and each individual raw label has atom at most $10/H$. Use this global count instead of $L^{-1}$ in the probability of a fresh rank and in the full repair charge. Only the long-prefix estimate needs the local bound $20(1+r/L)$. There the V6 incidence count gives the former error bound with $\delta r$ replaced by $(\delta+L^{-1})r$. In particular
\[
 10^{15}((\delta+L^{-1})r+\omega_s H)<pr/10
 \qquad(r\ge\lfloor S/(10^4L)\rfloor)
\]
by the chosen constants. For shorter supplier repairs the same prefix estimate at that lower cutoff bounds the total loss. The global missed edge count is bounded separately by the total score and the omitted incidence estimate. In the forest there are no $x_i$, and all fixed site labels can be charged by their total count in the prefix estimates containing the additive $\omega H$ term. Positive grid spacing still controls small-scale fixed hits as in Part O.

\subsection{Checking the grid and omissions}
For supplier cases set $H=n-\lfloor\alpha_s n\rfloor$ before classifying sites. For the forest use O Section 4 with its second-column rules,
\[
 E_*=E/F,\quad c_*=10^{-2100}E_*,\quad B_*=10^6/c_*,
 \quad S_{\rm seed}=10^{3500}/E_*,\quad Z=10^{60000}.
\]
Here $S_{\rm seed}$ bounds both the cost of the seed with its exterior and closure, and the separate exempt-limb cost in the separator alternative. The scans and packing in O use $t=100U$, $g=250$. The comparisons there hold since $c_*n>10^{2600}$, $\log_2(1/c_*)<10^6$, $4 S_{\rm seed}^2< Z/(3G)$ and $10Z<n$. The separate star step remains $10^{30}$. The two strip widths in the scan are bounded by the seed cost, giving the stated lower bound on $H$. Specifically
\[
 L<10^{6931},\quad G<10^{6936},\quad F<10^{20802},\quad
 C<10^{22432},\quad S_{\rm seed}<10^{25812},
\]
\[
 \alpha_s>10^{-50472},\qquad \omega_s>10^{-64329},\qquad
 \alpha_f>10^{-71244}.
\]
These imply (G1), including $10^{10}G/k_0<10^{-108054}$.

Heads have original degree above $H^{.977}$ and medium sites are the remaining sites with degree above $H^{.927}$. Heavy means either class. Promote all initial forest exterior and closure sites and the special center to heads. Promote the first supplier when present. Use block size $b=\lfloor H^{.048}\rfloor$. Keep the site construction of V6 Section 3 and L Section 4, using step $2G$ above $2Z$ in the forest. At most $5H^{.023}$ heads occur. With at most $5i+1$ excluded grid positions due to $i$ earlier sites, and $202b+5$ additional exclusions per earlier medium at a new medium, the two shift bounds follow from
\[
\begin{split}
 2Z+1000G(H^{.023}+S_{\rm seed}+2)&< H^{.024},\\
 2Z+1000G(H^{.073}(b+1)+S_{\rm seed}+2)&<H^{.124}.
\end{split}
\]
The initial fixed edges are charged by their number, at most $S_{\rm seed}$, since a later site has at most two earlier neighbors. Only the separator has shift $-1$. In the forest the light sites cost at most $2Z+1000G(S_{\rm seed}+3n/k_0+2)$ in shift. The total number of forest fixed entries affecting the main matching is below $100(S_{\rm seed}+k_0+3n/k_0+Z^2)<zH/10^6$. In supplier exits the count apart from $x_i$ uses the preceding scan. The omitted vertices and edges, including cuts, parity protection, opening and buffer losses but excluding the regular contacts, total less than $10^{-30}\delta H$ in either exit. Here a site costs one vertex and fixed edges between sites cost at most the site count. This does not charge the original degrees of sites.

\section{A conditional law for the leaf window}
Keep the component partition and center selection of V5 Section 2. In leaf mode discard parents of degree above $10^{1520}$ at cost at most $2\cdot10^{-1520}n$. Charge missing marked edges by omitted incidences, removed parents by site count, and in the forest use (G2) to exclude contacts at their parents. In leaf mode use the mobile exchange. In path mode use the degree-two intervals and test whether at least $\eta n/4$ leaves are incident with sites, even after the seven-vertex start. If so use the internal and site-leaf exchange. Otherwise at least $\eta n/4$ mobile leaves remain for the mobile exchange. The smaller threshold $Bn$ alone gives no such lower bound on site leaves. In leaf mode internal degree-two vertices may be absent entirely.

For the mobile exchange the estimate for leaves by branch and contact degrees in V5 now has additive error $2+10^{-28}\delta H$ for components without a contact. Component contributions to any of the three supplies are at most $2k_0$, so the same independent three-way partition retains at least a sixth of each by the variance bound there. In leaf mode split parents first by presence of a head contact and then take a larger color class of the tree bipartition. There remain at least $En/100$ windows with nonadjacent parents. In path mode retain at least $\eta n/600$ candidates with spacers. Take $m_0=\lfloor\tau H\rfloor$ windows and thin the exchange groups as in V5 at threshold $10^{-1520}H$ in number or degree sum, using the first crossing.

In leaf mode remove only each selected child when forming the alternating complementary components. Give each removed child its own independent uniform rank. The parent stays in the component. In path mode continue to remove all four vertices as in V6. The number $s_{\rm ind}$ of mobile edges with independent ends before trades is now $m_0$ or $5m_0$, respectively. In particular the V5 trade rates with $s_0$ there replaced by $s_{\rm ind}$ require at most $10^{-15}$ of any old density, since $8\cdot 40\cdot5\tau/10^{-1520}<10^{-15}$. The total mobile degree incident to trade positions is below $10^{-1518}H$. Even counting all edges incident with window parents at the degree cutoff, the exceptional mobile fraction in V5 (B) is below $10^{-12}$. The aggregate label and length density identities of the exchange table are unchanged.

\paragraph{Keeping the parent.}
Condition on the common noise $e_0$ in the middle half of its range as in V6 Section 5. Let $\phi\ge1/3$ be the probability of this event. At a leaf window let $f(a)$ be the raw parent probability given just $e_0$ and $g(x)$ the independent raw child law. Given the entire raw exterior, including parent value $a$, use
\[
   g(x)-\frac{w(a,x)}{\phi m_0 f(a)}
   \quad\text{at }x,\qquad
   \frac{\pi_A(a)}{\phi m_0 f(a)}
   \quad\text{for a pending child}.                              \tag{C1}
\]
Here $w$ is the signed array of V6 Section 4, with $\sum_xw(a,x)=\pi_A(a)$, the anchor probability. Off the support of the correction keep the original law. Use independent draws given the exterior. In the legal interval $f,g\ge1/(5H)$ and the bound on $w$ below gives a change of less than half the original child mass in either direction. Thus (C1) is a probability law even for signed $w$. It is normalized for each exterior separately, so all exterior edge laws, including any parent contact, are preserved. Averaging first over the parent and then over $e_0$ produces exactly the required debit. Outside the middle half do nothing. The four-vertex subtraction is unchanged.

In O (1)--(2) condition also on the complementary ranks. The parent then has its own noise with atom at most $1/(\omega H)$, and a specified complete child given the exterior costs at most twice its original law conditional on $e_0$. A pending flag can be bounded by one if the parent is already being tested. A complete child alone obeys the same bound after integrating its unspecified parent. Thus all tuple estimates there continue to hold. Conditioning the denominator of (C1) on the shared rank could destroy its lower bound. The pending-parent prefix estimates use the actual marginal in (C1) and a restoration is charged to a change at the parent as before.

\paragraph{Order of corrections.}
For (C1) root each ordinary component away from the selected children, charging any restoration to its parent. For a pending path keep both central endpoints, and traverse the remaining mobile forest after removing pending windows. The only neighbors of its fixed endpoints in this forest are degree-two spacers. A spacer has at most two earlier neighbors in total, even if shared. Every other vertex has at most its predecessor and a site contact. Apply the fresh rules of F Section 14.5 with the raw tests exposed first. An internal edge of a restored child is charged at the child. These rules also apply to branching components in path mode.

\paragraph{Grouping head contacts.}
Let $\ell_i H$ count the contacts at head $i$ and $t_i$ sum the masses of rank exchanges at those endpoints. The exchange formulas in V5 give $\sum_i t_i\le 100s_{\rm ind}$, since a contact center of mobile degree $d$ receives $5s_i/d$ and each vertex has at most one contact. Include site-leaf exchanges in the same bound by the determinant 12 in V6. The mass at an individual label at an untraded contact before fresh corrections is at most $1/H$. The exchanged part adds at most $10t_i/H$ in aggregate at site $i$. The fresh probability at each vertex is bounded by
\[
 10^6(\omega+\alpha_s+T/H)
\]
using the global fixed count, the V6 forward calculation and $T=0$ in supplier exits (replace $\alpha_s$ by $\alpha_f$ in the forest). The cutoff $T$ below satisfies $T/H<10^{-71000}$. Hence the ordinary head pair demand $b_i(y)$ of V6 Section 7 is at most $(1+\delta)\ell_i+10t_i/H$. Deleting pending uses only decreases the demand here. Pre-grouping joint availability $a_i(y)$ is at least $1-10^{-1630}$ at positive demand by the individual mark estimates below. Emergency and individual colors have disjoint support from these pairs. Consequently
\[
 \sum_i\sup_{y:\,b_i(y)>0} b_i(y)/a_i(y)
 \le (1+10^{-1620})\left((1+\delta)\sum_i\ell_i+5000\tau\right)
 <1-10^{-1515},
\]
with empty suprema zero. Here at least $En/20$ regular vertices have no contact by the pre-thinning supply, and $n/H-1<10^{-30000}$. Use these suprema for the disjoint intervals of V6, activating each pair on the initial segment of its required length. The unused interval gives single entries at tail contacts probability at least $10^{-1520}$. This argument charges the total exchange mass, avoiding a uniform loss at every contact.

\section{A shorter rotation for the private reserve}

Use the displacement coordinates of Folz (F), Sections 3 and 4.2. The six columns for paths are the pairwise differences of four potentials. Ports in different columns, including those with opposite displacements, are distinct physical objects. The packet identity of F releases a row of active ports by regrouping their packets.

\paragraph{Rotation assertion.}
In the path reserve give all packets whose port has absolute displacement $d$ one common activation coin of mean $q$, independently for different $d$. Use the V5 rule requiring no competing ordinary proposal at any packet position. Suppose $0<q\le 10^{-40}$, $K=\lfloor10^{-20}(H-1)\rfloor$, $H\ge 10^{1000}$, $a=q/2$ and
\[
                     K a^{10}\ge 10^{60}\log H.
\]
Except with probability below $.001$, the rotation in F Lemma 3.1 works simultaneously for every list of $s\ge3$ requests per column in $[-K,K]$ with row-compatible sums, distinct active requested ports in each column and intact requested packets, even after arbitrary damage to $D$ other packets, provided
\[
                      s+D\le 10^{-50}K a^{10}.                 \tag{P1}
\]
All new ports have absolute displacement at most $6K$. The original independent activation coins give the same assertion with $a^{14}$ throughout, by a scalar version of the construction below. These are statements about the rotation step of the private reserve.

\paragraph{Activation.}
In path mode there are no head gates on the private marks. At a position the competing ordinary offer probability is at most $10^6\sqrt q$ by the ordinary load bound, allowing either endpoint of an anchor. A failed endpoint still counts as an offer. There are at most twelve packets in a group and at most 84 positions in a packet. The event that the whole group is active has probability at least $q(1-1008\cdot10^6\sqrt q)\ge a$. Different groups use disjoint coins and disjoint positions. We may thin these events independently to probability $a$ for the proof. Actual packet activation is still tested separately in each packet after its common coin, so every ordinary designation probability and every individual packet probability and hence the signed subtraction are unchanged. Disjointness of packet positions remains deterministic. Store the common coin at the block of the first anchor endpoint of the first column port with displacement $+d$. The new support maps from a packet entry to that position have the form $\mathrm{const}\pm t$, where $t$ is obtained from the entry by undoing its signed multiplier. There are at most $2\cdot6^2\cdot12\cdot2$ such affine branches before inverses, with absolute slopes between $1/7$ and $7$ including inverses. They fit the million-map count of V6 Section 7 alongside $2\cdot 6^3\cdot12^2\cdot4$ earlier branches and the anchor translations. No indicator needs the competing offers of the other packets in its group. The all-active event is used only for lower bounds.

\paragraph{Two transfers.}
Keep the ordering, partial sums and perturbations of F Lemma 3.1. For one column write $x_i$ for the requests, $y_i$ for the entries of the initial released rows and $T_i$ for the discrepancies. Thus $T_{i+1}-T_i=y_i-x_i$, $|T_i|\le 2.2K+2$ and $|y_i|\le 1.4K+2$, with cyclic indices. First choose the perturbations solely to obtain fresh $y$ rows. Each scalar determines at most six new ports since it occurs in at most three columns on each of two consecutive differences.

Independently for each column introduce integer variables $R_i\in[-K/10,K/10]$ and set
\[
            z_i=x_i+R_{i+1}-R_i,\qquad B_i=T_i-R_i .
\]
First exchange $y$ for $z$ with discrepancies $B$ and then $z$ for $x$ with discrepancies $R$. Indeed $B_{i+1}-B_i=y_i-z_i$. To check the exact inventory, a transfer with input $u$, output $v$ and discrepancies $A$ satisfying $A_{i+1}-A_i=u_i-v_i$ releases rows
\[
             p-q'=v_i,\quad p-r=A_i,\quad p-t=-A_{i+1}.
\]
Increase $p$ by $u_i-v_i$ and put the shifted rows back. The two auxiliary lists rotate while the other three columns are fixed. Thus the input is consumed and the output freed. Every intermediate $z_i$ is released once and consumed once. All displacements fit since $|B_i|\le 2.3K+2$ and $|z_i|\le1.2K$.

Apart from column orientation signs, the five auxiliary columns in the two transfers use
\[
\begin{array}{c|cc}
 & z\text{ to }x & y\text{ to }z\\ \hline
 p-r &R_i&B_i\\
 p-t &-R_{i+1}&-B_{i+1}\\
 q'-r &R_i-x_i&T_i-x_i-R_{i+1}\\
 q'-t &-R_{i+1}-x_i&-T_{i+1}-x_i+R_i\\
 t-r &R_i+R_{i+1}&T_i+T_{i+1}-R_i-R_{i+1}
\end{array}                                                    \tag{P2}
\]
An entry in the first two rows is counted once per physical column. For any one $R_i$ there are eight unary entries and three entries on each adjacent pair, including $z$ in the latter count. The unary entries $R_i,-R_i$ and $B_i,-B_i$ each cost just one group, so at most six unary tests remain. All the equality exclusions in a fixed physical column are proper. In each of the first four rows the two families have opposite coefficient signs on their indexed variables. In the last row the unordered adjacent pairs are distinct for $s\ge3$ and again the signs are opposite. The $z$ entries have distinct consecutive differences. Different rotations use disjoint variables, and the earlier $y$ rows have distinct nonzero coefficient vectors within each column by F. Exclude equality at the last choice on which its difference depends, even if both entries still depend on later choices.

\paragraph{Order of choices.}
With independent coins each scalar of $R$ requires at most $8+2\cdot3=14$ fresh port tests. With grouped coins choose $R$ in cyclic order, leaving the last three variables for a joint choice. Each earlier scalar determines at most $6+3=9$ tests. A scalar test here has slope $1$ or $-1$. The final three variables have at most 30 tests, six unary per variable, three per internal adjacent pair and three at each external end. For $s=3$ they form a triangle with no external ends. In every sublist of coefficient rank $r$ there are at most $10r$ tests. Indeed a connected component on $l$ variables linked by binary tests has rank at least $l-1$, and full rank $l$ if it has any unary test. Without unary tests the path has at most $3(l-1)$ tests, or the triangle has nine. With unary tests a proper connected part of the path has at most one external end, costing at most $6l+3(l-1)+3=9l$. The whole path costs at most 30, and the triangle at most 27. Sum over components.

\paragraph{A uniform supply of joint choices.}
We detail why the exponent ten suffices even after arbitrary deletions. This argument also works for a scalar with at most ten tests (or fourteen with independent coins and exponent fourteen). For the grouped case write the at most 30 tests as affine integer forms in the final three variables, testing absolute values. Merge identical forms up to sign. In an integer box of side $m=\lceil10^{25} a^{-10}\rceil$ lying inside the allowed cube, discard points with any coinciding absolute values. At least $m^3/2$ points remain by exclusion of at most 900 proper hyperplanes. Let $X$ count successful remaining points for a list of length $b$. Then $\mathbb E X\ge m^3 a^b/2$. For a fixed first point, group second points by the nonempty subset of their tests that hit groups of the first point. If its rank is $r$, choose a basis, prescribe its signed targets in at most $(2b)^r$ ways and solve for $r$ pivots. This gives at most $(2b)^r m^{3-r}$ second points. Their joint success probability is at most $a^{2b-10r}$. Disjoint pairs contribute zero covariance, so
\[
 \frac{\operatorname{Var}X}{(\mathbb E X)^2}
 \le 4\cdot2^{30}\sum_{r=1}^3\left(\frac{60}{ma^{10}}\right)^r<.01 .
\]
For a scalar use the same bound with dimension one. For independent coins the test identity includes the column and the signed displacement, so the same upper bounds apply using exponent fourteen and $m=\lceil10^{25}a^{-14}\rceil$.

Translate the box $[0,m-1]^3$ by $100mj(1,4,16)$ for $0\le j\le\lfloor K/(20000m)\rfloor$. All boxes fit. Every nonzero coefficient vector with entries of magnitude at most two has nonzero dot product with $(1,4,16)$ by its last nonzero coordinate. Thus any one forbidden equality involving this choice intersects at most one box, since its variation within a box is at most $6m$. For each pair of test indices and either sign, a fixed box has overlapping possible signed ranges with at most one box in the other index, by the same spacing. Greedy selection gives at least $K/(10^8m)$ boxes with pairwise disjoint tested groups. Use direction 1 for scalar boxes. By independence and the binomial lower tail, except with probability $\exp(-K/(10^9m))$ or less at least $K/(4\cdot10^8m)$ such boxes succeed. At most $(1000H)^{100}$ test lists are required since the coefficients are bounded and only the integer intercepts, signs and columns vary. The union failure is below $.001$ under the hypothesis. This argument is uniform before any greedy choices, including the choice of requested lists.

At a step at most 60 physical entries involve the chosen variables after the initial $y$ stage. All auxiliary, intermediate and requested entries together number at most $100s$ (six columns, with $s$ requests, $s$ initial entries, $s$ intermediate entries and $10s$ other entries per rotation). While choosing the initial perturbations, check only the $y$ entries against each other, the requests and damaged packets, since every later entry involves a new variable. Fewer than $10^6(s+D)$ equalities need exclusion at any step, counting used and damaged ports. Each removes at most one box. By (P1) a successful box remains. This proves the rotation assertion. In particular $q=10^{-1650}$ works in this assertion for paths already at $H\ge 10^{19500}$, with a linear allowance exceeding $10^{-17000}H$ for $s+D$. This example concerns just the activation needed for rotation.

\paragraph{Larger choices at polynomial cost.}
For grouped coins we replace the two tests involving $Ka^{10}$ by the weaker requirements below.
\[
    \nu=9+3/1000,\qquad Ka^\nu\ge 10^{60}\log H,\qquad
                 s+D\le10^{-50}K a^\nu .                         \tag{P3}
\]
Take the last $\min(s,1000)$ variables jointly. At most $b_0=9003$ tests remain. A proper connected part on $l$ variables of an open path with a unary test has at most $6l+3(l-1)+3=9l$ tests, the whole path has at most $9003$, and a closed cycle at most $9l$. Without a unary test each component with $l\ge2$ costs at most $3l$ for rank at least $l-1$. Thus every sublist has at most $\nu$ times its rank in tests.

Use $m=\lceil10^{12}a^{-\nu}\rceil$. Fewer than $b_0^2$ proper coincidence hyperplanes are removed. For a fixed first point classify the second points by the actual rank of all their hits, then choose just a basis of those hits, costing at most $b_0^r$ choices for rank $r$. The basis and its signed targets fix $r$ pivots, and the rank already bounds the number of common groups. Overcounting by the choice of basis is harmless. Hence relative variance is at most
\[
              4\sum_{r=1}^{1000}(2b_0^2/10^{12})^r<.001 .
\]
For $k=1000$ translate in the truncated integer direction $v_i=100k^3+4k^2 i+i^2$, $1\le i\le k$. Every nonzero integer vector with $\ell^1$ norm at most four has nonzero dot product with this direction. Indeed vanishing forces the coefficient sum to be zero by the leading term. The remaining positive and negative multisets each have size at most two. Reduction modulo $4k^2$ forces equal sums of squares, then equal sums, hence equal multisets. This covers differences of gradients even at a choice made before all variables are fixed.

The step $100m v$ with $0\le j\le K/(10^{15}m)$ fits since $\max v_i<2\cdot10^{11}$. Any equality varies by at most $4m$ within a box. Since $2b_0^2+1<10^9$, at least $K/(10^{24}m)$ boxes with disjoint tests remain. With failure at most $\exp(-K/(10^{25}m))$ there are at least $K/(4\cdot10^{24}m)$ successes. Every test has at most two indices, bounded coefficients and one intercept of magnitude at most $10H$. There are fewer than $(1000H)^{30000}$ lists, so joint failure is below $.001$. Even comparing $14000$ moving entries to $100s+D$ entries costs fewer than $10^7(s+D)$ boxes. This proves (P3). For $q=10^{-1650}$ and $H\ge10^{15400}$ it permits $s+D\le10^{-14930}H$.

\section{Standalone reserves made from whole rows}

\subsection{Path reserve}
Let $H=M+1\ge10^{15400}$, $q=10^{-1650}$ and $\rho=10^{-15300}$. There is a random matching of path rows as in F Section 4.1, with anchor pairs $A$, supplied labels $P_s$ and lengths $D_s$, determined by at most $10^5H$ independent Bernoulli trials. All initial anchors have gap $g=\lfloor.499M\rfloor-\lfloor.500M\rfloor$. Every supplied label in $[0,M]$, every absolute length in $[1,\lfloor.8M\rfloor]$ and each anchor with first endpoint within $.04M$ of $\lfloor.500M\rfloor$ and second endpoint at signed gap $g$ has mark probability at least $10^{-62}q$. At each numerical label or length position the total probability of use in its own kind is at most $3q$. There is a signed array on $[0,M]^4$ of sup norm at most $10^{70}q/M^3$ preserving the individual label and signed successive difference marginals of the expected row measure.

With probability above $.99$, all edits of size at most $\rho M$ in symmetric difference per set admit an exact new matching on the edited sets if they obey F's range and label distinctness rules, the counts $|P_s|=2|A|$, $|D_s|=3|A|$ and the parity of the sum of lengths against the sum of anchor endpoints. Only lists with at most six compatible designations will be used. This assertion makes no claim about arbitrary bounded lists in F Lemma 4.2(i). Edited anchor endpoints can be arbitrary in $[.45M,.55M]$ subject to these conditions.

\paragraph{A bounded collection of proposals.}
Use the packets and displacement bands of V6 Section 4 with $K=\lfloor10^{-20}M\rfloor$. Here activate whole groups of absolute displacement with independent probability $q$ and give them priority. Thus the preceding rotation proof applies directly with the same lower probability $a=q/2$.

For each allowed designation of F Section 4.3 preselect 100 legal completions in its box. The fixed positions of the designation consist of both endpoints for an anchor, or its one label or absolute length otherwise. Call every other position free. We can choose these completions with free positions disjoint among the 100 alternatives for any one designation and with every position used by at most $10^{60}$ proposals in all. Positions distinguish labels from lengths throughout.

\paragraph{Control by blocks.}
The collection of proposals can be chosen with the following locality property. There are at most $100H$ designations, with at most 100 types per position. Use the potentials in F Section 4.3 before translation. When the prescribed displacement is $t$, the two fixed potentials are $0,t$ and the two free ones have common target $\alpha t$, with $\alpha$ equal to $1/2$, $1/15$ or $14/15$. For $\epsilon=10^{-24}$ use
\[
 U=\lfloor(\alpha+\epsilon)t\rfloor+j,\qquad
 V=\lfloor(\alpha+3\epsilon)t\rfloor+3j,\qquad 0\le j\le9000.
\]
All choices are within $K/100$ of the original targets. A proper affine equality for coinciding labels, zero lengths or equal absolute lengths within a row eliminates at most one $j$. Its gradient in the free potentials has coordinates of magnitude at most two, so whenever nonzero its dot product with $(1,3)$ is nonzero. An equality with zero gradient is ruled out by the same fixed-entry checks as in F. In particular two remaining signed lengths beside a prescribed length sum to $g$ minus that length, which is nonzero. All free positions vary in $j$, taking any prescribed physical value at most twice, allowing a sign. At most $100+2\cdot 6^2\cdot99<9001$ values can be lost while selecting 100 completions with disjoint free parts for a given designation. Choices for different designations need not be coordinated.

Each physical position on a given role, allowing the two possible signs for an absolute length, differs by at most two from an affine function of $t$ with absolute slope between $\epsilon$ and two. Indeed the slopes arise from differences among $0,1,\alpha+\epsilon,\alpha+3\epsilon$. Include both ends for anchors. There are fewer than $10^8$ such functions over all roles, types and choices of $j$, since there are at most 100 types, 9001 choices and at most fourteen signed positions per row. At a fixed position they therefore permit at most $10^8(1+4/\epsilon)<10^{60}$ proposals, as required above.

Partition both numerical ranges into blocks of $b\ge1$ consecutive integers. Store a proposal coin in the block of its designated numerical value (first endpoint for anchors). A block meets proposals whose positions all lie in a union of at most $10^{44}$ blocks. For each of the fewer than $10^{16}$ pairs of functions the possible $t$ form a subset of an interval of length at most $(b+4)/\epsilon$, and the second image meets fewer than $10^{27}$ blocks. Include both directions and the incident packet groups, which use the smaller affine count proved above. This symmetric neighborhood includes the blocks of all the relevant stored coins. To determine all marks of a block requires at most two such steps, the second to test competing proposals at the other positions of a proposed row. Consequently each block reads at most $10^{88}$ blocks of trials, and is read by at most that many. These counts are uniform in $H$ and $b$. They concern the standalone marks before any further authorizations for tree placements.

Propose each preselected row independently with probability $10^{-60}q$. Keep it if it meets no other proposed row and no active packet. Intersection means sharing any position. Distinguish different designations of the same row as competing proposals. Every kept row has exactly one designation. Its indicator looks at its own trial, directly competing trials and the packet groups at its positions. A position has at most $10^{60}$ proposals and one packet, so both the trials per position indicator and the position indicators per trial are below $10^{125}$. There is no recursive removal. Conditional on proposing one row, the union bound for conflicts is at most $14q$. This proves the stated mark bounds.

\paragraph{Signed array.}
Apply the seven kernel averages of F Section 4.4 to the expected rows, grouping by the possible boundary coordinate and side. Every initial row has at most one label within $.005M$ of either boundary. For each label or signed successive difference, fix the shift of that coordinate at zero or tie the two involved shifts together, respectively. Average over the three free shifts in $[-K,K]$, restricting the boundary shift, if free, to point inward. All compositions remain in the interval. Write $U_f$ for each average and replace the expected row measure $\nu$ of the group by $\nu-\prod_f(1-U_f)\nu$. Take convolution on the integer lattice, with initial arrays extended by zero and fixed kernels inside each boundary group. The averages commute and the product has zero marginal at each $f$. Each first average costs at most $3q/K^3$ at a point by the label or length bound, and further averages contract the sup norm. The factor $9\cdot 2^7$ fits the claimed constant. The original nonnegative measure gives exactly the desired anchor, supplied-label and absolute length loads since every outcome is a matching.

\paragraph{Simultaneous lists.}
For at most six compatible prescribed designations, with $b$ distinct requests, the probability all occur on kept rows is at least $(10^{-62}q)^b$. Choose one preselected proposal per request successively. Avoid the fixed positions of every other request and all positions of the earlier chosen rows. At most $12+35<100$ choices are lost by disjointness of the free positions, and fixed parts are compatible by construction. Given that these proposals are drawn, a union bound on further proposals and active packets gives survival probability above $1/2$.

Use the preparation, opening, sign, central borrowing and padding lists of F Section 4.5. Each list on $j=1,2,3$ variables has at least $10^{-100}H^j$ candidates after the deterministic exclusions, and at most $10^6H^{j-1}$ candidates through any one moving position. These are the boxes of V6 Section 4. In particular, at a new anchor take the internal labels within $.01M$ of $.40M$ and $.60M$. The three signed length gradients are pairwise independent. For a nonzero sign correction the two moving magnitudes are distinct. Each list asks either for at most six compatible ordinary designations or for at most six fresh packet ports. Repeated packet groups increase the latter probability. Thus the expectation exceeds $2\cdot10^{-480}q^6H^j$.

We only need many choices surviving deletion. For each list greedily select candidates with disjoint sets of trials, including those required for testing competing proposals. The number excluded per choice is at most $10^{260}H^{j-1}$ by the two incidence bounds $10^{125}$, six requests and the multiplicity $10^6H^{j-1}$. For a port test include the packet group coin. Thus at least $10^{-370}H$ independent indicators remain. Each succeeds with probability at least $10^{-372}q^6$. The elementary binomial lower tail gives at least $10^{-10700}H$ successes except with probability below $\exp(-10^{-10650}H)$. Take a union bound over $(1000H)^{100}$ lists and combine with the rotation event before fixing edits. Within any one list a specific designated position can occur on at most one successful sampled candidate, since its required proposal coins are included in the tests. For different designation types at the same position the competitors are tested too. The same claim holds for a given packet. This makes the lower bound useful even though the sample was only linear in $H$.

\paragraph{Repair budget.}
Use the exact procedure of F Section 4.5 starting with the complete matching. Remove any affected ordinary row and the whole of any damaged packet. With the additions there are at most $10^4\rho H$ initial uncovered entries. The preparation through each initial entry opens at most five intact rows and yields at most 25 new entries. Assign roles and signs as in F. Exchanging two length roles in one additional row corrects the two odd errors when present, and reversing signs on selected lengths corrects the even errors. The sum of absolute discrepancies before sign adjustment is at most $10^4 M$ per initial terminal by the preceding entry bound and the ranges. Splitting each required half discrepancy into pieces of magnitude at most $.01M$ as in F uses fewer than $10^8$ rows per initial terminal, allowing for the odd correction. Zero terminals require no operations.

\paragraph{A potential for the return to the centers.}
Give an entry of displacement $t$ potential $(|t|/K)^{13}$ if $|t|>K$, zero otherwise. In a row prescribed at such a $t$ the other five entries have total potential below $.95$ times its potential. In fact two free potentials are within $K/100$ of the same target. Besides the prescribed difference there are two differences to each endpoint and one between the free potentials. Relative to $|t|$ the first four absolute differences are bounded by $.51$ in the midpoint case, and otherwise by $.944$ twice and $.077$ twice. The last difference is at most $.02K$. Thus both $4(.51)^{13}$ and $2(.944)^{13}+2(.077)^{13}$ are below $.95$. If $|t|\le K$ all other entries have zero potential. This calculation uses displacement from the signed centers on both sides of an opening.

Each noncentral repair takes the companions of the new row, then the other entries of their designated rows. The designation determines the companion's role and sign on both sides. The potential contracts twice, so the total decreases by more than $.09$ at each such repair. The initial potential after sign correction is at most $10^{16}\rho H (M/K)^{13}$, with $(M/K)^{13}<10^{264}$. Each repair produces at most 25 terminals, including those of zero potential. Therefore the noncentral and central steps together, the number of physical positions touched, damaged packets and final requests including padding are all below $10^{320}\rho H$. This pays also for the preparation and sign uses. The simultaneous lists still have choices after removing all previously used rows and damaged packets, since even $10^{10}\cdot10^{320}\rho H<10^{-10700}H$. In this count charge a touched row by all of its positions and a touched packet by the packet itself. Subtracting terminal lists from the central rows now gives equal counts and compatible sums for the borrowed ports. Pad to at least three with fresh complete rows if needed. The required $s+D$ is below $10^{-14980}H$ and fits (P3). Release the borrowed ports and put back padding, completing all edited sets.

\subsection{Leaf reserve without head authorizations}
Here is the leaf version at
\[
             H\ge10^{14000},\qquad q=10^{-1650},\qquad
             \rho=10^{-13700}.
\]
Use positive labels in $[1,M]$, one anchor, one supplied label and one absolute length in $[1,\lfloor.8M\rfloor]$ per row. Initially require $A\cap D_s=\varnothing$. The same bounds on individual mark probabilities, trial counts and block participation hold for all these labels and lengths. The signed array has sup norm below $10^{70}q/M$. With probability above $.99$ any edits of size at most $\rho M$ per set preserving ranges, disjointness of the two label sets, equal counts and parity of the length sum against the total label sum have an exact matching. The edited sets need not preserve $A\cap D_s=\varnothing$.

Use the triangle packets of F with independent coins of mean $q$ per packet. Their label and absolute length bands are disjoint. For every allowed prescription of F use just the first free potential $U$ in the preceding construction. The proper equalities now include label against absolute length in a row. In $x-a=d$ with one entry prescribed, these equalities are proper because a prescribed label is positive and a prescribed length nonzero. The same 9001 choices give 100 alternatives with disjoint free positions, here avoiding even numerical equality across the two kinds among free parts. Each previous alternative excludes at most eight choices. The slopes of moving roles have magnitude at least $10^{-24}$. Keep the same independent proposal probabilities and isolation rule, adding a conflict between an anchor and a length at the same integer, including conflicts with active packets. A supplied label and a length remain compatible. At most twice the earlier incident proposals and packet coins at a position need inspection. The loose bounds $10^{125}$ and $10^{88}$ still hold by the displayed affine counts. The survival probability given a proposal exceeds $1-30q$ and the simultaneous argument for six compatible designations still works since each avoided numerical position excludes at most one alternative. There are now three averaging forms, one free shift per form and at most five boundary groups. This proves the signed bound as well.

For ordinary borrowing the two companions in any proposed new row have distinct numerical values by F's exclusions. Sign correction uses two distinct magnitudes in the sole length column, and parity already makes the discrepancy even. Central borrowing and padding use only active packets. The same independent samples prove the list estimate since $10^{-10650}H$ still dominates $10^4\log H$. Each noncentral prescription has only two other displacements, both bounded by $.944|t|$, so the potential argument gives total cost below $10^{320}\rho H=10^{-13380}H$. Finally use the triangle rotation with at most eight tests per scalar, as in O Section 3.1. Each slope is $\pm1$. From at least $K/6$ choices retain at least $K/(6\cdot65)$ with disjoint packet sets. The simultaneous lower tail over $(100H)^{100}$ lists gives at least $10^{-13300}H$ successes except with probability below $.001$, since $Kq^8>10^{-13221}H$. Exclude each equality at the last variable in its difference. At most $10^6$ times the cost bound in scalar exclusions or damaged choices is affordable. This proves the leaf assertion. This version does not provide the conditional authorizations for pending head contacts.

\section{Local overlap tests at two precisions}
In this section $R=H^{.0116}$ bounds the size and individual score of a row. Use $W=H^{.0029}$ for the rounding horizon and $\zeta=10^{-28500}$ for the relative error. The assertions concern the schedule at the start, independently of the standalone reserve.

\begin{lemma}\label{S:round}
Use the setting of O Section 2, with at most $H^2$ possible tokens, at most $1000H$ available, and at most $H^{101}$ nonnegative scores with targets $C_0\le1000H$. Suppose each row size and each score value are at most $R$, each row is screened for shared trials, $p_x\ge H^{-.046}$, $w(x)\le p_x$, and each token has at most $H^{.0711}$ related tokens, including itself. Let the marked pairs be disjoint in each row. Require
\[
 u_{xy}\le H^{-.93},\qquad
 w(S)\le H^{-\max(.93,.30(k-2))}\quad(k=|S|\ge3),\qquad
 \max_{x,y}\sum_{z'\sim y,\ z'\ne x}\frac{a_{xz'}}{p_xp_{z'}}\le H^{-.0226}.
\]
Here $a$ and $u$ are respectively the marked and unmarked pair loads. Except with probability below $.01$ over availability, there exists an available matching with all errors below
\[
                       \zeta C_0+zH/10.                        \tag{R1}
\]
\end{lemma}
\begin{proof}
As in O Section 2 use $q_0=200000$ factors in the moment expansion. By O (3) a meeting of a new row with $j$ exposed tokens costs at most $H^{.13j}$ times the largest extended load, before normalization for pins. Indeed $q_0 RH^{.0711+.046}<H^{.13}$. We can use the bound even for a prescribed subfamily, counting all the extensions in that family. In centered products only lists without isolated occurrences contribute. Ordering a spanning tree from each root forces meetings at half or more of the steps. Expanding the differences, choosing the order and the meeting steps costs at most $(4q_0)^{q_0}$. An unrestricted step costs at most the original load when unexposed, with exposed steps bounded separately. For uncentered products add the two bounds at each step.

For a normalized singleton the marked one-exposure cost is at most $q_0RH^{-.0226}$. The unmarked cost is bounded by $H^{.046+.13-.93}$ and multiple exposures by
\[
           H^{.046}\sum_{j\ge2}H^{.13j-\max(.93,.30(j-1))}.
\]
The largest exponent in the sum occurs at $j=4$ and after $j=5$ the ratio is $H^{-.17}$. The total meeting bound is below $H^{-.0109}$. The probability of any normalized load above $1+10^{-5}/W$ is below
\[
     H^2(4q_0\,10^5 H^{.0029-.0109/2})^{q_0}<.001 .
\]
Divide by this common load ceiling.

For two pins the sum over meetings before paying for the pins is at most
$\sum_{j\ge1}H^{.13j-\max(.93,.30j)}<H^{-.53}$.
For marked pairs use centered moments and deviation $H^{-.15}$ at this stage. The failure bound is $H^4(4q_0 H^{.15-.53/2})^{q_0}<.001$. Paying for the two pins gives at most $H^{-.0226}+H^{-.058}<d/2$ with
\[
  d=10^{-21}/(W^3\log H),\qquad s=H^{-.075},\qquad
  A_k=H^{-.13-.09(k-3)}\quad(k\ge3).
\]
For unmarked pairs use uncentered moments, each step costing at most $2H^{-.53+.092}$. For $k\ge3$ the uncentered cost is at most $2H^{-.30(k-2)+.046k}$ by summing the geometric meeting series. Thus failure at $s/2$ or $A_k/2$ costs at most
\[
 H^4(4H^{-.363})^{q_0}+\sum_{k\ge3}H^{2k}
          (4H^{-.032-.164(k-3)})^{q_0}<.001 .
\]

For a score use the trivial load bound one through two exposures, then the higher estimates. Including the score multiplier $R$ gives a meeting cost below $H^{.28}$, since the costs for $j\ge3$ use the maximum in the hypothesis. The centered failure at $a=zH/100>H^{.989}$ costs below
\[
 H^{101}(4q_0)^{q_0}(1000H^{1.28})^{q_0/2}a^{-q_0}<.001 .
\]
The common division costs at most $10^{-5}C_0/W$ in addition to this absolute error.

Apply L (L1)--(L3) with $e^{T'}=10^4W$, multiplying the surviving weights by $1-10^{-4}/W$, using $a_c=a$. The same disjoint-pair calculation with the row size $R$ gives
\[
\begin{split}
 V_1&\le10^4W(4d+5R^2s)<10^{-15}W^{-2}/\log H,\\
 V_2/A_2^2&\le10^4W(2RA_3/s+R^2s)<H^{-.04}\quad(A_2=d,s),\\
 V_k/A_k^2&\le10^4WR^2 H^{-.09}<H^{-.063}\quad(k\ge3).
\end{split}
\]
For scores $b_c\le2R^2$ and $V_c\le4000HR^4 T'$. The sum in (L2) is at most
\[
 1000H H^{-10^6}+2H^4 e^{-H^{.04}/8}
  +RH^{2R} e^{-H^{.063}/8}+3H^{101} e^{-H^{.92}}<1 .
\]
The division, scaling and terminal residual together cost at most $.001C_0/W$ plus the one absolute availability error, and L gives two more errors of size $a$. Since $1/W<\zeta$, this proves (R1). In particular nowhere do we require $H/W<zH$.
\end{proof}

\section{Joint application and repairs}

\subsection{Private menus}
Return to the V5 Section 3 menus with independent packet coins, $K=\lfloor10^{-20}M\rfloor$. Use (C1) in leaf mode and V6 Section 5 on paths. Each permitted ordinary designation has probability at least $10^{-1700}$ by $q(K/(1000M))^j$, $j=1,2$. The two separate endpoint proposals of a path use the original square roots. All complete mark probabilities, including packet contributions, are below $10^{-1640}$ by $10^6q+q$. For the signed array,
\[
         10^9\cdot2^8q/K^{k-1}<10^{-1570}/M^{k-1}
         \quad(k=2,4).
\]
Thus relative subtraction on the product inside the legal interval is at most $10^{10}10^{-1570}/\tau<1/2$. The pending contact debit, gated exclusions and the restriction on supplied labels are exactly V5 Section 3 and V6 Section 4. In particular all permitted edits avoid occupied sites. The ordinary degree and load calculations precede the screening of whole rows. Use the factor $1-\delta$ for regular placements. The fresh and omitted losses above are small enough for this factor, and in V6 (3) the mark loss can be replaced by $10^{-1630}$.

Only the original V5 menus are used in this joint argument. The scalar rotation uses at most fourteen packets on paths by (P2) and eight on leaves by O Section 3.1. Conditional on selectors the probability for each packet exceeds $4^{-84}q>10^{-1701}$. Distinct packets then have independent activation by the separation of bands. Thus fourteen packets succeed with probability above $10^{-23814}$, and at most six compatible ordinary designations give at least $10^{-10210}$, allowing constant losses. Use the V6 boxes of size $10^{-100}H^j$ for the ordinary steps, central borrowing and padding, with the V5 gate exclusions of at most $5H^{.023}$ choices in the one-dimensional leaf test. Scalar rotation lists use slopes $\pm1$ on $[-K/10,K/10]$. Consequently simultaneous targets $10^{-24000}H^j$ suffice for all these tests. We justify concentration below. The potential proof in the standalone argument applies to any F prescription with two free potentials on a path. A leaf prescription has one free potential and only two other differences, bounded by $.944|t|$ for $|t|>K$. Hence the same $.95$ bound holds for leaves. With at most $10^4\rho H$ initial terminals, including private misses, at most $10^{320}\rho H$ entries are involved. Even $10^8\cdot10^{320}\rho H<10^{-24000}H$ pays for the multiplicity per excluded position, damaged packets and all scalar equality exclusions. This is why fourteen independent activations suffice here.

\subsection{Boundary and overlap hypotheses}
In the forest use the shapes, slopes, cell size $250$, individual scales and $\sigma=10^{-12}$ of O Section 3.2. Set
\[
 m=\lfloor10^{-99400}H\rfloor,\qquad
 T=1024\xi^{-4}m,\qquad s_0=10^{-7100}m,\qquad \kappa=10^{-13}.
\]
These give $1000T<\alpha_f H$, $\omega_f H<\xi m$, $750s_0<m/10$, $2\kappa s_0<\xi m/10$ and $10Z^2<s_0/3$. No boundary scales are used in supplier cases. Use V5 Section 4 with exponent four as in O. The factor $1-\delta$ and the label and length point estimates keep their global parameter. In (B) the contact shift term now telescopes with $R_{\rm noise}=\lceil\omega_f H\rceil$ as above. In the truncated moment, cutoff error, (C) and isolated-edge trimming use $\xi$. More explicitly the lost tail is bounded by $(512m/T)^{1/4}<\xi$ and the mean width by $2\xi T$. The integrated excess in (B) is bounded by $10^7(\delta r+\omega_f H)+10^4\epsilon_X rV(r)$ with $\epsilon_X<10^{-12}$. For $r\ge m/10$ we have $\omega_f H<\xi r$ and $\delta<\xi$, so the isolated remainder and trimming bounds of O hold with error $2\cdot10^{10}\xi r$. Below $m$ ordinary length mass is zero. Use the dyadic split at $s_0$ as in L and the individual checks of O with $U=10^{600}$. The small-scale fixed hit estimate uses grid spacing at least $10^{30}$, $S_{\rm seed}/Z<10^{-30000}$ at depths above $Z/2$, and the cell exclusions already counted in O.

Use the notation of Lemma~\ref{S:round}. The size and scores satisfy $3k_0+3<R$. With $A=10^{12}/(\omega\tau)^2$ in O (1) we have $Ak_0\le 10^{332092}<H^{.0333}$. An unmarked numerical pair, or $k\ge3$ numerical requests, costs at most $2^{k+2}H^{1-.9667r}$, with $r=2$ for the pair and $r=\lceil(k+1)/3\rceil$ otherwise. In particular $r=2$ covers $k=3,4,5$ with exponent $-.9334$. Each three additional requests cost another $.9667$ in the exponent. With an index the exponent is $-.9667\lceil k/3\rceil$ by restricting the component. Both estimates meet the lemma with room to add the other families. The collision bound O (2) costs at most $10^{25} k_0^2/(\omega\tau)^4<zH/10^4$.

For branching rows use $2H/(\sigma s_0)<H^{.011}$, $H/(10T)<H^{.011}$ and at most $76^k$ choices of roles. The same argument applies with $.989$ in place of $.9667$ by conditioning on the base, using the atom bound at just the pivot depths and the uniform index factor. Isolated-edge rows have at most four entries, any two numerical ones fixing the split with weight at most $6/s_0$ and any index contributing $1/(10T)$. Collisions cost at most $10^{10}H/(\sigma s_0)<zH/10^4$. For ordinary private rows the bound $10^6q/M$ suffices for two and three entries. Any four of six different potential differences have rank three, so O Section 5.3 gives the stronger $12^6\cdot10^6q/M^2$ for four to six.

\paragraph{Counting token identities.}
A position has at most $10^4(1+H^{.023})$ possible tokens. Indeed the only unbounded choice besides the numerical position is the identity of a head, of which there are at most $5H^{.023}$. There are only constantly many anchor ends, marks, designation types and main roles. Tail contacts use single entries. Individual-scale colors never enter this matching. Thus the total is at most $10^8 H^{1+.023}$, including indices. The V6 affine support proof still gives at most $10^{18}$ related blocks and hence fewer than $10^{30} H^{.023}(b+1)<H^{.0711}$ related tokens per token. For a fixed marked pin and one block of possible partners, the signed shift determines the site, with at most one medium and $b$ light shifts. Its contribution is at most $20(H^{-.023}+bH^{-.073})\le40H^{-.023}$. At each end of a mark $p_x\ge10^{-1700}$ by the unused interval or ordinary anchor rate. Therefore the normalized neighborhood sum in the lemma is at most $10^{24+3400}H^{-.023}<H^{-.0226}$.

Remove tokens below $H^{-.046}$ and rows using related entries. By summing loads, the loss divided by $H$ on each score is at most
\[
 R\left[10^8 H^{.023}(H^{-.046}+H^{.0711-.93})
                   +10^{24}H^{-.023}\right]<z/10^4 .
\]
In the marked term the first token is a single label, anchor or length, with at most $10H$ choices. Head crossings cost at most $10R(H/b+1)(1+H^{.024})<zH/10^4$. The available token count, score count and targets are as in O. Fixed forest hits were bounded in the grid check. We can thus use Lemma~\ref{S:round} on the main and ordinary private matchings on the same menus. Including screening, each error is below $\zeta C_0+zH$. In particular the private misses are fewer than $10^{-28490}H$ after also counting ordinary objects to accuracy $zH$, as each row accounts for at most six objects. The edit argument above has room for these misses.

\subsection{One realization and the final counts}
Apply the simultaneous list construction of V6 Section 8 with the new threshold $p$. For the greedy and long tests at most four ordinary designations suffice. The four rates give joint probability at least $10^{-6810}$ after the compatible-role and gate checks. This covers a parity choice, the two lengths for a prescribed path anchor with ordered endpoints, and all the supplied-label and length tests of V6. A supplied label has its ordinary probability on either gate outcome. Candidate losses from coincidences of moving distances are bounded as there. The anchor and supplied label in a long leaf test use different positions. Use the supplier threshold $r_*=\lfloor S/(10^4L)\rfloor$, so $zH<10^{-10}p r_*$ and $zH<10^{-10}pm$. For all ordinary and private lists and counts, including prefixes and private object counts, use deviation $zH^j$. At most $10^6H$ trials with single influences at most $10^{15}(b+1)^2H^{j-1}$ give bounded-difference exponent above $H^{.78}$, since $4(.048)+216000/D<.214$. Thus over at most $(1000H)^{101}$ tests failure costs below $.01$. Combine with the two matching failures, the individual-scale total below $2U^{-2}$ and the emergency tests of O with total failure below $.01$. The emergency pairs use disjoint positions and at least $.18h$ trials before testing the two $10^{-4}$ colors, including the fixed grid and seed exclusions. Independence here is only across the pairs at a fixed deficit.

Count deficits strictly below $h$ in each prefix, including the paid grouped contacts. In (R1) each ordinary prefix target is at most its length by the fractional capacities, including the marked-parent debit. Hence the extra relative loss is at most $\zeta h$ on a prefix of length $h$, and $1000\zeta H$ on a global score. In the forest the missing count up to $h<T$ is bounded by
\[
 \min(6\kappa h,2\kappa s_0)+3\sigma U+4+
 2\cdot10^{10}\xi h\one_{h\ge m/10}+
 (\zeta h+100zH)\one_{h\ge s_0/3}.
\]
Indeed individual scales start at $s/3$, main boundary scales at $s_0/3$, and ordinary edges have zero load below $m$. Twice the bound is less than $10^{-10}h$ for $U\le h<m/10$, since $zH/h\le6\cdot10^{-1500}$ when present. For $h\ge m/10$ the loss is below $ph/10$ by $s_0/m=10^{-7100}$ and $zH/h\le 20\cdot10^{-8600}$. Thus the fresh isolated edges pay the deficits below $T$ in order using the emergency and ordinary lists. The early expenditure is at most $3\cdot10^{10}\xi T$, well below $\delta H$.

For $h\ge T$ in the forest the ordinary prefix and pending-parent bound before screening is $10^8(\delta h+\omega_f H+\xi T)$ by V5 (B) and the mean width estimate. In supplier cases use the fixed-hit calculation following (G2) down to $r_*$ and at $r_*$ for all shorter repairs. Including previous expenditures and the multiplicities in V6, at most
\[
       10^{15}\big((\delta+\xi+1/L)h+\omega H\big)<ph/10
\]
choices are obstructed in each long list, substituting $r_*$ for shorter supplier prefixes. In particular the relative error does not need to be smaller than $z$. In the global estimate use the total count of fixed $x_i$ instead of $H/L$, and the global order and pending scores. The global count of long repairs is bounded by the total unpaid edges outside pending windows since their internal lengths use only the short reserve. The old comparisons $1/L<\delta$ and $\omega_s H<\delta r_*$ would both fail here. All omitted incidences, strip losses, unmatched orders and pending losses fit the $10^9\delta H$ estimate of V6 Section 8. Here one also uses the $1-\delta$ scaling and charges a missed regular component by at most twice its order. Thus at most $10^{15}\delta H$ choices are obstructed in a greedy list. There are at least $10^{-1710}H$ expected pending windows by the ordinary anchor supply.

The remaining steps are V6 Section 8 and L Section 4.4. Complete long lengths in decreasing order, then grow omitted components and buffered pieces from their connected assigned portions. Each buffer has at most two further predecessors and each subsequent side branch has only its parent. Use the protected even vertex, site parities or the spare leaf as appropriate. With $a$ pending windows, the sets of remaining labels and lengths have sizes $ka/2$ and $(k-1)a$ for $k=2,4$. Subtracting assigned edges gives exactly F's parity condition since an internal path label counts twice. The symmetric differences, by counting consumed marks and using the three cardinalities, are below $10^{17}\delta H<\rho M$ per set. Private completion applies. This proves Theorem~\ref{S:main} with its stated inputs.

\paragraph{Remaining scale obstruction.}
At $H=2^{65536}$ the standalone path reserve and the earlier standalone seed estimates can be studied separately. The joint parameter $\alpha_f H$ is less than one, the forest width $m$ vanishes, and the prescribed $k_0$ exceeds $H$. Even the condition $3k_0+3<H^{.0116}$ alone needs $\log_{10}H>9.91\cdot10^6$. A further reduction must address the cost of cutting the tree and controlling the simultaneous placements. The next section shows how whole rows can also simplify the joint proof without changing its order.

\section{Eliminating the private matching step}
We give a second implementation at the joint order. It replaces the private rounding application by the whole rows of Section 4. Keep the same main matching. There are two compatibility issues, namely head authorizations and independent colors at individual scales.

\paragraph{Supplier openings with pending heads.}
These use leaf rows. The head shifts $c_i$ are distinct, nonnegative and $(G-1)$-spaced. Apply V5's independent selector in each block. A paired anchor $a$ and length $d=a-c_i$ in that block require opposite outcomes of one fair gate. Each unpaired anchor or length requires one outcome of its own fair gate. Supplied labels have no gate. Use the following modified proposals.
\begin{itemize}
\item Forbid a supplied label at any head shift. No final edit needs such a label since these are assigned sites. Also forbid $a-|x-a|=c_i$ for every head in each preselected leaf row $(a,x)$. This additional exclusion is possible with the same 9001 trials for the free potential. For a fixed anchor or length the supplied label and the tested difference are affine of slope $\pm1$ on each sign interval. For fixed $x$ the second expression is $x$ if $a>x$, and $2a-x$ otherwise. Each nonconstant image has span below $20000<G-1$, so fewer than ten additional choices are lost. Packet positions already avoid all these exclusions since their central bands have separation much larger than $H^{.024}$.
\item Test packets with their independent proposal coins and all their required gates. A proposed ordinary row must pass its two gates and avoid every competing ordinary proposal and incident packet proposal, whether those competitors passed their gates or not. For this version use conflicts only within each numerical kind. Opposite sides of an enabled gate cannot occur together. In particular any authorized pending head anchor rules out the paired length. Retain the original rule excluding repeated numerical values within a single proposed leaf row.
\end{itemize}
Given the selectors each row's two gates are distinct. Within and across all packets the gates are distinct by separation of bands. Every individual row and packet thus has a fixed conditional probability independent of the selectors. The signed array is computed from this new expected matching. In particular the pending debit at $d$ is exactly $\sum_i\lambda_i\pi_A(d+c_i)$ over permitted in-block mates as in V6. All marginal estimates use this identity before fresh corrections.

In the ordinary repair tests first exclude moving supplied labels equal to a head shift and moving anchor-length pairs that could be gated together. Only the prescription of $x$ requires both an anchor and length. It costs at most one extra value of $a$ per shift, since $x$ is not a head shift. The other leaf prescriptions move the supplied label with unit slope. This costs at most $10^3H^{.023}$ in the one-dimensional tests. For greedy lists omit head shifts as label choices as well. For given selectors call fixed designations compatible if they use distinct positions within each kind and never require opposite outcomes of a common gate. Given at most six such designations, select their preassigned rows successively. Avoid all other fixed positions, earlier chosen positions and the gate mates of all these positions. A position and its mate exclude at most two alternatives since free parts are disjoint. At most $2(12+35)=94$ alternatives are excluded. The resulting gates are independent. The probability that all $l$ chosen proposals survive is at least $(10^{-1718})^l$ by the two fair gates and the union bound on competing proposals. Packet activations conditional on selectors are independent with rates at least $q2^{-84}$. Use the eight-test triangle lists with this lower bound and the joint repair budget $10^{320}\rho H$.

\paragraph{Individual scales in forest openings.}
Here there are no pending head contacts. At every label of depth at most $m/10$ use an independent uniform variable. An ordinary proposal touching such a label must have that variable below $10^{-6}$ to be kept. Use this extra test only on the row itself, with competing proposals still counted unconditionally. At most one label per proposal is affected by F's boundary property, and no packet can be affected. Use the resulting unconditional mark law in the kernel. After computing fractional boundary loads assign individual and emergency label colors to disjoint intervals above $10^{-6}$ of the same uniform, leaving the rest for the main matching when unmarked. This fits by the $.99996$ bound of O Section 3.2, and the depths used are below $m/10$. Large differences use independent singleton colors as before. Thus the individual scale has independent position trials, while the main availability subtracts exactly the probabilities of mutually exclusive marks and colors. The gate-free ordinary designation argument still gives $(10^{-1718})^l$ because the chosen proposal rows are physically disjoint. Supplier openings without pending heads use Section 4 directly.

\paragraph{Margins for the substitution.}
With either modification the kernel bound $10^{70}q/M^{k-1}$ suffices. The four main designations now give at least $10^{-6872}$ per compatible candidate, enough for $p=10^{-6900}$. Six suffice for every private designation test. Use the same simultaneous bounded-difference proof for counts of the intact designated rows and packet tests. For the path rotation use (P3) separately, since it needs uniformity under adaptive choices. The absolute accuracy $zH^j$ still suffices for all other lists with the previous private targets. No private row count or private miss term is needed.

To check dependence, both a selector and the uniform for a color are stored in the block already containing the numerical position. Testing competition looks at proposal coins only. Each mark reads at most $10^{88}$ blocks in either direction by Section 4. Primary contact authorizations combine only entries of the same block, allowing also the translated second endpoint of a path anchor. Thus $10^{90}$ blocks in either direction suffice for all tests of one block, and $10^{180}$ blocks suffice for tokens related to a fixed token. In particular $10^{190}H^{.023}(b+1)<H^{.0711}$. In the normalized marked bound use $10^{190+3436}H^{-.023}<H^{-.0226}$ and in the marked deletion use $10^{190}RH^{-.023}<z/10^4$. The simultaneous list proof allows single influences $10^{100}(b+1)^2H^{j-1}$ since a changed block touches at most $10^{90}$ other blocks, each with $O(b)$ positions, and there are at most $10^6H^{j-1}$ uses per moving position. The exponent remains above $H^{.78}$. The mark lower bound gives $\mu>10^{-1725}H$, more than required for repairs. All remaining estimates of Section 6 hold. This alternative uses a single main matching in addition to the individual scales. It makes no independence assumption between a color and a mark at the same position.

\appendix
\section{A refinement for future singleton estimates}
The following independent observation is not needed in Theorem~\ref{S:main}. It permits a larger marked contribution when rows are long. Here $q$ denotes a moment order.

Let the rows through a pin $x$ have weights $v_e=w_e/p_x$, with
$\sum_e v_e\le1$. No two tokens of a row share a trial. Write $Z_z=I_z/p_z$
for the normalized indicator of token $z$. Put $y_e$ equal to the unique
partner of $x$ marked in row $e$, using a formal constant $Z_{y_e}=1$
if absent. Write $U_e$ for the remaining tokens of $e$ other than $x,y_e$.
In the following sums all tokens are real and different from $x$. Let
$M$ bound
\[
 \max_t\ \sum_{z\sim t}p_z^{-1}\sum_{e:y_e=z} v_e ,
\]
where $z\sim t$ includes equality and sharing any independent trial.
Fix an even integer $q\ge2$. Let $R$ bound the row size. For any union $N$
of neighborhoods of at most $qR$ tokens, suppose
\[
 \sum_{\emptyset\ne D\subseteq N}
 \left(\prod_{z\in D}p_z^{-1}\right)
 \sum_{\substack{e:\,D\subseteq e\setminus\{x\}\\D\cap U_e\ne\emptyset}}
       v_e\le B .
\]
The part with $|D|=1$ uses only unmarked pair loads. Larger sets can use
the ordinary higher-load bounds.

\paragraph{Claim.}
For $qM\le1$ and $a>0$,
\[
 \Pr\left\{\left|
 \sum_e v_e\left(\prod_{z\in e\setminus\{x\}} Z_z-1\right)\right|>2a\right\}
 \le \left(\frac{4q}a\right)^q
 \left[(qM)^{q/2}+\big(B(1+qRM+B)\big)^{q/2}\right].
\]
In particular the marked contribution alone does not pay the number of
unmarked positions of the earlier rows.

\begin{proof}
Split each centered product as
\[
 (Z_{y_e}-1)+Z_{y_e}\left(\prod_{z\in U_e}Z_z-1\right).
\]
Expand the $q$th moment of the first sum. In any nonzero term each
occurrence meets a different occurrence through its marked variable.
Order components starting from a root. At least half the steps meet a
predecessor. Integrate backwards, replacing exposed factors by their
supremum, then sum backwards. Each meeting costs at most $qM$
and a step without a meeting costs at most one.

In the second sum a term vanishes whenever some occurrence has no
unmarked variable meeting another occurrence. Indeed its unmarked
product is then independent of the other factors, including its own
marked variable, and has mean one. For each surviving occurrence
point to one such other occurrence. A uniformly random permutation puts
an expected $q/2$ occurrences after the occurrence they point to, so
some order has at least $q/2$ such steps. For these steps the set of
exposed tokens meets $U_e$, hence the step costs at most $B$. This
remains true when the unmarked product has been replaced by one in
expanding the difference, since the omitted exposure factors are
bounded above by their inverse probabilities. Other steps cost at
most $1+qRM+B$, counting no exposure, only a marked exposure, or at
least one unmarked exposure, respectively. These product bounds follow
by the same two reverse summations, since the unexposed factors in each
row are independent of all previous rows and of each other. In both
moments allow $q!$ orders, $2^q$ choices of steps and $2^q$ choices of
terms after expanding the differences. Markov's inequality at $a$
for the two sums gives the claim.
\end{proof}

\proofpart{P}{Pair sums and the narrow boundary}
A graceful labeling of a tree of order $n$ uses the integers from $0$ to $n-1$ bijectively, with distinct absolute differences on the edges.
\begin{theorem}\label{P:main}
With the inputs below, the construction gives a graceful labeling for every tree of order $n\ge 10^{2\,000\,000}$.
\end{theorem}

\paragraph{Scope.}
Write S, O, L, V5, V6 for the corresponding supporting parts and F for Folz \cite{F}.
This is an amendment to S using its Section 7 version with whole private rows.
We retain its inputs, in particular V5 Section 1, the corrected pruning
of V6, the cited work of Younso, Liu's leaf extension theorem and
F Sections 3--8 and 13--16. We use the dense case of S with at least
$10^{-1501}n$ leaves and as many nonleaves. All physical choices precede
the menus. The matching theorem below is independent of those inputs
apart from the elementary continuous matching process of L, whose
estimates we spell out. It replaces S Section 5 for the main matching. The specializations in A Sections 5 and 6 modify the charges in (2)--(4) below, retaining the stopping and prefix arguments.
The smaller independent scales still have constant row size.

The new feature is that a rare bad extension need not spoil a whole
realization. Its removal is charged in score units. We reserve high
moments of random loads for the single partner of a marked pin, where
the other positions of the row do not enter. The physical cuts will
still be used to supply aggregate moment bounds. In particular the result
does not give uniform placement for arbitrary uncut trees.

\section{Simultaneous matching by an estimate on pairs of rows}
Notation in this section is local. Each row $e$ in a finite weighted family
contains a private component index $i$, shared among that component's
placements, and otherwise numerical tokens. Put $r_e=r_i\ge2$ where $r_i$
bounds row size and each full score. Set $M_j=\sum_i r_i^j$. Each score
family is an ordered list of bins with nonnegative additive scores $c_e(I)$
on intervals. We want every prefix including the full list. Write
$l=1+\lceil\log_2 n_0\rceil$ for a list of $n_0$ bins.

Availability $I_x$ has probability $p_x\ge P>0$ and depends on a specified
subset of independent trials. Write $x\sim y$ for equality or shared trials.
Indices are deterministically available with empty support. Within a row
all tokens are distinct and unrelated. We have $\sum_{e\ni x}w_e\le p_x$
for nonnegative weights. In each row some disjoint pairs of numerical
tokens are marked, with $p_x\ge P_m$ at their ends. All other pairs,
including pairs with the index, are called unmarked.
Let $a_{xy}$ be the weight marking $xy$ and assume
\[
 \max_{x,t}\sum_{y\sim t}a_{xy}/(p_xp_y)\le\mu .
\]
Let $N_0$ bound the number of possible tokens and $N$ a deterministic upper bound on the number
simultaneously available.

A projection records kind and numerical value. Within a row require
distinct numerical projections. Each token's numerical neighbors have at
most $\Delta$ projections. Use these basis hypotheses.
\begin{enumerate}
\item Each numerical singleton and each unmarked numerical pair is
independent in the linear rank of the row. In a numerical subset of
rank $u>0$, counting both ends of each fully included mark just once
leaves at most $2u-1$ entries.
\item Within component $j$ the weight realizing $u$ specified distinct
projections independently is at most $(A r_j/H)^u$ for a scale $H$.
The roles realizing them need not be fixed.
\end{enumerate}

\begin{theorem}\label{P:energy}
Take $K\ge2$, $t_*=\log K$, $B=K/P$, $KP\le P_m^2$,
$0<a<1/8$, $0<d,s<1$, $Kd\le1$, $\mu\le d/4$.
Define
\[
\begin{split}
 \lambda&=\Delta B^2 A/H,\qquad \nu=\lambda+t_*(Kd+s),\\
 I&=K\Delta B(A/H)M_2^2,\\
 J&=K\Delta\left[B^3(A/H)^2 M_3^2+2B(A/H)M_4\right],\\
 V&=s^{4/3}(N+M_4)^{1/3},\\
 W&=\nu M_3+\sqrt{2 M_3 J(20/a^2+40/d^2)}+J/s .
\end{split}
\]
For even $q_0\ge2$ with $q_0\mu\le1$ and $b_0>0$, outside probability at most
\[
\begin{split}
 &N_0(4q_0/a)^{q_0}(q_0\mu)^{q_0/2}
 + N\exp\left(-\frac{a^2}{4t_*(2Kd+s+V)}\right)
 + N^2\exp\left(-\frac{d^2}{8t_* V}\right)\\
 &\hspace{10mm}+\frac W{b_0}
 +\frac{I+3t_* M_4}{b_0^2}\sum_{\rm families} l^2 ,
\end{split}                                                     \tag{1}
\]
there is a matching of available rows. For every prefix, if $C$ is its
initial weighted target, its realized score differs from $C$ by at most
$(4a+1/K)C+3b_0$.
\end{theorem}

\subsection{Counting meetings}
All weights and probabilities below refer to the initial family until live weights are introduced. We count rows with multiplicity even if they have the same token set.
Use $w'_e=w_e\exp(-\nu r_e^2/2)$ at cost at most $\nu M_3$ in every score.
In the ordered pair $e,f$ call a token of $f$ exposed if related to any
token of $e$. Put
\[
 Z(e,f)=K^{|e\cap f|}\prod_{y\in f\ {\rm exposed}}p_y^{-1},\quad
 Q(e,f)=w'_ew'_f r_e r_f Z(e,f)\exp(t_*(Kd+s)r_e r_f).
\]
Let $h(e,f)$ count ordered pairs $x,y$ with $x\in e\cap f$,
$y\in f$ exposed, $x\ne y$ and $xy$ unmarked in $f$. Then
\[
 \sum_{e,f:\,\text{numerical exposure}}Q(e,f)\le I,\qquad
 \sum_{e,f}h(e,f)Q(e,f)\le J .                                  \tag{2}
\]
Indeed the numerical factors in $Z$ cost at most $B^{2u-1}$ at rank $u$,
since $(K/P_m)^2\le B$. Allow $K$ for a common index. Fix $e$ of index
$i$ and a second index $j$. For the first sum designate one exposed
numerical entry in $f$, with at most $\Delta r_i$ projected choices.
For the second sum with two numerical entries designate $x,y$ in at most
$r_i^2\Delta$ ways, using actual common tokens for $x$. The designated
entries are independent. When one entry is an index we have $i=j$, and
at most $2\Delta r_i$ choices with one independent numerical entry.
Complete the designated entries to a basis of the actual exposed set.
For $v$ further entries we can choose an unordered subset in at most
$(\Delta r_i)^v/v!$ ways. Dropping restrictions on the dependent
entries costs nothing further. The factor per extra basis element is
$B^2 A r_j/H$, hence the sum costs at most $\exp(\lambda r_i r_j)$.
Both exponentials are paid by reducing the weights since
$2r_i r_j\le r_i^2+r_j^2$. Multiplying by $r_i r_j$, using the index
loads and summing proves (2).

\subsection{Availability and removal of excessive initial loads}
Set $Z_x=I_x/p_x$, $\widehat w_e=w'_e\prod_{x\in e}Z_x$.
In the expectation of two such products, bound only the exposed factors
in the second row by their suprema. Everything else in that row integrates
out independently, and the first product has mean one. If no numerical
exposure occurs the covariance vanishes. Thus for any partition of one
list the sum of the variances of its interval targets is at most $I$.
Indeed the sum of the products of the two interval scores is at most
$r_e r_f$, and even the absolute covariance of the normalized products
is bounded by the product of inverse probabilities.

For a token $x$ the available load is $I_xY_x$ with
\[
 Y_x=\sum_{e\ni x}(w'_e/p_x)Z_{y_e}
                         \prod_{z\in e\setminus\{x,y_e\}}Z_z ,
\]
where $y_e$ is its marked partner, using a formal unit factor if absent.
Call the sum with the last product replaced by one $D_x$, and put
$U_x=Y_x-D_x$. The first term in (1) bounds failure of $D_x\le1+a$
anywhere. Indeed expand the centered $q_0$th moment as in S Appendix A.
Every nonvanishing term admits an order with at least half its occurrences
meeting an earlier marked partner, by rooting each meeting component.
Integrating backwards, then summing backwards, each such step costs
$q_0\mu$ and the others cost one, allowing $q_0!4^{q_0}$ for orders,
step types and difference expansions.

For a pair marked in some rows let $Y_{xy}$ be the analogous sum on just
these rows, dividing by $p_xp_y$ and omitting both factors. Its mean is at
most $\mu$. We have
\[
 \sum_x p_x\E U_x^2\le4J,\qquad
 \sum_{\{x,y\}}p_xp_y\operatorname{Var}Y_{xy}\le2J .               \tag{3}
\]
In the first expansion a term is zero unless an unmarked extension of
$x$ in $f$ meets the other row, by independence and centering. In the
second a meeting off the two pins is necessary. Such an extension is
unmarked relative to $x$ since $xy$ is marked. Fix the first pin by a
total order in this second sum. It determines the other pin in $f$.
Each expansion is therefore charged by $h$ in (2). The remaining
normalizations at the common pins are exactly the inverse probabilities
in the exposed product, and the expansions have at most four and two
terms, respectively.

Discard the outcome on failure of the $D_x$ tests. Otherwise delete
all rows at singleton loads $Y_x>1+2a$ and all marking $xy$ where
$Y_{xy}>d/2$. In the first test $|U_x|>a$. Since each variable tested
is independent of availability at its own pins, the expected total
deleted weight, counting incidences, is at most
$J(20/a^2+40/d^2)$. Indeed on the good event $Y_x\le1+a+|U_x|$,
and for the pair use $Y_{xy}\le d/4+|Y_{xy}-\E Y_{xy}|$ with
deviation above $d/4$. Apply (3) and the second moment inequality,
using only the indicated local necessary events. With a factor $r_e$
for lost scores the cost is at most the square root in $W$, by Cauchy
and $\E\sum_e 2r_e^3\widehat w_e\le2M_3$. Scale survivors by $1-4a$.

\subsection{Removing overloaded unmarked pairs during matching}
Use the process of L Section 1.1 on $[0,t_*]$. Write $w_e(t)$ for
the current live real weights. Singleton padding brings each live load
to one. Rows $f$ ring at their current rates, accepting a real ringing
row and killing all rows meeting the ring. Between rings
$\dot w_e=(U(e)-1)w_e$ where $U(e)$ is the total ringing rate meeting
$e$, including padding. Stop if a real singleton load reaches one or
a marked load reaches $de^t$. Before starting and subsequently whenever
\[
             \sum_{e:\,xy\ {\rm unmarked}}\sqrt{r_e}\,w_e(t)\ge s
                                                                    \tag{4}
\]
delete all rows in this sum. Give stopping priority at ties. Resolve deletion ties successively and replenish
padding. No such pair needs deletion twice. The finite process has
bounded rates and only finitely many deletions. For initially excessive
pairs carry out all necessary deletions at time zero before running
the clocks.

For a given pair at its deletion the cost in scores is at most
$s^{-1}\sum_{e,f}r_e r_f w_e(t) w_f(t)$ over rows in (4), by multiplying
the lost score by the load divided by $s$. Up to that deletion, for
two fixed live rows the drift of their product divided by the product
is at most
\[
 -2+\sum_{g:\,g\cap e\ne\emptyset,\ g\cap f\ne\emptyset} w_g(t)
 \le |e\cap f|+(Kd+s)r_e r_f .
\]
This follows from inclusion-exclusion for the two killing rates, then
the single and pair bounds, and also holds for identical rows. Other
deletions only decrease the product. Discount by the constant on the
right and stop just before performing the specified deletion, or at
termination. This is the nonnegative supermartingale bound with that
one deletion suppressed at the stopping instant. Thresholds can be
reached only initially or by continuous increase. Thus the expected
cost, also averaging availability, is at most $J/s$ by (2), since the
two rows share this unmarked pair. This is where the exponential
reduction pays for the entire evolution.

\subsection{Probability of a stop}
For a singleton or a marked pair of $k$ pins freeze the load discounted
by $e^{-(k-1)t}$ at its left limit when a pin dies. Its drift is
nonpositive, as the total rate meeting the pins is at most $k$.
All other jumps are downward. Predictable deletion losses may simply
be subtracted as decreasing finite variation. We bound the squared
jump rate from rings avoiding the pins.

First take only unmarked extensions of a singleton, or all extensions
of a marked pair in the tested rows. At any extension $x$ the weighted
sum with coefficients $\sqrt{r_e}$ is at most $s$ by (4). Write $v_x$
for the sum with coefficient one, $u_x$ for the sum with coefficient
$1/r_e$, setting both to zero on pins. Then $\sum_x u_x\le1$ and
$v_x\le s^{2/3}u_x^{1/3}$ by H\"older. The squared loss rate is at most
\[
 \sum_f w_f(t)\left(\sum_{x\in f}v_x\right)^2
 \le s^{4/3}\left(\sum_f w_f(t)|f|^4\right)^{1/3}
       \left(\sum_f w_f(t)\sum_{x\in f}u_x\right)^{2/3}\le V .
\]
Here and below index loads bound the contribution of real rows and
there are at most $N$ padding rows. For the remaining marked extensions
of a singleton the vector of loads has sum at most one and maximum
$Kd$. In the squared loss expansion the diagonal costs $Kd$, the
marked cross terms at most another $Kd$ by disjoint marks in each
ringing row and $2uv\le u^2+v^2$, and the unmarked terms at most $s$.
Combining both parts costs at most $2(2Kd+s+V)$ for singletons.
The initial gaps are at least $a$ and $d/2$. For a process with nonpositive drift, only downward jumps and integrated squared jump rate bounded by $v$, the upward crossing probability for gap $g_0$ is at most $\exp(-g_0^2/(2v))$. Indeed $e^{-x}-1+x\le x^2/2$ for $x\ge0$ gives an exponential supermartingale on subtracting half the squared parameter times the integrated rate in the exponent. Stop at crossing and use parameter $g_0/v$, as in L. This gives the two exponential stop terms in (1).

\subsection{All prefixes}
Write $C_I(t)$ for the live target and $G_I(t)$ for accepted score.
Add to
\[
                  G_I(t)+(1-e^{t-t_*})C_I(t)
\]
the cumulative target lost at deletions, each multiplied at deletion
time by $1-e^{t-t_*}$. Start before the first (4) deletion.
This stopped process is a martingale since the continuous and ring
drifts of $G_I,C_I$ are $C_I,-C_I$. Over a partition the sum of
squared jumps at a ring $f$ is at most
\[
 c_f^2+\left(\sum_{e:\,e\cap f\ne\varnothing}w_e(t)c_e\right)^2 ,
\]
using full scores, zero on padding. Put $m_x=\sum_{e\ni x}w_e(t) r_e$
over real rows. The second term summed against rates is at most
$\sum_x(1+m_x)m_x^2$ by Cauchy on $f$ and the single loads. Since
$\sum_x m_x^j\le M_{j+1}$ for $j=2,3$ by Jensen and index loads,
the sum of terminal variances is at most $3t_* M_4$.

Each prefix is a disjoint union of at most $l$ dyadic intervals after
zero padding. Cauchy bounds the maximum squared deviation by $l$ times
the sum of squared deviations over all levels. Apply this separately
to availability fluctuations and the stopped martingale changes, giving
the last term in (1) at tolerance $b_0$ each. All reductions and
deletions together cost at most $b_0$ outside probability $W/b_0$ by
Markov, simultaneously for all scores. Finally the common multiplier
$(1-4a)(1-1/K)$ costs at most $(4a+1/K)C$. An availability outcome admitting no such matching forces failure whatever the later clocks. This proves the theorem.

\section{A narrower forest strip}

In the forest of S use three possible shapes. They allow
\[
  d=7/6,\qquad g(t)=\min\{1,(m/t)^{6/7}\},\quad g(0)=1,
  \qquad T=\lceil 10^{16}\xi^{-7/6} m\rceil .
\]
The symbols $m,T,U,s_0,\xi,\kappa,\sigma,\varepsilon$ have the meanings in S and O. We keep $U=10^{600}$, $\sigma=10^{-12}$, $\varepsilon=10^{-7}$ and $\kappa=10^{-13}$. In applying this change assume $m\ge10^{14}U$, $10^{16}s_0<m$, $U<s_0$, $T<10^{-10}H$, $\omega_f H<\xi m/100$, $\delta\le\xi\le10^{-10}$ and the seed and grid comparisons below. Here $m$ is the initial flat width and $T$ the truncation. For example, at $\xi=10^{-7000}$ the new ratio $T/m$ is below $10^{8183}$.

\subsection{Three shapes from one hitting set}

Use a star on 16 edges, a tree with arms $20,20,20$, or one with arms $160,160,1$. Take the forest after deleting the high degrees of $T'$ in the proof of (G2) in S. Its maximum degree is at most $4F+4$, it has at most $1+6Bn$ components, and it has at least $.9En$ marked leaf edges. Here $B=10^{-100}E/F$ as there. We obtain at least $10^{-40}En/F$ disjoint shapes of one type.

Indeed root the components and consider all copies of all three trees. Select a copy whose nearest vertex to the root is as deep as possible. Record that vertex and remove all copies meeting the selected copy from the list. Each removed copy contains the recorded vertex because their top vertices both lie on the path from the root to a common vertex. Iterate. This gives a packing and a vertex set of the same size hitting every copy.

Suppose the packing has fewer than $3\cdot 10^{-40}En/F$ members. Delete the recorded vertices only. The resulting forest has fewer than $10^{-37}En$ components and at least $.8En$ original marked edges, charging the deleted vertices by degree. Its maximum degree is at most 15. Prune leaves and isolated vertices 20 times simultaneously. A branch in the remainder would supply three disjoint arms of length 20 by tracing survival backwards. Hence in each component the remainder is a path, possibly a point or empty. Every vertex of the component lies within distance 20 of this path when it is nonempty. Indeed, along the unique route to a surviving vertex the removal times strictly increase until the remainder is reached. No vertex of the path at distance at least 160 from both endpoints can have an extra neighbor, by the third excluded shape. Thus original leaves lie in the radius-20 balls about the first and last 160 vertices of the path. A vanished component has diameter at most 40 and is covered by one such ball. Each ball has fewer than $15^{21}$ vertices, and $321\cdot15^{21}<10^{28}$. This contradicts the marked-edge count. Take a most frequent type in the packing. Restoration of the deleted leaves of $T'$, virtual stops, selection of small occupied components, buffers and the parity protection are unchanged. This proof uses no bound on the ambient degrees of the chosen shapes.

\subsection{A finite certificate}

Write $a_0=1$ for the center. The following table prescribes the rest. Along a long arm $i$ is the distance from the center. Write $c_e=a_v+a_w$ on $e=vw$, $A=\sum_e1/c_e$, and put
\[
 V(x)=A^{-1}\sum_e g(x/c_e)/c_e,\qquad
 J(x)=A^{-1}\sum_v g(x/(2a_v))/(2a_v).
\]
\begin{center}
\begin{tabular}{cccc}
 Shape & Long-arm slopes & Other slopes & Lower bound on $1-J/V$\\\hline
 16-star & --- & $10$ & $.002125$\\
 $20,20,20$ & $(28/(28-i))^{12}$ & --- & $.002415$\\
 $160,160,1$ & $(200/(200-i))^{18}$ & $9/2$ & $.000037$\\
\end{tabular}
\end{center}
In each row $A>1$, $1\le a_v$, $2a_v,c_e<10^{13}$ and $J(0)<.99562$. For a verification by integers put $y=x/m$ and
\[
 L(c,y)=\left\lfloor\left(10^{210}/(c\max(c,y)^6)\right)^{1/7}\right\rfloor .
\]
Each unnormalized summand with parameter $c$ lies between $10^{-30}L(c,y)$ and $10^{-30}(L(c,y)+1)$. At each distinct $y$ among the $2a_v,c_e$, divide the sum of upper bounds for the vertices by the sum of lower bounds for the edges. Integer evaluation gives the table by this test, with 3, 41 and 323 breakpoints respectively. The first breakpoint also checks the flat bound. Between successive breakpoints both sums are affine in $y^{-6/7}$, below all breakpoints they are constant, and above all breakpoints they have the same power. This proves the comparison for every $x\ge0$.

A lower bound on the width follows even without a power law. Suppose $g$ is nonnegative, nonincreasing, equal to one through $m$, $T\ge 2m$, $J\le V$ throughout $[0,T]$ and $V(T)\le\xi$. Put $I(y)=\int_0^y g(t)\,dt$. Assign each edge $e$ to its child $v$ in the tree rooted at the center. Its contribution to $A\int_0^T(V-J)$ after subtracting that child is
\[
 I(T/c_e)-I(T/(2a_v))\le \frac{T}{2a_v}g(T/(2a_v)),
\]
since $c_e\ge a_v$. The unpaired root costs $I(T/2)\ge m$. Thus $0\le ATJ(T)-m\le AT\xi-m$, giving $T/m\ge1/(A\xi)$. For this type of test the power law $d=1$ is impossible with a fixed finite tree. Past the last breakpoint each unnormalized term would equal $1/y$, and the number of vertex terms exceeds the number of edge terms by one.

\subsection{The residual demand}

Use V5 Section 4 with this $g,V,T$. In its notation $\lambda$ is the adjusted fraction of standard complementary edges, $F(h)=(1-\lambda)V(h)+\lambda V(h/2)$, and $r_h$ is the residual length demand after ordinary placement. Use the same base density
$(1-\varepsilon)((1-\lambda)g(t)+\lambda g(t/2))/A$,
fair orientation of the bipartition and depths
$\lfloor U/2+a_v t+(t+U)V_v\rfloor$ with independent $V_v$ uniform on $[0,\sigma]$.
Here $F(h)$ is a function, distinct from the supplier threshold $F$. Write $K$ for the truncated ordinary width in that section. We have
\[
 \begin{gathered} V(T)\le(10^{13}m/T)^{6/7}<\xi/100,\qquad
 \mathbb E K\le 1+7TV(T)\le 2\xi T,\\
 \mathbb E[K\mathbf 1_{K\le r}]\le 1+7rV(r)\le8rV(r)
 \quad(U\le r\le T).\end{gathered}
\]
Indeed use $V(y)\le(x/y)^{6/7}V(x)$ for $0<y\le x$ and sum or integrate the survival function. The constant $10^4$ on exceptional edges in V5 (B) still suffices. The two endpoint strip tests each cost at most $100(K+3)/H$ when $K\le r$, and $rV(r)\ge U$. The contact shift uses $\lceil\omega_f H\rceil$ as in S.

For the branching measure replace $t<T/256$ in V5 by $t<T/10^{14}$. Every deficit is below $T$ since $c_e<10^{13}$ and $U\le10^{-14}m$. The discarded part costs at most $(2\cdot10^{14}m/T)^{6/7}<\xi$ per length and zero below $m$. In the inverse derivative comparisons for depths and deficits the relative inflation remains below $10^{-9}$ by the same displacement bounds $2\sigma$ and $(U+2)/m$, now with exponent $6/7$. For the two-floor correction a contributing $t$ satisfies $t+U\ge h/10^{13}$, using $c_e+2\sigma<10^{13}$ by the displayed slopes. Thus $10^{28}/(\sigma^2 h)$ suffices in place of $10^7/(\sigma^2h)$ in O. Indeed the integral costs at most $20\cdot10^{13}/(\sigma^2h)$ per edge times the base density factor at $h/c_e$, and converting to the weighted sum costs at most another $10^{13}$. This proves V5 (C) with $\xi$ as in S.

The label contribution is at most $(1+10^{-9})J(x)\le .999965 V(x)$. The isolated estimate of V5 is still below $10^{-5}V(x)+10^{10}\xi$ for $x\ge m/10$. In that estimate $V(h/2)\le 2V(x)$ for $h\ge 5x/3$, and $rV(r)\le 3xV(x)$ for $x\le r\le3x$. The combined bound $.99998V(x)+10^{10}\xi$ permits the same trimming of isolated edges alone. Below $m/10$ use the flat bound on the branching term and the $10^{-6}$ bound on the isolated term.

For $s\le t+U<2s$ or $s\le h<2s$ in the isolated case, depths and deficits lie in $[s/3,2\cdot10^{13}s]$. Use the one-sided correction of L with $g=250$ for the seed cell size as in O. Only scales $s<s_0$ are corrected. The inflation is below $1.004017$ on the right, with cumulative change at most $5/(\sigma(t+U))$. The edge-mass change after summation by parts and integration is at most
\[
        321\cdot10\cdot10^{13}/(\sigma^2 h)<10^{-12}
\]
since the base density is below one. All affected depths and deficits are below $2\cdot10^{13}s_0$. All deficits needed in their isolated splits are below $5\cdot10^{13}s_0<m/10$. Thus we remain in the flat range. Including the emergency allocation gives at most
\[
           1.004017\cdot .99562 +10^{-6}+10^{-4}<.9999.
\]
The recalculated isolated mass is nonnegative by the upper margin in (C). As in L, when a split is conditioned directly at a smaller scale, its inflation is below $1.004017$, and $6/h$ and $4/x$ still bound its coefficient. This proves the capacities and retains the prefix trimming cost $2\cdot10^{10}\xi r$ above $m/10$ with no trimming below that cutoff.

\subsection{Individual scales with larger shapes}

A branching scale has mass at most $s$ since $A>1$ and an isolated scale has mass at most $s$. Use the two sets of $10s$ indices for each individual scale. The main inventory is a separate comparison. One may use $10T$ per type and $10T$ for repairs if $1000T<\alpha_f H$, or $\lceil10\xi T\rceil$ per type and the same number for repairs under the mean-width inventory hypotheses and $1000\xi T<\alpha_f H$. In the latter case the index factor uses the reduced inventory. The larger shapes are always used whole or on a connected subset as before. One scale contains fewer than $10^{15}s$ tokens with at most $10^{14}s$ prefix scores. Rows have at most 644 entries counting their index. Scores lie in $[0,321]$ with targets below $642s+1$ by the two mass estimates.

Here are details of the changes to L Section 1.4. Delete colors with probability below $10^{-35}$, costing at most $321\cdot10^{15}\cdot10^{-35}s<.001\kappa s$ per score. Use barriers
\[
 A_k=s^{-.35-.20(k-2)},\qquad 2\le k\le644 .
\]
For $j$ specified numerical requests in a branching row a pinned connected part on $v$ variables has rank $v$ with at most $2v-1$ requests, by one depth per vertex and one sum per edge. An unpinned part has independent edge forms. Thus $2r\ge j+1$ for rank $r$. Given the base and orientation each pivot depth has atom at most $2/(\sigma s)$ even after the one-sided correction. With $644^j$ role choices, at most $s$ mass and an extra $1/(10s)$ when the index is specified, the resulting $k$-load is bounded by
\[
       10^{16k}s^{-(k-1)/2}<A_k/4.
\]
For isolated edges any two numerical requests fix the split, with mass at most $6/s$. A specified index and one numerical request have load at most $1/(10s)$. These suffice through $k=4$ even after adding the branching loads. Internal repetitions cost at most $2\cdot644^2\cdot321/\sigma<10^{22}$ in score by one unshared depth.

In the preliminary and matching stages of L keep $\theta=10^{-18}$, take $\alpha'=10^{35}$, $\beta'=1/\theta$, and use $10^6>644+644^2$ in the variance bounds. The normalized bounds are
\[
    10^6 s^{-.35}(\alpha')^2(\beta')^3<s^{-.05},
    \qquad
    10^6 s^{-.20}\alpha'\beta'<s^{-.05}.
\]
Score jumps are below $10^6$ since $645\cdot321<10^6$. Integrated variance at most $10^{28}s\log s$ follows by summing the squared jump bound over the at most $10^{15}s$ token rates and the two time horizons. Consequently the total failure probability is bounded by
\[
        s^{700}\exp(-s^{.05}/8)+3\cdot10^{14}s\exp(-s^{.8})<s^{-2}.
\]
The score deviations here are $\kappa s/10$, and the scaling and terminal errors together cost at most $2\theta(642s+1)$. Thus the rounding error is below $.3\kappa s$.

For the fixed-entry estimate take $G\ge10^{35}$, $S_{\rm seed}/Z<10^{-100}$, and use the same support and separation hypotheses on the seed as in O. Count all grid labels by spacing, and the initial grid lengths by $S_{\rm seed}$ only where the tested range reaches $Z/2$. Edges between grid sites have small length. The two ordinary scans avoid the extra right labels. The separator is different, with at most $U+1$ extra left labels starting beyond $10^{30}U$. A bound for all these deletions per score is
\[
 321\left(
 100+10^{15}s/G+
 S_{\rm seed}\mathbf 1_{2\cdot10^{13}s\ge Z/2}
 +(U+1)\mathbf 1_{2\cdot10^{13}s\ge10^{30}U}
 \right)<\kappa s/10 .
\]
In particular the last term uses the full threshold on $s$ before charging the separator. The total cost stays below $\kappa s$ on each individual scale. Color compatibility and the emergency lists are as in O since $2\cdot10^{13}s_0<m/10$.

In the main boundary rows allow $644^k$ roles, $321$ score loss per unit incident mass at a fixed hit and $10^{10}H/(\sigma s_0)$ for collisions, using $2\cdot644^2\cdot321<10^{10}$. The lower support endpoint $s/3$ and the pivot atom bound $2/(\sigma s_0)$ are unchanged. No main boundary row competes for true extra seed positions at depths below $s_0/3$. The proof giving the main loss of order $zH$ requires the absolute fixed count to be multiplied by 321. These are the only increases in the placement constants from the larger pieces.

\section{Fewer reserved pieces and separate supplier thresholds}

\paragraph{Two lists for a long path.}
Use the whole-row construction of S Section 7. At most six compatible ordinary designations have joint
probability at least $10^{-1718}$ per designation, multiplicatively. Keep the four-designation threshold $10^{-6900}$
for the global greedy lists. For all long prefixes put $p_1=10^{-1750}$ and
$p=p_1^2=10^{-3500}$. The supplier opening tests one supplied label. Two label designations suffice in the forest below $T$ outside the emergency range and in the long leaf test. In a path test first require only the two ordinary
supplied labels $x,y=x+M-h$, with $.4h\le x\le .6h$. For each such pair
prepare a second list. Take
\[
 .49M\le a\le .51M,\qquad b'=a+g,\qquad
 (a,b')\in A,\quad |a-x|,|b'-y|\in D_s ,
\]
using an ordinary anchor and two ordinary positive length designations.
Here $g=\lfloor.499M\rfloor-\lfloor.500M\rfloor$. Throughout the long
range $x<.13M$, $y>.87M$. The two lengths are nonzero and short,
and equality removes at most one $a$. The three designations use
disjoint positions of their respective kinds. They have joint probability
at least $10^{-5154}$ by the ordinary rates, since one paired anchor designation covers both endpoints. No realization is conditioned on the first
list. Require the second lists for all deterministic pairs at once. Each
position occurs a bounded number of times per list by the nonzero slopes.
The bounded-difference calculation below at deviation $zH$ therefore
gives at least $10^{-5170}H$ successes in each second list when
$z<10^{-5180}$. The additional $H^2$ lists fit the old union bound.

The number of marked anchors without an intact pending pair, together
with previously spent short marks, is bounded by $10^{15}\delta H$ by
the global scores and counts, including long repairs. Indeed the original
number of long lengths still to repair is at most the global unpaid count
outside pending windows, whose internal lengths can all be short. A
lost anchor or spent length blocks at most two choices in a fixed second
list. Thus if $10^{17}\delta<10^{-5170}$ the second list always works.
Only losses of supplied labels enter the first path list. The prefix
comparisons now use $p$, since even two designations have joint
probability at least $10^{-3436}$ before counting the available interval.
This argument uses the two lengths after the labels have been chosen.

\paragraph{Using the mean width in the physical inventory.}
Let $\xi$ bound the tail $V(T)$ and assume the width estimates
$\sum_{h=0}^{T-1}V(h)\le2\xi T$, $\omega_f H\le\xi m$,
$10^9(\delta T+\omega_f H)\le\xi T$, and $s_0<10^{-3}\xi T$.
With $\epsilon_X<10^{-12}$ the exceptional mobile edge fraction, use the residual $r_h$ and $F(h)$ of V5 (B), with the corresponding
profile and $V(h/2)\le 2V(h)$. Then
\[
 \sum_{U\le h<T} r_h
 \le 4\xi T+10^7(\delta T+\omega_f H)
                     +10^4\epsilon_X T V(T)<5\xi T .
\]
Each main branching row pays at least one length and every isolated
row pays one. Their total mass is therefore at most $5\xi T$, including
the costs before internal collisions are discarded. Allocate
$J=\lceil10\xi T\rceil$ physical indices per type for the main matching,
and $J$ further pieces for repairs. In the main matching the load per
index is at most $1/2$. The index factor in the overlap estimate is
$1/J$, acceptable whenever $J\ge s_0$. The two sets of individual
indices on scales below $s_0$ together use at most $40s_0$ pieces.
The extra center for local zero uses one more piece.

To check the repair inventory even without a sharp trimming count,
use the ordinary length score alone on $[U,T)$. Its target before
screening is $T-U-\sum_{U\le h<T}r_h$. Add this one score if needed.
The ordinary matching alone therefore leaves fewer than $6\xi T$
deficits there provided $\zeta T+100zH<\xi T$. All further payments
can only decrease that number. Thus the total reserved inventory fits
$100\xi T$ pieces, and the previous sufficient condition $1000T<\alpha_f H$
can be replaced by $1000\xi T<\alpha_f H$. Keep $T$ itself in the
support, noise and cutoff comparisons. In particular a profile
$T=C_0\xi^{-d}m$ now requires a budget proportional to
$\xi^{1-d}m$.

\paragraph{Two cutoffs.}
Write $L_c=10^4$, $G_c=10^{10}$ for the copy opening and
$L_\ell=2\cdot10^{30}/p$, $G_\ell=10^{35}$ for the seven-vertex
opening. Put
\[
 F_i=10^{35}G_iL_i/p_1\quad(i=c,\ell),\qquad
 F=F_\ell,\qquad C=10^{120}F/E,\qquad B=10^{-100}E/F.
\]
Use $F_\ell$ for the leaf-children test in path mode and $F_c$
for the limb test in either mode, with common stopping fraction $B$.
In the supplier exit of type $i$ keep
$\alpha_s=10^{-40}\delta/C$, use $\omega_s=10^{-25}\alpha_s p_1/L_i$,
and substitute $G_i,L_i,F_i$ in the grid, allocation and gap estimates.
The size comparisons of (G1) may use the larger $F$ and $L_\ell$,
the larger grid step $10^{35}$, and the smaller noise fraction.
All lower bounds on allocations and upper bounds on numbers of selected
suppliers use the threshold of the actual exit. In particular
$10^4 G_i\alpha_s/F_i<10^{-5}\omega_s$ directly.
Copies have no $x_i$, so use only $\delta r+\omega_s H$ in their
prefix cost. The $1/L_i$ term is confined to the seven-vertex case.

For copies the old gap estimate applies since $G_c\ge10^5L_c$.
For seven vertices put $G=G_\ell$ and $L=L_\ell$.
At $v_i$ prescribe a residue $i+r_i$ modulo $G$ with
$0\le r_i\le4$, avoiding
$v_{\lfloor3i/4\rfloor}+\{-1,0,1\}$ modulo $G$.
The resulting $x_i$ cannot be a site, because original site labels,
including the supplier's, are all congruent to $X$ or $X+1$.
Within the chosen residue the interval of width $L/10$ contains
more than twenty trials. Their $x_i$ are distinct by monotonicity,
and lie in at most two intervals of width $L/10$.
Earlier gap targets exclude at most two trials, and the three
earlier indices from the same ceiling class exclude at most three.
At a gap $h$ the target $h-v_i$ can be a site only for
$i\equiv h-X-j\pmod G$ for some $0\le j\le5$.
Among the first $\lfloor h/(12L)\rfloor$ indices this removes at most
$6+6h/(12LG)$ trials. Adding $4h/(10^5L)$ losses to earlier gaps
still gives less than $h/(60L)$ since $h\ge F_\ell/7$.
The other gap, spacing and offer estimates are unchanged.

\paragraph{A later handoff from the opening.}
Take $Q=S/(100L_i)$ as before, and now
\[
          r_*=\left\lfloor\frac{p_1 S}{10^4p L_i}\right\rfloor.
\]
Since $\alpha_s\ll p_1$, this is below $.01H$. For copies $r_*$
can exceed $S$. The free-neighbor offers of F Section 13.3 are still
valid. At deficit $0\le h<r_*$ the required original left depth
$S+h-v_i$ lies between $.8S$ and $S+.01H$. The intended difference
is $M-h$. This label is in the local interval and avoids every $x_i$.
The only exceptional fixed hits cost at most $\omega_s H$ as before.
Thus there are at least $Q-\omega_s H$ distinct proposed labels to
test. Require only one ordinary supplied label, giving at least
$p_1 Q$ successes by the same concentration calculation whenever
$zH<10^{-10}pr_*$. Each earlier payment blocks at most two offers.
Here
\[
 \frac{\omega_s H}{p r_*}\le 2\cdot10^{-21},\qquad
        p r_*\le p_1 Q/100.
\]
Consequently the same $10^{15}$ prefix allowance works at $r_*$
and at every larger long prefix, and all the shorter payments combined
fit the single-label tests. This change is needed when $F_c$ is
chosen using $p_1$.

\paragraph{Forest protection.}
On failure of both tests use $E_*=E/F$ as before, and
\[
 \alpha_f=10^{-130}\delta E/(F F_c).
\]
The nonleaf estimate (G2) improves to
$\sum_{v\in D}d_+(v)\le(F_c+2)|D|+n/C+Bn$ because only the
limb test enters its proof. For shape selection the old degree-sum
estimate with $F$ remains valid, since $F_c\le F$.
Thus for the original shapes or the stronger three-shape packing $M_c\ge10^{-80}En/F$ disjoint candidates
remain. Take the virtual threshold $100F_c$ representatives. If
$10^{10}(S_{\rm seed}+k_0+n/k_0)<10^{-90}En/(F F_c)$,
the stop and branch set has size at most
\[
 2M_c/(100F_c)+20(S_{\rm seed}+k_0+n/k_0).
\]
The number of lost candidates is at most $(F_c+3)$ times this size
plus $n/C+Bn$, less than $M_c/2$. This is exactly the adjacency
argument for (G2), as the only neighbor of a candidate leaf already
lies in the candidate. Every remaining component has at most
$100F_c$ representatives. More than $10^{-84}En/(F F_c)$ occupied
components survive. The smallest $\lceil1000\alpha_f n\rceil+1$
have aggregate order below $2000\cdot10^{-46}\delta n$ by averaging.
The buffer and incidence estimates continue to hold.

\section{A joint choice of parameters}
Take the following values in S, with the supplier thresholds above and
the whole-row menus of S Section 7. Write $H$ for the working order,
$M=H-1$, $D=\log_{10}H$. We use $n/2\le H\le n$, so $D\ge1\,999\,999$.
\[
\begin{array}{ccccccc}\toprule
 &\eta&E&\tau&q&\rho&\delta\\\addlinespace[1.5pt]
 \text{fraction}&10^{-1501}&10^{-1510}&10^{-1540}&10^{-1650}&10^{-15300}&10^{-15500}\\
\midrule
 &p&\xi&z&k_0&\omega_f&U\\\addlinespace[1.5pt]
 \text{value}&10^{-3500}&10^{-3600}&10^{-29500}&10^{31000}&10^{-28800}&10^{600}
\\\bottomrule\end{array}
\]
Here $p$ is used for long prefixes, $p_1=10^{-1750}$ for one supplied
label, and $10^{-6900}$ for the global greedy lists. Use
$\zeta=10^{-15600}$ for relative accuracy in the main matching.
The boundary choices are
\[
 m=\lfloor 10^{-25000}H\rfloor,\qquad s_0=10^{-3700}m,\qquad
 T=10^{4216}m .
\]
Round $s_0$ down to the dyadic grid from $U$ at cost at most a factor
two. For the forest take grid parameter $G=10^{35}$ independently
of either supplier step.

\subsection{Opening, site shifts and trade parameters}
With $F_c=10^{1799}$, $F=2\cdot10^{5350}$ we have
\[
 C=2\cdot10^{6980},\quad \alpha_s>10^{-22521},\quad
 \omega_s>10^{-27827},\quad \alpha_f>10^{-24290}.
\]
Use $H=n-\lfloor\alpha_s n\rfloor$ at the supplier exits. In the forest
use O Section 4 with $E_*=E/F$, $c_*=10^{-2100}E_*$,
$B_*=10^6/c_*$, $S_{\rm seed}=10^{3500}/E_*<10^{10361}$,
$Z=10^{22000}$. The comparisons $c_*n>10^{2600}$,
$\log_2(1/c_*)<10^6$, $4 S_{\rm seed}^2< Z/(3G)$ and $10Z<n$
suffice as in S. Keep the separate star step $10^{30}$.
The two exempt strips fit the seed allowance, giving the stated order
comparison. We have $10Z^2<s_0/3$, $T/H<10^{-100}\delta$,
$1000\xi T<\alpha_f H$ and $\omega_f H<\xi m/100$.
The comparisons in the mean-width inventory hold,
including $\zeta T+100zH<\xi T$.

Take heads above degree $H^{.938}$, remaining medium sites above
$H^{.820}$, and block size $b=\lfloor H^{.114}\rfloor$. Keep the
promotions in S. At most $5H^{.062}$ heads and $4H^{.180}$ medium
sites occur. The two shift bounds of S now follow from
\[
\begin{split}
 2Z+1000G(H^{.062}+S_{\rm seed}+2)&< H^{.063},\\
 2Z+1000G(H^{.180}(b+1)+S_{\rm seed}+2)&<H^{.296}.
\end{split}
\]
Use the larger grid step in these upper bounds. The medium exclusion
is $202b+5$ per earlier medium as in S. Use $H^{.4}$ for the heavy
supplier filter in place of $H^{1/5}$. The comparisons (G1) become
\[
\begin{gathered}
 10^{10}F H^{.580}<Bn,\quad \alpha_s n>10^6 F,\quad
 10^{10}G/k_0<\omega,\quad C<k_0<10^{-40}\delta n,\\
 10^{10}H^{.296}<\omega H,\qquad H^{.104}>10^{12}L_\ell,\\
 10^{10}(S_{\rm seed}+k_0+n/k_0)<10^{-90}En/(FF_c).
\end{gathered}
\]
All follow directly from the displayed bounds for the parameters.
Thus the filter loses at most $4H^{.580}$ and the heavy term in the
supplier shift is paid by $y\ge H^{.4}/3$ at a switch. Use S Section 1
with the residue construction and handoff above. The count of forest
fixed entries affecting main rows satisfies
\[
 321\cdot100(S_{\rm seed}+k_0+3n/k_0+Z^2)<zH/10^6.
\]
The linear shift proof of S applies. Use S Section 2 without changing
the leaf law, degree cutoff or trade thresholds. In its grouping
calculation replace $10^{-30000}$ for $n/H-1$ by $10^{-22000}$.
The fresh probability $10^6(\omega+\alpha_s+T/H)$, using $\alpha_f$
in the forest, is below $10^{-30}\delta$. The contact and exceptional
edge estimates therefore retain their margins. Use V5 (B) and (C)
as modified above, including the telescoping shift term of S.

\subsection{Applying the basis estimate}
Give each ordinary component $i$ of order $c_i$ budget $r_i=3c_i+3$,
and each main boundary index budget $1000$. The nonnegative score
families of S are total regular order, pending counts, length prefixes
and the pending-parent prefix counts used for repair, with separate
ordinary and boundary counts as needed. Include the ordinary
$[U,T)$ count. Use one-bin families for isolated scores. There are fewer
than $10^4$ families of at most $1000H$ bins. In particular a prefix
of paid lengths counts grouped contacts as well. By the sum of orders
and the inventory,
\[
 M_j\le10^{15}H k_0^{j-1}\le H^{1+.016(j-1)}
            \quad (2\le j\le4).
\]
This is where we estimate the moments for the theorem using the
physical component cutoff.

Project to the kind and the value of a label, first anchor endpoint or
length. For a group use its label or first endpoint. The site of a
contact is fixed at the chosen vertex, so forgetting its identity adds
no choices once the role is specified. Repeated labels and lengths have
already been excluded. Use the linear forms of O Section 1, contracting
pending paths and omitting unpaid children. The disjoint marks are the
unbundled tail contacts paired with their own label or anchor. On a
connected pinned part with $v$ variables the rank is $v$, with at most
$v$ pins after merging marks and $v-1$ edge forms. On an unpinned part
all edge forms are independent. This proves the first basis condition,
including independence of every unmarked numerical pair.

For $u$ independent projections count at most $(10^3 c_i)^u$ choices of
roles and signs. In each choice solve for $u$ pivots among at most
$2u$ involved variables. The tuple estimate of O (1) with S (C1)
gives the second hypothesis with
\[
 A=10^{12}/(\omega\tau)^2<H^{.031}.
\]
Indeed with $v\le2u$ implicated coordinates there are at most $H^{v-u}$
legal tuples, with weight at most $(10^4/(\omega\tau H))^v$ each.
Here we condition on complementary ranks for testing the ordinary
noises, keep the denominator of (C1) conditioned only on the common noise, bound a pending
flag by one, and test fresh values at their actual draws after exposing
raw data as in S. This counts only the chosen basis, with no factors
for the remaining requests.

For a main branching row condition on base and orientation. Use at most
$644^u$ roles, pivot atoms $2/(\sigma s_0)$, and index load at most one.
For isolated edges take the two depths as variables. A deficit is their
sum. At a fixed index the total weight at one deficit or depth is at
most $1/\lceil10\xi T\rceil$ by the capacities. Any two entries
fix the split with weight at most $6/(s_0\lceil10\xi T\rceil)$.
These fit the same $A$ since $\omega=\omega_f$ and
$\lceil10\xi T\rceil\ge s_0$. There are no marks in boundary rows.

\subsection{Screening without a worst-row score}
Use the block supports of S Section 7. There are at most
$10^8H^{1+.062}$ possible tokens, at most $1000H$ simultaneously
available by exclusivity at each position, and at most
$\Delta=10^{200}(b+1)<H^{.115}$ projected neighbors per token.
Indeed only the head identity has unbounded multiplicity at a position
and each block reaches at most $10^{180}$ blocks through shared trials.
The projection here discards just the site information and keeps the type of authorization. Each marked end has probability at least $P_m=10^{-1718}$.
For a fixed pin and a block of partners the signed shift determines the
site. At most one medium and $b$ light shifts contribute, giving
$20(H^{-.062}+bH^{-.180})\le40H^{-.062}$. Therefore
\[
        \mu\le10^{190+3436}H^{-.062}<H^{-.060}.
\]
Use the same relation for deletion within a row. Before screening a
weighted mass $D_0$ of deleted rows costs at most
\[
                M_4^{1/3}D_0^{2/3}
\]
on every full score by H\"older and the index loads. Here $D_0$ can be
the total mass, without counting order. Cross-block head requests,
related marked pairs and tokens of probability below $P=H^{-.113}$
cost in total at most
\[
 10(H/b+1)(1+H^{.063})+
 10^{190}H^{1-.062}+10^8H^{1+.062}P < H^{.950}.
\]
For a cross-block head request the label lies within the shift of
a block end. For rare tokens use their single loads after grouping.
For unmarked related numerical pairs use at most $10^8H^{1+.062}\Delta$
choices of a first token and a second projection. The load through
each such request is at most $A^2 M_2/H^2$. This adds less than
$H^{.3}$ in mass. The resulting total score loss is below $zH/10^4$,
since $(1.048+2\cdot .950)/3<.983$. Internal repetitions, separately,
cost at most
\[
 10^{25}M_3/(H(\omega\tau)^4)+10^{10}H/(\sigma s_0)<zH/10^4
\]
by O (2) and the boundary calculation. In supplier cases omit the
second term. The fixed entries in that exit are treated by fresh
correction as in S.

\subsection{Main matching and list estimates}
In Theorem~\ref{P:energy} take
\[
 K=10^{15700},\quad a=1/K,\quad d=H^{-.058},\quad s=H^{-.36},
 \quad q_0=200,\qquad b_0=zH/100 .
\]
Use $N_0=10^8H^{1+.062}$ and $N=1000H$ as deterministic bounds. These letters are local to the theorem. In particular $K$ here is
independent of the packet displacement radius. Since $K<H^{.008}$,
$B=K/P<H^{.121}$ and $KP<P_m^2$, direct substitution gives
\[
 \begin{array}{ccc}
 \lambda<H^{-.612}& I<H^{1.308}&J<H^{.613}\\
 V<H^{-.130}& \nu M_3<H^{.983}& J/s<H^{.973}.
 \end{array}
\]
Indeed the first exponent for $J$ is bounded by
$.008+.115+3(.121)+2(.031)+.064=.612$.
The square root in $W$ is below $H^{.882}$, so $W<H^{.984}$.
Also $b_0>H^{.985}$, $\sum l^2<H^{.001}$. The first term of (1)
is below $H^{-2}$ since $.060/2-.008=.022$.
Both negative exponents in the exponential tails have magnitude
above $H^{.013}$ by $Kd<H^{-.050}$ and $2(.058)=.116$.
Thus (1) is below $.01$. Including all screening, the main scores have
error at most $\zeta C+zH$ from the unscreened targets $C$.

Use S Sections 4 and 7 for the private rows and the gate and individual
color tests, with the new head counts and shifts. In particular
$20000<G_c-1$, and packet separation exceeds $H^{.063}$.
In the forest the flat capacity with the larger shapes still leaves
the interval of size $10^{-6}$ for ordinary proposals. The kernel bound
$10^{70}q/M^{k-1}$ for $k=2,4$ is unchanged. The exclusions for moving
head mates in leaf lists cost at most $10^3H^{.062}$ candidates per
free line. The ordinary designation bound $10^{-1718}$ per compatible
request applies through six requests. Four suffice for the greedy
lists. Use the two-list construction for paths above.
As in S the simultaneous deviations $zH^j$ for the list and count
tests with $j$ free variables cost less than $.01$ in probability.
Indeed $10^6H$ independent trials with single influences at most
$10^{100}(b+1)^2H^{j-1}$ give a bounded-difference exponent above
$H^{.50}$ since $4(.114)+59220/D<.49$. Fewer than $(1000H)^{102}$
tests are required, including all second lists.

For clarity, private lists with six ordinary requests have expectation
at least $10^{-100-6\cdot1718}H^j$ by the boxes of S. A list of at most six packet ports uses the lower activation probability $10^{-1701}$ per distinct packet or group instead. Eight triangle
packet tests cost at most eight factors $10^{-1701}$ in the lower
bound, with at least $10^{-100}H$ candidate scalars. This leaves
$10^{-14000}H^j$ in these tests after deviations. Each used or damaged
position removes at most $10^6H^{j-1}$ choices. The potential and
preparation of S cost at most $10^{320}\rho H=10^{-14980}H$.
For path rotation apply the uniform (P3) of S separately, with
$K_{\rm port}=\lfloor10^{-20}M\rfloor$ and activation $q/2$. We have
\[
 10^{-50}K_{\rm port}(q/2)^{9.003}>10^{-14940}H .
\]
The conditional testing of triangle packets uses distinct fair gates
within and across packets. The grouped path coins are used only in
path mode. Thus no additional private matching is required. The
uniform path event, the emergency lists of O and the individual
roundings together cost less than $.04$ by S and the scale estimates.
All choices can therefore be made on one realization.

\subsection{Repair and conclusion}
Run the completion of S Section 6 on this realization. Here are the
prefix comparisons with the new parameters. The bound for deficits
strictly below $h\le T$ in the forest is
\[
 \min(6\kappa h,2\kappa s_0)+3\sigma U+4+
 2\cdot10^{10}\xi h\one_{h\ge m/10}+
 (\zeta h+100zH)\one_{h\ge s_0/3}.
\]
This uses the support $[s/3,2\cdot10^{13}s]$, the summed individual
errors, the isolated trimming estimate and the length capacities.
For $U\le h<m/10$ twice this is below $10^{-10}h$ since when present
$zH/h<10^{-790}$. For $m/10\le h\le T$ it is below $ph/10$
since $s_0/m\le10^{-3700}$ and $zH/h<10^{-4490}$. Pay in order
from the emergency and then the ordinary lists. Use the separate
ordinary count on $[U,T)$ to bound the \emph{number} of repairs by
$6\xi T$, within the allocated inventory and below $\delta H$.

At $h\ge T$ use the ordinary prefix and pending-parent loss
$10^8(\delta h+\omega_f H+\xi T)$ of S via V5 (B).
In supplier cases use the new $r_*$ and the same loss accounting
at $r_*$ for shorter prefixes. In each case the number of obstructed
choices in a long list is bounded by
\[
             10^{15}\big((\delta+\xi+u)h+\omega H\big)<ph/10 ,
\]
where $u=1/L_\ell$ only for the seven-vertex start, zero otherwise,
and $h$ is replaced by $r_*$ below the handoff. Indeed
$\omega_s H/(pr_*)\le2\cdot10^{-21}$, and $zH<10^{-10}p\min(m,r_*)$
using the applicable cutoff. For short supplier repairs the same bound at $r_*$ is below $p_1Q/1000$. Each prefix target is bounded by its
length. The global order and pending estimates instead use the actual
count of fixed $x_i$, below $\alpha_s n$. As in S the global omissions,
unmatched orders, pending losses and strip costs fit $10^9\delta H$,
charging at most twice the missed order for the incident edges.
The number of unpaid long lengths is bounded by the global unpaid
count outside pending windows because their internal lengths can
all be short. Thus the obstruction cost $10^{15}\delta H$ fits both
the second path lists and the greedy tests.

Complete long lengths, then grow omitted components from their
connected assigned parts. Each buffer has at most two further
predecessors. Use the parity protection of S. With $a'$ pending
windows the remaining label and length counts are $ka'/2$ and
$(k-1)a'$ respectively. Subtracting assigned edges gives F's parity
condition as an internal path label counts twice. The count of consumed
marks gives symmetric differences at most $10^{17}\delta H<\rho M$
per set, so the private completion applies. This proves
Theorem~\ref{P:main} with the stated inputs.

\paragraph{What remains.}
For $E_0=1$, $E_{i+1}=2^{E_i}$, $\log_{10} E_5$ is between
19728 and 19729. At the parameters of this part $m$ vanishes at $H=E_5$, and the physical
cutoff $k_0$ exceeds $H$. Thus the new matching estimate removes the
maximum from its hypotheses but the application still needs smaller
moments and less expenditure on the initial cuts and the repair lists.
The width lower bound here applies to the stated class of profiles
only. None of these obstructions is a lower bound on orders of
graceful trees.

\clearpage
\fancyhead[R]{\small References}
\phantomsection
\small
\paragraph{Attribution and license.}
This revision adapts the construction of Younso \cite{Y} under CC BY-SA 4.0 and uses the procedures of Folz \cite{F}. Changes include explicit order estimates, the corrected pruning count, a different matching argument and modified reserves. The revision is distributed under the same Creative Commons Attribution-ShareAlike 4.0 license, \url{https://creativecommons.org/licenses/by-sa/4.0/}.
\paragraph{Provenance.}
Christopher D. Long directed the research and checked and understood the strategy and selected estimates. He has not checked and understood the remaining details. OpenAI's ChatGPT developed the arguments, wrote the text and performed internal reviews and reference checks. Python was used to test finite identities, examples and numerical inequalities. The combined proof has not been externally refereed or formally verified.
\end{document}